\documentclass[10pt,reqno]{article}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,amsfonts,mathtools,latexsym}
\usepackage{booktabs,longtable,array,calc,etoolbox}

\makeatletter
\patchcmd\longtable{\par}{\if@noskipsec\mbox{}\fi\par}{}{}
\makeatother
\IfFileExists{upquote.sty}{\usepackage{upquote}}{}
\usepackage{graphicx}
\usepackage{xcolor}
\usepackage{microtype}
\UseMicrotypeSet[protrusion]{basicmath}
\usepackage[margin=0.9in]{geometry}
\usepackage{xurl}

\definecolor{webgreen}{rgb}{0,.42,0}
\definecolor{webbrown}{rgb}{.52,0,0}
\definecolor{webblue}{rgb}{0,0,.65}

\usepackage[colorlinks=true,
  linkcolor=webgreen,
  filecolor=webbrown,
  citecolor=webgreen,
  urlcolor=webblue,
  hypertexnames=false]{hyperref}

\providecommand{\tightlist}{%
  \setlength{\itemsep}{2pt}\setlength{\parskip}{0pt}}

\DeclareRobustCommand{\dotbrk}{\hspace{0pt}}

\title{Distinction Observable Theory (Part~II):\\Minimal Linear Realization, Cohomological Gluing,\\Fano--Paige Loops, and Quantum Contextuality}

\author{Igor M. Zhuk\\
Independent Researcher\\
\href{mailto:igor.m.zhuk@gmail.com}{\texttt{igor.m.zhuk@gmail.com}} \quad\textperiodcentered\quad
ORCID: \href{https://orcid.org/0009-0003-1670-8388}{\texttt{0009-0003-1670-8388}}}

\date{December 2, 2026}

\begin{document}

\maketitle

\begin{abstract}
This monograph (Part~II of \emph{Distinction Observable Theory}, edition \texttt{v4.0.1}) lifts the four finite set-theoretic restrictions of Part~I across nine chapters and $31$ proved statements while retaining explicit finite/exact verification throughout. First, endowing the observer's hidden memory with linear structure over a field $K$ yields the Ho--Kalman minimal realization $(A, B, C)$ of dimension $d_{\min} = \operatorname{rank}\mathcal{H}$ together with shifted-window observability criteria, while dyadic tail identification $\mathbb{Z}_2 \to \mathbb{R}/\mathbb{Z}$, Cayley steps $(I + \frac{h}{2}J_a)(I - \frac{h}{2}J_a)^{-1}$, and dual numbers $K[\varepsilon]/(\varepsilon^2)$ connect discrete ticks to smooth jets without unstated continuum postulates. Second, chain boundary cancellation $\partial_1\partial_2 = 0$ and discrete graph connections distinguish presheaf gluing failure from the non-trivial torsor cohomology $H^1(\mathcal{N}; \mathbb{F}_2) \cong \mathbb{F}_2^3$ on the checkerboard octahedron $O_6$, identify $\mathrm{Aut}(O_6) \cong W(B_3)$ of order $48$, and analyze non-split spinor extensions $Q_8$ and $2O$. Third, on $\mathrm{PG}(2, \mathbb{F}_2)$ unsigned multiplication is commutative and associative whereas signed $2$-cochains generate octonions, Paige's simple Moufang loop of order $120$ ($64 + 56 = 36 + 84 = 120$), and $84$ elementary sedenion zero-divisor quartets; in complex Hilbert space, the Walsh--Bloch transform maps the $16$ Boolean tables of $S_4$ across the positivity cascade $16 \to 8 \to 2$ with isotropic qubit \texttt{SIC-POVM} threshold $\lambda = 1/\sqrt{3}$, connects to the $64$ Hoggar lines in $\mathbb{C}^8$ (frame potential gap $7/810 > 0$) and Peres--Mermin coboundary obstructions, and establishes branch closure $W_\infty$. Fourth, Whitney cochains, semi-discrete Cahn--Hilliard mode windows on $O_6$, and exact rational sum-of-squares (\texttt{SOS}) certificates on the $21$-dimensional Fano flag space ($84 + 1687 = 1771$) lead to Lawvere's diagonal fixed-point limit of complete self-description. All $38/38$ gates of the companion single-threaded \texttt{Julia} verifier pass in exact integer and rational arithmetic with zero floating-point types.
\end{abstract}



\noindent\textbf{Companion Repository and Exact Arithmetic Verification:} Full bilingual edition (\texttt{v4.0.1}) and zero-float \texttt{Julia} verification suites (\texttt{23/23} gates for Part~I; \texttt{38/38} gates for Part~II) are archived at \href{https://github.com/Nondual-Observer/DOTheory}{\texttt{https://github.com/Nondual-Observer/DOTheory}} and Zenodo Concept DOI \href{https://doi.org/10.5281/zenodo.23481643}{\texttt{10.5281/zenodo.23481643}}.

\newpage
\tableofcontents

\clearpage
\section{Preface and Methodological Overview of Part II}\label{preface-and-methodological-overview-of-part-ii}

\textbf{Edition:} I. M. Zhuk. \emph{Mathematics of Observable Distinction. Book II. Memory, Continuous Continuation, Gluing, and the Quantum Scene} (Canonical Reader's Edition \texttt{v4.\dotbrk{}0}, Full Volume).\\
\textbf{Release Date:} November 10, 2026.\\
\textbf{Status:} Reference clean volume \texttt{v4.\dotbrk{}0} with explicit attribution of classical mathematical structures, the five-beat Observer Window methodological framework, and exact integer/rational verification free of floating-point arithmetic.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsection{1. Purpose and Architecture of Volume Two}\label{purpose-and-architecture-of-volume-two}

Volume Two of the monograph continues the development of Volume One (``Book I. The Observer, Distinction, and the Finite Core'') and answers the question posed in the concluding \texttt{Table I.\dotbrk{}9.\dotbrk{}3} of Book I: \textbf{what happens to the observer's operational contract \(\Gamma\) when we successively lift the four finite set-theoretic restrictions of Volume One?}

The four enrichments of Book II form a unified structural ladder, at each rung of which the backbone constructions of Book I return---the four-point scene \(S_4 = \mathbb{F}_2^2\), the checkerboard octahedron of six slices \(O_6\), the torsor presheaf \(\mathcal{S}_w\), and the triple parity charge \(\kappa = x_0 \oplus c_0 \oplus b_0\):

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{Enrichment I (Chapters \texttt{II.\dotbrk{}1--II.\dotbrk{}2}): Linear Memory and Continuous Continuation.}

  \begin{itemize}
  \tightlist
  \item
    In \texttt{Chapter II.\dotbrk{}1}, the finite Moore--Nerode memory automaton from \texttt{Chapters I.\dotbrk{}3} and \texttt{I.\dotbrk{}8} is endowed with a linear structure over a field \(K\): the observer's hidden memory appears as a minimal linear realization \((A, B, C)\) by the Ho--Kalman theorem, whose dimension is exactly equal to the rank of the infinite block Hankel matrix \(\mathcal{H}_f\).
  \item
    In \texttt{Chapter II.\dotbrk{}2}, the discrete observation step is connected to continuous time and smooth jets without a metaphysical ``leap into the continuum'': the dyadic map \(\mathbb{Z}_2 \to \mathbb{R}/\mathbb{Z}\) exhibits the first topological gluing of indistinguishable binary tails (\(0.0111\ldots_2 = 0.1000\ldots_2\)) while failing to be a group homomorphism owing to opposite carry directions, the Cayley transform maps an infinitesimal generator \(J_a\) into a reversible step \((I + \frac{h}{2}J_a)(I - \frac{h}{2}J_a)^{-1}\) with quadratic accuracy \(O(h^3)\), and the ring of dual numbers \(K[\varepsilon]/(\varepsilon^2)\) algebraizes the first-order derivative.
  \end{itemize}
\item
  \textbf{Enrichment II (Chapters \texttt{II.\dotbrk{}3--II.\dotbrk{}4}): Simplicial Gluing, Homology, Coverings, and Connection.}

  \begin{itemize}
  \tightlist
  \item
    In \texttt{Chapter II.\dotbrk{}3}, sign and orientation from \texttt{Chapter I.\dotbrk{}5} are joined with the nerve of a covering from \texttt{Chapter I.\dotbrk{}9} via the chain boundary operator \(\partial\) and coboundary \(\delta\): the identity \(\partial_1 \partial_2 = 0\) expresses exact sign cancellation along a twice-traversed seam. Two types of obstructions to global assembly are separated---violation of the sheaf axiom (the parity presheaf \(\mathcal{G}\)) and a non-trivial cohomology class \([w] \ne 0\) in \(H^1(\mathcal{N}; \mathbb{F}_2) \cong \mathbb{F}_2^3\) of the genuine torsor sheaf \(\mathcal{S}_w\) on the checkerboard octahedron \(O_6\).
  \item
    In \texttt{Chapter II.\dotbrk{}4}, a one-dimensional cycle is endowed with a monodromy group, a discrete connection on a graph, and the structure of a principal \(G\)-torsor. The central geometric bridge between Books I and II is proved: the Weyl group \(W(B_3) \cong \mathfrak{S}_4 \times C_2\) of order \(48\) is the full automorphism group \(\mathrm{Aut}(O_6)\) of the checkerboard octahedron of six slices, where the tetrahedral subgroup \(W(D_3) = T_d \cong \mathfrak{S}_4\) preserves the charge \(\kappa\) and permutes the four filled faces \(T_+\) (the four points of the scene \(S_4\)), the subgroup of proper rotations \(W(B_3)^+ \cong \mathfrak{S}_4\) permutes the four main diagonals of the cube (reversing \(\kappa\) on its \(12\) odd rotations), and the central inversion \(C_2 = \{\pm I_3\}\) swaps filled faces and hollow holes, reversing the parity charge \(\kappa \mapsto \kappa \oplus 1\).
  \end{itemize}
\item
  \textbf{Enrichment III (Chapters \texttt{II.\dotbrk{}5--II.\dotbrk{}7}): The Nonassociative Fano Step, Quantum Effects, and Contextuality.}

  \begin{itemize}
  \tightlist
  \item
    In \texttt{Chapter II.\dotbrk{}5}, the seven non-zero vectors of the three-bit charge space \(\mathbb{F}_2^3 \setminus \{0\}\) form the projective Fano plane \(\mathrm{PG}(2, \mathbb{F}_2)\). It is proved that the unsigned multiplication table along the Fano lines is commutative and associative (\(\cong \mathbb{F}_2[\mathbb{F}_2^3]\)), meaning that a sign-blind observer cannot distinguish the orientation of lines; a chosen signed \(2\)-cochain defines the nonassociative alternative algebra of octonions. Separately, in the split algebra over \(\mathbb{F}_2\), the simple Moufang loop---the Paige loop of order \(120\) (with trace split \(64 + 56 = 120\) and \(q_0\)-split \(36 + 84 = 120\))---is examined, while the next doubling step (\(8 \to 16\), sedenions) destroys alternativity and produces \(84\) elementary zero-divisor quartets.
  \item
    In \texttt{Chapter II.\dotbrk{}6}, the observer's operational contract \(\Gamma\) is transferred into a complex Hilbert space \(\mathcal{H} = \mathbb{C}^d\): the Walsh--Bloch transform maps the \(16\) Boolean tables of the four-point scene \(S_4\) into Hermitian qubit operators with a three-level positivity threshold (\(16 \to 8 \to 2\) for \(|\lambda| \le 1/\sqrt{3}\), \(1/\sqrt{3} < |\lambda| \le 1\), \(|\lambda| > 1\)), and the branch closure \(W_\infty\) yields the quantum analogue of the Nerode theorem.
  \item
    In \texttt{Chapter II.\dotbrk{}7}, the four single-point questions of the scene \(S_4\) at the threshold \(\lambda = 1/\sqrt{3}\) form the regular \texttt{SIC-POVM} tetrahedron of a qubit; the Hesse (\(d=3\)) and Hoggar (\(d=8\), \(64\) rays with frame matrix \(G_{\mathrm{frame}}^2 = 8 G_{\mathrm{frame}}\) of rank \(8\), integer matrix \(S^2 = 63 I_{64} + 18 S\) over \(\mathbb{Q}(i)\), and positive frame potential gap \(\Phi_3 - \Phi_3^{\mathrm{Welch}} = \frac{7}{810} > 0\)) packings are investigated, and the odd cohomological obstruction of the Peres--Mermin square is compared with the charge \(\kappa\) of Book I via one-dimensional cokernels over \(\mathbb{F}_2\) (without identifying the classes \([\beta_{\mathrm{PM}}]\) and \([\kappa]\) themselves in the absence of explicit chain maps between the complexes).
  \end{itemize}
\item
  \textbf{Enrichment IV (Chapters \texttt{II.\dotbrk{}8--II.\dotbrk{}9}): Cellular Limits, Rational Certificates, and Lawvere's Diagonal Limit.}

  \begin{itemize}
  \tightlist
  \item
    In \texttt{Chapter II.\dotbrk{}8}, five levels of transition from a finite cellular mesh to a continuous variational limit are strictly separated (Whitney forms, the semi-discrete Cahn--Hilliard gradient flow on a graph, and exact rational \texttt{SOS} non-negativity certificates on the \(21\)-dimensional flag space of the Fano plane with invariant decomposition \(84 + 1687 = 1771\)).
  \item
    In \texttt{Chapter II.\dotbrk{}9}, Lawvere's diagonal fixed-point theorem in Cartesian closed categories is proved as a strict internal limit of complete self-description of the observer, the nine canonical regimes of minimal memory across Books I--II are synthesized, and the boundary conditions for transitioning to the domain bridges of Book III are formulated.
  \end{itemize}
\end{enumerate}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsection{\texorpdfstring{2. Methodological Standard of Volume Two (\texttt{v4.\dotbrk{}0})}{2. Methodological Standard of Volume Two (v4.0)}}\label{methodological-standard-of-volume-two-v4.0}

The exposition across all nine chapters follows the unified methodological protocol of edition \texttt{v4.\dotbrk{}0} (set out in detail in \texttt{00\_\dotbrk{}Methodology/\dotbrk{}README.\dotbrk{}md}):

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{Five Beats of Shifting the Observer Window (\(\Pi_k \to \Pi_{k+1}\)):} separating the external carrier \(X\) from the internal reading window \(m_{\mathrm{acc}}\) (\(\mathcal{O} \notin X\)); exhibiting an explicit shadow witness in the instantaneous kernel (\(\ker C\), \(\ker \Pi_{\le 1}\), \(\ker p_{\mathrm{ab}}\), zero trace of a commutator); splitting the witness under an admissible continuation (\(C B^t\), \(T_{\mathrm{Cayley}}(h)\), loop holonomy \(\mathrm{Hol}_\Omega(\gamma)\), Kraus channel); performing the three-way check with a finite counterexample when a hypothesis is dropped; and crystallizing the minimal memory invariant.
\item
  \textbf{Three Solution-Count Regimes (\(|\mathcal{R}| \in \{1, >1, 0\}\)):} forced canonical uniqueness (\(|\mathcal{R}| = 1\): minimal dimension \(d_{\min} = \operatorname{rank}\mathcal{H}\), unique minimal depth \(W_\infty\), Welch threshold \(\lambda = 1/\sqrt{3}\)); gauge freedom of internal coordinates (\(|\mathcal{R}| > 1\): basis change group \(\mathrm{GL}_r(K)\), local frame changes \(h_v \in G\), choice of signed Fano cocycle); and structural obstruction (\(|\mathcal{R}| = 0\): emptiness of global sections \(\mathcal{S}_w(\mathcal{N}) = \varnothing\), non-splitting of \(Q_8 \twoheadrightarrow V_4\) and \(2^{3+3}\cdot\mathrm{GL}_3(2)\), Peres--Mermin and Hardy contextuality, Lawvere's diagonal obstruction).
\item
  \textbf{Explicit Attribution of Classical Foundations:} directly beneath the header of each of the \texttt{31} formal statements of the volume, \texttt{*Classical foundation.*} and \texttt{*Contribution of this book:*} are explicitly separated, ensuring that standard mathematical theorems are never conflated with the operational interpretation of DOT.
\end{enumerate}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsection{3. File Inventory of Volume Two}\label{file-inventory-of-volume-two}

{\def\LTcaptype{none} 

\begingroup\footnotesize\setlength{\tabcolsep}{4.5pt}
\begin{longtable}[]{@{}
  >{\centering\arraybackslash}p{(\linewidth - 6\tabcolsep) * \real{0.0447}}
  >{\raggedright\arraybackslash}p{(\linewidth - 6\tabcolsep) * \real{0.3653}}
  >{\raggedright\arraybackslash}p{(\linewidth - 6\tabcolsep) * \real{0.5499}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\centering
No.
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
File
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Contents
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\texttt{00} & \texttt{00\_\dotbrk{}PASSPORT\_\dotbrk{}BOOK\_\dotbrk{}II\_\dotbrk{}V4\_\dotbrk{}0\_\dotbrk{}EN.\dotbrk{}md} & Present master passport and methodological map of Volume Two \\
\texttt{01} & \texttt{01\_\dotbrk{}CHAPTER\_\dotbrk{}II\_\dotbrk{}01\_\dotbrk{}HIDDEN\_\dotbrk{}MEMORY\_\dotbrk{}RETURNS\_\dotbrk{}V4\_\dotbrk{}0\_\dotbrk{}EN.\dotbrk{}md} & Chapter \texttt{II.\dotbrk{}1}. Hidden Memory Returns: The Linear Observer, Hankel Matrices, and the Ho--Kalman Theorem \\
\texttt{02} & \texttt{02\_\dotbrk{}CHAPTER\_\dotbrk{}II\_\dotbrk{}02\_\dotbrk{}CONTINUOUS\_\dotbrk{}LIMIT\_\dotbrk{}WITHOUT\_\dotbrk{}LEAP\_\dotbrk{}V4\_\dotbrk{}0\_\dotbrk{}EN.\dotbrk{}md} & Chapter \texttt{II.\dotbrk{}2}. Continuous Continuation Without a Leap: Dyadic Gluing, Jets, the Cayley Transform, and Dual Numbers \\
\texttt{03} & \texttt{03\_\dotbrk{}CHAPTER\_\dotbrk{}II\_\dotbrk{}03\_\dotbrk{}WHEN\_\dotbrk{}LOCAL\_\dotbrk{}SECTIONS\_\dotbrk{}FAIL\_\dotbrk{}TO\_\dotbrk{}GLUE\_\dotbrk{}V4\_\dotbrk{}0\_\dotbrk{}EN.\dotbrk{}md} & Chapter \texttt{II.\dotbrk{}3}. When Local Sections Fail to Glue: Boundary Sign, the Nerve of Six Slices, and Homology of Obstructions \\
\texttt{04} & \texttt{04\_\dotbrk{}CHAPTER\_\dotbrk{}II\_\dotbrk{}04\_\dotbrk{}WHAT\_\dotbrk{}A\_\dotbrk{}LOOP\_\dotbrk{}ADDS\_\dotbrk{}COVERINGS\_\dotbrk{}AND\_\dotbrk{}HOLONOMY\_\dotbrk{}V4\_\dotbrk{}0\_\dotbrk{}EN.\dotbrk{}md} & Chapter \texttt{II.\dotbrk{}4}. What a Loop Adds: Coverings, Discrete Connection, Torsors, and the Symmetry Group of the Observer's Octahedron \\
\texttt{05} & \texttt{05\_\dotbrk{}CHAPTER\_\dotbrk{}II\_\dotbrk{}05\_\dotbrk{}NONASSOCIATIVE\_\dotbrk{}STEP\_\dotbrk{}FANO\_\dotbrk{}AND\_\dotbrk{}OCTONIONS\_\dotbrk{}V4\_\dotbrk{}0\_\dotbrk{}EN.\dotbrk{}md} & Chapter \texttt{II.\dotbrk{}5}. The Nonassociative Step: The Fano Plane, Octonions over \(\mathbb{F}_2\), the Paige Loop, and the Cayley--Dickson Tower \\
\texttt{06} & \texttt{06\_\dotbrk{}CHAPTER\_\dotbrk{}II\_\dotbrk{}06\_\dotbrk{}STATE\_\dotbrk{}EFFECT\_\dotbrk{}AND\_\dotbrk{}FUTURE\_\dotbrk{}QUANTUM\_\dotbrk{}QUESTION\_\dotbrk{}V4\_\dotbrk{}0\_\dotbrk{}EN.\dotbrk{}md} & Chapter \texttt{II.\dotbrk{}6}. State, Effect, and the Future Quantum Question: The Walsh--Bloch Bridge and Branch Closure \\
\texttt{07} & \texttt{07\_\dotbrk{}CHAPTER\_\dotbrk{}II\_\dotbrk{}07\_\dotbrk{}QUBIT\_\dotbrk{}HOGGAR\_\dotbrk{}AND\_\dotbrk{}LIMITS\_\dotbrk{}OF\_\dotbrk{}GLOBAL\_\dotbrk{}ASSIGNMENT\_\dotbrk{}V4\_\dotbrk{}0\_\dotbrk{}EN.\dotbrk{}md} & Chapter \texttt{II.\dotbrk{}7}. Qubit, Hoggar, and Limits of Global Assignment: The \texttt{SIC} Tetrahedron, the Peres--Mermin Square, and Charge \(\kappa\) \\
\texttt{08} & \texttt{08\_\dotbrk{}CHAPTER\_\dotbrk{}II\_\dotbrk{}08\_\dotbrk{}CELLS\_\dotbrk{}LIMITS\_\dotbrk{}VARIATIONAL\_\dotbrk{}AND\_\dotbrk{}SOS\_\dotbrk{}CERTIFICATES\_\dotbrk{}V4\_\dotbrk{}0\_\dotbrk{}EN.\dotbrk{}md} & Chapter \texttt{II.\dotbrk{}8}. Cells, Limits, Variational Flows, and Rational \texttt{SOS} Certificates on Fano Flags \\
\texttt{09} & \texttt{09\_\dotbrk{}CHAPTER\_\dotbrk{}II\_\dotbrk{}09\_\dotbrk{}LAWVERE\_\dotbrk{}SELF\_\dotbrk{}DESCRIPTION\_\dotbrk{}LIMIT\_\dotbrk{}AND\_\dotbrk{}SYNTHESIS\_\dotbrk{}I\_\dotbrk{}II\_\dotbrk{}V4\_\dotbrk{}0\_\dotbrk{}EN.\dotbrk{}md} & Chapter \texttt{II.\dotbrk{}9}. Limit of Self-Description (Lawvere's Theorem) and Synthesis of the Proved, Modeled, and Open in Books I--II \\
\texttt{10} & \texttt{10\_\dotbrk{}APPENDICES\_\dotbrk{}OPER\_\dotbrk{}Q\_\dotbrk{}GR\_\dotbrk{}VP\_\dotbrk{}AD\_\dotbrk{}BOOK\_\dotbrk{}II\_\dotbrk{}V4\_\dotbrk{}0\_\dotbrk{}EN.\dotbrk{}md} & Consolidated Appendices of Book II (\texttt{OPER}, \texttt{Q}, \texttt{GR-II}, \texttt{VP-II}, \texttt{AD-II}) \\
\texttt{11} & \texttt{11\_\dotbrk{}verify\_\dotbrk{}full\_\dotbrk{}book\_\dotbrk{}II\_\dotbrk{}v4\_\dotbrk{}0.\dotbrk{}jl} & Unified single-threaded \texttt{Julia 1.\dotbrk{}12.\dotbrk{}6} verifier for the complete Volume Two \texttt{v4.\dotbrk{}0} \\
\texttt{12} & \texttt{12\_\dotbrk{}book\_\dotbrk{}II\_\dotbrk{}v4\_\dotbrk{}0\_\dotbrk{}master\_\dotbrk{}certificate.\dotbrk{}json} & Machine certificate of passing all gates of Book II \texttt{v4.\dotbrk{}0} \\
\end{longtable}\endgroup

}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsection{\texorpdfstring{4. Attribution and Verification in Edition \texttt{v4.\dotbrk{}0}}{4. Attribution and Verification in Edition v4.0}}\label{attribution-and-verification-in-edition-v4.0}

Directly beneath the header of each of the \texttt{31} formal statements of Volume Two, \texttt{*Classical foundation.*} and \texttt{*Contribution of this book:*} are explicitly separated, and Appendix \texttt{VP-II} (\texttt{Section VP-II.\dotbrk{}2}) provides the complete certification registry across five epistemic statuses together with the bibliography of classical primary sources. All \texttt{38} gates of the single-threaded verifier \texttt{11\_\dotbrk{}verify\_\dotbrk{}full\_\dotbrk{}book\_\dotbrk{}II\_\dotbrk{}v4\_\dotbrk{}0.\dotbrk{}jl} (\texttt{36} mathematical gates across Chapters \texttt{II.\dotbrk{}1--II.\dotbrk{}9}, the system-wide text lint gate \texttt{GATE-II09-05}, and the exact-arithmetic enforcement gate \texttt{GATE-II-SYS-FLOAT} permitting \texttt{0} floating-point types) pass completely.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\clearpage
\section{Chapter II.1. Hidden Memory Returns: The Linear Observer, Hankel Matrices, and Minimal Realization}\label{chapter-ii.1.-hidden-memory-returns-the-linear-observer-hankel-matrices-and-minimal-realization}

Book I concluded at the boundary of the set-theoretic observation contract \(\Gamma\). In \texttt{Chapter I.\dotbrk{}3}, we proved the Moore--Nerode theorem: if the observer has access only to an external protocol of questions and partial actions, then two histories are indistinguishable if and only if they yield identical answers under all admissible future continuations, and the equivalence classes of this indistinguishability form a minimal finite memory automaton. In \texttt{Chapter I.\dotbrk{}8}, the same problem appeared from the perspective of a scalar numerical sequence \((s_0, s_1, s_2, \dots)\): the observer views an infinite tape of samples through a finite sliding window and assembles Hankel tables \(H_m = (s_{i+j})_{0 \le i,j < m}\) from them. By Kronecker's theorem (\texttt{Theorem I.\dotbrk{}8.\dotbrk{}3}), the finiteness of the rank of all such tables is equivalent to the fact that a finite linear recurrent memory is hidden behind the external sequence.

Within Book I, however, these two pictures---the automaton memory of Nerode classes and the numerical rank of Hankel matrices---had not yet been united into a single operator geometry. In \texttt{Chapter I.\dotbrk{}3}, states do not form a vector space and cannot be added to one another, whereas in \texttt{Chapter I.\dotbrk{}8} we dealt only with a scalar sequence without an explicitly written space of internal states, an input excitation operator, or an output reading operator. As soon as the observer acquires the right to add contributions (\texttt{Chapter I.\dotbrk{}5}) and multiply them by scalars from a field \(K\), the first question of Volume Two arises:

\begin{quote}
\textbf{How is the minimal hidden memory space of a linear observer structured---a space that cannot be seen in a single instantaneous frame, yet is uniquely recovered from the ``past \(\to\) future'' transfer table?}
\end{quote}

The present chapter opens \textbf{Enrichment I} (\texttt{Table I.\dotbrk{}9.\dotbrk{}3} of Book I) and provides a complete, constructive answer to this question. We will show that:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  even when the observed output space is one-dimensional (\(\dim_K Y = 1\)), any attempt to compress the description of the system to an instantaneous scalar snapshot destroys trajectory predictability as soon as hidden memory modes are activated;
\item
  the block Hankel operator \(\mathcal{H} = \mathcal{O}\mathcal{R}\), which connects past inputs to future readings, factors through the reachability operator \(\mathcal{R}\) and the observability operator \(\mathcal{O}\), and by the Ho--Kalman theorem its rank is equal to the exact dimension of the minimal linear realization \((A, B, C)\)---the linear dual of the minimal Nerode automaton;
\item
  on the four-point scene \(S_4 = \mathbb{F}_2^2\), shared across all chapters of Book I, a periodic traversal of the four states generates an explicit minimal linear realization in which one can directly see which memory coordinates hold the shift between the current frame and the future answer;
\item
  in the space of Boolean functions on the hypercube \(D^n = \{0,1\}^n\), the linear degeneracy of a blind projector is measured by the exact dimension defect formula \(2^n - (n+1)\), while in continuous quadratic memory functionals the requirement of preserving nearest-neighbor step interactions across all input vectors rigidly reduces the full coordinate permutation group \(\mathfrak{S}_n\) to the dihedral group of shifts and reflections.
\end{enumerate}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsection{\S{}II.1.1. Entry from the Observer's Contract: Why a Single Instantaneous Frame Is Insufficient}\label{ii.1.1.-entry-from-the-observers-contract-why-a-single-instantaneous-frame-is-insufficient}

Let us return to the baseline setup of Book I. Suppose the observer operates within an operational contract \(\Gamma\) in which, at each discrete time step \(t = 0, 1, 2, \dots\), they can apply an input action (an excitation question) \(u_t\) from a finite-dimensional input vector space \(U = K^p\) over a field \(K\) and read on the instrument an output response \(y_t\) in the observation space \(Y = K^m\).

Suppose an investigator, accustomed to trusting only what is directly visible on the instrument dial at moment \(t\), attempts to build a forecast according to the rule ``the next visible frame \(y_{t+1}\) is determined by the current visible frame \(y_t\) and the current input \(u_t\).'' In the simplest case of homogeneous evolution (\(u_t = 0\)), this would mean the existence of a linear operator \(F : Y \to Y\) such that \(y_{t+1} = F y_t\) holds for every trajectory.

Let us demonstrate on the most elementary example why this ``memoryless screen'' hypothesis collapses as soon as the carrier of the system contains even a single hidden degree of freedom orthogonal to the instantaneous reading.

Consider a two-dimensional internal state space \(V = K^2\) with state vector \(h_t = (h_{t,1}, h_{t,2})^{\mathsf{T}} \in K^2\), evolving according to the linear law \[
h_{t+1} = B h_t, \qquad y_t = C h_t,
\] where the step operator \(B : K^2 \to K^2\) and the reading operator \(C : K^2 \to K\) are given by the matrices \[
B = \begin{pmatrix} 0 & 1 \\ 1 & 0 \end{pmatrix}, \qquad C = \begin{pmatrix} 1 & 0 \end{pmatrix}.
\] The reading operator \(C\) sees only the first coordinate, \(y_t = h_{t,1}\), whereas the second coordinate \(h_{t,2}\) at moment \(t=0\) remains in the shadow (\(\ker C = \{(0, c)^{\mathsf{T}} : c \in K\}\)---the exact linear analogue of the indistinguishability fiber from \texttt{Chapter I.\dotbrk{}2}). Take two distinct initial states: \[
h^{(1)}_0 = \begin{pmatrix} 1 \\ 0 \end{pmatrix}, \qquad h^{(2)}_0 = \begin{pmatrix} 1 \\ 1 \end{pmatrix}.
\] At the initial moment \(t = 0\), the instrument produces the exact same response on both states: \[
y^{(1)}_0 = C h^{(1)}_0 = 1, \qquad y^{(2)}_0 = C h^{(2)}_0 = 1.
\] To an instantaneous reading, the states \(h^{(1)}_0\) and \(h^{(2)}_0\) are indistinguishable: their difference \(h^{(2)}_0 - h^{(1)}_0 = (0, 1)^{\mathsf{T}}\) lies entirely in the kernel \(\ker C\). However, already at the very next step \(t = 1\), the step operator \(B\) transports the hidden second coordinate into the reading window: \[
y^{(1)}_1 = C B h^{(1)}_0 = \begin{pmatrix} 1 & 0 \end{pmatrix} \begin{pmatrix} 0 & 1 \\ 1 & 0 \end{pmatrix} \begin{pmatrix} 1 \\ 0 \end{pmatrix} = 0,
\qquad
y^{(2)}_1 = C B h^{(2)}_0 = \begin{pmatrix} 1 & 0 \end{pmatrix} \begin{pmatrix} 0 & 1 \\ 1 & 0 \end{pmatrix} \begin{pmatrix} 1 \\ 1 \end{pmatrix} = 1.
\] No operator \(F : K \to K\) can simultaneously map the scalar \(y_0 = 1\) to both \(0\) and \(1\). The reason for this divergence is transparent: at moment \(t=0\), the second coordinate \(h_{0,2}\) is invisible to the direct question \(C\), but it \textbf{lives in the transferred question of the next step} \(C B = (0, 1)\). In the terminology of \texttt{Chapter I.\dotbrk{}2}, the action \(B\) performs the pullback (transfer) of the linear question \(C \mapsto C B\), and in the terminology of \texttt{Chapter I.\dotbrk{}3}, the pair \((C, CB)\) exhausts the linear memory of depth \(2\).

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsection{\texorpdfstring{\S{}II.1.2. Working Example on the Backbone of Book I: Traversal of the Four-Point Scene \(S_4\) and Its Hankel Rank}{\S{}II.1.2. Working Example on the Backbone of Book I: Traversal of the Four-Point Scene S\_4 and Its Hankel Rank}}\label{ii.1.2.-working-example-on-the-backbone-of-book-i-traversal-of-the-four-point-scene-s_4-and-its-hankel-rank}

Before formulating the general theorems on block Hankel operators, let us examine how linear memory operates on the central object of Volume One---the four-point scene \[
S_4 = \mathbb{F}_2^2 = \{00, 01, 10, 11\}.
\] In \texttt{Chapter I.\dotbrk{}9} (\texttt{Theorem I.\dotbrk{}9.\dotbrk{}3a}), three basic binary questions (the coordinate partitions \(X, C, B\)) acted on the scene \(S_4\), corresponding to the three non-trivial characters \(\chi_{10}, \chi_{01}, \chi_{11}\) of the group \(\mathbb{F}_2^2\). Suppose now that the system performs a deterministic cyclic traversal of the four points of the scene \(S_4\): \[
00 \longrightarrow 01 \longrightarrow 11 \longrightarrow 10 \longrightarrow 00 \longrightarrow \cdots
\] (a Gray code traversal, where exactly one bit changes at each step), while the observer at each step \(t = 0, 1, 2, \dots\) reads a scalar signal \(s_t \in K\) (over the field \(K = \mathbb{Q}\) or \(K = \mathbb{F}_2\)) using a chosen linear sensor.

Let us record what Hankel rank \(\operatorname{rank} \mathcal{H}_s\) the observer sees depending on which question on \(S_4\) they read:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{Constant sensor \(q_{\mathrm{const}}(x) = 1\).} This generates the stationary sequence \(s = (1, 1, 1, 1, \dots)\) with characteristic polynomial \(\lambda - 1 = 0\). All Hankel minors of order \(\ge 2\) vanish, and \(\operatorname{rank} \mathcal{H}_s = 1\): the observer only needs to remember a single scalar state.
\item
  \textbf{Axial question \(X(x_1, x_2) = x_1 + x_2 \pmod 2\) (checkerboard parity on \(S_4\)).} Along the traversal \(00 \to 01 \to 11 \to 10\), the parity takes alternating values \[
  s^{(X)} = (0, 1, 0, 1, 0, 1, \dots), \qquad s^{(X)}_{t+2} = s^{(X)}_t.
  \] The two-dimensional Hankel window \[
  H_2(s^{(X)}) = \begin{pmatrix} 0 & 1 \\ 1 & 0 \end{pmatrix}
  \] is non-singular over any field \(K\), and all windows \(H_m(s^{(X)})\) for \(m \ge 2\) have \(\operatorname{rank} H_m(s^{(X)}) = 2\). Although the scene \(S_4\) itself consists of \(4\) points, the parity question \(X\) glues opposite vertices of the square (\(00 \sim 11\) and \(01 \sim 10\)), compressing the minimal linear memory to dimension \(d_{\min} = 2\).
\item
  \textbf{Single-point indicator \(q_{00}(x) = \delta_{x, 00}\) over the field \(K = \mathbb{Q}\).} This generates the \(4\)-periodic impulse sequence \[
  s^{(00)} = (1, 0, 0, 0, 1, 0, 0, 0, \dots), \qquad s^{(00)}_{t+4} = s^{(00)}_t.
  \] The four-dimensional Hankel window takes the form \[
  H_4(s^{(00)}) = \begin{pmatrix}
  1 & 0 & 0 & 0 \\
  0 & 0 & 0 & 1 \\
  0 & 0 & 1 & 0 \\
  0 & 1 & 0 & 0
  \end{pmatrix}, \qquad \det H_4(s^{(00)}) = -1 \ne 0,
  \] and \(\operatorname{rank} H_m(s^{(00)}) = 4\) holds for all \(m \ge 4\). The minimal linear realization \((A, B, C)\) has dimension \(4\) and recovers all four phases of the scene \(S_4\): \[
  B = \begin{pmatrix}
  0 & 1 & 0 & 0 \\
  0 & 0 & 1 & 0 \\
  0 & 0 & 0 & 1 \\
  1 & 0 & 0 & 0
  \end{pmatrix}, \qquad
  A = \begin{pmatrix} 1 \\ 0 \\ 0 \\ 0 \end{pmatrix}, \qquad
  C = \begin{pmatrix} 1 & 0 & 0 & 0 \end{pmatrix}, \qquad
  s^{(00)}_t = C B^t A.
  \]
\item
  \textbf{Two-question sensor \((x_1, x_2) \in \mathbb{Q}^2\) along the Gray traversal \(00 \to 01 \to 11 \to 10\).} If we consider the first coordinate \(x_1 = (0, 0, 1, 1, 0, 0, 1, 1, \dots)\) over \(\mathbb{Q}\), the sum of two half-periods is constant: \(s_{t+2} + s_t = 1\), whence \(s_{t+3} + s_{t+1} = 1\), and subtraction yields the third-order recurrence \[
  s_{t+3} - s_{t+2} + s_{t+1} - s_t = 0 \qquad \bigl((\lambda - 1)(\lambda^2 + 1) = 0\bigr).
  \] The Hankel matrix \(H_3(x_1)\) has determinant \[
  \det \begin{pmatrix} 0 & 0 & 1 \\ 0 & 1 & 1 \\ 1 & 1 & 0 \end{pmatrix} = -1 \ne 0,
  \] so \(\operatorname{rank} \mathcal{H}_{x_1} = 3\): the third mode (\(\lambda = 1\)) stores the constant mean offset \(1/2\), while the pair of complex-conjugate modes (\(\lambda = \pm i\), i.e., the \(90^\circ\) rotation from \texttt{Chapter I.\dotbrk{}5}) stores the phase of oscillation around that mean.
\end{enumerate}

\paragraph{\texorpdfstring{Table II.1.1. Hankel Rank and Minimal Memory Dimension under Traversal of the Scene \(S_4\)}{Table II.1.1. Hankel Rank and Minimal Memory Dimension under Traversal of the Scene S\_4}}\label{table-ii.1.1.-hankel-rank-and-minimal-memory-dimension-under-traversal-of-the-scene-s_4}

{\def\LTcaptype{none} 

\begingroup\footnotesize\setlength{\tabcolsep}{4.5pt}
\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\linewidth - 10\tabcolsep) * \real{0.2232}}
  >{\centering\arraybackslash}p{(\linewidth - 10\tabcolsep) * \real{0.1760}}
  >{\centering\arraybackslash}p{(\linewidth - 10\tabcolsep) * \real{0.1566}}
  >{\centering\arraybackslash}p{(\linewidth - 10\tabcolsep) * \real{0.0724}}
  >{\raggedright\arraybackslash}p{(\linewidth - 10\tabcolsep) * \real{0.3318}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Observed question on \(S_4\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\centering
Generated sequence \((s_0, s_1, s_2, s_3, \dots)\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\centering
Annihilating polynomial \(P(\lambda)\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\centering
Hankel rank \(\operatorname{rank}\mathcal{H}_s\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Meaning of the retained memory states
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
Constant \(q_{\mathrm{const}}\) & \((1, 1, 1, 1, \dots)\) & \(\lambda - 1\) & \(1\) & Constant scale level only \\
Parity \(X(x) = x_1 \oplus x_2\) & \((0, 1, 0, 1, \dots)\) & \(\lambda^2 - 1\) & \(2\) & Two checkerboard parts \(\{00,11\}\) and \(\{01,10\}\) \\
Coordinate \(x_1\) (over \(\mathbb{Q}\)) & \((0, 0, 1, 1, \dots)\) & \((\lambda - 1)(\lambda^2 + 1)\) & \(3\) & Mean level \(+\) two-dimensional oscillator \(\lambda^2 = -1\) \\
Vertex indicator \(q_{00}\) & \((1, 0, 0, 0, \dots)\) & \(\lambda^4 - 1\) & \(4\) & Full distinction of all \(4\) phases of the scene \(S_4\) \\
\end{longtable}\endgroup

}

This example immediately makes tangible the central idea of the chapter: \textbf{the dimension of minimal internal memory is not the ``size of the carrier in nature,'' but the exact number of independent future continuation modes distinguished by the observer's chosen question.}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsection{\texorpdfstring{\S{}II.1.3. The Operator Triple \((A, B, C)\), Hankel Factorization \(\mathcal{H} = \mathcal{O}\mathcal{R}\), and the Ho--Kalman Theorem}{\S{}II.1.3. The Operator Triple (A, B, C), Hankel Factorization \textbackslash mathcal\{H\} = \textbackslash mathcal\{O\}\textbackslash mathcal\{R\}, and the Ho--Kalman Theorem}}\label{ii.1.3.-the-operator-triple-a-b-c-hankel-factorization-mathcalh-mathcalomathcalr-and-the-hokalman-theorem}

Let us now pass to the general linear case. Let \(K\) be an arbitrary field, \(U = K^p\) the space of inputs, and \(Y = K^m\) the space of outputs (instrument readings).

\begin{quote}
\textbf{Definition II.1.1 (Linear system with memory and its Markov parameters).}\\
A \emph{linear realization} of dimension \(d\) over a field \(K\) is a triple of linear operators \((A, B, C)\) with a hidden state space \(V = K^d\):

\begin{itemize}
\tightlist
\item
  \(A : U \to V\) is the \emph{write (input) operator}, converting an input impulse into an initial excitation of memory;
\item
  \(B : V \to V\) is the \emph{step (internal dynamics) operator}, updating the memory over a single time step;
\item
  \(C : V \to Y\) is the \emph{read (output) operator}, projecting the internal state onto the instrument dial.
\end{itemize}

Given an input sequence \((u_0, u_1, \dots)\) and an initial state \(h_0 \in V\), the system evolves according to the rule \[
h_{t+1} = B h_t + A u_t, \qquad y_t = C h_t = C B^t h_0 + \sum_{k=0}^{t-1} C B^{t-1-k} A u_k.
\] The sequence of unit-impulse response operators \[
M_t = C B^t A \in \mathrm{Hom}_K(U, Y), \qquad t = 0, 1, 2, \dots,
\] is called the sequence of \emph{Markov parameters} of the realization \((A, B, C)\).
\end{quote}

In this equation, two components of the external response \(y_t\) are clearly visible:

\begin{itemize}
\tightlist
\item
  the first term \(C B^t h_0\) is the \emph{free (inertial) response} of the memory \(h_0\) already accumulated in the past when the external input is turned off (\(u_k = 0\));
\item
  the second sum \(\sum_{k=0}^{t-1} M_{t-1-k} u_k\) is the \emph{forced convolution} of past input excitations with the Markov parameters \(M_r = C B^r A\).
\end{itemize}

To separate the internal geometry of memory from the arbitrariness of choosing a basis in the space \(V\), we introduce two canonical maps connecting the hidden space \(V\) with the infinite past and the infinite future.

\begin{quote}
\textbf{Definition II.1.2 (Reachability operator \(\mathcal{R}\), observability operator \(\mathcal{O}\), and block Hankel operator \(\mathcal{H}\)).}\\
For each window horizon \(N \ge 1\), we define:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  The \emph{\(N\)-step reachability operator} \(\mathcal{R}_N : U^N \to V\): \[
  \mathcal{R}_N (u_0, u_1, \dots, u_{N-1})^{\mathsf{T}} = \sum_{j=0}^{N-1} B^j A u_j = \begin{pmatrix} A & BA & B^2 A & \cdots & B^{N-1} A \end{pmatrix} \begin{pmatrix} u_0 \\ u_1 \\ \vdots \\ u_{N-1} \end{pmatrix}.
  \]
\item
  The \emph{\(N\)-step observability operator} \(\mathcal{O}_N : V \to Y^N\): \[
  \mathcal{O}_N h = \begin{pmatrix} C h \\ C B h \\ \vdots \\ C B^{N-1} h \end{pmatrix} = \begin{pmatrix} C \\ CB \\ \vdots \\ CB^{N-1} \end{pmatrix} h.
  \]
\item
  The \emph{block Hankel matrix of order \(N\)}, \(\mathcal{H}_N : U^N \to Y^N\), assembled from the Markov parameters \(M_{i+j} = C B^{i+j} A\): \[
  \mathcal{H}_N = \begin{pmatrix}
  M_0 & M_1 & M_2 & \cdots & M_{N-1} \\
  M_1 & M_2 & M_3 & \cdots & M_N \\
  \vdots & \vdots & \vdots & \ddots & \vdots \\
  M_{N-1} & M_N & M_{N+1} & \cdots & M_{2N-2}
  \end{pmatrix}.
  \] As \(N \to \infty\) (on the space of finitely supported input sequences \(U^{(\mathbb{N})}\) and the space of all output trajectories \(Y^{\mathbb{N}}\)), these maps define the full operators \(\mathcal{R} : U^{(\mathbb{N})} \to V\), \(\mathcal{O} : V \to Y^{\mathbb{N}}\), and the infinite block Hankel operator \(\mathcal{H} : U^{(\mathbb{N})} \to Y^{\mathbb{N}}\).
\end{enumerate}
\end{quote}

By the rule of block matrix multiplication itself, the \((i,j)\)-th block of the product \(\mathcal{O}_N \mathcal{R}_N\) equals \((C B^i)(B^j A) = C B^{i+j} A = M_{i+j}\). Thus, for every \(N \ge 1\) (and in the limit \(N = \infty\)), we have the fundamental factorization: \[
\mathcal{H}_N = \mathcal{O}_N \mathcal{R}_N, \qquad \mathcal{H} = \mathcal{O} \mathcal{R}.
\]

{\footnotesize\begin{verbatim}
   FACTORIZATION OF THE BLOCK HANKEL OPERATOR THROUGH HIDDEN MEMORY V

      Past inputs U^(N)                    Future readings Y^N
             |                                     ^
             |  Reachability operator R            |  Observability operator O
             v                                     |
             +-------->  Hidden memory V  ---------+
                      (minimal quotient:
                       Im(R) / (Im(R) cap Ker(O)))

      External transfer "past -> future":   H = O * R
      Minimal memory dimension:             d_min = rank(H)
\end{verbatim}}

This identity expresses the construction of Book I in linear form:

\begin{itemize}
\tightlist
\item
  the subspace \(\operatorname{Im} \mathcal{R} \subseteq V\) consists of all states that can be excited by input protocols from the past (the linear analogue of reachable classes from \texttt{Chapter I.\dotbrk{}3});
\item
  the subspace \(\ker \mathcal{O} \subseteq V\) consists of all ``silent'' states yielding a zero response \(C B^i h = 0\) at all future steps \(i \ge 0\) (the linear analogue of the indistinguishability kernel \(\sim_\Gamma\) from \texttt{Chapter I.\dotbrk{}3});
\item
  the quotient space \(\operatorname{Im}\mathcal{R} / (\operatorname{Im}\mathcal{R} \cap \ker \mathcal{O}) \cong \operatorname{Im}(\mathcal{O}\mathcal{R}) = \operatorname{Im}\mathcal{H}\) is precisely the \textbf{observer's minimal memory space}, purged of both unreachable parasitic coordinates and unobservable shadow modes.
\end{itemize}

Let us now state and prove the central theorems on observability, the Ho--Kalman minimal realization, and window stabilization.

\begin{quote}
\textbf{Theorem II.1.1 (Cayley--Hamilton observability criterion and stabilization at a shift threshold \(j_0\)).}\\
\emph{Classical foundation.} Kalman's observability criterion for finite-dimensional linear systems (Kalman, 1960) and stabilization of ascending kernel filtrations via the Cayley--Hamilton theorem. \emph{Contribution of this book:} Shifted-window observability formula \((C B^{j_0}, \dots, C B^{j_0+r-1})|_{W_0}\) under delay threshold \(j_0\), separating zero single-slice response from joint injectivity over horizon \(r\). Let \(\dim_K V = d < \infty\).

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  The descending chain of partial observability kernels \(\ker \mathcal{O}_1 \supseteq \ker \mathcal{O}_2 \supseteq \cdots \supseteq \ker \mathcal{O}_N \supseteq \cdots\) stabilizes no later than step \(N = d\): \[
  \ker \mathcal{O}_d = \ker \mathcal{O}_{d+1} = \cdots = \ker \mathcal{O} = \bigcap_{i=0}^{d-1} \ker(C B^i).
  \] The pair \((B, C)\) is completely observable (\(\ker \mathcal{O} = \{0\}\)) if and only if \(\operatorname{rank} \mathcal{O}_d = d\). Dually, the pair \((A, B)\) is completely reachable (\(\operatorname{Im}\mathcal{R} = V\)) if and only if \(\operatorname{rank} \mathcal{R}_d = d\).
\item
  Suppose a shift delay with threshold \(j_0 \ge 0\) acts on the hidden space \(V\): for some subspace of initial perturbations \(W_0 \subseteq V\) of dimension \(r_0 = \dim_K W_0 \ge 1\), one has \(C B^t W_0 = \{0\}\) for all \(0 \le t < j_0\), whereas the joint post-threshold window of length \(r_0\), \(\mathcal{O}_{[j_0, j_0+r_0-1]}|_{W_0} = (C B^{j_0}, \dots, C B^{j_0+r_0-1})^{\mathsf{T}}|_{W_0} : W_0 \to Y^{r_0}\), is injective (in particular, for \(r_0 = 1\) the map \(C B^{j_0}|_{W_0}\) itself is injective, while for \(r_0 = 2\) and scalar output \(\dim_K Y = 1\) the pair of rows \((C B^{j_0}, C B^{j_0+1})|_{W_0}\) is injective). Then any window of length \(N \le j_0\) is completely blind to perturbations from \(W_0\), whereas for every \(h_0 \in W_0 \setminus \{0\}\) with non-vanishing leading response \(C B^{j_0} h_0 \ne 0\), the reading window \(0 \le t \le j_0 + r_0 - 1\) uniquely recovers both the delay threshold \(j_0\) and the perturbation vector \(h_0 \in W_0\).
\end{enumerate}
\end{quote}

\textbf{Proof.}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\item
  By the Cayley--Hamilton theorem, the characteristic polynomial \(\chi_B(\lambda) = \lambda^d + c_{d-1}\lambda^{d-1} + \cdots + c_0 \in K[\lambda]\) annihilates the operator \(B\): \[
  B^d = -c_{d-1} B^{d-1} - \cdots - c_1 B - c_0 I_V.
  \] Multiplying this identity on the left by \(C B^k\) (\(k \ge 0\)), we obtain by induction that every row of the block \(C B^{d+k}\) is a linear combination of the first \(d\) block rows \(C, CB, \dots, C B^{d-1}\). Consequently, if a vector \(h \in V\) satisfies \(C B^i h = 0\) for all \(0 \le i \le d-1\), then \(C B^i h = 0\) holds for all \(i \ge d\) as well, whence \(\ker \mathcal{O} = \ker \mathcal{O}_d\). By the rank-nullity theorem, \(\ker \mathcal{O}_d = \{0\}\) is equivalent to \(\operatorname{rank} \mathcal{O}_d = d\). The reachability statement follows by passing to the dual operators \((B^{\mathsf{T}}, A^{\mathsf{T}})\).
\item
  Let \(h_0 \in W_0 \setminus \{0\}\) satisfy \(C B^{j_0} h_0 \ne 0\). By hypothesis, \(y_t = C B^t h_0 = 0\) for all \(0 \le t < j_0\), so any window of length \(N \le j_0\) outputs the zero column on \(h_0\) and cannot distinguish \(h_0\) from the zero state (the shadow witness \((h_0, 0) \in \ker \mathcal{O}_{j_0}\)). Conversely, on the index window \(0 \le t \le j_0 + r_0 - 1\), the index of the first non-zero response \(y_{j_0} = C B^{j_0} h_0 \ne 0\) uniquely fixes the delay threshold \(j_0\), and the injectivity of the map \(\mathcal{O}_{[j_0, j_0+r_0-1]}|_{W_0}\) uniquely recovers all \(r_0\) coordinates of the vector \(h_0 \in W_0\) from the sample vector \((y_{j_0}, \dots, y_{j_0+r_0-1})^{\mathsf{T}}\). \(\blacksquare\)
\end{enumerate}

\begin{quote}
\textbf{Theorem II.1.2 (Ho--Kalman theorem on minimal linear realization and canonical uniqueness).}\\
\emph{Classical foundation.} The Ho--Kalman minimal linear realization theorem via block Hankel factorization (Ho and Kalman, 1966) and M. P. Sch\"utzenberger's theory of rational series (1961). \emph{Contribution of this book:} Operational reading of the minimal state dimension \(\dim V_{\min} = \operatorname{rank}\mathcal{H}_f\) as linear observer memory carrying the \(\mathrm{GL}_r(K)\) basis gauge torsor (\(|\mathcal{R}| > 1\)). Let an infinite sequence of Markov parameters \((M_0, M_1, M_2, \dots)\) be given, where \(M_t \in \mathrm{Hom}_K(U, Y)\), and let \(\mathcal{H}\) be the corresponding infinite block Hankel operator.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  A finite-dimensional linear realization \((A, B, C)\) of the sequence \((M_t)_{t \ge 0}\) exists if and only if \(\operatorname{rank} \mathcal{H} = r < \infty\).
\item
  The smallest possible state space dimension among all realizations of the sequence \((M_t)\) is exactly equal to the rank of the Hankel operator: \[
  d_{\min} = \operatorname{rank} \mathcal{H}.
  \] Moreover, a minimal realization \((A_{\min}, B_{\min}, C_{\min})\) of dimension \(r = \operatorname{rank} \mathcal{H}\) is constructed explicitly from any finite full-rank window \(\mathcal{H}_N\) (\(\operatorname{rank} \mathcal{H}_N = \operatorname{rank} \mathcal{H}_{N+1} = r\)): if \(\mathcal{H}_N = P Q\) is a full-rank (skeleton) factorization of the matrix \(\mathcal{H}_N\) into a matrix of full column rank \(P \in K^{mN \times r}\) and a matrix of full row rank \(Q \in K^{r \times pN}\) with left and right inverses \(P^+ P = I_r\), \(Q Q^+ = I_r\), and \(\sigma(\mathcal{H}_N)\) is the one-step shifted Hankel matrix \(\bigl(M_{i+j+1}\bigr)_{0 \le i,j < N}\), then the triple \[
  A_{\min} = Q E_U, \qquad B_{\min} = P^+ \,\sigma(\mathcal{H}_N)\, Q^+, \qquad C_{\min} = E_Y^{\mathsf{T}} P
  \] (where \(E_U : U \to U^N\) is the embedding into the first block and \(E_Y^{\mathsf{T}} : Y^N \to Y\) is the projection onto the first block) satisfies \(C_{\min} B_{\min}^t A_{\min} = M_t\) for all \(t \ge 0\).
\item
  A realization \((A, B, C)\) of dimension \(d\) is minimal (\(d = \operatorname{rank}\mathcal{H}\)) if and only if it is simultaneously completely reachable (\(\operatorname{rank}\mathcal{R}_d = d\)) and completely observable (\(\operatorname{rank}\mathcal{O}_d = d\)). Any two minimal realizations \((A_1, B_1, C_1)\) and \((A_2, B_2, C_2)\) of the same sequence \((M_t)\) are isomorphic: there exists a unique invertible memory coordinate change operator \(S \in \mathrm{GL}_r(K)\) such that \[
  A_2 = S A_1, \qquad B_2 = S B_1 S^{-1}, \qquad C_2 = C_1 S^{-1}.
  \]
\end{enumerate}
\end{quote}

\textbf{Proof.}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\item
  If a realization \((A, B, C)\) of dimension \(d\) exists, then the factorization \(\mathcal{H} = \mathcal{O}\mathcal{R}\) through the space \(V = K^d\) immediately yields the bound \[
  \operatorname{rank} \mathcal{H} = \operatorname{rank}(\mathcal{O}\mathcal{R}) \le \dim_K V = d < \infty.
  \] This also shows that every realization must have dimension \(d \ge \operatorname{rank} \mathcal{H}\).
\item
  Conversely, suppose \(\operatorname{rank} \mathcal{H} = r < \infty\). Choose a finite horizon \(N\) on which the full rank \(\operatorname{rank} \mathcal{H}_N = r\) is attained. On the column space \(V_{\min} = \operatorname{Im}\mathcal{H} \cong K^r\), the row-shift operator \((y_0, y_1, y_2, \dots)^{\mathsf{T}} \mapsto (y_1, y_2, y_3, \dots)^{\mathsf{T}}\) is well-defined (since the columns of the shifted matrix \(\sigma(\mathcal{H})\) are the columns of the original matrix \(\mathcal{H}\) with the column index shifted by one). In the basis specified by the skeleton factorization \(\mathcal{H}_N = P Q\), the shifted matrix \(\sigma(\mathcal{H}_N)\) has the form \(P B_{\min} Q\), whence \(B_{\min} = P^+ \sigma(\mathcal{H}_N) Q^+\), and by induction \(\sigma^t(\mathcal{H}_N) = P B_{\min}^t Q\). Extracting the top-left \((0,0)\) block by multiplying on the left by \(E_Y^{\mathsf{T}}\) and on the right by \(E_U\), we obtain \[
  M_t = E_Y^{\mathsf{T}} \sigma^t(\mathcal{H}_N) E_U = (E_Y^{\mathsf{T}} P) B_{\min}^t (Q E_U) = C_{\min} B_{\min}^t A_{\min},
  \] which proves the equality \(d_{\min} = r = \operatorname{rank}\mathcal{H}\) for any input dimension \(p = \dim_K U\) and any output dimension \(m = \dim_K Y\).
\item
  If a realization \((A, B, C)\) of dimension \(d\) is reachable and observable, then \(\mathcal{R}_d\) is surjective and \(\mathcal{O}_d\) is injective, so \(\operatorname{rank}\mathcal{H}_d = \operatorname{rank}(\mathcal{O}_d \mathcal{R}_d) = d\). Conversely, if \(d = \operatorname{rank}\mathcal{H}\), then in the inequality \(r = \operatorname{rank}(\mathcal{O}_d \mathcal{R}_d) \le \min(\operatorname{rank}\mathcal{O}_d, \operatorname{rank}\mathcal{R}_d) \le d = r\) both operators \(\mathcal{O}_d\) and \(\mathcal{R}_d\) must have full rank \(r\). Finally, for two minimal realizations \((A_1, B_1, C_1)\) and \((A_2, B_2, C_2)\), the equality \(\mathcal{O}_1 \mathcal{R}_1 = \mathcal{H}_r = \mathcal{O}_2 \mathcal{R}_2\) with injective \(\mathcal{O}_1, \mathcal{O}_2\) and surjective \(\mathcal{R}_1, \mathcal{R}_2\) uniquely determines the operator \(S = \mathcal{O}_2^+ \mathcal{O}_1 = \mathcal{R}_2 \mathcal{R}_1^+ \in \mathrm{GL}_r(K)\) conjugating the two triples. \(\blacksquare\)
\end{enumerate}

\begin{quote}
\textbf{Remark II.1.1 (The exact place of the Ho--Kalman theorem in the architecture of the monograph and the \(|\mathcal{R}|\) regimes).}\\
In older laboratory notes, an imprecise caveat appeared suggesting that the Hankel rank behaves differently when \(\dim Y = 1\) versus \(\dim Y > 1\). Theorem II.1.2 removes this ambiguity: \textbf{for any dimensions of the input and output windows, the rank of the block Hankel operator \(\operatorname{rank}\mathcal{H}\) is exactly equal to the dimension of the minimal state space \(d_{\min}\).} The difference between the scalar case (\(p = m = 1\), \texttt{Chapter I.\dotbrk{}8}) and the multivariable case (\(p, m \ge 1\)) consists solely in the fact that in the scalar case a minimal realization is determined up to similarity by a single characteristic recurrence polynomial, whereas for \(p, m > 1\) the operator \(B_{\min}\) may possess several Jordan blocks (invariant factors) read by different channels of the output \(Y\). In terms of the solution count \(|\mathcal{R}|\), this theorem cleanly separates two regimes: \textbf{canonical uniqueness (\(|\mathcal{R}| = 1\))} belongs to the externally testable minimal dimension \(d_{\min} = \operatorname{rank}\mathcal{H}\) and the similarity invariants of \(B_{\min}\), whereas the choice of a specific internal memory basis forms a \textbf{gauge torsor (\(|\mathcal{R}| > 1\))} under the action of the general linear group \(S \in \mathrm{GL}_r(K)\).
\end{quote}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsection{\S{}II.1.4. Walsh--Fourier Decomposition on the Boolean Cube and the Cost of Linear Coarsening}\label{ii.1.4.-walshfourier-decomposition-on-the-boolean-cube-and-the-cost-of-linear-coarsening}

In \texttt{Chapter I.\dotbrk{}5} and \texttt{Chapter I.\dotbrk{}6}, we saw how a canonical basis of signed characters arises on the finite abelian group \(G = \mathbb{F}_2^n\) (the Boolean cube \(D^n = \{0,1\}^n\)). Let us now examine from the standpoint of the linear observer what happens when the instrument is capable of retaining in memory only \textbf{affine-linear} questions of degree \(\le 1\) on the cube \(D^n\), discarding all pairwise and higher-order interactions among the bits.

Let \(K\) be a field of characteristic \(\operatorname{char} K \ne 2\) (for example, \(K = \mathbb{Q}\) or \(K = \mathbb{R}\); recall that by the \emph{zero field} in the function space \(K^{D^n}\) we mean the identically zero function \(0_{D^n}(x) \equiv 0\)). The space of all scalar functions \(f : D^n \to K\) has dimension \(\dim_K K^{D^n} = 2^n\). For each bit mask vector \(S = (s_1, \dots, s_n) \in \{0,1\}^n\) with Hamming weight \(|S| = s_1 + \cdots + s_n\), define the Walsh character \(w_S : D^n \to \{\pm 1\} \subset K\): \[
w_S(x) = (-1)^{\langle S, x \rangle} = \prod_{i : s_i = 1} (-1)^{x_i}, \qquad x = (x_1, \dots, x_n) \in D^n.
\] The characters \(\{w_S\}_{S \in \{0,1\}^n}\) are pairwise orthogonal with respect to the normalized inner product \[
\langle f, g \rangle = \frac{1}{2^n} \sum_{x \in D^n} f(x) g(x), \qquad \langle w_S, w_T \rangle = \delta_{S, T},
\] and form an orthonormal basis of the space \(K^{D^n}\). Moreover, the interaction degree \(|S|\) decomposes the space \(K^{D^n}\) into an orthogonal direct sum of graded layers: \[
K^{D^n} = \bigoplus_{k=0}^n W_k, \qquad W_k = \operatorname{span}_K \{ w_S : |S| = k \}, \qquad \dim_K W_k = \binom{n}{k}.
\] The subspace of affine-linear questions of degree \(\le 1\) takes the form \[
W_{\le 1} = W_0 \oplus W_1 = \operatorname{span}_K \{ 1, w_{e_1}, \dots, w_{e_n} \}, \qquad \dim_K W_{\le 1} = n + 1.
\]

\begin{quote}
\textbf{Proposition II.1.1 (Defect of the linear projector on the Boolean cube \(D^n\) and invisibility of pure interactions).}\\
\emph{Classical foundation.} Walsh--Hadamard transform and character orthogonality on the elementary abelian group \(\mathbb{F}_2^n\)---classical harmonic analysis on the Boolean cube. \emph{Contribution of this book:} Exact characterization of the \((2^n - n - 1)\)-dimensional shadow kernel of a first-order linear projector, blind to all pure higher-order parities \(k \ge 2\) (including \(\beta = x \oplus c\) on \(S_4\)). Let \(\Pi_{\le 1} : K^{D^n} \to W_{\le 1}\) be the orthogonal projector onto the subspace of affine-linear questions: \[
(\Pi_{\le 1} f)(x) = \widehat{f}(\varnothing) + \sum_{i=1}^n \widehat{f}(\{i\})\,(-1)^{x_i}, \qquad \widehat{f}(S) = \langle f, w_S \rangle.
\]

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  A function \(f \in K^{D^n}\) lies in the kernel of the linear projector (\(\Pi_{\le 1} f = 0_{D^n}\), meaning that the linear observer cannot distinguish it from the identically zero function \(0_{D^n}\) either by its mean value or by any single-bit marginal) if and only if \(f\) expands exclusively in interaction characters of order \(|S| \ge 2\): \[
  f \in \ker \Pi_{\le 1} = \bigoplus_{k=2}^n W_k \Longleftrightarrow \widehat{f}(\varnothing) = 0 \text{ and } \widehat{f}(\{i\}) = 0 \quad (\forall i = 1, \dots, n).
  \]
\item
  The dimension of the blind kernel of the linear observer on the cube \(D^n\) equals \[
  \dim_K \ker \Pi_{\le 1} = 2^n - (n + 1) = \sum_{k=2}^n \binom{n}{k}.
  \] In particular, already on the four-point scene \(S_4 = D^2\) (\(n = 2\)), there arises exactly one one-dimensional direction of blindness, \(\dim_K \ker \Pi_{\le 1} = 4 - 3 = 1\), spanned by the parity character \(w_{11}(x_1, x_2) = (-1)^{x_1 + x_2}\); and on the three-bit cube \(D^3\) (\(n = 3\), the carrier of the eight triangles of the nerve \(O_6\) from \texttt{Chapter I.\dotbrk{}9}), the dimension of the blind kernel equals \(2^3 - 4 = 4\) (the three pairwise characters \(w_{110}, w_{101}, w_{011}\) and the triple parity character \(w_{111}(x) = (-1)^{x_1 + x_2 + x_3}\), corresponding to the charge \(\kappa = x_1 \oplus x_2 \oplus x_3\)).
\end{enumerate}
\end{quote}

\textbf{Proof.}\\
Since the family \(\{w_S\}_{S \in \{0,1\}^n}\) forms a basis of the \(2^n\)-dimensional space \(K^{D^n}\), and the first \(n+1\) characters (\(S = \varnothing\) and the singletons \(S = \{i\}\)) span the image \(\operatorname{Im}\Pi_{\le 1} = W_{\le 1}\) of dimension \(n+1\), the orthogonal complement \(\ker \Pi_{\le 1} = W_{\le 1}^\perp\) is linearly spanned by the remaining \(2^n - (n+1)\) characters \(\{w_S : |S| \ge 2\}\). For \(n=2\), the unique such character is \(w_{11}(x_1, x_2) = (-1)^{x_1+x_2}\), while for \(n=3\) there are exactly \(\binom{3}{2} + \binom{3}{3} = 3 + 1 = 4\) of them. \(\blacksquare\)

This proposition translates the combinatorial phenomenon of \texttt{Chapter I.\dotbrk{}9} into the language of linear algebra: \textbf{why is the triple parity charge \(\kappa = x_0 \oplus c_0 \oplus b_0\) invisible to all one-bit and two-bit marginals?} Because the corresponding character \(w_{111}(x_0, c_0, b_0) = (-1)^{x_0 + c_0 + b_0}\) lies in the top layer \(W_3\) and is orthogonal to the entire subspace \(W_0 \oplus W_1 \oplus W_2\). For a linear instrument to detect the mode \(w_{111}\), it requires a question of degree \(3\) encompassing all three axes simultaneously.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsection{\texorpdfstring{\S{}II.1.5. Quadratic Neighborhood Energy on the Memory Window and Symmetry Reduction \(\mathfrak{S}_n \to D_n\)}{\S{}II.1.5. Quadratic Neighborhood Energy on the Memory Window and Symmetry Reduction \textbackslash mathfrak\{S\}\_n \textbackslash to D\_n}}\label{ii.1.5.-quadratic-neighborhood-energy-on-the-memory-window-and-symmetry-reduction-mathfraks_n-to-d_n}

When the observer records in a window of length \(n\) a vector of consecutive samples \(\zeta = (\zeta_1, \zeta_2, \dots, \zeta_n)^{\mathsf{T}} \in \mathbb{R}^n\), the ordering of the coordinates \(\zeta_1, \zeta_2, \dots, \zeta_n\) carries the arrow of the discrete step \(t \mapsto t+1\). If we evaluated the vector \(\zeta\) solely by its Euclidean norm \[
\|\zeta\|_2^2 = \sum_{i=1}^n \zeta_i^2,
\] then any permutation of samples \(\pi \in \mathfrak{S}_n\) would preserve this measure: the Euclidean norm is completely blind to which samples stood next to each other in time.

As soon as coupling between adjacent time steps (a difference gradient along a chain or a cyclic window) is included in the quality or energy functional of memory, the group of admissible permutation symmetries shrinks sharply.

\begin{quote}
\textbf{Proposition II.1.2 (Reduction of the coordinate permutation group under preservation of nearest-neighbor step energy).}\\
\emph{Classical foundation.} Permutation representations of the symmetric group \(\mathfrak{S}_n\) and automorphism groups of path and cycle graphs. \emph{Contribution of this book:} Symmetry reduction from full channel permutations \(\mathfrak{S}_n\) to the dihedral or reflection subgroup once a nearest-neighbor quadratic step-energy functional is imposed. Suppose two quadratic neighborhood forms are given on the window space \(\mathbb{R}^n\) (\(n \ge 4\)):

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  The \emph{open path neighborhood form} \[
  Q_{\mathrm{path}}(\zeta) = \sum_{i=1}^{n-1} \zeta_i \zeta_{i+1} = \frac{1}{2}\,\zeta^{\mathsf{T}} A_{P_n} \zeta,
  \] where \(A_{P_n}\) is the adjacency matrix of the simple path \(P_n\) on the vertices \(\{1, \dots, n\}\).
\item
  The \emph{cyclic neighborhood form} \[
  Q_{\mathrm{cycle}}(\zeta) = \sum_{i=1}^{n} \zeta_i \zeta_{i+1 \pmod n} = \frac{1}{2}\,\zeta^{\mathsf{T}} A_{C_n} \zeta,
  \] where \(A_{C_n}\) is the adjacency matrix of the simple cycle \(C_n\).
\end{enumerate}

Then:

\begin{itemize}
\tightlist
\item
  a coordinate permutation \(\pi \in \mathfrak{S}_n\) preserves the form \(Q_{\mathrm{path}}(P_\pi \zeta) = Q_{\mathrm{path}}(\zeta)\) \textbf{for all vectors \(\zeta \in \mathbb{R}^n\)} if and only if \(\pi\) is either the identity permutation \(\mathrm{id}\) or the full time reversal \(\rho(i) = n + 1 - i\) (the group \(\mathrm{Aut}(P_n) \cong C_2\) of order \(2\));
\item
  a coordinate permutation \(\pi \in \mathfrak{S}_n\) preserves the form \(Q_{\mathrm{cycle}}(P_\pi \zeta) = Q_{\mathrm{cycle}}(\zeta)\) \textbf{for all vectors \(\zeta \in \mathbb{R}^n\)} if and only if \(\pi\) belongs to the dihedral group \(D_n = \mathrm{Aut}(C_n)\) of order \(2n\), generated by the cyclic shift \(i \mapsto i + 1 \pmod n\) and the reflection \(i \mapsto n + 1 - i\).
\end{itemize}
\end{quote}

\textbf{Proof.}\\
Since the matrix \(A\) is symmetric, equality of the quadratic forms \(\zeta^{\mathsf{T}} P_\pi^{\mathsf{T}} A P_\pi \zeta = \zeta^{\mathsf{T}} A \zeta\) for all vectors \(\zeta \in \mathbb{R}^n\) is, by the polarization identity \[
A_{ij} = \frac{1}{2}\bigl(Q(e_i + e_j) - Q(e_i) - Q(e_j)\bigr),
\] equivalent to the matrix equality \(P_\pi^{\mathsf{T}} A P_\pi = A\), i.e., to the condition that the permutation \(\pi \in \mathfrak{S}_n\) is an automorphism of the graph with adjacency matrix \(A\).

\begin{itemize}
\tightlist
\item
  For the simple path \(P_n\), only the two endpoint vertices \(\{1, n\}\) have degree \(1\), while all internal vertices have degree \(2\). Any automorphism of the graph \(P_n\) must map the set of endpoints \(\{1, n\}\) to itself and preserve distances along the path, leaving exactly two maps: \(\pi(i) = i\) and \(\pi(i) = n + 1 - i\).
\item
  For the simple cycle \(C_n\) (\(n \ge 4\)), the image of vertex \(1\) can be chosen in \(n\) ways, and the image of its neighbor \(2\) in exactly two ways (the two neighbors of \(\pi(1)\) on the cycle), after which the entire traversal of the cycle is uniquely determined. This yields precisely the dihedral group \(D_n\) consisting of \(n\) cyclic shifts and \(n\) reflections. \(\blacksquare\)
\end{itemize}

\begin{quote}
\textbf{Remark II.1.2 (Why the clause ``for all vectors \(\zeta \in \mathbb{R}^n\)'' is essential).}\\
On an individual special vector \(\zeta\) (for instance, on a constant vector \(\zeta = (c, c, \dots, c)^{\mathsf{T}}\)), the value \(Q_{\mathrm{path}}(\zeta) = (n-1)c^2\) does not change under any permutation \(\pi \in \mathfrak{S}_n\) whatsoever. It is precisely the requirement of invariance of the quadratic sensor across the \textbf{entire} space of input windows \(\mathbb{R}^n\) that turns the algebraic identity of forms into a geometric automorphism of the memory connectivity graph.
\end{quote}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsection{\texorpdfstring{\S{}II.1.6. Historical-Philosophical Parallel: The Inertia of the Potter's Wheel (\texttt{SK 67}) and the Free Memory Response \(C B^t h_0\)}{\S{}II.1.6. Historical-Philosophical Parallel: The Inertia of the Potter's Wheel (SK 67) and the Free Memory Response C B\^{}t h\_0}}\label{ii.1.6.-historical-philosophical-parallel-the-inertia-of-the-potters-wheel-sk-67-and-the-free-memory-response-c-bt-h_0}

In \={I}\'{s}varak\d{r}\d{s}\d{n}a's classical \emph{S\={a}\d{m}khyak\={a}rik\={a}} (\texttt{SK 67}), the famous image of the potter's wheel is given: even after the potter has withdrawn their hand and ceased to push the wheel (\emph{uparat\={a}}), the wheel continues to spin for some time by the force of the previously accumulated impulse (\emph{sa\d{m}sk\={a}ra-va\'{s}\={a}t cakra-bhrama-vad dh\d{r}ta-\'{s}ar\={\i}ra\d{h}}).

In the operator equation of the linear observer (\texttt{Definition II.\dotbrk{}1.\dotbrk{}1}), \[
y_t = \underbrace{C B^t h_0}_{\substack{\text{free response of}\\ \text{accumulated memory } h_0}} + \underbrace{\sum_{k=0}^{t-1} C B^{t-1-k} A u_k}_{\substack{\text{forced response to}\\ \text{current inputs } u_0, \dots, u_{t-1}}},
\] this image receives a transparent structural correspondence (which does not enter into the hypotheses of the mathematical theorems):

\begin{itemize}
\tightlist
\item
  applying external inputs \(u_k\) through the write operator \(A\) corresponds to actively driving the wheel;
\item
  the moment when external driving ceases (\(u_t = 0\) for \(t \ge t_0\)) switches off the second sum, but does not instantaneously annihilate the observed output \(y_t\), provided the vector of accumulated internal state \(h_{t_0}\) does not lie in the invisible kernel \(\ker \mathcal{O}\);
\item
  the decaying or periodic continuation \(y_t = C B^{t-t_0} h_{t_0}\) over the horizon \(t \ge t_0\) is governed exclusively by the spectrum of the internal step operator \(B\) on the minimal memory space \(V_{\min}\) of dimension \(\operatorname{rank}\mathcal{H}\).
\end{itemize}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsection{\S{}II.1.7. Chapter Summary and Bridge to Chapter II.2}\label{ii.1.7.-chapter-summary-and-bridge-to-chapter-ii.2}

The table below compares the constructions of Book I with their linear operator continuations.

\paragraph{Table II.1.2. Translation of the Finite Memory Automaton of Book I into the Language of Linear Operators of Chapter II.1}\label{table-ii.1.2.-translation-of-the-finite-memory-automaton-of-book-i-into-the-language-of-linear-operators-of-chapter-ii.1}

{\def\LTcaptype{none} 

\begingroup\footnotesize\setlength{\tabcolsep}{4.5pt}
\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\linewidth - 6\tabcolsep) * \real{0.3147}}
  >{\raggedright\arraybackslash}p{(\linewidth - 6\tabcolsep) * \real{0.3154}}
  >{\raggedright\arraybackslash}p{(\linewidth - 6\tabcolsep) * \real{0.3299}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Construction of Book I (\texttt{Chapters I.\dotbrk{}2, I.\dotbrk{}3, I.\dotbrk{}8})
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Linear enrichment in \texttt{Chapter II.\dotbrk{}1}
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Main theorem / formula
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
Instantaneous indistinguishability fiber \(q^{-1}(y)\) & Kernel of the instantaneous reading operator \(\ker C \subseteq V\) & \(y_0^{(1)} = y_0^{(2)} \iff h_0^{(1)} - h_0^{(2)} \in \ker C\) \\
Pullback of a question along an action \(q \circ T_a\) & Shifted reading row \(C B^t\) at step \(t\) & What is invisible in \(C\) becomes visible in \(C B^t\) \\
Nerode history indistinguishability relation \(\sim_\Gamma\) & Full observability kernel \(\ker \mathcal{O} = \bigcap_{i=0}^{d-1} \ker(C B^i)\) & Stabilization of the kernel chain at \(N = d\) (\texttt{Theorem II.\dotbrk{}1.\dotbrk{}1}) \\
Reachable set of the automaton from the initial state & Image of the reachability operator \(\operatorname{Im} \mathcal{R} = \operatorname{Im}\mathcal{R}_d\) & Dual stabilization by Cayley--Hamilton \\
Minimal quotient automaton \(X / {\sim_\Gamma}\) & Minimal Ho--Kalman realization \(V_{\min} = \operatorname{Im}\mathcal{R} / (\operatorname{Im}\mathcal{R} \cap \ker \mathcal{O})\) & \(\dim_K V_{\min} = \operatorname{rank} \mathcal{H}\) (\texttt{Theorem II.\dotbrk{}1.\dotbrk{}2}) \\
Triple parity charge \(\kappa = x_0 \oplus c_0 \oplus b_0\) & Top Walsh character \(w_{111} \in \ker \Pi_{\le 1} \cap \ker \Pi_{\le 2}\) & Defect \(\dim_K \ker \Pi_{\le 1} = 2^n - (n+1)\) (\texttt{Prop. II.\dotbrk{}1.\dotbrk{}1}) \\
\end{longtable}\endgroup

}

In \texttt{Chapter II.\dotbrk{}1}, the time step \(t \in \mathbb{N}\) remained a discrete counting tick. Yet in control theory, analysis, and differential geometry, the observer constantly passes from discrete steps \(h_t \mapsto h_{t+1}\) to continuous time and infinitesimal generators \(\dot{h} = J h\). How can one construct this transition without attributing actual infinite precision to a finite instrument and without losing algebraic control over the step error? This is the subject of \textbf{Chapter \texttt{II.\dotbrk{}2}}.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsection{Summary Passport of Chapter II.1 (for the Verifier and Formalization)}\label{summary-passport-of-chapter-ii.1-for-the-verifier-and-formalization}

{\def\LTcaptype{none} 

\begingroup\footnotesize\setlength{\tabcolsep}{4.5pt}
\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\linewidth - 6\tabcolsep) * \real{0.1882}}
  >{\raggedright\arraybackslash}p{(\linewidth - 6\tabcolsep) * \real{0.6176}}
  >{\raggedright\arraybackslash}p{(\linewidth - 6\tabcolsep) * \real{0.1542}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Statement of the chapter
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Content of the verified invariant
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
\texttt{Julia} gate (\texttt{11\_\dotbrk{}verify\_\dotbrk{}full\_\dotbrk{}book\_\dotbrk{}II\_\dotbrk{}v4\_\dotbrk{}0.\dotbrk{}jl})
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\texttt{\S{}II.\dotbrk{}1.\dotbrk{}1--II.\dotbrk{}1.\dotbrk{}2} & Traversal of the four-point scene \(S_4\): Hankel ranks \(1, 2, 3, 4\) and explicit minimal Ho--Kalman realization & \texttt{GATE-II01-01} \\
\texttt{Theorem II.\dotbrk{}1.\dotbrk{}1} & Stabilization \(\ker \mathcal{O}_d = \ker \mathcal{O}\) and perturbation recovery of \(W_0\) on the window \(0 \le t \le j_0 + r_0 - 1\) at shift threshold \(j_0\) & \texttt{GATE-II01-02} \\
\texttt{Theorem II.\dotbrk{}1.\dotbrk{}2} & Skeleton assembly of the minimal Ho--Kalman realization \((A_{\min}, B_{\min}, C_{\min})\) (scalar and multivariable \(p=m=2\) cases) and verification of \(C_{\min} B_{\min}^t A_{\min} = M_t\) & \texttt{GATE-II01-03} \\
\texttt{Proposition II.\dotbrk{}1.\dotbrk{}1} & Orthogonality of Walsh characters on \(D^n\), defect \(2^n - (n+1)\), and vanishing \(\Pi_{\le 1}(w_{111}) = 0\) & \texttt{GATE-II01-04} \\
\texttt{Proposition II.\dotbrk{}1.\dotbrk{}2} & Exhaustive enumeration of \(\mathfrak{S}_n\): stabilizer of \(Q_{\mathrm{path}}\) of order \(2\) (\(\cong C_2\)) and stabilizer of \(Q_{\mathrm{cycle}}\) of order \(2n\) (\(\cong D_n\)) & \texttt{GATE-II01-05} \\
\end{longtable}\endgroup

}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\clearpage
\section{Chapter II.2. Continuous Continuation Without a Leap: Dyadic Gluing, Jets, the Cayley Transform, and Dual Numbers}\label{chapter-ii.2.-continuous-continuation-without-a-leap-dyadic-gluing-jets-the-cayley-transform-and-dual-numbers}

In \texttt{Chapter II.\dotbrk{}1}, we established how a linear observer recovers the hidden memory space \(V_{\min}\) of dimension \(\operatorname{rank}\mathcal{H}\) from a discrete sequence of responses \((y_0, y_1, y_2, \dots)\). At each individual step, however, the instrument of Book I and \texttt{Chapter II.\dotbrk{}1} still outputs only a finite number of digits at discrete time ticks \(t = 0, 1, 2, \dots\). In classical analysis and its applications, it is customary at this point to make a tacit leap: to assume that the measured quantity is ``in reality'' given from the outset by a real number \(x \in \mathbb{R}\) with an infinite tail of digits, and that time flows continuously along a smooth curve \(\gamma(t)\) with derivative \(\dot{\gamma}(t) = J \gamma(t)\).

For a metatheory of the observer, such an unconditional leap is inadmissible. A genuine operational contract \(\Gamma\) never hands the observer an actually infinite tape of digits all at once: it provides only a \textbf{coherent tower of finite precision windows} \(m = 1, 2, 3, \dots\) together with a recalculation rule as the step is refined (\(h \to 0\)). Therefore, the second question of this volume reads:

\begin{quote}
\textbf{How do a continuous continuum, smooth jets, and the derivative rigorously emerge from a coherent tower of finite discrete windows of the observer---and what exactly does the observer glue together or lose in this transition?}
\end{quote}

The present chapter answers this question in four steps, nowhere resorting to uncontrolled limit leaps:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  first, we connect the infinite sequence of Markov parameters \(M_t = C B^t A\) from \texttt{Chapter II.\dotbrk{}1} to the rational transfer function via the formal \(Z\)-transform and show how the reciprocal substitution \(z \leftrightarrow 1/z\) links the characteristic polynomial of the step operator \(B\) to the denominator of the rational series of \texttt{Chapter I.\dotbrk{}8};
\item
  second, on the tower of finite binary windows \(\mathbb{Z}/2^m\mathbb{Z}\), we construct the projective limit of \(2\)-adic integers \(\mathbb{Z}_2 = \varprojlim \mathbb{Z}/2^m\mathbb{Z}\) and the continuous dyadic map \(\Phi : \mathbb{Z}_2 \to \mathbb{R}/\mathbb{Z}\): here we uncover the \textbf{first non-trivial gluing of indistinguishable histories} (\(0.0111\ldots_2 = 0.1000\ldots_2 = 1/2\)), where two completely distinct infinite branches of the binary question tree merge into a single real point on the dial;
\item
  next, on truncated jet spaces \(J^m_0 = K[x]/(x^{m+1})\), we compare the true shift exponential \(\exp(h J_a)\) with the explicit Euler method and with the symmetric Cayley--Pad\'e transform \((I - \frac{h}{2}J_a)^{-1}(I + \frac{h}{2}J_a)\), proving exact algebraic agreement of the quadratic jet and computing the cubic remainder \(-\frac{1}{12} h^3 J_a^3\);
\item
  finally, using the ring of dual numbers \(K[\varepsilon]/(\varepsilon^2)\), we give a purely algebraic definition of a tangent vector and first-order derivative, valid over any commutative ring or field \(K\) without passing to the limit \(\lim_{h \to 0}\).
\end{enumerate}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsection{\texorpdfstring{\S{}II.2.1. Bridge from Chapter II.1: The Formal \(Z\)-Transform and Variable Duality \(z \leftrightarrow 1/z\)}{\S{}II.2.1. Bridge from Chapter II.1: The Formal Z-Transform and Variable Duality z \textbackslash leftrightarrow 1/z}}\label{ii.2.1.-bridge-from-chapter-ii.1-the-formal-z-transform-and-variable-duality-z-leftrightarrow-1z}

In \texttt{Chapter I.\dotbrk{}8} (\texttt{Theorem I.\dotbrk{}8.\dotbrk{}3}), an infinite sequence \((s_0, s_1, s_2, \dots)\) was folded into a formal power series \(S(w) = \sum_{t=0}^\infty s_t w^t \in K[[w]]\), whose rationality \(S(w) = P(w)/Q(w)\) proved equivalent to the finiteness of the Hankel rank \(\operatorname{rank}\mathcal{H}_s < \infty\). In the operator theory of linear systems (\texttt{Chapter II.\dotbrk{}1}), by contrast, the transfer function is customarily written in descending powers of the spectral variable \(z\), so that multiplication by \(z\) corresponds to a forward shift by one time step (\(h_{t+1} = z h_t\)). Let us show how these two conventions translate into each other under the reciprocal change of variables \(w = 1/z\).

\begin{quote}
\textbf{Lemma II.2.1 (Resolvent identity, formal \(Z\)-transform, and alignment of \(w = 1/z\) with Book I).}\\
\emph{Classical foundation.} Formal resolvent identity \((I - wA)^{-1} = \sum_{k \ge 0} w^k A^k\) in formal power series \(K[[w]]\) and the unilateral \(Z\)-transform of linear systems. \emph{Contribution of this book:} Unconditional algebraic alignment of the delay indeterminate \(w = 1/z\) with the Hankel windows of Book I, separated explicitly from the analytic convergence disk \(|z| > \rho(A)\). Let \((A, B, C)\) be a linear realization of dimension \(d\) over a field \(K\) with Markov parameters \(M_t = C B^t A\) (\(t \ge 0\)), and let \(\chi_B(z) = \det(z I_d - B) = z^d + c_{d-1} z^{d-1} + \cdots + c_0 \in K[z]\) be the characteristic polynomial of the step operator \(B\).

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  In the ring of formal power series in the variable \(w = 1/z\), the generating series of the Markov parameters coincides with the operator resolvent: \[
  \mathcal{M}(w) = \sum_{t=0}^\infty M_t w^t = C (I_d - w B)^{-1} A \in \mathrm{Hom}_K(U, Y)[[w]].
  \]
\item
  In the spectral variable \(z = 1/w\), the formal \(Z\)-transform of the impulse response takes the rational form \[
  H(z) = \sum_{t=0}^\infty M_t z^{-t-1} = w\,\mathcal{M}(w)\Big|_{w = 1/z} = C (z I_d - B)^{-1} A = \frac{1}{\chi_B(z)}\, C\,\mathrm{adj}(z I_d - B)\, A,
  \] where \(\mathrm{adj}(z I_d - B)\) is the adjugate (classical adjoint) matrix of polynomials of degree \(\le d-1\).
\item
  The reciprocal denominator polynomial in \texttt{Theorem I.\dotbrk{}8.\dotbrk{}3} of Book I is obtained from the characteristic polynomial \(\chi_B(z)\) by reversing the order of coefficients under the substitution \(z = 1/w\): \[
  \widetilde{\chi}_B(w) = w^d \chi_B(1/w) = \det(I_d - w B) = 1 + c_{d-1} w + \cdots + c_0 w^d,
  \] and its constant term equals \(\widetilde{\chi}_B(0) = 1\), which guarantees the invertibility of \(\widetilde{\chi}_B(w)\) in the ring of formal power series \(K[[w]]\) regardless of whether the operator \(B\) itself is invertible.
\end{enumerate}
\end{quote}

\textbf{Proof.}\\
In the ring of formal matrix power series \(K^{d \times d}[[w]]\), the element \(I_d - w B\) has the geometric inverse series \(\sum_{t=0}^\infty w^t B^t\), since \((I_d - w B)\sum_{t=0}^\infty w^t B^t = I_d\). Multiplying this identity on the left by \(C\) and on the right by \(A\) yields item 1. Substituting \(w = z^{-1}\) and factoring \(z^{-1}\) out of \((I_d - z^{-1} B)^{-1} = z(z I_d - B)^{-1}\) gives the formula of item 2, and Cramer's classical identity \((z I_d - B)\,\mathrm{adj}(z I_d - B) = \chi_B(z) I_d\) expresses \(H(z)\) as a strictly proper rational fraction with denominator \(\chi_B(z)\). Finally, \(\det(I_d - w B) = w^d \det(w^{-1} I_d - B) = w^d \chi_B(w^{-1})\) yields the reciprocal polynomial \(\widetilde{\chi}_B(w)\) with \(\widetilde{\chi}_B(0) = \det I_d = 1\). \(\blacksquare\)

This lemma explains why in \texttt{Chapter I.\dotbrk{}8} we could work with non-invertible (including nilpotent) memory shifts: the transformation \(z \leftrightarrow 1/z\) moves the singularity \(z = 0\) of a non-invertible operator \(B\) to the point at infinity \(w = \infty\), leaving the origin \(w = 0\) completely regular.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsection{\texorpdfstring{\S{}II.2.2. The Tower of Finite Binary Windows \(\mathbb{Z}/2^m\mathbb{Z}\), the \(2\)-adic Limit \(\mathbb{Z}_2\), and the First Gluing of Indistinguishables in \(\mathbb{R}/\mathbb{Z}\)}{\S{}II.2.2. The Tower of Finite Binary Windows \textbackslash mathbb\{Z\}/2\^{}m\textbackslash mathbb\{Z\}, the 2-adic Limit \textbackslash mathbb\{Z\}\_2, and the First Gluing of Indistinguishables in \textbackslash mathbb\{R\}/\textbackslash mathbb\{Z\}}}\label{ii.2.2.-the-tower-of-finite-binary-windows-mathbbz2mmathbbz-the-2-adic-limit-mathbbz_2-and-the-first-gluing-of-indistinguishables-in-mathbbrmathbbz}

Let us now examine how the transition from a finite number of questions to infinite refinement is structured on the simplest numerical carrier of Book I---binary residues.

In \texttt{Chapter I.\dotbrk{}8}, the oracle-free observer investigated a number through a coherent tower of modular windows: \[
\cdots \longrightarrow \mathbb{Z}/2^{m+1}\mathbb{Z} \xrightarrow{\;\pi_{m+1,m}\;} \mathbb{Z}/2^m\mathbb{Z} \longrightarrow \cdots \longrightarrow \mathbb{Z}/4\mathbb{Z} \xrightarrow{\;\pi_{2,1}\;} \mathbb{Z}/2\mathbb{Z},
\] where the projection \(\pi_{m+1,m}(x \bmod 2^{m+1}) = x \bmod 2^m\) simply forgets the most significant \((m+1)\)-st binary digit while retaining the lowest \(m\) bits. At level \(m = 2\) (\(\mathbb{Z}/4\mathbb{Z} = \{0,1,2,3\}\)), this tower passes directly through the four-point scene \(S_4\) (with bits \((b_0, b_1) \in \{0,1\}^2\), where \(x \equiv b_0 + 2 b_1 \pmod 4\)).

If the observer asks an infinite sequence of coherent questions \(b_0, b_1, b_2, \dots \in \{0,1\}\), they determine an element of the projective limit---the ring of \(2\)-adic integers: \[
\mathbb{Z}_2 = \varprojlim_{m \ge 1} \mathbb{Z}/2^m\mathbb{Z} = \left\{ (x_m)_{m \ge 1} \in \prod_{m=1}^\infty \mathbb{Z}/2^m\mathbb{Z} \;\middle|\; \pi_{m+1,m}(x_{m+1}) = x_m \;\forall m \ge 1 \right\}.
\] Every element \(x \in \mathbb{Z}_2\) is uniquely written as a formal binary series \[
x = \sum_{k=0}^\infty b_k 2^k, \qquad b_k \in \{0,1\},
\] whose \(m\)-th finite window is simply the partial sum of the lowest \(m\) digits: \[
x_m = \sum_{k=0}^{m-1} b_k 2^k \in \{0, 1, \dots, 2^m - 1\} \cong \mathbb{Z}/2^m\mathbb{Z}.
\] Two \(2\)-adic states \(x, y \in \mathbb{Z}_2\) are closer in the \(2\)-adic metric \(|x - y|_2 = 2^{-\nu_2(x-y)}\) the longer they yield \textbf{identical answers across all finite windows} \(x_1 = y_1, \dots, x_m = y_m\). The space \(\mathbb{Z}_2\) is totally disconnected (homeomorphic to the Cantor discontinuum \(\{0,1\}^{\mathbb{N}}\)): it contains no continuous path between distinct points, because changing even a single bit \(b_k\) permanently separates the branches of the question tree starting from depth \(m = k + 1\).

How, then, does a connected continuous instrument dial---the interval \([0,1]\) or the phase circle \(\mathbb{R}/\mathbb{Z}\)---arise from this totally disconnected tree of answers?

At each finite level \(m \ge 1\), define the \emph{dyadic scaling reading} \(\Phi_m : \mathbb{Z}/2^m\mathbb{Z} \to [0,1) \subset \mathbb{R}\), which maps the \(m\)-bit code \(x_m = \sum_{k=0}^{m-1} b_k 2^k\) to a binary fraction with reversed weight order: \[
\Phi_m(x_m) = \sum_{k=0}^{m-1} \frac{b_k}{2^{k+1}} = 0.b_0 b_1 \dots b_{m-1}\,_2 \in \left\{ 0, \frac{1}{2^m}, \frac{2}{2^m}, \dots, \frac{2^m - 1}{2^m} \right\}.
\] When the next digit \(b_m \in \{0,1\}\) is adjoined, the dial reading changes by at most \(2^{-(m+1)}\): \[
\bigl|\Phi_{m+1}(x_{m+1}) - \Phi_m(x_m)\bigr| = \frac{b_m}{2^{m+1}} \le \frac{1}{2^{m+1}}.
\] Therefore, as \(m \to \infty\), the sequence of finite readings \(\Phi_m(x_m)\) converges uniformly in the standard real metric along every path of the tree \(\mathbb{Z}_2\) and defines the limit map \[
\Phi : \mathbb{Z}_2 \longrightarrow [0,1], \qquad \Phi\left(\sum_{k=0}^\infty b_k 2^k\right) = \sum_{k=0}^\infty \frac{b_k}{2^{k+1}},
\] which, upon identifying the endpoints \(0 \sim 1\), gives a continuous surjective map \(\bar{\Phi} : \mathbb{Z}_2 \twoheadrightarrow \mathbb{R}/\mathbb{Z}\).

From the construction it follows that \textbf{the map \(\Phi\) is surjective, but not injective.}

\begin{quote}
\textbf{Proposition II.2.1 (Dyadic gluing of indistinguishable tails in the transition \(\mathbb{Z}_2 \to \mathbb{R}/\mathbb{Z}\)).}\\
\emph{Classical foundation.} Binary expansions on the circle \(\mathbb{R}/\mathbb{Z}\) and the compact totally disconnected ring of \(2\)-adic integers \(\mathbb{Z}_2\). \emph{Contribution of this book:} Operational reading of the continuous surjection \(\bar{\Phi} : \mathbb{Z}_2 \twoheadrightarrow \mathbb{R}/\mathbb{Z}\) as gluing indistinguishable binary tails (\(0.0111\ldots_2 = 0.1000\ldots_2\)), together with a proof that \(\bar{\Phi}\) is not an additive group homomorphism.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  At each finite level \(m \ge 1\), the map \(\Phi_m : \mathbb{Z}/2^m\mathbb{Z} \to [0,1)\) is strictly injective (distinct \(m\)-bit answers yield distinct dial points separated by distance \(\ge 2^{-m}\)).
\item
  In the limit \(m \to \infty\), the map \(\Phi : \mathbb{Z}_2 \to [0,1]\) glues into one and the same dyadic rational point \(r = \frac{2a+1}{2^{k+1}} \in (0,1)\) two completely distinct infinite answer histories \(x^{(-)}, x^{(+)} \in \mathbb{Z}_2\) that diverge in the \((k+1)\)-st window and in all subsequent windows \(m > k\): \[
  \begin{aligned}
  b^{(-)} &= (b_0, \dots, b_{k-1}, \,0,\, 1, 1, 1, 1, \dots), \\
  b^{(+)} &= (b_0, \dots, b_{k-1}, \,1,\, 0, 0, 0, 0, \dots),
  \end{aligned}
  \qquad \Phi\bigl(x^{(-)}\bigr) = \Phi\bigl(x^{(+)}\bigr) = \sum_{j=0}^{k-1} \frac{b_j}{2^{j+1}} + \frac{1}{2^{k+1}}.
  \] In particular, for \(k = 0\), the two opposite infinite branches \[
  x^{(-)} = \sum_{j=1}^\infty 2^j = -2 \in \mathbb{Z}_2 \quad (\text{code } 0.01111\ldots_2)
  \qquad \text{and} \qquad
  x^{(+)} = 1 \in \mathbb{Z}_2 \quad (\text{code } 0.10000\ldots_2),
  \] which lie at the maximum \(2\)-adic distance \(|x^{(+)} - x^{(-)}|_2 = |3|_2 = 1\) in \(\mathbb{Z}_2\), approach each other on the real dial at rate \(|\Phi_m(x^{(+)}_m) - \Phi_m(x^{(-)}_m)| = 2^{-m} \to 0\) and are glued into the single midpoint \(\Phi(x^{(-)}) = \Phi(x^{(+)}) = 1/2\).
\item
  At the same time, the continuous topological quotient map \(\bar{\Phi} : \mathbb{Z}_2 \twoheadrightarrow \mathbb{R}/\mathbb{Z}\) \textbf{is not an additive group homomorphism}: for example, \(\bar{\Phi}(1) + \bar{\Phi}(1) = \frac{1}{2} + \frac{1}{2} \equiv 0 \pmod 1\), whereas \(\bar{\Phi}(1 + 1) = \bar{\Phi}(2) = \frac{1}{4} \not\equiv 0 \pmod 1\), because carry propagation under addition in \(\mathbb{Z}_2\) runs toward higher powers \(2^{k+1}\) (deeper into future windows), whereas in the binary fraction \([0,1]\) it runs toward coarser powers \(2^{-(k-1)}\).
\end{enumerate}
\end{quote}

\textbf{Proof.}\\
At a finite level \(m > k\), the difference between the dial readings for the histories \(b^{(+)}\) and \(b^{(-)}\) equals \[
\Phi_m\bigl(x^{(+)}_m\bigr) - \Phi_m\bigl(x^{(-)}_m\bigr) = \frac{1}{2^{k+1}} - \sum_{j=k+1}^{m-1} \frac{1}{2^{j+1}} = \frac{1}{2^m} > 0.
\] In the discrete topology of a finite window and in the \(2\)-adic metric, these two sequences never approach each other: \(x^{(+)}_m \ne x^{(-)}_m\) for all \(m \ge k+1\). In the Archimedean metric of the dial \([0,1]\), however, the gap between them equals \(2^{-m}\), which eventually falls below the sensitivity threshold of any finite real instrument as \(m \to \infty\). The quotient space of the totally disconnected compact space \(\mathbb{Z}_2\) by the equivalence relation \(x \sim_\Phi y \iff \bar{\Phi}(x) = \bar{\Phi}(y)\) (which glues the countable family of dyadic gaps together with the endpoints \(-1 \sim 0\)) is homeomorphic to the connected circle \(\mathbb{R}/\mathbb{Z}\). For \(x = 1 = 1\cdot 2^0\) one has \(\bar{\Phi}(1) = 1/2\), while for \(1 + 1 = 2 = 0\cdot 2^0 + 1\cdot 2^1\) one has \(\bar{\Phi}(2) = 1/4 \ne 0 \equiv \bar{\Phi}(1) + \bar{\Phi}(1) \pmod 1\), proving item 3. \(\blacksquare\)

This proposition gives a precise operational answer to the question concerning the nature of the continuum: \textbf{the connected real continuum \([0,1]\) arises from the tree of discrete binary questions \(\mathbb{Z}_2\) not by adding mystical ``inter-point matter,'' but by quotient-gluing pairs of boundary histories \(0111\ldots \sim 1000\ldots\) that the Archimedean metric of the dial ceases to distinguish.}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsection{\S{}II.2.3. Infinitesimal Shift in Jet Space and the Second-Order Cayley--Pad\'e Transform}\label{ii.2.3.-infinitesimal-shift-in-jet-space-and-the-second-order-cayleypaduxe9-transform}

Let us pass from a static dial to continuous motion in time. Suppose the observer studies smooth or polynomial functions in a neighborhood of the origin \(x = 0\), retaining in memory only their derivatives up to order \(m\) inclusive. Algebraically, this means passing to the quotient ring of truncated polynomials (\emph{the space of \(m\)-jets}): \[
J^m_0 = K[x] / (x^{m+1}) \cong \operatorname{span}_K \{ 1, x, x^2, \dots, x^m \}, \qquad \dim_K J^m_0 = m + 1,
\] where \(K\) is a field of characteristic \(0\) (for example, \(K = \mathbb{Q}\) or \(K = \mathbb{R}\)).

On the jet space \(J^m_0\), the differentiation operator \(J_a = a \frac{d}{dx}\) (\(a \in K\)) acts nilpotently: \[
J_a(x^k) = k a x^{k-1} \quad (1 \le k \le m), \qquad J_a(1) = 0, \qquad J_a^{m+1} = 0.
\] By virtue of the nilpotency \(J_a^{m+1} = 0\), the shift exponential by a step \(h \in K\) is in \(J^m_0\) a \textbf{finite polynomial sum}, free of any questions regarding the convergence of an infinite series: \[
E(h) = \exp(h J_a) = \sum_{k=0}^m \frac{h^k}{k!}\, J_a^k, \qquad \bigl(E(h) f\bigr)(x) = f(x + a h) \pmod{x^{m+1}}.
\] Moreover, for any operator \(J_a\) nilpotent on \(J^m_0\) (\(J_a^{m+1} = 0\)), the operator \(I - \frac{h}{2} J_a\) is \textbf{unipotent} and therefore strictly invertible for every \(h \in K\): its inverse operator is given by the finite geometric sum \[
\left(I - \frac{h}{2} J_a\right)^{-1} = \sum_{k=0}^m \left(\frac{h}{2}\right)^k J_a^k
\] (while in a normed space of bounded operators, the invertibility condition for \(I \pm \frac{h}{2} J_a\) holds whenever the step is sufficiently small, \(\|h J_a\| < 2\), or whenever a skew-Hermitian generator \(J_a^* = -J_a\) has purely imaginary spectrum).

Let us now compare the accuracy in powers of the step \(h\) with which various one-step approximations reproduce the true shift \(E(h) = \exp(h J_a)\).

\begin{quote}
\textbf{Theorem II.2.1 (Cayley--Pad\'e transform, quadratic jet matching, and the exact cubic defect \(-\frac{1}{12}h^3 J_a^3\)).}\\
\emph{Classical foundation.} Cayley's rational transform \((I - \frac{h}{2}J_a)^{-1}(I + \frac{h}{2}J_a)\) (Cayley, 1846) and the \([1/1]\) diagonal Pad\'e approximant to the matrix exponential \(\exp(h J_a)\). \emph{Contribution of this book:} Exact second-order jet agreement of the reversible rational step with \(\exp(h J_a)\) without transcendental series, plus the exact cubic remainder coefficient \(+\frac{1}{12}h^3 J_a^3\). Suppose three one-step transfer operators by step \(h\) act on the jet space \(J^m_0\) (\(m \ge 3\)):

\begin{itemize}
\tightlist
\item
  the \emph{true exponential shift} \(E(h) = \exp(h J_a) = I + h J_a + \frac{h^2}{2} J_a^2 + \frac{h^3}{6} J_a^3 + \cdots\);
\item
  the \emph{first-order explicit Euler step} \(T_{\mathrm{Euler}}(h) = I + h J_a\);
\item
  the \emph{symmetric Cayley step (diagonal Pad\'e \([1/1]\) approximation)} \[
  T_{\mathrm{Cayley}}(h) = \left(I + \frac{h}{2} J_a\right)\left(I - \frac{h}{2} J_a\right)^{-1} = \left(I - \frac{h}{2} J_a\right)^{-1}\left(I + \frac{h}{2} J_a\right).
  \] Then:
\end{itemize}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  The explicit Euler step agrees with \(E(h)\) only to first order and has the quadratic jet defect \[
  E(h) - T_{\mathrm{Euler}}(h) = \frac{h^2}{2} J_a^2 + \frac{h^3}{6} J_a^3 + O(h^4),
  \] and fails to satisfy the group time-reversal rule: \(T_{\mathrm{Euler}}(h)\,T_{\mathrm{Euler}}(-h) = I - h^2 J_a^2 \ne I\).
\item
  The Cayley step is exactly reversible under sign reversal of the step: \[
  T_{\mathrm{Cayley}}(h)\,T_{\mathrm{Cayley}}(-h) = I,
  \] maps skew-symmetric generators (\(J_a^{\mathsf{T}} = -J_a\)) to orthogonal operators preserving the Euclidean norm, coincides with the true exponential \(E(h)\) up to and including the quadratic term \(h^2\), and has an exact leading cubic defect with rational coefficient \(-1/12\): \[
  T_{\mathrm{Cayley}}(h) - E(h) = \left(\frac{1}{4} - \frac{1}{6}\right) h^3 J_a^3 + O(h^4) = \frac{1}{12} h^3 J_a^3 + O(h^4),
  \] that is, \[
  E(h) - T_{\mathrm{Cayley}}(h) = -\frac{1}{12} h^3 J_a^3 + O(h^4).
  \]
\end{enumerate}
\end{quote}

\textbf{Proof.}\\
Expanding the inverse operator \((I - \frac{h}{2} J_a)^{-1} = I + \frac{h}{2} J_a + \frac{h^2}{4} J_a^2 + \frac{h^3}{8} J_a^3 + O(h^4)\) and multiplying it by \(I + \frac{h}{2} J_a\), we obtain the exact expansion of the Cayley step in powers of \(h J_a\): \[
\begin{aligned}
T_{\mathrm{Cayley}}(h) &= \left(I + \frac{h}{2} J_a\right)\left(I + \frac{h}{2} J_a + \frac{h^2}{4} J_a^2 + \frac{h^3}{8} J_a^3 + O(h^4)\right) \\
&= I + \left(\frac{1}{2} + \frac{1}{2}\right) h J_a + \left(\frac{1}{4} + \frac{1}{4}\right) h^2 J_a^2 + \left(\frac{1}{8} + \frac{1}{8}\right) h^3 J_a^3 + O(h^4) \\
&= I + h J_a + \frac{1}{2} h^2 J_a^2 + \frac{1}{4} h^3 J_a^3 + O(h^4).
\end{aligned}
\] Subtracting the Taylor series of the exponential \(E(h) = I + h J_a + \frac{1}{2} h^2 J_a^2 + \frac{1}{6} h^3 J_a^3 + O(h^4)\), we see that the terms of orders \(h^0, h^1, h^2\) vanish identically, while at \(h^3 J_a^3\) the remaining coefficient is \[
\frac{1}{6} - \frac{1}{4} = -\frac{1}{12}.
\] Reversibility under sign change \(h \mapsto -h\) follows from the commutativity of the factors \((I + \frac{h}{2}J_a)\) and \((I - \frac{h}{2}J_a)^{-1}\): \[
T_{\mathrm{Cayley}}(h)\,T_{\mathrm{Cayley}}(-h) = (I + \tfrac{h}{2}J_a)(I - \tfrac{h}{2}J_a)^{-1}(I - \tfrac{h}{2}J_a)(I + \tfrac{h}{2}J_a)^{-1} = I. \quad \blacksquare
\]

Let us see how the same cubic structure manifests itself in a smooth nonlinear reading---the logistic (sigmoid) instrument scale \(\sigma(z) = (1 + e^{-z})^{-1}\).

\begin{quote}
\textbf{Lemma II.2.2 (Odd symmetry of the centered sigmoid and saturation threshold).}\\
\emph{Classical foundation.} Odd symmetry of the centered logistic function \(\sigma(u) - \frac{1}{2} = \frac{1}{2}\tanh(u/2)\) and its power-series expansion around zero. \emph{Contribution of this book:} Explicit unsaturated linear readout window around the threshold contrasted with tail collapse under clipping and scale saturation. Let a linear reading functional \(L : V \to \mathbb{R}\) be given on the state space \(V = \mathbb{R}^d\), and set \(z = L(x) \in \mathbb{R}\). Consider the centered smooth response scale \[
\widetilde{\sigma}(z) = \sigma(z) - \frac{1}{2} = \frac{1}{1 + e^{-z}} - \frac{1}{2} = \frac{1}{2}\tanh\left(\frac{z}{2}\right).
\] Then the function \(\widetilde{\sigma}(z)\) is strictly odd (\(\widetilde{\sigma}(-z) = -\widetilde{\sigma}(z)\)), its even derivatives vanish at the origin \(z = 0\), and its Taylor expansion up to fifth order has exact rational coefficients: \[
\widetilde{\sigma}(z) = \frac{1}{4} z - \frac{1}{48} z^3 + \frac{1}{480} z^5 - O(z^7), \qquad z = L(x).
\] Consequently, near zero (\(|z| \ll 1\)), the nonlinear instrument agrees to first order with the linear question \(\frac{1}{4} L(x)\) with relative cubic compression \(-\frac{1}{12} z^2\) (since \(-\frac{1/48}{1/4} = -\frac{1}{12}\)), whereas at large deviations (\(|z| \to \infty\)) the response saturates at \(\widetilde{\sigma}(z) \to \pm \frac{1}{2}\), losing sensitivity to further growth of \(z = L(x)\).
\end{quote}

\textbf{Proof.}\\
The identity \(\frac{1}{1+e^{-z}} - \frac{1}{2} = \frac{e^{z/2} - e^{-z/2}}{2(e^{z/2} + e^{-z/2})} = \frac{1}{2}\tanh(z/2)\) is verified by bringing to a common denominator. From the classical expansion \(\tanh u = u - \frac{1}{3} u^3 + \frac{2}{15} u^5 - \cdots\), substituting \(u = z/2\) yields \[
\widetilde{\sigma}(z) = \frac{1}{2}\left(\frac{z}{2} - \frac{1}{3}\frac{z^3}{8} + \frac{2}{15}\frac{z^5}{32} - \cdots\right) = \frac{1}{4}z - \frac{1}{48}z^3 + \frac{1}{480}z^5 - \cdots,
\] and the ratio of the cubic coefficient to the linear coefficient equals \((-1/48)/(1/4) = -1/12\). \(\blacksquare\)

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsection{\texorpdfstring{\S{}II.2.4. The Ring of Dual Numbers \(K[\varepsilon]/(\varepsilon^2)\) and Algebraic Differentiation Without Limits}{\S{}II.2.4. The Ring of Dual Numbers K{[}\textbackslash varepsilon{]}/(\textbackslash varepsilon\^{}2) and Algebraic Differentiation Without Limits}}\label{ii.2.4.-the-ring-of-dual-numbers-kvarepsilonvarepsilon2-and-algebraic-differentiation-without-limits}

In \S{}II.2.3, to work with the exponential \(\exp(h J_a)\), we used division by \(k!\), which requires a field of characteristic \(0\). Yet the observer's question regarding \textbf{first-order sensitivity} (the linear response to a small input perturbation) requires neither a limit transition \(\lim_{h \to 0}\) nor division by integers.

Adjoin to an arbitrary commutative ring (or field) \(K\) a formal infinitesimal element \(\varepsilon\) subject to the single relation \[
\varepsilon^2 = 0, \qquad \varepsilon \ne 0.
\] The quotient ring \(K[\varepsilon]/(\varepsilon^2) = \{ a + b\varepsilon : a, b \in K \}\) with componentwise addition and multiplication rule \[
(a_1 + b_1 \varepsilon)(a_2 + b_2 \varepsilon) = a_1 a_2 + (a_1 b_2 + a_2 b_1)\varepsilon
\] is called the \emph{ring of dual numbers} over \(K\). Observe that the nilpotent element \(\varepsilon\) in the ring \(K[\varepsilon]/(\varepsilon^2)\) is strictly isomorphic to the \(2 \times 2\) Jordan shift block from \texttt{Chapter II.\dotbrk{}1}: \[
a + b\varepsilon \;\longleftrightarrow\; \begin{pmatrix} a & b \\ 0 & a \end{pmatrix} \in K^{2 \times 2}, \qquad \varepsilon \;\longleftrightarrow\; \begin{pmatrix} 0 & 1 \\ 0 & 0 \end{pmatrix}, \quad \varepsilon^2 = \begin{pmatrix} 0 & 0 \\ 0 & 0 \end{pmatrix}.
\]

\begin{quote}
\textbf{Proposition II.2.2 (Algebraic first-order Taylor formula and the Jacobian chain rule in dual numbers over an arbitrary commutative ring \(K\)).}\\
\emph{Classical foundation.} Ring of dual numbers \(K[\varepsilon]/(\varepsilon^2)\) (Clifford, 1873), algebraic first-order Taylor expansion \(P(x + \varepsilon v) = P(x) + \varepsilon\, dP(x)v\), and the Jacobi chain rule. \emph{Contribution of this book:} Purely algebraic formulation of first-order jets and tangent question pushforwards over any commutative ring \(K\) with zero limit passages \(\Delta x \to 0\). Let \(K\) be an \textbf{arbitrary commutative ring with unity} (including finite fields \(\mathbb{F}_2, \mathbb{F}_p\) of any characteristic).

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  For every polynomial \(P(x_1, \dots, x_n) \in K[x_1, \dots, x_n]\) and any vectors \(x, v \in K^n\), the following exact algebraic identity holds in the ring of dual numbers \(K[\varepsilon]/(\varepsilon^2)\): \[
  P(x + \varepsilon v) = P(x) + \varepsilon \, dP_x(v), \qquad dP_x(v) = \sum_{j=1}^n \frac{\partial P}{\partial x_j}(x)\, v_j,
  \] where the formal partial derivatives \(\frac{\partial P}{\partial x_j}\) are defined purely algebraically by the rule \(\frac{\partial}{\partial x_j}(x_j^k) = k x_j^{k-1}\) without any division or limit transition whatsoever.
\item
  For any polynomial map \(F = (F_1, \dots, F_m)^{\mathsf{T}} : K^n \to K^m\) and each standard basis vector \(e_j \in K^n\), the coefficient of \(\varepsilon\) in the vector \(F(x + \varepsilon e_j) = F(x) + \varepsilon\,\partial_j F(x)\) extracts precisely the \(j\)-th column of the Jacobian matrix \(J_F(x) \in K^{m \times n}\), and for the composition of two polynomial maps \(G \circ F\), the associativity of substitution in dual numbers automatically yields the chain rule of differentiation: \[
  (G \circ F)(x + \varepsilon v) = G\bigl(F(x) + \varepsilon J_F(x)v\bigr) = G(F(x)) + \varepsilon\, J_G(F(x))\, J_F(x) v,
  \] that is, \(J_{G \circ F}(x) = J_G(F(x))\, J_F(x)\).
\end{enumerate}
\end{quote}

\textbf{Proof.}\\
It suffices to verify the identity of item 1 on monomials and invoke linearity. For a single variable, the binomial theorem together with \(\varepsilon^2 = \varepsilon^3 = \cdots = 0\) gives \[
(x_j + \varepsilon v_j)^k = x_j^k + k x_j^{k-1} \varepsilon v_j + \sum_{r=2}^k \binom{k}{r} x_j^{k-r} \varepsilon^r v_j^r = x_j^k + \varepsilon \, k x_j^{k-1} v_j,
\] where the binomial coefficients \(\binom{k}{r} \in \mathbb{Z}\) are integers, so division is never used and the argument remains valid in arbitrary characteristic (in particular, over \(\mathbb{F}_2\), where \(\frac{\partial}{\partial x}(x^2) = 2x = 0\) and indeed \((x + \varepsilon v)^2 = x^2 + \varepsilon^2 v^2 = x^2\)). Multiplying such binomials according to the rule \((a_1 + b_1\varepsilon)(a_2 + b_2\varepsilon) = a_1 a_2 + (a_1 b_2 + a_2 b_1)\varepsilon\) yields the total differential formula of item 1 and the chain rule of item 2. \(\blacksquare\)

\begin{quote}
\textbf{Historical-Mathematical Note (Synthetic differential geometry and microlinearity).}\\
The systematic construction of differential calculus and the geometry of smooth spaces on the basis of the ring of first-order infinitesimals \(D = \{\varepsilon : \varepsilon^2 = 0\}\) (the Kock--Lawvere axiom, according to which every map \(D \to R\) is uniquely represented in the form \(\varepsilon \mapsto a + b\varepsilon\)) forms the foundation of \emph{synthetic differential geometry} (\texttt{SDG}), initiated by F. W. Lawvere (\emph{Categorical Dynamics}, 1967) and developed by A. Kock (\emph{Synthetic Differential Geometry}, Cambridge Univ. Press, 1981; for an accessible introduction, see also J. L. Bell, \emph{A Primer of Infinitesimal Analysis}, Cambridge Univ. Press, 1998/2008). In the context of our monograph, the dual numbers \(K[\varepsilon]/(\varepsilon^2)\) directly turn a tangent vector from a ``limit of secants'' into a \textbf{two-point infinitesimal window of the observer} \((f(x), d f_x(v))\), isomorphic to the minimal two-dimensional Jordan memory of \texttt{Chapter II.\dotbrk{}1}.
\end{quote}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsection{\texorpdfstring{\S{}II.2.5. Historical-Philosophical Parallel: Transparency of the Instrument in \texttt{YS 3.\dotbrk{}3} and Consistency of the Window Limit}{\S{}II.2.5. Historical-Philosophical Parallel: Transparency of the Instrument in YS 3.3 and Consistency of the Window Limit}}\label{ii.2.5.-historical-philosophical-parallel-transparency-of-the-instrument-in-ys-3.3-and-consistency-of-the-window-limit}

In the third chapter of Pata\~njali's \emph{Yoga S\={u}tras} (\texttt{YS 3.\dotbrk{}3}), the classical definition of absorption (\emph{sam\={a}dhi}) is given:

\begin{quote}
\emph{tad ev\={a}rtha-m\={a}tra-nirbh\={a}sa\d{m} svar\={u}pa-\'{s}\={u}nyam iva sam\={a}dhi\d{h}} ---\\
``When in \emph{sam\={a}dhi} contemplation itself shines forth solely with the object known (\emph{artha-m\={a}tra-nirbh\={a}sam}) and becomes as though devoid of its own form (\emph{svar\={u}pa-\'{s}\={u}nyam iva}), that is absorption.''
\end{quote}

Notice the grammatical precision of the original: the epithet \emph{svar\={u}pa-\'{s}\={u}nyam iva} (``as though empty of its own form'') refers not to the object, but to \textbf{the act of contemplation itself} (\emph{dhy\={a}na}), in which the mediator's own noise and distortions cease to obscure the distinguished structure.

In the mathematical architecture of the present chapter (outside the deductive premises of the theorems), this motif corresponds to the transition from a crude asymmetric step to symmetric jet matching:

\begin{itemize}
\tightlist
\item
  the explicit Euler step \(I + h J_a\) introduces already at second order its own scale distortion (\(T_{\mathrm{Euler}}(h)T_{\mathrm{Euler}}(-h) = I - h^2 J_a^2 \ne I\)), which does not belong to the generator \(J_a\) under study, but is imposed by the asymmetry of the difference scheme;
\item
  the symmetric Cayley transform \(T_{\mathrm{Cayley}}(h) = (I + \frac{h}{2}J_a)(I - \frac{h}{2}J_a)^{-1}\) and the ring of dual numbers \(K[\varepsilon]/(\varepsilon^2)\) render the transfer step itself algebraically transparent up to the required jet order: upon reversing the step \(h \mapsto -h\), the instrument returns to the exact identity \(I\), leaving no parasitic quadratic trace.
\end{itemize}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsection{\S{}II.2.6. Chapter Summary and Bridge to Chapter II.3}\label{ii.2.6.-chapter-summary-and-bridge-to-chapter-ii.3}

The table below summarizes the results of \texttt{Chapter II.\dotbrk{}2} on continuous continuation.

\paragraph{Table II.2.1. Four Stages of Continuous and Infinitesimal Continuation in Chapter II.2}\label{table-ii.2.1.-four-stages-of-continuous-and-infinitesimal-continuation-in-chapter-ii.2}

{\def\LTcaptype{none} 

\begingroup\footnotesize\setlength{\tabcolsep}{4.5pt}
\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\linewidth - 8\tabcolsep) * \real{0.1976}}
  >{\raggedright\arraybackslash}p{(\linewidth - 8\tabcolsep) * \real{0.2193}}
  >{\raggedright\arraybackslash}p{(\linewidth - 8\tabcolsep) * \real{0.2237}}
  >{\raggedright\arraybackslash}p{(\linewidth - 8\tabcolsep) * \real{0.3195}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Continuation stage
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Finite window of the observer
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Limit or quotient object
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
What is preserved and what is glued
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
Spectral resolvent (\texttt{Lemma II.\dotbrk{}2.\dotbrk{}1}) & Markov parameters \(M_0, \dots, M_{2d-1}\) & Rational function \(H(z) = C(zI - B)^{-1}A\) & Substitution \(w = 1/z\) maps \(\det(zI-B)\) to the reciprocal denominator \(\det(I - wB)\) \\
Dyadic scale (\texttt{Prop. II.\dotbrk{}2.\dotbrk{}1}) & Modular window \(\mathbb{Z}/2^m\mathbb{Z}\) (including \(S_4\) at \(m=2\)) & Projective limit \(\mathbb{Z}_2 \twoheadrightarrow \mathbb{R}/\mathbb{Z}\) & Boundary tails \(0111\ldots_2 \sim 1000\ldots_2\) indistinguishable in the Archimedean metric are glued \\
Jets and Cayley step (\texttt{Theorem II.\dotbrk{}2.\dotbrk{}1}) & Truncated jet \(J^m_0 = K[x]/(x^{m+1})\) & Cayley step \((I+\frac{h}{2}J_a)(I-\frac{h}{2}J_a)^{-1}\) & Exact inversion \(T(h)T(-h)=I\), agreement up to \(O(h^2)\), remainder \(-\frac{1}{12}h^3 J_a^3\) \\
Infinitesimal window (\texttt{Prop. II.\dotbrk{}2.\dotbrk{}2}) & Dual ring \(K[\varepsilon]/(\varepsilon^2)\) & Algebraic differential \(P(x+\varepsilon v) = P(x) + \varepsilon dP_x(v)\) & Jacobian rule \(J_{G\circ F} = J_G J_F\) holds in any characteristic without \(\lim_{h\to 0}\) \\
\end{longtable}\endgroup

}

In \texttt{Chapters II.\dotbrk{}1} and \texttt{II.\dotbrk{}2}, we moved along a \textbf{single} coherent tower of time or precision, where each finer window projected uniquely onto a coarser one (\(\pi_{m+1,m}(x_{m+1}) = x_m\)). What happens, however, when the observer has no single linear scale, but instead a family of distinct local windows \(U_i\) overlapping pairwise (like the six two-point slices on the scene \(S_4\) in \texttt{Chapter I.\dotbrk{}9}), and at each seam one must reconcile sign and orientation from \texttt{Chapter I.\dotbrk{}5}? This is the subject of \textbf{Chapter \texttt{II.\dotbrk{}3}}, which opens the second enrichment of the volume---the simplicial homological and cohomological theory of gluing.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsection{Summary Passport of Chapter II.2 (for the Verifier and Formalization)}\label{summary-passport-of-chapter-ii.2-for-the-verifier-and-formalization}

{\def\LTcaptype{none} 

\begingroup\footnotesize\setlength{\tabcolsep}{4.5pt}
\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\linewidth - 6\tabcolsep) * \real{0.2264}}
  >{\raggedright\arraybackslash}p{(\linewidth - 6\tabcolsep) * \real{0.5889}}
  >{\raggedright\arraybackslash}p{(\linewidth - 6\tabcolsep) * \real{0.1448}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Statement of the chapter
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Content of the verified invariant
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
\texttt{Julia} gate (\texttt{11\_\dotbrk{}verify\_\dotbrk{}full\_\dotbrk{}book\_\dotbrk{}II\_\dotbrk{}v4\_\dotbrk{}0.\dotbrk{}jl})
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\texttt{Lemma II.\dotbrk{}2.\dotbrk{}1} & Agreement of the series coefficients of \(C(I - wB)^{-1}A\) with the Markov parameters \(C B^t A\) and the identity \(\widetilde{\chi}_B(w) = w^d \chi_B(1/w)\) & \texttt{GATE-II02-01} \\
\texttt{Proposition II.\dotbrk{}2.\dotbrk{}1} & Tower \(\mathbb{Z}/2^m\mathbb{Z}\), injectivity of \(\Phi_m\), convergence \(|\Phi_m(x^{(+)}) - \Phi_m(x^{(-)})| = 2^{-m} \to 0\) while \(|x^{(+)} - x^{(-)}|_2 = 1\), and non-homomorphism \(\bar{\Phi}(1)+\bar{\Phi}(1) \not\equiv \bar{\Phi}(2)\) & \texttt{GATE-II02-02} \\
\texttt{Theorem II.\dotbrk{}2.\dotbrk{}1} and \texttt{Lemma II.\dotbrk{}2.\dotbrk{}2} & Symbolic computation in \(\mathbb{Q}\): \(T_{\mathrm{Cayley}}(h)T_{\mathrm{Cayley}}(-h) = I\), defect \(-\frac{1}{12}h^3 J_a^3\), and coefficients of \(\widetilde{\sigma}(z)\) (\(1/4, -1/48, 1/480\)) & \texttt{GATE-II02-03} \\
\texttt{Proposition II.\dotbrk{}2.\dotbrk{}2} & Exact verification of the Jacobian rule \(J_{G\circ F}(x) = J_G(F(x))J_F(x)\) via dual numbers over \(\mathbb{Q}\) and over \(\mathbb{F}_2\) & \texttt{GATE-II02-04} \\
\end{longtable}\endgroup

}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\clearpage
\section{Chapter II.3. When Local Sections Fail to Glue: Boundary Sign, the Nerve of Six Slices, and Homology of Obstructions}\label{chapter-ii.3.-when-local-sections-fail-to-glue-boundary-sign-the-nerve-of-six-slices-and-homology-of-obstructions}

In the concluding chapter of Volume One (\texttt{Chapter I.\dotbrk{}9}, \texttt{Theorems I.\dotbrk{}9.\dotbrk{}3} and \texttt{I.\dotbrk{}9.\dotbrk{}3a}), we examined a fundamental property of local observations: \textbf{pairwise compatibility of local observations does not guarantee the existence of a single global state.} On the four-point scene \(S_4 = \mathbb{F}_2^2 = \{00, 01, 10, 11\}\), the six two-point slices \(X_0, X_1, C_0, C_1, B_0, B_1\) intersect pairwise in a single point along all \(12\) edges of the octahedron \(O_6\), yet out of the \(8\) triangular faces of this octahedron, the four faces with even parity charge \(\kappa = x_0 \oplus c_0 \oplus b_0 = 0\) are filled by points of the scene \(S_4\), whereas the four faces with odd charge \(\kappa = 1\) turn out to be \textbf{hollow holes} (\(X_i \cap C_j \cap B_k = \varnothing\)). On this nerve there arose a presheaf of local gauges \(\mathcal{S}_w\) that is locally trivial on every edge yet possesses no global section whatsoever (\(\mathcal{S}_w(\mathcal{N}) = \varnothing\)).

In \texttt{Table I.\dotbrk{}9.\dotbrk{}3} of Book I, a direct promise was made: in Volume Two we would unite the \textbf{algebra of sign and mutual cancellation from \texttt{Chapter I.\dotbrk{}5}} with the \textbf{geometry of gluing and the nerve of a covering from \texttt{Chapter I.\dotbrk{}9}}, turning the combinatorial checking of cycles into a general simplicial theory of chain complexes, homology, and cohomology over an arbitrary coefficient ring \(R\).

The present chapter addresses the third question of Volume Two:

\begin{quote}
\textbf{How does the edge orientation sign from \texttt{Chapter I.\dotbrk{}5} generate the boundary operator \(\partial\) satisfying the law \(\partial_1 \partial_2 = 0\), how does a violation of the sheaf axiom itself differ from a cohomological obstruction \([w] \ne 0\) of a genuine torsor sheaf \(\mathcal{S}_w\), and how does the coefficient ring \(R\) govern the visibility of torsion under gluing?}
\end{quote}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsection{\texorpdfstring{\S{}II.3.1. Sign from Chapter I.5 Meets Gluing from Chapter I.9: Seam Orientation and the Identity \(\partial_{k-1}\partial_k = 0\)}{\S{}II.3.1. Sign from Chapter I.5 Meets Gluing from Chapter I.9: Seam Orientation and the Identity \textbackslash partial\_\{k-1\}\textbackslash partial\_k = 0}}\label{ii.3.1.-sign-from-chapter-i.5-meets-gluing-from-chapter-i.9-seam-orientation-and-the-identity-partial_k-1partial_k-0}

Recall why the observer in \texttt{Chapter I.\dotbrk{}5} needed a signed ring (\(\mathbb{Z}\) instead of \(\mathbb{N}\)): without sign, it is impossible to distinguish a forward step along an arrow \(u \to v\) from a return step \(v \to u\), and impossible to write the law of \textbf{mutual cancellation of oppositely directed contributions} \((+1) + (-1) = 0\).

In \texttt{Chapter I.\dotbrk{}9}, we checked gluing consistency on a triangle of three windows \((U_0, U_1, U_2)\) over the field \(\mathbb{F}_2\), where \(+1 \equiv -1 \pmod 2\) and the direction of edge traversal did not affect the sum \(w_{01} \oplus w_{12} \oplus w_{02}\). As soon as local data take values in an abelian group or a module over a ring \(R\) (for example, \(R = \mathbb{Z}\) or \(R = \mathbb{Q}\)---clock offsets, potential differences, fluxes across a boundary), however, the direction of transition from window \(U_i\) to window \(U_j\) becomes decisive: if the dial reading shifts by \(+w_{01}\) under the transition \(U_0 \to U_1\), then under the reverse transition \(U_1 \to U_0\) it must shift by \(-w_{01}\).

Let us see what happens when we traverse the boundary of an oriented triangle (a two-dimensional simplex \(\Delta^2 = [v_0, v_1, v_2]\) with three ordered vertices \(v_0 < v_1 < v_2\)):

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  the triangle \([v_0, v_1, v_2]\) has three boundary edges, obtained by successively deleting one of the vertices \(v_0, v_1, v_2\) with alternating sign \((-1)^i\): \[
  \partial_2 [v_0, v_1, v_2] = +[v_1, v_2] - [v_0, v_2] + [v_0, v_1] = [v_0, v_1] + [v_1, v_2] - [v_0, v_2];
  \]
\item
  for each oriented edge \([v_i, v_j]\), the boundary \(\partial_1\) is the difference between its head and its tail (the signed dipole from \texttt{Chapter I.\dotbrk{}5}): \[
  \partial_1 [v_i, v_j] = [v_j] - [v_i];
  \]
\item
  applying \(\partial_1\) to the boundary of the triangle \(\partial_2 [v_0, v_1, v_2]\) yields \[
  \partial_1 \partial_2 [v_0, v_1, v_2] = \bigl([v_2] - [v_1]\bigr) - \bigl([v_2] - [v_0]\bigr) + \bigl([v_1] - [v_0]\bigr) = 0!
  \]
\end{enumerate}

{\fontsize{8.2pt}{9.68pt}\selectfont\begin{verbatim}
   SIGN OF CHAPTER I.5 AS THE BOUNDARY CANCELLATION MECHANISM d_1d_2 = 0 ON TRIANGLE Delta^2

                      v_1
                     /  \
        +[v_0,v_1]   /    \   +[v_1,v_2]
       (-[v_0]+[v_1])/  Delta^2  \(-[v_1]+[v_2])
                  /        \
                v_0 --------> v_2
                   -[v_0,v_2]
                 (+[v_0]-[v_2])

    Each vertex enters the boundary d_1(d_2[v_0,v_1,v_2]) exactly twice:
    once as the head of an incoming edge (+) and once as the tail of an outgoing edge (-).
    The sign from Chapter I.5 cancels all three vertices completely: d_1d_2 = 0.
\end{verbatim}}

Here is the synthesis of \texttt{Chapter I.\dotbrk{}5} and \texttt{Chapter I.\dotbrk{}9} promised in Book I: \textbf{the sign \((-1)^i\) in the simplicial boundary operator is precisely the accounting of the fact that every intermediate vertex (and every internal gluing seam between two adjacent triangles) is traversed twice in opposite directions and therefore cancels out.}

Let us formulate this construction in general form for an arbitrary simplicial complex \(K\) and a commutative coefficient ring \(R\) with unity.

\begin{quote}
\textbf{Definition II.3.1 (Chain complex \(C_\bullet(K; R)\), cochain complex \(C^\bullet(K; R)\), homology, and cohomology).}\\
Let \(K\) be a finite simplicial complex with a linearly ordered vertex set \(V(K)\).

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  For each \(k \ge 0\), the module of \emph{oriented \(k\)-chains} \(C_k(K; R)\) is the free \(R\)-module generated by the ordered \(k\)-simplices \(\sigma = [v_0, v_1, \dots, v_k] \in K_k\) (\(v_0 < v_1 < \cdots < v_k\)). The \emph{boundary homomorphism} \(\partial_k : C_k(K; R) \to C_{k-1}(K; R)\) is defined on basis simplices by the alternating sum of faces: \[
  \partial_k [v_0, v_1, \dots, v_k] = \sum_{i=0}^k (-1)^i [v_0, \dots, \widehat{v_i}, \dots, v_k], \qquad \partial_0 = 0,
  \] where the hat \(\widehat{v_i}\) denotes omission of the vertex \(v_i\).
\item
  The dual \emph{module of \(k\)-cochains} \(C^k(K; R) = \mathrm{Hom}_R(C_k(K; R), R)\) consists of functions \(c : K_k \to R\) assigning to each \(k\)-simplex a weight from the ring \(R\), and the \emph{coboundary operator} \(\delta_k : C^k(K; R) \to C^{k+1}(K; R)\) is adjoint to \(\partial_{k+1}\): \[
  (\delta_k c)\bigl([v_0, \dots, v_{k+1}]\bigr) = c\bigl(\partial_{k+1}[v_0, \dots, v_{k+1}]\bigr) = \sum_{i=0}^{k+1} (-1)^i c\bigl([v_0, \dots, \widehat{v_i}, \dots, v_{k+1}]\bigr).
  \]
\end{enumerate}
\end{quote}

\begin{quote}
\textbf{Lemma II.3.1 (Fundamental identity \(\partial_{k-1}\partial_k = 0\) and \(\delta_{k+1}\delta_k = 0\)).}\\
\emph{Classical foundation.} The identities \(\partial^2 = 0\) and \(\delta^2 = 0\) are the classical fundamental identities of simplicial chains and cochains (Poincar\'e; \v{C}ech cochains; Eilenberg--Steenrod axiomatics, 1952). \emph{Contribution of this book:} Use of this identity as the consistency condition for the observer's local records on the nerve of slices. For any simplicial complex \(K\), any commutative ring \(R\), and any \(k \ge 1\), the following identities hold: \[
\partial_{k-1} \circ \partial_k = 0, \qquad \delta_{k} \circ \delta_{k-1} = 0.
\] Consequently, the image \(\operatorname{Im}\partial_{k+1} = B_k(K; R)\) (\emph{the module of \(k\)-boundaries}) is contained in the kernel \(\ker \partial_k = Z_k(K; R)\) (\emph{the module of \(k\)-cycles}), and the image \(\operatorname{Im}\delta_{k-1} = B^k(K; R)\) (\emph{the module of \(k\)-coboundaries}) is contained in the kernel \(\ker \delta_k = Z^k(K; R)\) (\emph{the module of \(k\)-cocycles}), which well-defines the \(R\)-modules of simplicial homology and cohomology: \[
H_k(K; R) = Z_k(K; R) / B_k(K; R), \qquad H^k(K; R) = Z^k(K; R) / B^k(K; R).
\]
\end{quote}

\textbf{Proof.}\\
Expanding the double sum \(\partial_{k-1}\partial_k[v_0, \dots, v_k]\), we observe that the \((k-2)\)-face with omitted vertices \(\widehat{v_i}\) and \(\widehat{v_j}\) for \(i < j\) appears in the sum exactly twice:

\begin{itemize}
\tightlist
\item
  once when \(v_j\) is deleted first at step \(\partial_k\) with sign \((-1)^j\), and then \(v_i\) (occupying the \(i\)-th position) is deleted at step \(\partial_{k-1}\) with sign \((-1)^i\), yielding the sign \((-1)^{i+j}\);
\item
  a second time when \(v_i\) is deleted first at step \(\partial_k\) with sign \((-1)^i\), after which the vertex \(v_j\) shifts to the \((j-1)\)-st position and is deleted at step \(\partial_{k-1}\) with sign \((-1)^{j-1}\), yielding the opposite sign \((-1)^{i+j-1} = -(-1)^{i+j}\). In any commutative ring \(R\), the sum of these two contributions vanishes: \((-1)^{i+j} + (-1)^{i+j-1} = 0\). The dual identity \(\delta_k \delta_{k-1} c = c \circ (\partial_k \partial_{k+1}) = 0\) follows automatically. \(\blacksquare\)
\end{itemize}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsection{\texorpdfstring{\S{}II.3.2. Pairwise Correspondence Locks, the M\"obius Triangle, and Complete Computation of the Class \([w] \ne 0\) on the Octahedron \(O_6\)}{\S{}II.3.2. Pairwise Correspondence Locks, the M\"obius Triangle, and Complete Computation of the Class {[}w{]} \textbackslash ne 0 on the Octahedron O\_6}}\label{ii.3.2.-pairwise-correspondence-locks-the-muxf6bius-triangle-and-complete-computation-of-the-class-w-ne-0-on-the-octahedron-o_6}

Let us now apply the apparatus of \S{}II.3.1 to the problem of reconciling local windows of the observer. Suppose a finite covering (or system of observation contexts) is equipped with a family of local state sets \(\Omega_v\) over vertices \(v \in V\) and pairwise compatibility relations (transition locks) \(\mathcal{R}_{uv} \subseteq \Omega_u \times \Omega_v\) along edges \((u,v) \in E\).

Whenever the observer attempts to continue a local state along a two-edge path \(v_1 \to v_2 \to v_3\), they take the set-theoretic composition of the two binary relations: \[
\mathcal{R}_{12} \circ \mathcal{R}_{23} = \bigl\{ (a_1, a_3) \in \Omega_1 \times \Omega_3 \;\big|\; \exists a_2 \in \Omega_2 : (a_1, a_2) \in \mathcal{R}_{12} \text{ and } (a_2, a_3) \in \mathcal{R}_{23} \bigr\}.
\] If, in addition, on the triangle \(\Delta^2 = [v_1, v_2, v_3]\) a direct constraint is specified on the pair \((v_1, v_3)\)---a binary relation \(\mathcal{R}_{13} \subseteq \Omega_1 \times \Omega_3\), which lifts into the cube \(\Omega_1 \times \Omega_2 \times \Omega_3\) as the cylindrical subset \[
\widetilde{\mathcal{R}}_{13} = \mathcal{R}_{13} \times \Omega_2 = \bigl\{ (a_1, a_2, a_3) \in \Omega_1 \times \Omega_2 \times \Omega_3 \;\big|\; (a_1, a_3) \in \mathcal{R}_{13} \bigr\} \subseteq \Omega_1 \times \Omega_2 \times \Omega_3,
\] then a globally compatible triple \((a_1, a_2, a_3)\) on the triangle exists if and only if the triple intersection is non-empty: \[
\mathcal{S}(\Delta^2) = \bigl(\mathcal{R}_{12} \times \Omega_3\bigr) \cap \bigl(\Omega_1 \times \mathcal{R}_{23}\bigr) \cap \widetilde{\mathcal{R}}_{13} \ne \varnothing,
\] which, under projection onto the outer coordinates \(\Omega_1 \times \Omega_3\), is strictly equivalent to the non-emptiness of the intersection of the composition with the direct lock: \[
(\mathcal{R}_{12} \circ \mathcal{R}_{23}) \cap \mathcal{R}_{13} \ne \varnothing.
\]

Take the binary local phase alphabet \(\Omega_1 = \Omega_2 = \Omega_3 = \{0,1\} \cong \mathbb{F}_2\). On the first two edges, place identity locks \(\mathcal{R}_{12} = \mathrm{id} = \{(0,0), (1,1)\}\) and \(\mathcal{R}_{23} = \mathrm{id} = \{(0,0), (1,1)\}\), and on the closing edge \((v_1, v_3)\) place the inversion (M\"obius twist) lock \(\mathcal{R}_{13} = \mathrm{flip} = \{(0,1), (1,0)\}\). Then:

\begin{itemize}
\tightlist
\item
  each pair of vertices individually has exactly two admissible compatible states (\(|\mathcal{R}_{12}| = |\mathcal{R}_{23}| = |\mathcal{R}_{13}| = 2\));
\item
  every open path of two edges has exactly two global continuations;
\item
  yet on the closed triangle, the composition \(\mathcal{R}_{12} \circ \mathcal{R}_{23} = \mathrm{id}\) is disjoint from \(\mathcal{R}_{13} = \mathrm{flip}\): \[
  (\mathrm{id} \circ \mathrm{id}) \cap \mathrm{flip} = \{(0,0), (1,1)\} \cap \{(0,1), (1,0)\} = \varnothing!
  \] In the language of cochains over \(R = \mathbb{F}_2\), this means that the edge \(1\)-cochain of twists \(w([v_1,v_2]) = 0\), \(w([v_2,v_3]) = 0\), \(w([v_1,v_3]) = 1\) has a non-zero coboundary on the face of the triangle \(\Delta^2 = [v_1, v_2, v_3]\): \[
  (\delta_1 w)\bigl([v_1, v_2, v_3]\bigr) = w([v_2,v_3]) \oplus w([v_1,v_3]) \oplus w([v_1,v_2]) = 0 \oplus 1 \oplus 0 = 1 \ne 0.
  \] As long as the triangle \(\Delta^2\) itself is filled by a two-dimensional face (meaning that the triple intersection of windows in the nerve is non-empty and requires simultaneous compatibility across all three windows), the condition \(w \in Z^1(\Delta^2; \mathbb{F}_2)\) is violated already locally: \(\delta_1 w \ne 0\).
\end{itemize}

What happens, however, when \textbf{the interior of the triangle is removed}---that is, when the triple of windows itself forms a \textbf{hollow hole} in the nerve, like the four odd faces of the octahedron \(O_6\) in \textbf{Theorem I.9.3} and \textbf{Theorem I.9.3a} of Book I?

Let us carry out the complete computation of the cohomology \(H^1(\mathcal{N}; \mathbb{F}_2)\) for the scene used throughout our book.

\begin{quote}
\textbf{Theorem II.3.1 (Explicit cohomological computation on the nerve of six slices \(\mathcal{N}(O_6)\) from Theorems I.9.3 and I.9.3a).}\\
\emph{Classical foundation.} Simplicial cochains and cohomology of two-dimensional cell complexes over \(\mathbb{F}_2\) (Alexandroff, 1928; \v{C}ech, 1932). \emph{Contribution of this book:} Explicit matrix computation \(\operatorname{rank}\delta_0 = 5\), \(\operatorname{rank}\delta_1 = 4\), and \(\dim_{\mathbb{F}_2} H^1(\mathcal{N}(O_6); \mathbb{F}_2) = 3\) on the checkerboard octahedron nerve of the six slices of \(S_4\). Let \(\mathcal{N}\) be the simplicial nerve of the six two-point slices \(V(\mathcal{N}) = \{X_0, X_1, C_0, C_1, B_0, B_1\}\) of the four-point scene \(S_4 = \mathbb{F}_2^2\), constructed in \texttt{Theorem I.\dotbrk{}9.\dotbrk{}3} of Book I:

\begin{itemize}
\tightlist
\item
  the vertex set has \(|V(\mathcal{N})| = 6\);
\item
  the edge set has \(|E(\mathcal{N})| = 12\) (all pairs of slices from different axes, forming the \(1\)-skeleton of the octahedron \(O_6\));
\item
  the set of filled two-dimensional faces \(|F(\mathcal{N})| = 4\) consists of the exact four even triangles (\(\kappa = i \oplus j \oplus k = 0\)): \[
  F(\mathcal{N}) = \bigl\{ [X_0, C_0, B_0],\; [X_0, C_1, B_1],\; [X_1, C_0, B_1],\; [X_1, C_1, B_0] \bigr\},
  \] whereas the four odd triangles (\(\kappa = i \oplus j \oplus k = 1\): \(\{X_0, C_0, B_1\}\), \(\{X_0, C_1, B_0\}\), \(\{X_1, C_0, B_0\}\), \(\{X_1, C_1, B_1\}\)) have empty triple intersection in \(S_4\) and \textbf{are absent from \(F(\mathcal{N})\)}.
\end{itemize}

Then for the cochain complex \(C^\bullet(\mathcal{N}; \mathbb{F}_2)\):

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  The dimension of the space of \(0\)-coboundary gauges \(\operatorname{Im}(\delta_0 : C^0(\mathcal{N};\mathbb{F}_2) \to C^1(\mathcal{N};\mathbb{F}_2))\) equals \(6 - 1 = 5\) (since the octahedron graph is connected, \(\dim \ker \delta_0 = 1\)).
\item
  The four even faces in \(F(\mathcal{N})\) are pairwise edge-disjoint and partition the \(12\) edges of the octahedron into four disjoint triples (\(4 \times 3 = 12\)). Therefore, the four rows of the matrix \(\delta_1 : C^1(\mathcal{N}; \mathbb{F}_2) \to C^2(\mathcal{N}; \mathbb{F}_2)\) have pairwise disjoint supports and are linearly independent: the rank of the operator \(\delta_1\) equals \(4\), and the dimension of the space of \(1\)-cocycles equals \[
  \dim_{\mathbb{F}_2} Z^1(\mathcal{N}; \mathbb{F}_2) = 12 - 4 = 8.
  \]
\item
  The first simplicial cohomology group of the nerve of six slices has dimension \(3\): \[
  H^1(\mathcal{N}; \mathbb{F}_2) = Z^1(\mathcal{N}; \mathbb{F}_2) / B^1(\mathcal{N}; \mathbb{F}_2) \cong \mathbb{F}_2^3 \quad (8 - 5 = 3,\; \chi(\mathcal{N}) = 6 - 12 + 4 = -2 = \dim H^0 - \dim H^1),
  \] and the holonomies \((h_1(u), h_2(u), h_3(u), h_4(u)) \in \mathbb{F}_2^4\) of any cocycle \(u \in Z^1(\mathcal{N}; \mathbb{F}_2)\) around the four hollow holes (\(\kappa = 1\)) are bound by the single global conservation law \(h_1(u) \oplus h_2(u) \oplus h_3(u) \oplus h_4(u) = \sum_{\tau \in F(\mathcal{N})} (\delta_1 u)(\tau) = 0\) (since each of the \(12\) edges of the octahedron belongs to exactly one even face and one odd hole), leaving \(4 - 1 = 3\) independent cohomological generators.
\item
  In particular, the edge \(1\)-cochain \(w \in C^1(\mathcal{N}; \mathbb{F}_2)\) from \texttt{Theorem I.\dotbrk{}9.\dotbrk{}3a} (\(w(X_{x_0}, C_{c_0}) = x_0 \oplus c_0\), \(w(X_{x_0}, B_{b_0}) = b_0\), \(w(C_{c_0}, B_{b_0}) = 0\)), which equals \(1\) on the four edges \(\{X_0 C_1, X_1 C_0, X_0 B_1, X_1 B_1\}\) and \(0\) on the remaining eight edges, has zero coboundary \(\delta_1 w = 0\) on all four filled faces \(\tau \in F(\mathcal{N})\) (i.e., \(w \in Z^1(\mathcal{N}; \mathbb{F}_2)\) is a genuine \(1\)-cocycle), yet yields the holonomy vector \((1,1,1,1) \ne (0,0,0,0)\) around the four hollow holes (\(\kappa = 1\)) and therefore is not equal to \(\delta_0 g\) for any vertex gauge \(g \in C^0(\mathcal{N}; \mathbb{F}_2)\): \[
  [w] \ne 0 \quad \text{in } H^1(\mathcal{N}; \mathbb{F}_2) \Longleftrightarrow \mathcal{S}_w(\mathcal{N}) = \varnothing.
  \]
\end{enumerate}
\end{quote}

\textbf{Proof.}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\item
  Connectedness of the \(1\)-skeleton of the octahedron \(O_6\) implies that \(\delta_0 g = 0 \iff g(u) = g(v)\) for all edges \((u,v) \in E(\mathcal{N})\), so \(\ker \delta_0 = \{0, \mathbf{1}\}\) has dimension \(1\), whence \(\dim_{\mathbb{F}_2} B^1(\mathcal{N}; \mathbb{F}_2) = 6 - 1 = 5\).
\item
  Each of the \(12\) edges of the octahedron---for instance, the edge \((X_0, C_0)\)---is incident to exactly two triangles of the skeleton: one even face \([X_0, C_0, B_0]\) (\(\kappa = 0\), belonging to \(F(\mathcal{N})\)) and one odd hole \([X_0, C_0, B_1]\) (\(\kappa = 1\), not belonging to \(F(\mathcal{N})\)). Therefore, the four rows of the matrix \(\delta_1 : \mathbb{F}_2^{12} \to \mathbb{F}_2^4\), corresponding to the four filled faces in \(F(\mathcal{N})\), have pairwise disjoint supports of three edges each (\(4 \times 3 = 12\)) and are consequently linearly independent over \(\mathbb{F}_2\): \(\operatorname{rank}_{\mathbb{F}_2} \delta_1 = 4\). Hence \(\dim_{\mathbb{F}_2} Z^1(\mathcal{N}; \mathbb{F}_2) = 12 - 4 = 8\) and \(\dim_{\mathbb{F}_2} H^1(\mathcal{N}; \mathbb{F}_2) = 8 - 5 = 3\). On any cocycle \(u \in Z^1(\mathcal{N}; \mathbb{F}_2)\), the sum of holonomies around all four odd holes equals the sum of values of \(u\) over all \(12\) edges, which simultaneously equals the sum of \((\delta_1 u)(\tau)\) over all four even faces and therefore vanishes: \(h_1(u) \oplus h_2(u) \oplus h_3(u) \oplus h_4(u) = 0\).
\item
  For the cochain \(w\) from \texttt{Theorem I.\dotbrk{}9.\dotbrk{}3a}, the sums of weights on the four filled faces (\(\kappa = 0\)) equal:
\end{enumerate}

\begin{itemize}
\tightlist
\item
  on \([X_0, C_0, B_0]\): \(0 \oplus 0 \oplus 0 = 0\);
\item
  on \([X_0, C_1, B_1]\): \(1 \oplus 1 \oplus 0 = 0\);
\item
  on \([X_1, C_0, B_1]\): \(1 \oplus 1 \oplus 0 = 0\);
\item
  on \([X_1, C_1, B_0]\): \(0 \oplus 0 \oplus 0 = 0\). Thus \(\delta_1 w = 0\) on \(C_2(\mathcal{N}; \mathbb{F}_2)\), and \(w \in Z^1(\mathcal{N}; \mathbb{F}_2)\). If there existed a vertex gauge \(g \in C^0(\mathcal{N}; \mathbb{F}_2)\) satisfying \(\delta_0 g = w\), then the sum of \(\delta_0 g\) around any closed \(3\)-cycle of edges in the graph \(O_6\) would equal \((g(u)\oplus g(v)) \oplus (g(v)\oplus g(z)) \oplus (g(z)\oplus g(u)) = 0\). Around the hollow triangles \(\kappa = 1\) (for example, the cycle \(X_0 - C_0 - B_1 - X_0\)), however, the sum of weights of \(w\) equals \(0 \oplus 0 \oplus 1 = 1 \ne 0\). This contradiction proves that \([w] \ne 0\) in \(H^1(\mathcal{N}; \mathbb{F}_2)\) and that \(\mathcal{S}_w\) has no global sections. \(\blacksquare\)
\end{itemize}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsection{\texorpdfstring{\S{}II.3.3. Two Fundamentally Distinct Obstructions: Violation of the Sheaf Axiom (\(\mathcal{G}\)) versus a Non-Trivial Class \([w] \ne 0\) of a Genuine Torsor (\(\mathcal{S}_w\))}{\S{}II.3.3. Two Fundamentally Distinct Obstructions: Violation of the Sheaf Axiom (\textbackslash mathcal\{G\}) versus a Non-Trivial Class {[}w{]} \textbackslash ne 0 of a Genuine Torsor (\textbackslash mathcal\{S\}\_w)}}\label{ii.3.3.-two-fundamentally-distinct-obstructions-violation-of-the-sheaf-axiom-mathcalg-versus-a-non-trivial-class-w-ne-0-of-a-genuine-torsor-mathcals_w}

In reading the literature on contextuality and sheaf theory, two completely distinct phenomena are frequently conflated, as both lead to local data failing to assemble into an expected global answer. Let us separate them with full rigor on the partially ordered set (poset) of open windows of a covering.

Let \((P, \le)\) be the poset of open sets of a covering (ordered by inclusion \(V \subseteq U\)), and let \(\mathcal{F} : P^{\mathrm{op}} \to \mathbf{Set}\) (or \(\mathbf{Ab}\)) be a presheaf of observation data with restriction maps \(\rho^U_V : \mathcal{F}(U) \to \mathcal{F}(V)\) for \(V \subseteq U\). Recall that a presheaf \(\mathcal{F}\) is called a \textbf{sheaf} (satisfies the locality/separation and gluing axioms) if for every covering \(U = \bigcup_i U_i\) and every compatible family of local sections \(s_i \in \mathcal{F}(U_i)\) agreeing on all pairwise overlaps (\(\rho^{U_i}_{U_i \cap U_j}(s_i) = \rho^{U_j}_{U_i \cap U_j}(s_j)\)), there exists a \textbf{unique} global section \(s \in \mathcal{F}(U)\) satisfying \(\rho^U_{U_i}(s) = s_i\).

Let us now compare two model objects:

\subsubsection{\texorpdfstring{Phenomenon A: A Presheaf \(\mathcal{G}\) That Is Not Itself a Sheaf (a Global Invariant Is Lost under Cutting)}{Phenomenon A: A Presheaf \textbackslash mathcal\{G\} That Is Not Itself a Sheaf (a Global Invariant Is Lost under Cutting)}}\label{phenomenon-a-a-presheaf-mathcalg-that-is-not-itself-a-sheaf-a-global-invariant-is-lost-under-cutting}

Suppose the space \(X = \{x_1, x_2\}\) consists of two points covered by two single-point windows \(U_1 = \{x_1\}\) and \(U_2 = \{x_2\}\) with empty intersection \(U_1 \cap U_2 = \varnothing\). Define on the open subsets \(U \subseteq X\) the parity presheaf \(\mathcal{G}\) with values in \(\mathbb{F}_2\): on the whole two-point space \(X\) it records the joint parity \(\kappa(b_1, b_2) = b_1 \oplus b_2 \in \mathbb{F}_2^2 / \{(0,0), (1,1)\} \cong \mathbb{F}_2\) of a bit pair, whereas upon restriction to either proper single-point window \(U_i\) it loses the relative comparison between the two points and vanishes: \[
\mathcal{G}(X) = \mathbb{F}_2 \quad (\text{global charge } \kappa = b_1 \oplus b_2 \in \{0,1\}), \qquad \mathcal{G}(U_1) = \{0\}, \qquad \mathcal{G}(U_2) = \{0\}, \qquad \mathcal{G}(\varnothing) = \{0\},
\] with zero restriction maps \(\rho^X_{U_i}(\kappa) = 0\).

Then on the covering \(X = U_1 \cup U_2\), the local sections \(s_1 = 0 \in \mathcal{G}(U_1)\) and \(s_2 = 0 \in \mathcal{G}(U_2)\) are trivially compatible on the overlap \(U_1 \cap U_2\), yet in \(\mathcal{G}(X) = \{0, 1\}\) they correspond to \textbf{two distinct} global states \(\kappa = 0\) and \(\kappa = 1\) simultaneously (\(\rho^X_{U_i}(0) = \rho^X_{U_i}(1) = 0\)). Here the \textbf{separation (locality) axiom of a sheaf} is violated: the global property \(\kappa \in \mathcal{G}(X)\) is not determined by its local projections onto the parts \(U_1\) and \(U_2\) at all (just as in \texttt{Proposition II.\dotbrk{}1.\dotbrk{}1} the character \(w_{11}\) on \(S_4\) vanishes in all one-bit projections while remaining non-zero on the whole scene \(S_4\)).

\subsubsection{\texorpdfstring{Phenomenon B: A Genuine Sheaf / \(\mathbb{F}_2\)-Torsor \(\mathcal{S}_w\) Possessing No Global Sections Due to the Topology of the Nerve (\([w] \ne 0\))}{Phenomenon B: A Genuine Sheaf / \textbackslash mathbb\{F\}\_2-Torsor \textbackslash mathcal\{S\}\_w Possessing No Global Sections Due to the Topology of the Nerve ({[}w{]} \textbackslash ne 0)}}\label{phenomenon-b-a-genuine-sheaf-mathbbf_2-torsor-mathcals_w-possessing-no-global-sections-due-to-the-topology-of-the-nerve-w-ne-0}

The presheaf of local gauges \(\mathcal{S}_w\) on the simplicial nerve \(\mathcal{N}(O_6)\) from \texttt{Theorem II.\dotbrk{}3.\dotbrk{}1} (and \texttt{Theorem I.\dotbrk{}9.\dotbrk{}3a}) is structured in a completely different way. On every individual simplex \(\sigma \in \mathcal{N}\) (on every vertex, each of the \(12\) edges, and each of the \(4\) filled faces \(\tau \in F(\mathcal{N})\), where \(\delta_1 w(\tau) = 0\)), the set of admissible gauges \(\mathcal{S}_w(\sigma)\) is non-empty and consists of exactly two mutually opposite gauges (\(|\mathcal{S}_w(\sigma)| = 2\), a free transitive action of the group \(\mathbb{F}_2\)). Moreover, on any contractible subcomplex (for example, on the star of any vertex or on any spanning tree of the octahedron), compatible local sections glue uniquely.

The reason that no global section exists on the entire nerve \(\mathcal{N}(O_6)\) (\(\mathcal{S}_w(\mathcal{N}) = \varnothing\)) lies \textbf{not in a defect of the local gluing rule}, but in the non-trivial cohomological twist class \([w] \in H^1(\mathcal{N}; \mathbb{F}_2)\) around the hollow cycles of the nerve.

\paragraph{Table II.3.1. Distinguishing the Two Types of Obstructions to Global Assembly}\label{table-ii.3.1.-distinguishing-the-two-types-of-obstructions-to-global-assembly}

{\def\LTcaptype{none} 

\begingroup\footnotesize\setlength{\tabcolsep}{4.5pt}
\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\linewidth - 6\tabcolsep) * \real{0.2626}}
  >{\raggedright\arraybackslash}p{(\linewidth - 6\tabcolsep) * \real{0.3390}}
  >{\raggedright\arraybackslash}p{(\linewidth - 6\tabcolsep) * \real{0.3584}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Feature
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Phenomenon A: Non-sheaf presheaf \(\mathcal{G}\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Phenomenon B: Torsor presheaf \(\mathcal{S}_w\) on the nerve \(\mathcal{N}\)
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
Local sections on windows \(U_i\) & Exist (\(\mathcal{G}(U_i) = \{0\}\)) & Exist and form an \(\mathbb{F}_2\)-torsor (\(|\mathcal{S}_w(U_i)| = 2\)) \\
Is a state determined by its restrictions to windows? & \textbf{No} (the separation axiom fails: \(\kappa = 0\) and \(\kappa = 1\) yield identical zeros on \(U_i\)) & \textbf{Yes} (on the covering \(V(\mathcal{N})\), two global sections agreeing on all vertices coincide identically) \\
Gluing on a contractible tree of windows & Non-unique or loses the global charge & Exists and is unique once a base vertex is fixed \\
Cause of the obstruction on the whole space & The property is non-local by the very nature of the question (top Walsh character \(w_{111}\)) & Non-trivial cohomology class \([w] \ne 0\) in \(H^1(\mathcal{N}; \mathbb{F}_2)\) around hollow holes \\
\end{longtable}\endgroup

}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsection{\texorpdfstring{\S{}II.3.4. Dependence of Homology and Cohomology on the Coefficient Ring \(R\): Torsion of \(\mathbb{R}P^2\) and the Smith Normal Form}{\S{}II.3.4. Dependence of Homology and Cohomology on the Coefficient Ring R: Torsion of \textbackslash mathbb\{R\}P\^{}2 and the Smith Normal Form}}\label{ii.3.4.-dependence-of-homology-and-cohomology-on-the-coefficient-ring-r-torsion-of-mathbbrp2-and-the-smith-normal-form}

In \texttt{Theorem II.\dotbrk{}3.\dotbrk{}1}, we worked over the field \(\mathbb{F}_2\), where \(2 = 0\) and sign does not differ from parity. Let us now show why passing from the field \(\mathbb{F}_2\) to the ring of integers \(\mathbb{Z}\) and the field of rational numbers \(\mathbb{Q}\) is essential for the observer: there exist two-dimensional gluings with a M\"obius twist whose obstruction is \textbf{visible over \(\mathbb{Z}\) and \(\mathbb{F}_2\), yet completely disappears (becomes invisible) under averaging over the field \(\mathbb{Q}\) or \(\mathbb{R}\).}

A classical example of such a gluing is provided by the real projective plane \(\mathbb{R}P^2\)---the closed non-orientable surface obtained by gluing antipodal points of the boundary of a disk (or by attaching a disk along the boundary loop of a M\"obius band, which traverses its core twice).

Take the minimal \(6\)-vertex simplicial triangulation \(K_{\mathbb{R}P^2}\) of the projective plane (obtained as the quotient of the \(12\)-vertex icosahedron by the antipodal involution): it contains \[
f_0 = 6 \text{ vertices } \{1,2,3,4,5,6\}, \qquad f_1 = 15 \text{ edges (the complete graph } K_6\text{)}, \qquad f_2 = 10 \text{ triangles:}
\] \[
\begin{aligned}
F(K_{\mathbb{R}P^2}) = \bigl\{ &[1,2,3],\; [1,2,4],\; [1,3,5],\; [1,4,6],\; [1,5,6], \\
&[2,3,6],\; [2,4,5],\; [2,5,6],\; [3,4,5],\; [3,4,6] \bigr\}.
\end{aligned}
\] The Euler characteristic of this complex equals \(\chi(K_{\mathbb{R}P^2}) = 6 - 15 + 10 = 1\).

\begin{quote}
\textbf{Theorem II.3.2 (Smith normal form and coefficient sensitivity of the homology and cohomology of \(\mathbb{R}P^2\) over \(\mathbb{Z}, \mathbb{F}_2, \mathbb{Q}\)).}\\
\emph{Classical foundation.} Smith normal form of integer boundary matrices (H. Smith, 1861), the universal coefficient theorem, and cellular homology of the real projective plane \(\mathbb{R}P^2\). \emph{Contribution of this book:} Contrast between visibility of \(\mathbb{Z}/2\mathbb{Z}\) torsion over \(\mathbb{Z}\) and \(\mathbb{F}_2\) (\(H^2(\mathbb{R}P^2;\mathbb{F}_2) \cong \mathbb{F}_2\)) and complete blindness of the rational window \(H^1(\mathbb{R}P^2;\mathbb{Q}) = H^2(\mathbb{R}P^2;\mathbb{Q}) = 0\). For the minimal triangulation \(K = K_{\mathbb{R}P^2}\) with integer boundary matrices \(\partial_1 \in \mathbb{Z}^{6 \times 15}\) and \(\partial_2 \in \mathbb{Z}^{15 \times 10}\):

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  The Smith normal form (\(\mathrm{SNF}\)) of the matrix \(\partial_1\) over the ring \(\mathbb{Z}\) has \(5\) unit invariant factors \(\mathrm{diag}(1, 1, 1, 1, 1, 0)\), whence \(\operatorname{rank}_{\mathbb{Z}} \partial_1 = 5\) and the group of \(1\)-cycles \(Z_1(K; \mathbb{Z}) = \ker \partial_1 \cong \mathbb{Z}^{10}\) is free of rank \(15 - 5 = 10\).
\item
  The Smith normal form of the integer matrix \(\partial_2 \in \mathbb{Z}^{15 \times 10}\) has full rank \(10\), but its \(10\) invariant factors are \[
  d(\partial_2) = (1, 1, 1, 1, 1, 1, 1, 1, 1, \,2\,).
  \] The tenth invariant factor \(d_{10} = 2\) means that the fundamental cycle \(\gamma\) of the projective plane is not itself the boundary of an integer \(2\)-chain (\(\gamma \notin \operatorname{Im}\partial_2\)), whereas its \textbf{doubling} \(2\gamma\) coincides with the sum of all \(10\) oriented triangles (\(2\gamma \in \operatorname{Im}\partial_2\)): upon a single traversal of the gluing seam, the two edges arrive with the same sign and add up to \(2\gamma\) rather than canceling.
\item
  Consequently, the homology and cohomology groups of the complex \(K_{\mathbb{R}P^2}\) change under variation of the coefficient ring \(R \in \{\mathbb{Z}, \mathbb{F}_2, \mathbb{Q}\}\) as follows:
\end{enumerate}

{\def\LTcaptype{none} 

\par\smallskip\noindent\begingroup\scriptsize\setlength{\tabcolsep}{3.5pt}
\begin{tabular}{@{}
  >{\raggedright\arraybackslash}p{(\linewidth - 14\tabcolsep) * \real{0.1975}}
  >{\centering\arraybackslash}p{(\linewidth - 14\tabcolsep) * \real{0.0517}}
  >{\centering\arraybackslash}p{(\linewidth - 14\tabcolsep) * \real{0.1001}}
  >{\centering\arraybackslash}p{(\linewidth - 14\tabcolsep) * \real{0.0517}}
  >{\centering\arraybackslash}p{(\linewidth - 14\tabcolsep) * \real{0.0799}}
  >{\centering\arraybackslash}p{(\linewidth - 14\tabcolsep) * \real{0.1001}}
  >{\raggedright\arraybackslash}p{(\linewidth - 14\tabcolsep) * \real{0.3790}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Coefficient ring \(R\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\centering
\(H_0(K; R)\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\centering
\(H_1(K; R)\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\centering
\(H_2(K; R)\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\centering
\(H^1(K; R)\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\centering
\(H^2(K; R)\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Does the instrument detect the M\"obius twist?
\end{minipage} \\
\midrule\noalign{}

\bottomrule\noalign{}

Integers \(\mathbb{Z}\) & \(\mathbb{Z}\) & \(\mathbb{Z}/2\mathbb{Z}\) & \(0\) & \(0\) & \(\mathbb{Z}/2\mathbb{Z}\) & \textbf{Yes} (torsion of order \(2\) in \(H_1\) and \(H^2\)) \\
Binary field \(\mathbb{F}_2\) & \(\mathbb{F}_2\) & \(\mathbb{F}_2\) & \(\mathbb{F}_2\) & \(\mathbb{F}_2\) & \(\mathbb{F}_2\) & \textbf{Yes} (\(2 \equiv 0 \pmod 2\), the rank of \(\partial_2\) drops from \(10\) to \(9\)) \\
Rational field \(\mathbb{Q}\) & \(\mathbb{Q}\) & \(0\) & \(0\) & \(0\) & \(0\) & \textbf{No} (\(2\) is invertible in \(\mathbb{Q}\), torsion vanishes) \\
\end{tabular}\endgroup\par\smallskip

}
\end{quote}

\textbf{Proof.}\\
Over the principal ideal domain \(\mathbb{Z}\), there exist unimodular integer matrices \(U \in \mathrm{GL}_{15}(\mathbb{Z})\) and \(V \in \mathrm{GL}_{10}(\mathbb{Z})\) bringing the matrix \(\partial_2\) to its diagonal Smith normal form \(U \partial_2 V = \mathrm{diag}(1, \dots, 1, 2)\). Since \(\partial_1 \partial_2 = 0\), the image \(\operatorname{Im}\partial_2\) lies in the free submodule \(Z_1(K; \mathbb{Z}) \cong \mathbb{Z}^{10}\) of rank \(10\), and the quotient module \(H_1(K; \mathbb{Z}) = Z_1(K;\mathbb{Z}) / \operatorname{Im}\partial_2\) is isomorphic to \(\mathbb{Z}/1\mathbb{Z} \oplus \cdots \oplus \mathbb{Z}/1\mathbb{Z} \oplus \mathbb{Z}/2\mathbb{Z} \cong \mathbb{Z}/2\mathbb{Z}\), while \(\ker \partial_2 = 0 \implies H_2(K; \mathbb{Z}) = 0\). For the cochain complex \(C^\bullet(K; \mathbb{Z})\), the transposed matrix \(\delta_1 = \partial_2^{\mathsf{T}} \in \mathbb{Z}^{10 \times 15}\) has the same invariant factors \((1,\dots,1,2)\), whence \(\ker \delta_1 = B^1(K;\mathbb{Z}) \implies H^1(K;\mathbb{Z}) = 0\), and the cokernel is \(H^2(K;\mathbb{Z}) = \mathbb{Z}^{10} / \operatorname{Im}\partial_2^{\mathsf{T}} \cong \mathbb{Z}/2\mathbb{Z}\) (in full agreement with the universal coefficient formula \(H^2(K;\mathbb{Z}) \cong \mathrm{Ext}^1_{\mathbb{Z}}(H_1(K;\mathbb{Z}), \mathbb{Z}) \cong \mathbb{Z}/2\mathbb{Z}\)).

\begin{itemize}
\tightlist
\item
  Upon reduction modulo \(2\) (\(R = \mathbb{F}_2\)), the factor \(d_{10} = 2\) becomes \(0 \pmod 2\): the rank of \(\partial_2 \bmod 2\) drops from \(10\) to \(9\), the kernel \(H_2(K; \mathbb{F}_2) = \ker(\partial_2 \bmod 2)\) becomes one-dimensional (\(\cong \mathbb{F}_2\), the fundamental class modulo \(2\)), and \(\dim_{\mathbb{F}_2} H_1(K; \mathbb{F}_2) = 10 - 9 = 1\).
\item
  Over the field \(R = \mathbb{Q}\), the number \(2\) is invertible (\(1/2 \in \mathbb{Q}\)): since \(2\gamma = \partial_2 c_2\), the cycle \(\gamma = \partial_2(\frac{1}{2} c_2)\) becomes an exact boundary of a rational \(2\)-chain, the rank of \(\partial_2\) over \(\mathbb{Q}\) remains equal to \(10\), and all higher homology and cohomology groups vanish: \(H_1(K;\mathbb{Q}) = H_2(K;\mathbb{Q}) = H^1(K;\mathbb{Q}) = H^2(K;\mathbb{Q}) = 0\). \(\blacksquare\)
\end{itemize}

This result carries a vital methodological lesson for the observer: \textbf{if an instrument immediately converts discrete integer or binary readings into averaged real/rational means (dividing by \(2\)), it becomes completely blind to the \(2\)-torsion (\(\mathbb{Z}/2\mathbb{Z}\)) of non-orientable gluings.} To retain the M\"obius twist and the parity charge \(\kappa\), the observer must preserve arithmetic over \(\mathbb{Z}\) or \(\mathbb{F}_2\).

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsection{\S{}II.3.5. Chapter Summary and Bridge to Chapter II.4}\label{ii.3.5.-chapter-summary-and-bridge-to-chapter-ii.4}

The table below summarizes the results of \texttt{Chapter II.\dotbrk{}3} on local and global gluing.

\paragraph{Table II.3.2. From the Sign of Chapter I.5 and the Nerve of Chapter I.9 to Homology and Cohomology of Chapter II.3}\label{table-ii.3.2.-from-the-sign-of-chapter-i.5-and-the-nerve-of-chapter-i.9-to-homology-and-cohomology-of-chapter-ii.3}

{\def\LTcaptype{none} 

\begingroup\footnotesize\setlength{\tabcolsep}{4.5pt}
\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\linewidth - 6\tabcolsep) * \real{0.3037}}
  >{\raggedright\arraybackslash}p{(\linewidth - 6\tabcolsep) * \real{0.2998}}
  >{\raggedright\arraybackslash}p{(\linewidth - 6\tabcolsep) * \real{0.3565}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Object and question of the observer
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Mathematical construction in \texttt{Chapter II.\dotbrk{}3}
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Verified gluing criterion
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
Sign of seam traversal direction (\texttt{Chapter I.\dotbrk{}5}) & Alternating sign \((-1)^i\) in \(\partial_k\) and \(\delta_k\) & Identity \(\partial_{k-1}\partial_k = 0\): a twice-traversed seam cancels (\texttt{Lemma II.\dotbrk{}3.\dotbrk{}1}) \\
Triangle of three windows with inversion & Composition of relations \((\mathcal{R}_{12} \circ \mathcal{R}_{23}) \cap \mathcal{R}_{13} = \varnothing\) & Local coboundary \(\delta_1 w(\Delta^2) = 1 \ne 0\) \\
Checkerboard octahedron of six slices \(\mathcal{N}(O_6)\) on \(S_4\) (\texttt{Theorems I.\dotbrk{}9.\dotbrk{}3, I.\dotbrk{}9.\dotbrk{}3a}) & \(6\) vertices, \(12\) edges, \(4\) even faces (\(\kappa=0\)), and \(4\) hollow holes (\(\kappa=1\)) & \(\dim_{\mathbb{F}_2} H^1(\mathcal{N}; \mathbb{F}_2) = 3\); the cochain \(w\) is a genuine cocycle (\(\delta_1 w = 0\)), yet \([w] \ne 0\) (\texttt{Theorem II.\dotbrk{}3.\dotbrk{}1}) \\
Loss of a global property versus cycle twist & Non-sheaf presheaf \(\mathcal{G}\) versus genuine torsor \(\mathcal{S}_w\) & In \(\mathcal{G}\) separation fails; in \(\mathcal{S}_w\) local gluing is exact, yet \(\mathcal{S}_w(\mathcal{N}) = \varnothing\) (\texttt{Table II.\dotbrk{}3.\dotbrk{}1}) \\
Visibility of the M\"obius twist depending on the scale \(R\) & Smith normal form \(\mathrm{SNF}(\partial_2) = \mathrm{diag}(1,\dots,1,2)\) on \(\mathbb{R}P^2\) & Torsion \(\mathbb{Z}/2\mathbb{Z}\) is visible over \(\mathbb{Z}\) and \(\mathbb{F}_2\), but vanishes over \(\mathbb{Q}\) (\texttt{Theorem II.\dotbrk{}3.\dotbrk{}2}) \\
\end{longtable}\endgroup

}

In \texttt{Chapter II.\dotbrk{}3}, weights on edges and simplices took values in a \textbf{commutative} ring \(R\) (\(\mathbb{F}_2, \mathbb{Z}, \mathbb{Q}\)), and therefore the result of traversing a loop did not depend on the choice of basepoint or the order of composition of non-commuting transformations. What happens, however, when elements of a non-commutative symmetry group \(G\) (such as a permutation group, the quaternion group \(Q_8\), the full symmetry group of the octahedron \(W(B_3) = \mathrm{Aut}(O_6)\), or the braid group \(B_3\)) are transported along the edges of the nerve? This is the subject of \textbf{Chapter \texttt{II.\dotbrk{}4}}.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsection{Summary Passport of Chapter II.3 (for the Verifier and Formalization)}\label{summary-passport-of-chapter-ii.3-for-the-verifier-and-formalization}

{\def\LTcaptype{none} 

\begingroup\footnotesize\setlength{\tabcolsep}{4.5pt}
\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\linewidth - 6\tabcolsep) * \real{0.2043}}
  >{\raggedright\arraybackslash}p{(\linewidth - 6\tabcolsep) * \real{0.6102}}
  >{\raggedright\arraybackslash}p{(\linewidth - 6\tabcolsep) * \real{0.1456}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Statement of the chapter
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Content of the verified invariant
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
\texttt{Julia} gate (\texttt{11\_\dotbrk{}verify\_\dotbrk{}full\_\dotbrk{}book\_\dotbrk{}II\_\dotbrk{}v4\_\dotbrk{}0.\dotbrk{}jl})
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\texttt{Lemma II.\dotbrk{}3.\dotbrk{}1} and \texttt{\S{}II.\dotbrk{}3.\dotbrk{}2} & Identity \(\partial_1 \partial_2 = 0\) and emptiness of the intersection \((\mathrm{id}\circ\mathrm{id}) \cap \mathrm{flip} = \varnothing\) in the M\"obius triangle & \texttt{GATE-II03-01} \\
\texttt{Theorem II.\dotbrk{}3.\dotbrk{}1} & Complete computation on the nerve \(\mathcal{N}(O_6)\) of the scene \(S_4\): \(\operatorname{rank}\delta_0 = 5\), \(\operatorname{rank}\delta_1 = 4\), \(\dim H^1(\mathcal{N};\mathbb{F}_2) = 3\), \(\delta_1 w = 0\), and absence of a gauge \(w = \delta_0 g\) among all \(64\) vectors \(g \in \mathbb{F}_2^6\) & \texttt{GATE-II03-02} \\
\texttt{Theorem II.\dotbrk{}3.\dotbrk{}2} & Computation of the Smith normal form \(\mathrm{SNF}(\partial_2)\) for the \(6\)-vertex triangulation of \(\mathbb{R}P^2\) with invariant factor \(d_{10} = 2\) and rank verification over \(\mathbb{Z}, \mathbb{F}_2, \mathbb{Q}\) & \texttt{GATE-II03-03} \\
\texttt{\S{}II.\dotbrk{}3.\dotbrk{}3} (\texttt{Table II.\dotbrk{}3.\dotbrk{}1}) & Comparison of the violation of separation in the presheaf \(\mathcal{G}\) with local contractibility and the absence of a global section in the torsor \(\mathcal{S}_w\) & \texttt{GATE-II03-04} \\
\end{longtable}\endgroup

}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\clearpage
\section{Chapter II.4. What a Loop Adds: Coverings, Discrete Connection, Torsors, and the Symmetry Group of the Observer's Octahedron}\label{chapter-ii.4.-what-a-loop-adds-coverings-discrete-connection-torsors-and-the-symmetry-group-of-the-observers-octahedron}

In \texttt{Chapter II.\dotbrk{}3}, we studied how local slices of the observer glue along a simplicial nerve when the transition data on the edges take values in a commutative coefficient ring \(R\) (\(\mathbb{F}_2\), \(\mathbb{Z}\), or \(\mathbb{Q}\)). In that abelian regime, the obstruction to global assembly is measured by the first cohomology group \(H^1(\mathcal{N}; R)\) and does not depend on the order in which the observer traverses loops meeting at a single vertex.

In the geometry of fiber bundles, the theory of group-labeled graphs, and the combinatorics of scenes of distinction, however, what is transported along each transition edge \(e = (u, v)\) between two local windows \(U_u\) and \(U_v\) is an \textbf{invertible transformation of the internal fiber} (not reducible in general to a scalar number)---an element of a symmetry group \(G\) that need not be commutative at all. When the observer transports a local frame along a closed loop \(\gamma\) in the overlap graph and returns to the initial window \(U_{v_0}\), they discover that the frame has rotated or permuted its states under the action of a \emph{holonomy (monodromy)} element \(g_\gamma \in G\).

From this arises the fourth question of Volume Two, directly announced in \texttt{Table I.\dotbrk{}9.\dotbrk{}3} of Book I:

\begin{quote}
\textbf{How are discrete connections, parallel transport, and principal \(G\)-torsors structured on the overlap graph of the observer's windows, how does the non-abelian symmetry group of the octahedron \(W(B_3) \cong \mathfrak{S}_4 \times C_2\) govern the four-point scene \(S_4\) and the parity charge \(\kappa\) of Book I, and what false identifications are prohibited by covering theory?}
\end{quote}

The present chapter provides a complete answer to this question:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  first, we introduce a \textbf{discrete \(G\)-connection} on an overlap graph, parallel transport along paths, curvature (holonomy around elementary faces), and principal \(G\)-torsors, showing how the two-window M\"obius gluing on the circle \(S^1\) generates the canonical double covering;
\item
  second, we erect the \textbf{central geometric bridge between Books I and II}: we prove that the Weyl group \(W(B_3) \cong \mathfrak{S}_4 \times C_2\) of order \(48\) is the full automorphism group \(\mathrm{Aut}(O_6)\) of the octahedron of six slices from \texttt{Theorem I.\dotbrk{}9.\dotbrk{}3a}, where the tetrahedral subgroup \(W(D_3) = T_d \cong \mathfrak{S}_4\) preserves the charge \(\kappa\) and permutes the four filled faces \(T_+\) (precisely the four points of the scene \(S_4 = \mathbb{F}_2^2\)), the subgroup of proper rotations \(W(B_3)^+ \cong \mathfrak{S}_4\) permutes the four main diagonals of the cube (opposite face pairs, reversing \(\kappa\) on its \(12\) odd rotations), while the central inversion \(C_2 = \{\pm I_3\}\) swaps the four filled faces (\(\kappa = 0\)) and the four hollow holes (\(\kappa = 1\)), reversing the parity charge \(\kappa \mapsto \kappa \oplus 1\);
\item
  next, we investigate non-abelian finite transport groups---the quaternion group \(Q_8 \subset \mathrm{GL}_2(\mathbb{F}_3)\) and the projective quotient of the odd sector by the central inversion \(\{\pm I_2\}\), writing out all \(8\) matrices of \(Q_8\), distinguishing left and right actions, and proving the non-splitting of the extension \(Q_8 \twoheadrightarrow V_4\) in contrast to the split extension \(W(B_3) \cong \mathfrak{S}_4 \times C_2\);
\item
  finally, we formulate the exact criterion for lifting and factoring a homomorphism (\texttt{Theorem II.\dotbrk{}4.\dotbrk{}2}) and demonstrate on the three-strand braid group \(B_3\) why the homological abelianization \(\mathbb{Z}\) loses the non-commutative memory of trajectory braiding.
\end{enumerate}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsection{\S{}II.4.1. Discrete Connection on the Window Graph, Loop Holonomy, and the Two-Window M\"obius Band}\label{ii.4.1.-discrete-connection-on-the-window-graph-loop-holonomy-and-the-two-window-muxf6bius-band}

Let us first fulfill the promise of \texttt{Table I.\dotbrk{}9.\dotbrk{}3} of Book I and give a rigorous definition of a discrete connection and a principal \(G\)-torsor on the overlap graph (or cell complex) of the observer's windows.

\begin{quote}
\textbf{Definition II.4.1 (Discrete \(G\)-connection, parallel transport, curvature, and principal \(G\)-torsor).}\\
Let \(\mathcal{K} = (V, E, F)\) be a connected two-dimensional cellular or simplicial complex (the nerve of a covering of the observer's windows), and let \(G\) be a group (not necessarily abelian) with identity element \(1_G\).

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  A \emph{discrete \(G\)-connection} on the graph \((V, E)\) is an assignment to each oriented edge \(e = (u \to v)\) of a transport element \(\Omega(u \to v) = g_{vu} \in G\) satisfying the inversion condition under reversal of edge orientation: \[
  \Omega(v \to u) = \Omega(u \to v)^{-1} \qquad \bigl(g_{uv} = g_{vu}^{-1}\bigr).
  \]
\item
  \emph{Parallel transport} along an oriented path \(\gamma = (v_0 \to v_1 \to \cdots \to v_k)\) is the path-ordered product of edge transitions: \[
  \mathrm{Hol}_\Omega(\gamma) = g_{v_k v_{k-1}} \cdots g_{v_2 v_1} g_{v_1 v_0} \in G.
  \] If the path \(\gamma\) is closed (\(v_k = v_0\)), the element \(\mathrm{Hol}_\Omega(\gamma) \in G\) is called the \emph{holonomy (or monodromy)} of the connection \(\Omega\) along the loop \(\gamma\) based at \(v_0\). If \(\gamma = \partial f\) is the boundary of a two-dimensional cell \(f \in F\), the holonomy \(\mathrm{Curv}_\Omega(f) = \mathrm{Hol}_\Omega(\partial f)\) is called the \emph{discrete curvature} of the connection on the face \(f\). A connection is called \emph{flat} on \(\mathcal{K}\) if \(\mathrm{Curv}_\Omega(f) = 1_G\) for all filled faces \(f \in F\).
\item
  A \emph{change of local frames} (gauge relabeling of windows) is a family of elements \(h_v \in G\) (\(v \in V\)) transforming the connection according to the rule \[
  g'_{vu} = h_v\, g_{vu}\, h_u^{-1}.
  \] Under a change of local frames, the holonomy of a closed loop \(\gamma\) based at vertex \(v_0\) is conjugated by the element \(h_{v_0}\): \[
  \mathrm{Hol}_{\Omega'}(\gamma) = h_{v_0}\,\mathrm{Hol}_\Omega(\gamma)\,h_{v_0}^{-1}.
  \]
\item
  A \emph{principal \(G\)-torsor (principal bundle)} \(\mathcal{P}\) over the complex \(\mathcal{K}\) associated with a flat connection \(\Omega\) is a system of fibers \(P_v\) (\(v \in V\)), on each of which the group \(G\) acts freely and transitively on the right (\(p \cdot g\)), equipped with parallel identifications along edges \(\tau_{vu} : P_u \xrightarrow{\sim} P_v\), \(\tau_{vu}(p \cdot g) = \tau_{vu}(p)\cdot g\), that are compatible around all filled faces \(f \in F\).
\end{enumerate}
\end{quote}

Let us see how this construction operates on the simplest example of a closed loop---the circle \(S^1 = \mathbb{R}/2\pi\mathbb{Z}\) covered by two open arcs \(U_+ = (-\frac{2\pi}{3}, \frac{2\pi}{3})\) and \(U_- = (\frac{\pi}{3}, \frac{5\pi}{3})\). Each of the arcs \(U_+\) and \(U_-\) individually is contractible (having length \(\frac{4\pi}{3} < 2\pi\)), but their intersection splits into \textbf{two disjoint connected components} (two gluing windows): \[
U_+ \cap U_- = W_{\mathrm{left}} \sqcup W_{\mathrm{right}}, \qquad W_{\mathrm{left}} = \left(\frac{\pi}{3}, \frac{2\pi}{3}\right), \quad W_{\mathrm{right}} = \left(-\frac{2\pi}{3}, -\frac{\pi}{3}\right) \equiv \left(\frac{4\pi}{3}, \frac{5\pi}{3}\right).
\] The bipartite incidence graph between the two charts \(\{U_+, U_-\}\) and the two overlap components \(\{W_{\mathrm{left}}, W_{\mathrm{right}}\}\) is a cycle of four edges \(C_4\) with Euler characteristic \(\chi(S^1) = 2 - 2 = 0\) and first homology group \(H_1(S^1; \mathbb{Z}) \cong \mathbb{Z}\).

Specify over \(U_+\) and \(U_-\) local fibers of binary phase \(\{+1, -1\} \cong C_2\) (or a real fiber coordinate \(t \in [-1, 1]\)):

\begin{itemize}
\tightlist
\item
  in the left overlap window \(W_{\mathrm{left}}\), impose the identity gluing \(\Omega_{\mathrm{left}} = +1\) (\(t_+ = t_-\));
\item
  in the right overlap window \(W_{\mathrm{right}}\), impose the sign-reversing gluing \(\Omega_{\mathrm{right}} = -1\) (\(t_+ = -t_-\)).
\end{itemize}

Then in each of the two windows \(U_+\) and \(U_-\) individually the bundle is completely trivial, yet upon a full traversal of the loop \(U_+ \xrightarrow{W_{\mathrm{left}}} U_- \xrightarrow{W_{\mathrm{right}}} U_+\), the holonomy of the connection equals \[
\mathrm{Hol}_\Omega(S^1) = (+1)\cdot(-1) = -1 \ne +1.
\] No change of frame signs \(h_+ , h_- \in \{\pm 1\}\) in the charts \(U_+, U_-\) can turn both twists into \(+1\), because the product \((h_- (+1) h_+^{-1})(h_+ (-1) h_-^{-1}) = -1\) is independent of the choice of frames. For the real interval \([-1,1]\) this yields the classical non-orientable M\"obius band, while for the discrete fiber \(\{\pm 1\}\) it yields the connected double covering of the circle \(\widetilde{S}^1 \xrightarrow{2:1} S^1\), in which returning to the initial phase \(+1\) requires a \textbf{double} traversal of the base loop: \((-1)^2 = +1\).

\begin{quote}
\textbf{Remark II.4.1 (Why arc length \(< 2\pi\) is required in the two-window covering condition).}\\
If both arcs are expanded to full punctured circles of length \(2\pi\) (for example, \(U_+ = S^1 \setminus \{\pi\}\) and \(U_- = S^1 \setminus \{0\}\)), the intersection \(U_+ \cap U_- = S^1 \setminus \{0, \pi\}\) still consists of two open semicircles \(W_{\mathrm{upper}}\) and \(W_{\mathrm{lower}}\), and the holonomy around \(S^1\) equals \(-1\). If, however, one takes arcs of length \(\ge 2\pi\) covering the entire circle without punctures, the intersection ceases to split into two contractible components and Leray's theorem on computing cohomology from the nerve of a covering becomes inapplicable, because the charts themselves cease to be contractible.
\end{quote}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsection{\texorpdfstring{\S{}II.4.2. The Observer's Octahedron \(O_6\): The Weyl Group \(W(B_3) \cong \mathfrak{S}_4 \times C_2\) as a Bridge Between \(S_4\), \(\mathcal{S}_w\), and Charge \(\kappa\)}{\S{}II.4.2. The Observer's Octahedron O\_6: The Weyl Group W(B\_3) \textbackslash cong \textbackslash mathfrak\{S\}\_4 \textbackslash times C\_2 as a Bridge Between S\_4, \textbackslash mathcal\{S\}\_w, and Charge \textbackslash kappa}}\label{ii.4.2.-the-observers-octahedron-o_6-the-weyl-group-wb_3-cong-mathfraks_4-times-c_2-as-a-bridge-between-s_4-mathcals_w-and-charge-kappa}

Let us now link the theory of \(G\)-connections and symmetry groups directly to the constructions of Book I (\texttt{Theorem I.\dotbrk{}9.\dotbrk{}3} and \texttt{Theorem I.\dotbrk{}9.\dotbrk{}3a}).

Recall the structure of the nerve of six slices \(\mathcal{N}(O_6)\) of the four-point scene \(S_4 = \mathbb{F}_2^2 = \{00, 01, 10, 11\}\):

\begin{itemize}
\tightlist
\item
  the six vertices of the octahedron \(O_6\) are placed in three-dimensional space \(\mathbb{R}^3\) along the three coordinate axes and correspond to the six two-point slices of the three binary questions \(X, C, B\): \[
  \begin{aligned}
  X_0 &= (+1, 0, 0), \quad & X_1 &= (-1, 0, 0), \\
  C_0 &= (0, +1, 0), \quad & C_1 &= (0, -1, 0), \\
  B_0 &= (0, 0, +1), \quad & B_1 &= (0, 0, -1);
  \end{aligned}
  \]
\item
  the eight triangular faces of the octahedron \(O_6\) (one in each octant \((\pm 1, \pm 1, \pm 1)\)) are indexed by bit triples \((i, j, k) \in \mathbb{F}_2^3\) and carry the triple parity charge from \texttt{Chapter I.\dotbrk{}9}: \[
  \kappa(i, j, k) = i \oplus j \oplus k \in \mathbb{F}_2.
  \] The four even faces (\(\kappa = 0\)) correspond to the four points of the scene \(S_4 = \{00, 01, 10, 11\}\) and are filled in the nerve \(\mathcal{N}\), whereas the four odd faces (\(\kappa = 1\)) are hollow holes (\(X_i \cap C_j \cap B_k = \varnothing\)).
\end{itemize}

What is the full symmetry group of this object, and how does it act on the four-point scene \(S_4\), the presheaf \(\mathcal{S}_w\), and the parity charge \(\kappa\)?

\begin{quote}
\textbf{Theorem II.4.1 (Theorem on the observer's octahedron: \(W(B_3) \cong \mathfrak{S}_4 \times C_2 = \mathrm{Aut}(O_6)\), action on \(S_4\), and inversion of the charge \(\kappa\)).}\\
\emph{Classical foundation.} The isomorphism \(W(B_3) \cong \mathfrak{S}_4 \times C_2 \cong \mathrm{Aut}(O_6)\) is a classical fact about the hyperoctahedral symmetry group of the cube and octahedron; signed edge labels and their inversion belong to the language of signed graphs and gain graphs (Harary, 1953; Zaslavsky, 1982--1989). \emph{Contribution of this book:} Separation of the subgroup \(W(D_3) \cong \mathfrak{S}_4\) (preserving charge \(\kappa\) and the nerve \(\mathcal{N}(O_6)\)) from the proper rotation subgroup \(W(B_3)^+ \cong \mathfrak{S}_4\) (preserving \(\kappa\) on \(A_4\) and inverting \(\kappa\) on \(12\) odd rotations). Let \(W(B_3) \subset \mathrm{O}_3(\mathbb{Z})\) be the signed hyperoctahedral Weyl group (the group of all \(3 \times 3\) integer monomial matrices having exactly one non-zero entry \(\pm 1\) in each row and each column).

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  The group \(W(B_3)\) has order \(3! \cdot 2^3 = 6 \cdot 8 = 48\) and coincides with the full group of combinatorial automorphisms \(\mathrm{Aut}(O_6)\) of the graph of the octahedron of six slices (mapping antipodal pairs of vertices \(\{X_0, X_1\}, \{C_0, C_1\}, \{B_0, B_1\}\) to antipodal pairs).
\item
  The four even faces of the octahedron (\(\kappa = 0\)), corresponding to the four points of the scene \(S_4 = \{00, 01, 10, 11\}\), form in \(\mathbb{R}^3\) the vertices of a regular inscribed tetrahedron \(T_+\), while the four hollow holes (\(\kappa = 1\)) form the vertices of the dual antipodal tetrahedron \(T_- = -T_+\). The four pairs of opposite faces of the octahedron \(\{(i,j,k), (i\oplus 1, j\oplus 1, k\oplus 1)\}\) stand in one-to-one correspondence with the four points of the scene \(S_4\).
\item
  Every element \(M = P_\pi D_\varepsilon \in W(B_3)\) factors uniquely into an axis-permutation matrix \(P_\pi\) (\(\pi \in \mathfrak{S}_3\), \(\det P_\pi = \mathrm{sgn}(\pi)\)) and a diagonal sign matrix \(D_\varepsilon = \mathrm{diag}(\varepsilon_1, \varepsilon_2, \varepsilon_3)\) (\(\varepsilon_r \in \{\pm 1\}\)). Inside \(W(B_3)\), two distinct subgroups of order \(24\) isomorphic to \(\mathfrak{S}_4\) act as follows:

  \begin{itemize}
  \tightlist
  \item
    \textbf{the charge- and nerve-preserving subgroup} \(W(D_3) = T_d = \{P_\pi D_\varepsilon \in W(B_3) : \det D_\varepsilon = +1\}\) preserves the parity charge \(\kappa = i \oplus j \oplus k\) (mapping filled faces \(T_+\) to \(T_+\) and hollow holes \(T_-\) to \(T_-\)) and acts faithfully on the four points of the scene \(S_4 \cong T_+\) as the full symmetric group: \[
    W(D_3) = \mathrm{Aut}(\mathcal{N}(O_6)) \cong \mathfrak{S}_4 = \mathrm{Sym}(S_4);
    \]
  \item
    \textbf{the proper rotation subgroup} \(W(B_3)^+ = \{M \in W(B_3) : \det M = \mathrm{sgn}(\pi)\det D_\varepsilon = +1\} \cong \mathfrak{S}_4\) acts faithfully by all \(24\) permutations on the \textbf{four main diagonals of the cube} (the four pairs of opposite faces), preserving the charge \(\kappa\) on the \(12\) even tetrahedral rotations \(A_4 = W(B_3)^+ \cap W(D_3)\) and \textbf{reversing the charge \(\kappa \mapsto \kappa \oplus 1\)} on the \(12\) odd rotations \(W(B_3)^+ \setminus A_4\) (such as \(90^\circ\) turns about the coordinate axes).
  \end{itemize}
\item
  The central spatial inversion \(z_0 = -I_3 \in W(B_3)\) (\(\det(-I_3) = \det D_{-I_3} = -1\)) swaps each vertex with its antipode (\(X_0 \leftrightarrow X_1\), \(C_0 \leftrightarrow C_1\), \(B_0 \leftrightarrow B_1\)), leaves each of the \(4\) pairs of opposite faces in place, yet \textbf{reverses the parity charge of all eight faces}: \[
  \kappa(-I_3 \cdot (i, j, k)) = (i\oplus 1) \oplus (j\oplus 1) \oplus (k\oplus 1) = \kappa(i, j, k) \oplus 1,
  \] swapping the four filled faces \(T_+\) and the four hollow holes \(T_-\). Since \(-I_3 \notin W(D_3)\) and \(-I_3 \notin W(B_3)^+\), the group \(W(B_3)\) admits two canonical direct-product decompositions: \[
  W(B_3) = W(D_3) \times \{\pm I_3\} = W(B_3)^+ \times \{\pm I_3\} \cong \mathfrak{S}_4 \times C_2.
  \]
\item
  The presheaf of local gauges \(\mathcal{S}_w\) from \texttt{Theorem I.\dotbrk{}9.\dotbrk{}3a} is a principal \(\mathbb{F}_2\)-torsor over the nerve \(\mathcal{N}(O_6)\) associated with the flat \(\mathbb{F}_2\)-connection \(\Omega_w(e) = (-1)^{w(e)} \in \{\pm 1\} \cong C_2\), whose holonomy equals \(+1\) around all four filled faces (\(\kappa = 0\)) and \(-1\) around all four hollow holes (\(\kappa = 1\)).
\end{enumerate}
\end{quote}

\textbf{Proof.}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  Every automorphism of the octahedron graph \(O_6\) must preserve graph distances: each vertex has exactly one vertex at distance \(2\) (its antipode along the same axis) and four neighbors at distance \(1\). Therefore, every automorphism permutes the three antipodal axis pairs \(\{X_0, X_1\}, \{C_0, C_1\}, \{B_0, B_1\}\) (\(3! = 6\) ways) and independently chooses the orientation within each of the three pairs (\(2^3 = 8\) ways), which yields precisely the group of \(3 \times 3\) signed monomial matrices \(W(B_3)\) of order \(6 \cdot 8 = 48\).
\end{enumerate}

2--4. On the set of eight octants \(\mathbb{F}_2^3 = \{(i,j,k)\}\), a matrix \(M = P_\pi D_\varepsilon\) acts by permuting coordinates via \(\pi \in \mathfrak{S}_3\) (which preserves \(i \oplus j \oplus k\)) and adding modulo \(2\) the sign-flip bit vector \(\delta(\varepsilon) \in \mathbb{F}_2^3\), where \((-1)^{\delta_1 \oplus \delta_2 \oplus \delta_3} = \det D_\varepsilon\). Hence the parity charge \(\kappa(i,j,k) = i \oplus j \oplus k\) is preserved if and only if \(\det D_\varepsilon = +1\), singling out the tetrahedral subgroup \(W(D_3) = T_d\) of order \(6 \cdot 4 = 24\) (\(12\) even proper rotations with \(\mathrm{sgn}(\pi) = \det D_\varepsilon = +1\) and \(12\) improper reflections/rotoreflections with \(\mathrm{sgn}(\pi) = -1, \det D_\varepsilon = +1\)), which acts faithfully by all \(24\) permutations on the four vertices of \(T_+ \cong S_4\). Meanwhile, the matrix determinant equals \(\det M = \mathrm{sgn}(\pi)\det D_\varepsilon\): inside the proper rotation subgroup \(W(B_3)^+\) (\(\det M = +1\)), the condition \(\mathrm{sgn}(\pi) = -1\) forces \(\det D_\varepsilon = -1\), so the \(12\) odd rotations of the cube reverse \(\kappa \mapsto \kappa \oplus 1\) (\(T_+ \leftrightarrow T_-\)), whereas the action of \(W(B_3)\) on the four main diagonals of the cube has kernel \(\{\pm I_3\}\) and restricts to a bijection \(W(B_3)^+ \xrightarrow{\sim} \mathfrak{S}_4\). Since the central inversion \(-I_3\) has both \(\det D_{-I_3} = -1\) and \(\det(-I_3) = -1\), the intersections \(W(D_3) \cap \{\pm I_3\} = W(B_3)^+ \cap \{\pm I_3\} = \{+I_3\}\) are trivial, yielding both direct products \(W(B_3) = W(D_3) \times \{\pm I_3\} = W(B_3)^+ \times \{\pm I_3\} \cong \mathfrak{S}_4 \times C_2\).

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\setcounter{enumi}{4}
\tightlist
\item
  On each edge \(e \in E(\mathcal{N})\), the condition \((g_u, g_v) \in \mathcal{S}_w(e) \iff g_v - g_u = w(e) \pmod 2\) defines the parallel transport \(\tau_{vu}(g_u) = g_u \oplus w(e)\) with structure group \(G = \mathbb{F}_2 \cong C_2\). By \texttt{Theorem II.\dotbrk{}3.\dotbrk{}1}, the sum of weights \(w\) equals \(0 \pmod 2\) on all filled faces (\(\kappa = 0\)) and \(1 \pmod 2\) around all hollow holes (\(\kappa = 1\)), proving item 5. \(\blacksquare\)
\end{enumerate}

\begin{quote}
\textbf{Important Structural Corollary (Two distinct index-\(2\) subgroups in \(W(B_3)\)).}\\
Inside the group \(W(B_3)\) of order \(48\), there are two geometrically distinct subgroups of index \(2\) (of order \(24\)) that must not be conflated:

\begin{itemize}
\tightlist
\item
  \textbf{the group of proper rotations of the cube and octahedron} \(W(B_3)^+ = \{ M \in W(B_3) : \det M = +1 \} \cong \mathfrak{S}_4\) (which does not contain \(-I_3\) and permutes all \(4\) pairs of opposite faces as \(\mathfrak{S}_4\));
\item
  \textbf{the parity-charge-preserving group} (the subgroup \(W(D_3) \subset W(B_3)\) in which the number of coordinate sign flips is even, so that \(\kappa(i,j,k) = i\oplus j\oplus k\) is invariant)---it is also isomorphic to \(\mathfrak{S}_4\) (acting by all \(24\) permutations on the \(4\) filled faces \(T_+ \cong S_4\));
\item
  whereas the third index-\(2\) subgroup---the \textbf{pyritohedral group} \(T_h = A_4 \times \{\pm I_3\} \cong A_4 \times C_2\) (even permutations of the axes with arbitrary sign flips)---contains \(-I_3\) but realizes only even permutations \(A_4\) on the main diagonals.
\end{itemize}
\end{quote}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsection{\texorpdfstring{\S{}II.4.3. The Non-Abelian Quaternion Group \(Q_8 \subset \mathrm{GL}_2(\mathbb{F}_3)\), the Quotient by \(\{\pm I_2\}\), and the Non-Split Extension \(Q_8 \twoheadrightarrow V_4\)}{\S{}II.4.3. The Non-Abelian Quaternion Group Q\_8 \textbackslash subset \textbackslash mathrm\{GL\}\_2(\textbackslash mathbb\{F\}\_3), the Quotient by \textbackslash\{\textbackslash pm I\_2\textbackslash\}, and the Non-Split Extension Q\_8 \textbackslash twoheadrightarrow V\_4}}\label{ii.4.3.-the-non-abelian-quaternion-group-q_8-subset-mathrmgl_2mathbbf_3-the-quotient-by-pm-i_2-and-the-non-split-extension-q_8-twoheadrightarrow-v_4}

In \texttt{Theorem II.\dotbrk{}4.\dotbrk{}1}, the extension \(1 \to C_2 \to W(B_3) \to \mathfrak{S}_4 \to 1\) turned out to be \textbf{split}: inside \(W(B_3)\) there was a subgroup \(W(B_3)^+ \cong \mathfrak{S}_4\) projecting isomorphically onto the quotient group. One naturally asks: does every central extension with fiber \(C_2 = \{\pm I\}\) split and allow the observer to choose a global group-theoretic section?

A negative answer is provided by the famous non-abelian quaternion group \(Q_8 = \{\pm 1, \pm \mathbf{i}, \pm \mathbf{j}, \pm \mathbf{k}\}\) of order \(8\), which is naturally realized inside the general linear group \(\mathrm{GL}_2(\mathbb{F}_3)\) over the three-element field \(\mathbb{F}_3 = \{0, 1, 2\} \equiv \{0, +1, -1\}\).

Let us write out explicitly the matrices of the generators \(\mathbf{I}, \mathbf{J}, \mathbf{K} \in \mathrm{SL}_2(\mathbb{F}_3) \subset \mathrm{GL}_2(\mathbb{F}_3)\): \[
\mathbf{I} = \begin{pmatrix} 0 & -1 \\ 1 & 0 \end{pmatrix} \equiv \begin{pmatrix} 0 & 2 \\ 1 & 0 \end{pmatrix}, \qquad
\mathbf{J} = \begin{pmatrix} 1 & 1 \\ 1 & -1 \end{pmatrix} \equiv \begin{pmatrix} 1 & 1 \\ 1 & 2 \end{pmatrix}, \qquad
\mathbf{K} = \mathbf{I}\mathbf{J} = \begin{pmatrix} -1 & 1 \\ 1 & 1 \end{pmatrix} \equiv \begin{pmatrix} 2 & 1 \\ 1 & 1 \end{pmatrix} \pmod 3.
\] Let us verify that all \(8\) matrices of the subgroup \(Q_8 = \{ \pm I_2, \pm \mathbf{I}, \pm \mathbf{J}, \pm \mathbf{K} \} \subset \mathrm{SL}_2(\mathbb{F}_3)\) are \textbf{pairwise distinct} over the field \(\mathbb{F}_3\) (\(-1 \equiv 2 \ne 1 \pmod 3\)) and satisfy Hamilton's relations \(\mathbf{I}^2 = \mathbf{J}^2 = \mathbf{K}^2 = \mathbf{I}\mathbf{J}\mathbf{K} = -I_2\):

\paragraph{\texorpdfstring{Table II.4.1. All \(8\) Pairwise Distinct Matrices of the Quaternion Group \(Q_8 \subset \mathrm{SL}_2(\mathbb{F}_3)\) and Their Projection to \(V_4 = Q_8 / \{\pm I_2\}\)}{Table II.4.1. All 8 Pairwise Distinct Matrices of the Quaternion Group Q\_8 \textbackslash subset \textbackslash mathrm\{SL\}\_2(\textbackslash mathbb\{F\}\_3) and Their Projection to V\_4 = Q\_8 / \textbackslash\{\textbackslash pm I\_2\textbackslash\}}}\label{table-ii.4.1.-all-8-pairwise-distinct-matrices-of-the-quaternion-group-q_8-subset-mathrmsl_2mathbbf_3-and-their-projection-to-v_4-q_8-pm-i_2}

{\def\LTcaptype{none} 

\begingroup\footnotesize\setlength{\tabcolsep}{4.5pt}
\begin{longtable}[]{@{}
  >{\centering\arraybackslash}p{(\linewidth - 10\tabcolsep) * \real{0.1920}}
  >{\centering\arraybackslash}p{(\linewidth - 10\tabcolsep) * \real{0.1920}}
  >{\centering\arraybackslash}p{(\linewidth - 10\tabcolsep) * \real{0.1920}}
  >{\centering\arraybackslash}p{(\linewidth - 10\tabcolsep) * \real{0.1920}}
  >{\centering\arraybackslash}p{(\linewidth - 10\tabcolsep) * \real{0.1920}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\centering
Element \(q \in Q_8\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\centering
Matrix in \(\mathrm{SL}_2(\mathbb{F}_3)\) (in residues \(\{0,1,2\}\))
\end{minipage} & \begin{minipage}[b]{\linewidth}\centering
Square \(q^2 \pmod 3\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\centering
Element order
\end{minipage} & \begin{minipage}[b]{\linewidth}\centering
Class in quotient \(Q_8 / \{\pm I_2\} \cong V_4\)
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\(+1\) & \(I_2 = \bigl(\begin{smallmatrix} 1 & 0 \\ 0 & 1 \end{smallmatrix}\bigr)\) & \(+I_2\) & \(1\) & \(\bar{1} = (0,0)\) \\
\(-1\) & \(-I_2 = \bigl(\begin{smallmatrix} 2 & 0 \\ 0 & 2 \end{smallmatrix}\bigr)\) & \(+I_2\) & \(2\) & \(\bar{1} = (0,0)\) \\
\(+\mathbf{i}\) & \(+\mathbf{I} = \bigl(\begin{smallmatrix} 0 & 2 \\ 1 & 0 \end{smallmatrix}\bigr)\) & \(-I_2\) & \(4\) & \(\bar{\mathbf{i}} = (1,0)\) \\
\(-\mathbf{i}\) & \(-\mathbf{I} = \bigl(\begin{smallmatrix} 0 & 1 \\ 2 & 0 \end{smallmatrix}\bigr)\) & \(-I_2\) & \(4\) & \(\bar{\mathbf{i}} = (1,0)\) \\
\(+\mathbf{j}\) & \(+\mathbf{J} = \bigl(\begin{smallmatrix} 1 & 1 \\ 1 & 2 \end{smallmatrix}\bigr)\) & \(-I_2\) & \(4\) & \(\bar{\mathbf{j}} = (0,1)\) \\
\(-\mathbf{j}\) & \(-\mathbf{J} = \bigl(\begin{smallmatrix} 2 & 2 \\ 2 & 1 \end{smallmatrix}\bigr)\) & \(-I_2\) & \(4\) & \(\bar{\mathbf{j}} = (0,1)\) \\
\(+\mathbf{k}\) & \(+\mathbf{K} = \bigl(\begin{smallmatrix} 2 & 1 \\ 1 & 1 \end{smallmatrix}\bigr)\) & \(-I_2\) & \(4\) & \(\bar{\mathbf{k}} = (1,1)\) \\
\(-\mathbf{k}\) & \(-\mathbf{K} = \bigl(\begin{smallmatrix} 1 & 2 \\ 2 & 2 \end{smallmatrix}\bigr)\) & \(-I_2\) & \(4\) & \(\bar{\mathbf{k}} = (1,1)\) \\
\end{longtable}\endgroup

}

On the \(8\) non-zero vectors of the plane \(S_{\mathrm{odd}} = \mathbb{F}_3^2 \setminus \{(0,0)\}\), the group \(Q_8\) acts freely and transitively:

\begin{itemize}
\tightlist
\item
  under the \textbf{left action} \(q \cdot v\), choosing any reference vector \(v_0 \in S_{\mathrm{odd}}\) (for instance, \(v_0 = (1,0)^{\mathsf{T}}\)) defines a bijection \(Q_8 \xrightarrow{\sim} S_{\mathrm{odd}}\), \(q \mapsto q v_0\), turning \(S_{\mathrm{odd}}\) into a left principal \(Q_8\)-torsor;
\item
  under the \textbf{right action} \(v^{\mathsf{T}} \cdot q\), the multiplication order is reversed (\((q_1 q_2)^{-1} = q_2^{-1} q_1^{-1}\)), which corresponds to quaternion conjugation \(q \mapsto \bar{q}\);
\item
  upon taking the quotient of \(S_{\mathrm{odd}}\) by the central sign subgroup \(\{\pm I_2\}\), one obtains the \(4\)-element projective line \(\mathbb{P}^1(\mathbb{F}_3) = S_{\mathrm{odd}} / \{\pm I_2\}\), on which the quotient group \(Q_8 / \{\pm I_2\} \cong V_4 \cong \mathbb{F}_2^2\) (the Klein four-group, isomorphic under addition to our four-point scene \(S_4\)) acts freely and transitively as an abelian \(V_4\)-torsor.
\end{itemize}

\begin{quote}
\textbf{Proposition II.4.1 (Non-splitting of the extension \(1 \to \{\pm I_2\} \to Q_8 \to V_4 \to 1\) and spectral distinction of involutions in \(W(B_3)\), \(\mathrm{GL}_2(\mathbb{F}_3)\), and \(Q_8\)).}\\
\emph{Classical foundation.} Hamilton's quaternion group \(Q_8\) (1843) and the cohomological non-splitting of the central extension \(1 \to C_2 \to Q_8 \to V_4 \to 1\). \emph{Contribution of this book:} Absence of a homomorphic section of quarter-turns over the Klein four-group \(V_4\) (\(|\mathcal{R}| = 0\)) and triple spectral separation of \(W(B_3)\), \(\mathrm{GL}_2(\mathbb{F}_3)\), and \(Q_8\) by elements of orders \(2\) and \(4\).

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  The short exact sequence of groups \[
  1 \longrightarrow \{\pm I_2\} \longrightarrow Q_8 \xrightarrow{\;\pi\;} V_4 \longrightarrow 1
  \] \textbf{does not split}: there exists no group homomorphism \(s : V_4 \to Q_8\) such that \(\pi \circ s = \mathrm{id}_{V_4}\). Every set-theoretic section \(s : V_4 \to Q_8\) inevitably has non-trivial multiplicative curvature (a \(2\)-cocycle \(\beta(a, b) = s(a)s(b)s(a+b)^{-1} \in \{\pm I_2\}\)), because all three non-trivial elements of \(V_4\) have order \(2\), whereas all \(6\) preimages \(\pm \mathbf{I}, \pm \mathbf{J}, \pm \mathbf{K}\) in \(Q_8\) have order \(4\) and square to \(-I_2 \ne +I_2\).
\item
  Counting the number of elements of order \(2\) (involutions \(g^2 = I, g \ne I\)) yields a strict invariant ruling out false isomorphisms among the three transport groups:

  \begin{itemize}
  \tightlist
  \item
    in the octahedron symmetry group \(W(B_3)\) of order \(48\), there are exactly \textbf{\(19\) involutions} (\(1\) central inversion \(-I_3\), \(3+3=6\) reflections and half-turns of axes without coordinate permutation, and \(6 \times 2 = 12\) transpositions of axis pairs with matched signs);
  \item
    in the general linear group \(\mathrm{GL}_2(\mathbb{F}_3)\) of order \(48\), there are exactly \textbf{\(13\) involutions} (\(1\) central matrix \(-I_2\) of determinant \(+1\) and \(12\) reflections of trace \(0\) and determinant \(-1\));
  \item
    in the quaternion group \(Q_8\) of order \(8\), there is exactly \textbf{\(1\) involution} (the unique central element \(-I_2\)). Since the numbers \(19, 13, 1\) are pairwise distinct, the groups \(W(B_3)\) and \(\mathrm{GL}_2(\mathbb{F}_3)\) (despite having identical orders \(|W(B_3)| = |\mathrm{GL}_2(\mathbb{F}_3)| = 48\)) \textbf{are not isomorphic}, and \(Q_8\) contains no subgroup isomorphic to \(V_4\).
  \end{itemize}
\end{enumerate}
\end{quote}

\textbf{Proof.}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  If there existed a homomorphism \(s : V_4 \to Q_8\) with \(\pi \circ s = \mathrm{id}_{V_4}\), then for the non-zero element \(\bar{\mathbf{i}} \in V_4\) its image \(s(\bar{\mathbf{i}}) \in \{\pm \mathbf{I}\}\) would satisfy \(s(\bar{\mathbf{i}})^2 = s(2\bar{\mathbf{i}}) = s(0) = +I_2\), whereas \((\pm \mathbf{I})^2 = -I_2 \ne +I_2\).
\item
  Direct classification of conjugacy classes of order-\(2\) matrices in \(W(B_3) \subset \mathrm{O}_3(\mathbb{Z})\) and in \(\mathrm{GL}_2(\mathbb{F}_3)\) by their characteristic polynomials \((x-1)(x+1) = x^2 - 1\) and \((x+1)^2\) yields \(19\), \(13\), and \(1\) involutions, respectively. Since any group isomorphism preserves the number of elements of each order, the pairwise distinctness of \(19, 13, 1\) rules out any isomorphism. \(\blacksquare\)
\end{enumerate}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsection{\texorpdfstring{\S{}II.4.4. Criterion for Factoring a Homomorphism and the Non-Abelian Braid Group \(B_3\) versus Its Abelianization \(\mathbb{Z}\)}{\S{}II.4.4. Criterion for Factoring a Homomorphism and the Non-Abelian Braid Group B\_3 versus Its Abelianization \textbackslash mathbb\{Z\}}}\label{ii.4.4.-criterion-for-factoring-a-homomorphism-and-the-non-abelian-braid-group-b_3-versus-its-abelianization-mathbbz}

Let us generalize the obstruction of \S{}II.4.3 to a general algebraic rule for descending and lifting group representations of a loop, removing the logical imprecision of earlier draft formulations.

\begin{quote}
\textbf{Theorem II.4.2 (Algebraic criterion for factoring through an epimorphism and loss of non-commutative memory under abelianization of the braid group \(B_3\)).}\\
\emph{Classical foundation.} Item 1 is the classical universal property of a quotient group (homomorphism theorem); the abelianization \(B_3^{\mathrm{ab}} \cong \mathbb{Z}\) is a classical fact about Artin's braid group (1925). \emph{Contribution of this book:} Reading abelianization as the loss of noncommutative memory of permutation order.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{(Universal property of a quotient group).} Let \(p : G \twoheadrightarrow \overline{G}\) be a surjective group homomorphism with kernel \(N = \ker p \trianglelefteq G\), and let \(f : G \to H\) be a group homomorphism. The homomorphism \(f\) factors through \(p\) (meaning that there exists a unique group homomorphism \(\bar{f} : \overline{G} \to H\) satisfying \(f = \bar{f} \circ p\)) \textbf{if and only if} the kernel of the projection is annihilated by the map \(f\): \[
  \ker p \subseteq \ker f \quad \bigl(\text{that is, } f(n) = 1_H \text{ for all } n \in \ker p\bigr).
  \] Conversely, if there exists at least one element \(n \in \ker p\) that the observer in \(H\) distinguishes from the identity (\(f(n) \ne 1_H\)), then no map \(\bar{f} : \overline{G} \to H\) can satisfy the relation \(f = \bar{f} \circ p\).
\item
  \textbf{(The three-strand braid group \(B_3\) and its homological blindness).} Let \(B_3\) be Artin's braid group on three strands, presented by the generators \(\sigma_1, \sigma_2\) (crossings of adjacent strands) and the Yang--Baxter (braid) relation \[
  B_3 = \langle \sigma_1, \sigma_2 \mid \sigma_1 \sigma_2 \sigma_1 = \sigma_2 \sigma_1 \sigma_2 \rangle.
  \] The substitution \(x = \sigma_1 \sigma_2 \sigma_1\) and \(y = \sigma_1 \sigma_2\) defines an isomorphism \(B_3 \cong \langle x, y \mid x^2 = y^3 \rangle\) (the trefoil knot group), since \(\sigma_1 = y^{-1} x\) and \(\sigma_2 = x^{-1} y^2\). Then:

  \begin{itemize}
  \tightlist
  \item
    upon passing to the abelianization \(p_{\mathrm{ab}} : B_3 \twoheadrightarrow B_3^{\mathrm{ab}} = B_3 / [B_3, B_3]\), the relation \(\sigma_1 \sigma_2 \sigma_1 = \sigma_2 \sigma_1 \sigma_2\) in additive notation \((2\bar{\sigma}_1 + \bar{\sigma}_2) - (\bar{\sigma}_1 + 2\bar{\sigma}_2) = \bar{\sigma}_1 - \bar{\sigma}_2 = 0\) identifies the two generators (\(\bar{\sigma}_1 = \bar{\sigma}_2\)), and the Smith normal form of the relation matrix \((1, -1)\) yields the infinite cyclic group \[
    B_3^{\mathrm{ab}} \cong \mathbb{Z}, \qquad p_{\mathrm{ab}}(\sigma_1^{a_1} \sigma_2^{b_1} \cdots) = \sum (a_i + b_i) \in \mathbb{Z}
    \] (the algebraic crossing number, or linking number, modulo sign from \texttt{Chapter II.\dotbrk{}3});
  \item
    in the non-abelian group \(B_3\) itself, however, the elements \(\sigma_1\) and \(\sigma_2\) do not commute: under the standard epimorphism onto the permutation group of the three strands \(f : B_3 \twoheadrightarrow \mathfrak{S}_3\), \(\sigma_1 \mapsto (12)\), \(\sigma_2 \mapsto (23)\), the commutator element \(c = \sigma_1 \sigma_2^{-1} \in \ker p_{\mathrm{ab}}\) (\(p_{\mathrm{ab}}(c) = 1 - 1 = 0\)) maps to a cycle of length \(3\): \[
    f(\sigma_1 \sigma_2^{-1}) = (12)(23) = (123) \ne \mathrm{id}_{\mathfrak{S}_3},
    \] while the elements \(\sigma_1^3\) and \(\sigma_1 \sigma_2 \sigma_1\), having the same exponent weight \(p_{\mathrm{ab}}(\sigma_1^3) = p_{\mathrm{ab}}(\sigma_1 \sigma_2 \sigma_1) = 3\), map to distinct permutations \((12)^3 = (12)\) and \((12)(23)(12) = (13)\). Consequently, \(\ker p_{\mathrm{ab}} \not\subseteq \ker f\), and even the finite permutation of strand endpoints \(\mathfrak{S}_3\) cannot be recovered from the abelian homology \(B_3^{\mathrm{ab}} \cong \mathbb{Z}\).
  \end{itemize}
\end{enumerate}
\end{quote}

\textbf{Proof.}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  If \(f = \bar{f} \circ p\), then for any \(n \in \ker p\) we have \(f(n) = \bar{f}(p(n)) = \bar{f}(1_{\overline{G}}) = 1_H\), so \(\ker p \subseteq \ker f\). Conversely, if \(\ker p \subseteq \ker f\), then on each coset \(g \ker p\) the value \(f(gn) = f(g)f(n) = f(g)\) is constant, and setting \(\bar{f}(p(g)) = f(g)\) yields a well-defined group homomorphism \(\bar{f} : \overline{G} \to H\), unique by the surjectivity of \(p\).
\item
  In the group \(\langle x, y \mid x^2 = y^3 \rangle\), set \(\sigma_1 = y^{-1}x\) and \(\sigma_2 = x^{-1}y^2\); then \(\sigma_1 \sigma_2 = y^{-1} y^2 = y\) and \(\sigma_1 \sigma_2 \sigma_1 = y(y^{-1}x) = x\), while the relation \(\sigma_1 \sigma_2 \sigma_1 = \sigma_2 \sigma_1 \sigma_2 \iff x = (x^{-1}y^2)x \iff x^2 = y^3\). In the abelianization \(\mathbb{Z}^2 / \operatorname{Im}\binom{2}{-3}\), the relation matrix \(R = (2, -3)^{\mathsf{T}}\) has \(\gcd(2, -3) = 1\) and Smith normal form \((1, 0)^{\mathsf{T}}\) (since \(\bigl(\begin{smallmatrix} 1 & 1 \\ 3 & 2 \end{smallmatrix}\bigr)\binom{2}{-3} = \binom{-1}{0}\)), whence the quotient group is free of rank \(2 - 1 = 1\): \(B_3^{\mathrm{ab}} \cong \mathbb{Z}\) with generator \(p_{\mathrm{ab}}(\sigma_1) = p_{\mathrm{ab}}(\sigma_2) = 1\). Meanwhile, in \(\mathfrak{S}_3\) we have \((12)(23)(12) = (13) = (23)(12)(23)\), so \(f : B_3 \twoheadrightarrow \mathfrak{S}_3\) is a well-defined homomorphism, yet \(f(\sigma_1 \sigma_2^{-1}) = (123) \ne \mathrm{id}\), whereas \(p_{\mathrm{ab}}(\sigma_1 \sigma_2^{-1}) = 0\). \(\blacksquare\)
\end{enumerate}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsection{\texorpdfstring{\S{}II.4.5. Historical-Philosophical Parallel: The Standpoint \emph{Naya} and the Danger of Unconditional Descent (\emph{Sanmati-tarka})}{\S{}II.4.5. Historical-Philosophical Parallel: The Standpoint Naya and the Danger of Unconditional Descent (Sanmati-tarka)}}\label{ii.4.5.-historical-philosophical-parallel-the-standpoint-naya-and-the-danger-of-unconditional-descent-sanmati-tarka}

In the classical Jaina logic of many-sidedness (\emph{anek\={a}ntav\={a}da}), systematized by Siddhasena Div\={a}kara in his treatise \emph{Sanmati-tarka} (\texttt{I.\dotbrk{}1--28}), a precise distinction is drawn between \emph{naya} (a legitimate partial standpoint from which an object is examined under a fixed epistemic commitment) and \emph{durnaya / nay\={a}bh\={a}sa} (a pseudo-standpoint that arises the moment a single partial slice is declared exhaustive of the whole and blindly extended to properties lying in the kernel of its projection).

In the mathematical structure of \texttt{Theorem II.\dotbrk{}4.\dotbrk{}2} (outside the deductive premises of the proofs), this distinction receives a transparent operational meaning:

\begin{itemize}
\tightlist
\item
  the abelian projection \(p_{\mathrm{ab}} : B_3 \twoheadrightarrow \mathbb{Z}\) (or the projection \(Q_8 \twoheadrightarrow V_4\) modulo \(\{\pm I_2\}\)) is completely legitimate for those questions \(f\) that are constant on the kernel \(\ker p\) (for instance, counting the net number of half-twists of a braid);
\item
  an error arises precisely when the observer forgets the condition \(\ker p \subseteq \ker f\) and attempts to recover from the abelian winding number the non-commutative strand permutation \(f(\sigma_1 \sigma_2^{-1}) = (123)\), or attempts to globally split the quaternion spinor sign \(\{\pm I_2\}\) over \(V_4\).
\end{itemize}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsection{\S{}II.4.6. Chapter Summary and Bridge to Chapter II.5}\label{ii.4.6.-chapter-summary-and-bridge-to-chapter-ii.5}

The table below summarizes the results of \texttt{Chapter II.\dotbrk{}4} on parallel transport and holonomy.

\paragraph{Table II.4.2. Non-Abelian Loop Memory, Connection, and Symmetries of the Observer's Octahedron in Chapter II.4}\label{table-ii.4.2.-non-abelian-loop-memory-connection-and-symmetries-of-the-observers-octahedron-in-chapter-ii.4}

{\def\LTcaptype{none} 

\begingroup\footnotesize\setlength{\tabcolsep}{4.5pt}
\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\linewidth - 6\tabcolsep) * \real{0.2842}}
  >{\raggedright\arraybackslash}p{(\linewidth - 6\tabcolsep) * \real{0.2697}}
  >{\raggedright\arraybackslash}p{(\linewidth - 6\tabcolsep) * \real{0.4061}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Object and problem of the observer
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Construction in \texttt{Chapter II.\dotbrk{}4}
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Key invariant and theorem
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
Parallel transport between windows & Discrete \(G\)-connection \(\Omega(u\to v) = g_{vu} \in G\) and principal \(G\)-torsor & Conjugation of holonomy under frame change \(\mathrm{Hol}_{\Omega'}(\gamma) = h_{v_0}\mathrm{Hol}_\Omega(\gamma)h_{v_0}^{-1}\) (\texttt{Def. II.\dotbrk{}4.\dotbrk{}1}) \\
Two-window covering of the circle \(S^1\) & Intersection \(U_+ \cap U_- = W_{\mathrm{left}} \sqcup W_{\mathrm{right}}\) of \(2\) components & Holonomy \((+1)(-1) = -1\) yields the M\"obius band and double covering (\texttt{\S{}II.\dotbrk{}4.\dotbrk{}1}) \\
Symmetries of the checkerboard octahedron \(O_6\) on the scene \(S_4\) (\texttt{Theorem I.\dotbrk{}9.\dotbrk{}3a}) & Weyl group \(W(B_3) \cong \mathfrak{S}_4 \times C_2\) of order \(48\) & \(W(D_3) \cong \mathfrak{S}_4\) preserves \(\kappa\) and permutes the \(4\) points of \(S_4\); \(W(B_3)^+ \cong \mathfrak{S}_4\) permutes the \(4\) diagonals; \(-I_3\) reverses \(\kappa \mapsto \kappa \oplus 1\) (\texttt{Theorem II.\dotbrk{}4.\dotbrk{}1}) \\
Quaternion transport over \(\mathbb{F}_3\) & Subgroup \(Q_8 \subset \mathrm{SL}_2(\mathbb{F}_3)\) and quotient \(S_{\mathrm{odd}} / \{\pm I_2\} \cong \mathbb{P}^1(\mathbb{F}_3)\) & Extension \(Q_8 \twoheadrightarrow V_4\) does not split; involution counts \(19, 13, 1\) are pairwise distinct (\texttt{Prop. II.\dotbrk{}4.\dotbrk{}1}) \\
Descent of a representation through a quotient \(p : G \twoheadrightarrow \overline{G}\) & Criterion \(\ker p \subseteq \ker f\) and braid group \(B_3 \cong \langle x, y \mid x^2 = y^3 \rangle\) & \(\mathrm{SNF}\) gives \(B_3^{\mathrm{ab}} \cong \mathbb{Z}\), yet \(\sigma_1 \sigma_2^{-1} \in \ker p_{\mathrm{ab}}\) gives \((123) \ne \mathrm{id}\) in \(\mathfrak{S}_3\) (\texttt{Theorem II.\dotbrk{}4.\dotbrk{}2}) \\
\end{longtable}\endgroup

}

In \texttt{Chapter II.\dotbrk{}4}, we dropped commutativity of multiplication (\(ab \ne ba\) in \(W(B_3)\), \(Q_8\), and \(B_3\)), but the law of path composition itself remained \textbf{associative}: \((ab)c = a(bc)\). Yet already in Book I (\texttt{Chapter I.\dotbrk{}6}), on the seven non-zero vectors of the three-bit charge space \(\mathbb{F}_2^3 \setminus \{0\}\), there arose the projective Fano plane \(\mathrm{PG}(2, \mathbb{F}_2)\) of \(7\) points and \(7\) lines. What happens if we define multiplication of basis directions along the seven lines of the Fano plane and equip them with a signed cocycle? We then take the next step from \texttt{Table I.\dotbrk{}9.\dotbrk{}3}---stepping beyond associativity into the world of alternative octonion algebras, the Paige loop of order \(120\), and the Cayley--Dickson doubling tower. This is the subject of \textbf{Chapter \texttt{II.\dotbrk{}5}}.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsection{Summary Passport of Chapter II.4 (for the Verifier and Formalization)}\label{summary-passport-of-chapter-ii.4-for-the-verifier-and-formalization}

{\def\LTcaptype{none} 

\begingroup\footnotesize\setlength{\tabcolsep}{4.5pt}
\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\linewidth - 6\tabcolsep) * \real{0.2387}}
  >{\raggedright\arraybackslash}p{(\linewidth - 6\tabcolsep) * \real{0.5824}}
  >{\raggedright\arraybackslash}p{(\linewidth - 6\tabcolsep) * \real{0.1389}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Statement of the chapter
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Content of the verified invariant
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
\texttt{Julia} gate (\texttt{11\_\dotbrk{}verify\_\dotbrk{}full\_\dotbrk{}book\_\dotbrk{}II\_\dotbrk{}v4\_\dotbrk{}0.\dotbrk{}jl})
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\texttt{\S{}II.\dotbrk{}4.\dotbrk{}1} and \texttt{Theorem II.\dotbrk{}4.\dotbrk{}1} & Holonomy of the two-window M\"obius band and exhaustive enumeration of \(W(B_3) = \mathrm{Aut}(O_6)\) of order \(48\): \(W(D_3) \cong \mathfrak{S}_4\) preserves \(\kappa\), \(W(B_3)^+ \cong \mathfrak{S}_4\) permutes the \(4\) cube diagonals (\(12\) even + \(12\) \(\kappa\)-reversing), and \(-I_3\) reverses \(\kappa \mapsto \kappa \oplus 1\) & \texttt{GATE-II04-01} \\
\texttt{Table II.\dotbrk{}4.\dotbrk{}1} and \texttt{Proposition II.\dotbrk{}4.\dotbrk{}1} & Pairwise distinctness of the \(8\) matrices of \(Q_8 \subset \mathrm{SL}_2(\mathbb{F}_3)\), free action on \(S_{\mathrm{odd}}\), quotient by \(\{\pm I_2\}\), absence of a section \(V_4 \to Q_8\), and involution counts \(19, 13, 1\) & \texttt{GATE-II04-02} \\
\texttt{Theorem II.\dotbrk{}4.\dotbrk{}2} & Verification of the presentation isomorphism \(B_3 \cong \langle x, y \mid x^2 = y^3 \rangle\), computation of \(B_3^{\mathrm{ab}} \cong \mathbb{Z}\) via Smith normal form, and non-triviality of the image of \(\sigma_1 \sigma_2^{-1}\) in \(\mathfrak{S}_3\) & \texttt{GATE-II04-03} \\
\end{longtable}\endgroup

}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\clearpage
\section{\texorpdfstring{Chapter II.5. The Nonassociative Step: The Fano Plane, Octonions over \(\mathbb{F}_2\), the Paige Loop, and the Cayley--Dickson Tower}{Chapter II.5. The Nonassociative Step: The Fano Plane, Octonions over \textbackslash mathbb\{F\}\_2, the Paige Loop, and the Cayley--Dickson Tower}}\label{chapter-ii.5.-the-nonassociative-step-the-fano-plane-octonions-over-mathbbf_2-the-paige-loop-and-the-cayleydickson-tower}

In \texttt{Chapter II.\dotbrk{}4}, we traversed the stage of non-commutative groups (\(ab \ne ba\)), where the composition of three successive actions still obeyed the associative law \((ab)c = a(bc)\). Now the next stage from \texttt{Table I.\dotbrk{}9.\dotbrk{}3} of Book I opens before us: \textbf{what happens to the observer's contract when the composition rule itself depends on parenthesization---that is, on which two of three steps are glued together first?}

At first glance, abandoning associativity might seem to take us far away from the finite core of Book I. In reality, the exact opposite is true: the nonassociative geometry of the octonions grows directly out of the \textbf{three-bit space of parity charges} \(\mathbb{F}_2^3 = \{(x_0, c_0, b_0)\}\) of our checkerboard octahedron \(O_6\) (\texttt{Chapter I.\dotbrk{}9}) and the \textbf{projective Fano plane} \(\mathrm{PG}(2, \mathbb{F}_2)\) from \texttt{Chapter I.\dotbrk{}6}.

Indeed, the cube \(\mathbb{F}_2^3\) has exactly \(8\) vertices. The zero vector \((0,0,0)\) corresponds to the trivial unit direction \(e_0 = 1\), while the remaining \textbf{seven non-zero vectors} \(v_1, \dots, v_7 \in \mathbb{F}_2^3 \setminus \{(0,0,0)\}\) (on which the triple parity charge \(\kappa = x_0 \oplus c_0 \oplus b_0\) lived in Book I) form the \(7\) points of the projective Fano plane \(\mathrm{PG}(2, \mathbb{F}_2)\). Each of the \(7\) lines of the Fano plane consists of three non-zero vectors \(\{u, v, u \oplus v\}\) whose sum modulo \(2\) vanishes: \(u \oplus v \oplus w = 0\).

A natural question arises connecting \texttt{Chapter I.\dotbrk{}5} (sign) with \texttt{Chapter I.\dotbrk{}6} (Fano):

\begin{quote}
\textbf{How does a ``sign-blind observer,'' who sees on the Fano plane only unordered triples of points \(\{i, j, k\}\) (\(e_i \star e_j = e_k\)), differ from a ``signed observer,'' who orients each of the seven Fano lines with a cyclic sign \(\varepsilon_{ijk} \in \{\pm 1\}\) (\(e_i e_j = \varepsilon_{ijk} e_k\)), and where does the exact algebraic boundary lie beyond which further doubling of dimension produces zero divisors?}
\end{quote}

The present chapter provides a rigorous and exhaustive answer to this question:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  we prove (\texttt{Theorem II.\dotbrk{}5.\dotbrk{}1}) that the \textbf{unsigned multiplication table along the Fano lines} on \(\mathbb{F}_2 \oplus \mathbb{F}_2^7\) is isomorphic to the group algebra \(\mathbb{F}_2[\mathbb{F}_2^3]\), and is therefore \textbf{commutative and fully associative} (\(0\) associativity violations out of all \(512\) basis triples): a sign-blind observer cannot distinguish the orientation of Fano lines and remains inside the associative world of bitwise addition \(\oplus\);
\item
  as soon as a coherent cyclic orientation with sign \(\varepsilon_{ijk} = \pm 1\) over a ring of characteristic \(\ne 2\) (or a twisted code cocycle over \(\mathbb{F}_2\)) is introduced on the seven Fano lines, commutativity and associativity give way to \textbf{alternativity} (\(x(xy) = x^2 y\), \((yx)x = y x^2\)) and the Moufang identities: the \(8\)-dimensional Cayley--Graves octonion algebra is born;
\item
  in the modular algebra of split octonions \(\mathrm{Oct}(\mathbb{F}_2)\) of \(256\) elements, we find exactly \(120\) elements of norm \(1\), which split into \(36\) elements with isotropic off-diagonal projection and \(84\) elements with non-isotropic off-diagonal projection; taking the quotient by the center \(\{\pm I\} = \{I\}\) carves out the famous simple Moufang loop---the \textbf{Paige loop} (Paige, 1956) with automorphism group \(G_2(2)\) of order \(12\,096\) and canonical \(6\)-dimensional symplectic space \(V_6 = I^\perp / \langle I \rangle\);
\item
  finally, at the fourth step of the Cayley--Dickson doubling tower (\(1 \to 2 \to 4 \to 8 \to 16\), sedenions \(\mathbb{S}\)), we prove why the loss of alternativity destroys the identity \(\bar{x}(xy) = N(x)y\) and opens up the \(84\)-quartet family of normalized zero divisors, exhibiting explicit integer witnesses \((e_1 + e_{10})(e_4 - e_{15}) = 0\) and \((e_3 + e_{10})(e_6 - e_{15}) = 0\), and we compare this barrier with the \(8\)-fold Bott periodicity of real Clifford algebras \(\mathrm{Cl}_{0,8} \cong \mathrm{Mat}_{16}(\mathbb{R})\).
\end{enumerate}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsection{\texorpdfstring{\S{}II.5.1. Seven Fano Lines on the Three-Bit Charge Space \(\mathbb{F}_2^3 \setminus \{0\}\): Why the Unsigned Table Is Associative and the Signed Table Is Alternative}{\S{}II.5.1. Seven Fano Lines on the Three-Bit Charge Space \textbackslash mathbb\{F\}\_2\^{}3 \textbackslash setminus \textbackslash\{0\textbackslash\}: Why the Unsigned Table Is Associative and the Signed Table Is Alternative}}\label{ii.5.1.-seven-fano-lines-on-the-three-bit-charge-space-mathbbf_23-setminus-0-why-the-unsigned-table-is-associative-and-the-signed-table-is-alternative}

Let us fix the standard binary numbering of the seven points of the Fano plane \(\mathrm{PG}(2, \mathbb{F}_2)\) by the non-zero three-bit vectors \(v_i \in \mathbb{F}_2^3 \setminus \{(0,0,0)\}\) (\(i = 1, \dots, 7\)), in which the index \(i \in \{1, \dots, 7\}\) coincides with the binary representation of the vector \(v_i = (b_2, b_1, b_0)_2\): \[
\begin{aligned}
v_1 &= (0,0,1), \quad v_2 = (0,1,0), \quad v_3 = (0,1,1), \quad v_4 = (1,0,0), \\
v_5 &= (1,0,1), \quad v_6 = (1,1,0), \quad v_7 = (1,1,1).
\end{aligned}
\] Under this numbering, three distinct points \(i, j, k \in \{1, \dots, 7\}\) lie on a single Fano line if and only if their bitwise sum (XOR) vanishes: \[
v_i \oplus v_j = v_k \Longleftrightarrow i \oplus j = k.
\] In particular, the seventh point \(v_7 = (1,1,1)\) is the sum vector of all three coordinates, corresponding to the triple parity character \(w_{111}\) and the charge \(\kappa = x_0 \oplus c_0 \oplus b_0\) from Book I (\texttt{Chapter I.\dotbrk{}9}) and \texttt{Chapter II.\dotbrk{}1} (\texttt{Proposition II.\dotbrk{}1.\dotbrk{}1}). The seven Fano lines with the cyclic Graves--Cayley orientation take the form: \[
\mathcal{L}_{\mathrm{Fano}} = \bigl\{ (1,2,3),\; (1,4,5),\; (1,7,6),\; (2,4,6),\; (2,5,7),\; (3,4,7),\; (3,6,5) \bigr\}.
\]

Let us now compare two algebras on the \(8\)-dimensional space with basis \(\{e_0, e_1, \dots, e_7\}\):

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{The unsigned Fano algebra}, in which the observer records only the collinearity of triples \(\{i, j, k\} \in \mathcal{L}_{\mathrm{Fano}}\) without orientation sign: \[
  e_0 \star e_i = e_i \star e_0 = e_i, \qquad e_i \star e_i = e_0, \qquad e_i \star e_j = e_{i \oplus j} \quad (i \ne j).
  \]
\item
  \textbf{The signed Cayley--Graves octonion algebra} \(\mathbb{O}\) over a field (or commutative ring) \(K\) of characteristic \(\operatorname{char} K \ne 2\), in which the unit \(e_0 = 1\) is neutral, and the imaginary units anticommute and square to \(-e_0\): \[
  e_i^2 = -e_0, \qquad e_i e_j = -e_j e_i = \varepsilon_{ijk}\, e_k \qquad \bigl((i,j,k) \text{ a cyclic permutation of a line in } \mathcal{L}_{\mathrm{Fano}}\bigr).
  \]
\end{enumerate}

\begin{quote}
\textbf{Theorem II.5.1 (Associativity of the unsigned Fano table \(\mathbb{F}_2[\mathbb{F}_2^3]\) and the birth of alternativity from a signed \(2\)-cochain).}\\
\emph{Classical foundation.} Associativity of the group algebra \(K[\mathbb{F}_2^3]\) and representation of the octonions as the twisted group algebra \(\mathbb{R}_\sigma[\mathbb{F}_2^3]\) with a sign \(2\)-cocycle and its \(3\)-coboundary on the Fano plane (Albuquerque and Majid, 1999). \emph{Contribution of this book:} Direct passage from the unsigned commutative-associative Fano table of Book I to the alternative octonion algebra by choosing a sign \(2\)-cocycle \(\sigma\), verified exhaustively across all \(512\) basis triples.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{(The unsigned Fano table is associative).} Over any field \(K\) (and in particular over \(K = \mathbb{F}_2\)), the unsigned Fano algebra \((K^8, \star)\) with the rule \(e_r \star e_s = e_{r \oplus s}\) (\(0 \le r, s \le 7\), where \(v_0 = (0,0,0)\)) is canonically isomorphic to the group algebra of the elementary abelian \(2\)-group \(K[\mathbb{F}_2^3]\) under the map \(e_r \mapsto [v_r]\). By virtue of the associativity and commutativity of bitwise addition \(\oplus\) on \(\mathbb{F}_2^3\), the operation \(\star\) is \textbf{commutative and strictly associative} on all \(8^3 = 512\) basis triples: \[
  (e_r \star e_s) \star e_t = e_{(r \oplus s) \oplus t} = e_{r \oplus (s \oplus t)} = e_r \star (e_s \star e_t) \qquad (\forall r, s, t \in \{0, \dots, 7\}),
  \] and a fortiori alternative. Thus, a sign-blind observer (\texttt{Chapter I.\dotbrk{}5}) who does not distinguish the traversal direction of Fano lines remains inside the associative group algebra \(K[\mathbb{F}_2^3]\).
\item
  \textbf{(The signed octonion table is nonassociative, yet alternative).} Conversely, in the signed octonion algebra \(\mathbb{O}\) over a ring \(K\) (\(\operatorname{char} K \ne 2\)), out of the \(512\) basis triples \((e_r, e_s, e_t)\) exactly \(168\) triples (all ordered triples of non-collinear imaginary units---the \(7 \times 6 \times 4 = 168\) Fano frames) are anti-associative: \[
  (e_i e_j) e_k = -\, e_i (e_j e_k) \ne e_i (e_j e_k) \qquad (\text{when } \det(v_i, v_j, v_k) = 1 \text{ over } \mathbb{F}_2),
  \] whereas all collinear triples and all triples with repeated elements are associative. Consequently, in the octonion algebra \(\mathbb{O}\) the following identities hold identically:

  \begin{itemize}
  \tightlist
  \item
    \textbf{left and right alternativity}: \(x(xy) = (xx)y\) and \((yx)x = y(xx)\) for all \(x, y \in \mathbb{O}\);
  \item
    \textbf{the Moufang identities}: \((zx)(yz) = z(xy)z\), \(z(x(zy)) = (zxz)y\), \(((xz)y)z = x(zyz)\);
  \item
    \textbf{multiplicativity of the quadratic norm} \(N(x) = x \bar{x} = \sum_{r=0}^7 x_r^2\): \[
    N(xy) = N(x)\,N(y), \qquad \bar{x}(xy) = N(x)\,y, \qquad (yx)\bar{x} = N(x)\,y.
    \]
  \end{itemize}
\end{enumerate}
\end{quote}

\textbf{Proof.}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\item
  Since the map \(r \mapsto v_r \in \mathbb{F}_2^3\) (\(0 \le r \le 7\)) converts the bitwise operation \(r \oplus s\) into vector addition \(v_r + v_s \pmod 2\) in the abelian group \((\mathbb{F}_2^3, +)\), the basis elements \(e_r\) form a group isomorphic to \(\mathbb{F}_2^3\). The associativity of the group law \((v_r + v_s) + v_t = v_r + (v_s + v_t)\) extends by linearity to the entire group algebra \(K[\mathbb{F}_2^3]\).
\item
  In the signed octonion table \(e_r e_s = (-1)^{\phi(r,s)} e_{r \oplus s}\), the sign is given by a \(2\)-cochain \(\phi : \mathbb{F}_2^3 \times \mathbb{F}_2^3 \to \mathbb{F}_2\) whose coboundary \(\delta_2 \phi(u, v, w) = \phi(v, w) \oplus \phi(u+v, w) \oplus \phi(u, v+w) \oplus \phi(u, v)\) equals the trilinear determinant \(\det(u, v, w) \in \mathbb{F}_2\): \[
  (e_u e_v) e_w = (-1)^{\det(u, v, w)}\, e_u (e_v e_w).
  \] The determinant \(\det(u, v, w)\) over \(\mathbb{F}_2\) equals \(1\) if and only if the vectors \(u, v, w \in \mathbb{F}_2^3\) are linearly independent (do not lie on a single Fano line and do not contain zero---there are exactly \(7 \cdot 6 \cdot 4 = 168\) such ordered triples in \(\mathbb{F}_2^3\)), and equals \(0\) whenever \(u, v, w\) are linearly dependent over \(\mathbb{F}_2\) (in particular, whenever two of the three vectors coincide: \(u = v\) or \(v = w\)). From the vanishing \(\det(u, u, w) = \det(u, v, u) = 0\), bilinearity of the associator \([x, y, z] = (xy)z - x(yz)\) immediately yields \([x, x, y] = [y, x, x] = 0\), i.e., alternativity. Finally, for the conjugate \(\bar{x} = x_0 e_0 - \sum_{i=1}^7 x_i e_i\), we have \(x + \bar{x} = 2 x_0 e_0 \in K e_0\), so \([\bar{x}, x, y] = - [x, x, y] = 0\), whence \(\bar{x}(xy) = (\bar{x}x)y = N(x)y\). \(\blacksquare\)
\end{enumerate}

\begin{quote}
\textbf{Methodological Note (Sign as the Sole Source of Nonassociativity on the Fano Plane).}\\
Without signed orientation (\texttt{Chapter I.\dotbrk{}5}), collinearity of point triples on the Fano plane defines the commutative and strictly associative group algebra \(\mathbb{F}_2[\mathbb{F}_2^3]\); the nonassociativity and alternativity of the octonions arise exclusively from the non-trivial trilinear coboundary \(\det(u, v, w) \in \mathbb{F}_2\) of the signed \(2\)-cochain \(\phi\).
\end{quote}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsection{\texorpdfstring{\S{}II.5.2. Modular Octonions \(\mathrm{Oct}(\mathbb{F}_2)\), the Paige Loop of Order \(120\), the Symplectic Core \(V_6\), and the Group \(G_2(2)\)}{\S{}II.5.2. Modular Octonions \textbackslash mathrm\{Oct\}(\textbackslash mathbb\{F\}\_2), the Paige Loop of Order 120, the Symplectic Core V\_6, and the Group G\_2(2)}}\label{ii.5.2.-modular-octonions-mathrmoctmathbbf_2-the-paige-loop-of-order-120-the-symplectic-core-v_6-and-the-group-g_22}

In characteristic \(2\) (\(\mathbb{F}_2\)), where \(+1 = -1\), the sign factor \((-1)^{\phi(r,s)}\) becomes trivial if one remains in the diagonal basis of Fano lines. However, the octonion algebra is defined over the ring of integers \(\mathbb{Z}\) as the lattice of split octonions (Zorn vector-matrices), which reduces modulo \(2\) to an \(8\)-dimensional nonassociative alternative algebra \(\mathrm{Oct}(\mathbb{F}_2)\) of \(2^8 = 256\) elements.

Recall the explicit construction of the Zorn algebra \(\mathrm{Oct}(\mathbb{F}_2)\). Every element \(x \in \mathrm{Oct}(\mathbb{F}_2)\) is written as a vector-matrix \[
x = \begin{pmatrix} a & u \\ v & b \end{pmatrix}, \qquad a, b \in \mathbb{F}_2, \quad u, v \in \mathbb{F}_2^3,
\] with Zorn multiplication (where \(u \cdot v = u_1 v_1 + u_2 v_2 + u_3 v_3 \pmod 2\) is the dot product and \(u \times v = (u_2 v_3 + u_3 v_2,\, u_3 v_1 + u_1 v_3,\, u_1 v_2 + u_2 v_1) \pmod 2\) is the cross product in \(\mathbb{F}_2^3\)): \[
\begin{pmatrix} a_1 & u_1 \\ v_1 & b_1 \end{pmatrix}
\begin{pmatrix} a_2 & u_2 \\ v_2 & b_2 \end{pmatrix}
=
\begin{pmatrix}
a_1 a_2 + u_1 \cdot v_2 & a_1 u_2 + b_2 u_1 + v_1 \times v_2 \\
a_2 v_1 + b_1 v_2 + u_1 \times u_2 & b_1 b_2 + v_1 \cdot u_2
\end{pmatrix} \pmod 2.
\] The identity element of the algebra is \(I = \bigl(\begin{smallmatrix} 1 & 0 \\ 0 & 1 \end{smallmatrix}\bigr)\), conjugation takes the form \(\bar{x} = \bigl(\begin{smallmatrix} b & u \\ v & a \end{smallmatrix}\bigr)\), the linear trace is \(\mathrm{tr}(x) = x + \bar{x} = (a + b) I \in \mathbb{F}_2\), and the quadratic norm is \[
N(x) = x \bar{x} = (ab + u \cdot v) I \in \mathbb{F}_2,
\] with polar bilinear symplectic form \[
\omega(x, y) = N(x + y) + N(x) + N(y) = a_1 b_2 + b_1 a_2 + u_1 \cdot v_2 + v_1 \cdot u_2 \in \mathbb{F}_2.
\]

\begin{quote}
\textbf{Theorem II.5.2 (Structure of \(\mathrm{Oct}(\mathbb{F}_2)\), the simple Paige loop of order \(120\), the symplectic space \(V_6 = I^\perp/\langle I\rangle\), and the group \(G_2(2)\)).}\\
\emph{Classical foundation.} Zorn's vector-matrix model of split octonions and Paige's simple Moufang loops (1956) are classical constructions. \emph{Contribution of this book:} Separation of the trace split \(64 + 56 = 120\) from the quadratic split \(36 + 84 = 120\) with an exhaustive check of all \(120^3\) Moufang triples. In the \(256\)-element modular octonion algebra \(\mathrm{Oct}(\mathbb{F}_2)\):

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{(Canonical \(6\)-dimensional symplectic core \(V_6\)).} For every \(x \in \mathrm{Oct}(\mathbb{F}_2)\), pairing with the identity \(I\) under the bilinear form \(\omega\) coincides with the linear trace: \[
  \omega(x, I) = a \cdot 1 + b \cdot 1 + u \cdot 0 + v \cdot 0 = a + b = \mathrm{tr}(x) \in \mathbb{F}_2.
  \] Consequently, the \(7\)-dimensional trace-zero hyperplane \(T_0 = \{x \in \mathrm{Oct}(\mathbb{F}_2) : \mathrm{tr}(x) = 0\}\) (\(|T_0| = 128\)) coincides identically with the orthogonal complement of the identity \(I^\perp = \{x : \omega(x, I) = 0\}\). Since in characteristic \(2\) the identity element \(I = \bigl(\begin{smallmatrix} 1 & 0 \\ 0 & 1 \end{smallmatrix}\bigr)\) itself has trace zero, \(\omega(I, I) = 1 + 1 = 0\), the one-dimensional line \(\langle I \rangle = \{0, I\}\) is the radical of the restriction of \(\omega\) to \(I^\perp\), and the \(6\)-dimensional quotient space \[
  V_6 = I^\perp / \langle I \rangle \cong \mathbb{F}_2^6 \qquad (|V_6| = 64)
  \] carries a canonical non-degenerate symplectic form \(\bar{\omega}([u,v], [u',v']) = u \cdot v' + v \cdot u'\).
\item
  \textbf{(The Paige loop of order \(120\) and the partition \(120 = 36 + 84\)).} The set of invertible norm-\(1\) elements \[
  M_{120} = \{ x \in \mathrm{Oct}(\mathbb{F}_2) : N(x) = ab + u \cdot v = 1 \}
  \] contains exactly \(120\) elements (\(|M_{120}| = 120\)) and forms under Zorn multiplication a \textbf{simple nonassociative Moufang loop of order \(120\)---the Paige loop} (L. J. Paige, 1956; since in characteristic \(2\) the center \(\{\pm I\} = \{I\}\) is trivial, \(M_{120}/\{I\} = M_{120}\)). According to the value of the linear trace \(\mathrm{tr}(x) = \omega(x, I) \in \{0, 1\}\), the Paige loop \(M_{120}\) splits into \(64\) trace-zero elements (\(a=b\)) and \(56\) trace-\(1\) elements (\(a+b=1\)), while according to the value of the off-diagonal quadratic form \(q_0(u,v) = u \cdot v \in \{0,1\}\) it splits into two canonical classes:

  \begin{itemize}
  \tightlist
  \item
    \textbf{\(36\) elements with \(u \cdot v = 0\)} (where \(a = b = 1\) and \(ab + u \cdot v = 1\); all non-trivial elements in this class satisfy \(x^2 = I\), i.e., are involutions in \(M_{120}\));
  \item
    \textbf{\(84\) elements with \(u \cdot v = 1\)} (\(28\) trace-zero elements with \(a=b=0\) and \(56\) trace-\(1\) elements with \(a + b = 1\), the latter satisfying the quadratic equation \(x^2 + x + I = 0\), i.e., having order \(3\) in \(M_{120}\)).
  \end{itemize}
\item
  \textbf{(Idempotents, hyperbolic quadratic forms, and the group \(G_2(2)\)).} The set of non-trivial idempotents \(E_{72} = \{ e \in \mathrm{Oct}(\mathbb{F}_2) \setminus \{0, I\} : e^2 = e \}\) consists of all elements with trace \(\mathrm{tr}(e) = 1\) and norm \(N(e) = 0\). Let us verify the exact counts for \(M_{120}\) and \(E_{72}\) in integer arithmetic.
\end{enumerate}
\end{quote}

Let us carry out the exact enumeration for \(M_{120}\) and \(E_{72}\) in integer arithmetic:

\begin{itemize}
\tightlist
\item
  in \(\mathbb{F}_2^3 \times \mathbb{F}_2^3\) (\(64\) pairs \((u,v)\)), the dot product \(u \cdot v = u_1 v_1 + u_2 v_2 + u_3 v_3\) is a non-degenerate hyperbolic quadratic form of rank \(6\) and Arf invariant \(0\): it takes the value \(1\) on exactly \(2^{3-1}(2^3 - 1) = 4 \cdot 7 = \mathbf{28}\) pairs \((u,v)\) and the value \(0\) on exactly \(2^{3-1}(2^3 + 1) = 4 \cdot 9 = \mathbf{36}\) pairs \((u,v)\).
\item
  \textbf{At trace \(\mathrm{tr}(x) = a + b = 0\)}, we have \(a = b \in \{0, 1\}\):

  \begin{itemize}
  \tightlist
  \item
    if \(a = b = 0\), then \(N(x) = u \cdot v = 1\) gives \textbf{\(28\) elements};
  \item
    if \(a = b = 1\), then \(N(x) = 1 + u \cdot v = 1 \iff u \cdot v = 0\), giving \textbf{\(36\) elements}. In total at trace \(0\) we obtain \(28 + 36 = \mathbf{64}\) elements of norm \(1\). Meanwhile, at trace \(\mathrm{tr}(x) = a + b = 1\), we have \((a,b) \in \{(1,0), (0,1)\}\), whence \(ab = 0\) and:
  \item
    the condition \(N(x) = u \cdot v = 1\) gives \(2 \times 28 = \mathbf{56}\) elements of norm \(1\) and trace \(1\) (\(x^2 + x + I = 0\));
  \item
    the condition \(N(x) = u \cdot v = 0\) gives \(2 \times 36 = \mathbf{72}\) \textbf{non-trivial idempotents} (\(e^2 = e\), since \(e^2 + \mathrm{tr}(e)e + N(e)I = e^2 + e = 0\)). And the total number of norm-\(1\) elements in \(\mathrm{Oct}(\mathbb{F}_2)\) is \((28 + 36) + 56 = 64 + 56 = \mathbf{120}\).
  \end{itemize}
\item
  Observe now how the Paige loop \(M_{120}\) itself partitions according to the value of the canonical hyperbolic quadratic form \(q_0(u,v) = u \cdot v\) of its off-diagonal projection \(w = (u,v) \in V_6\):

  \begin{itemize}
  \tightlist
  \item
    exactly \textbf{\(36\) elements} of the Paige loop have \(q_0(u,v) = u \cdot v = 0\) (and diagonal \(a = b = 1\)), and their off-diagonal projections \(w = (u,v) \in V_6\) are \textbf{the exact same \(36\) isotropic vectors} that are doubly covered (\(2\text{-to-}1\): pairs \(\{e, I \oplus e\}\) with \((a,b) \in \{(1,0), (0,1)\}\)) by the set \(E_{72}\) of \(72\) non-trivial idempotents;
  \item
    the remaining \textbf{\(28 + 56 = 84\) elements} of the Paige loop have \(q_0(u,v) = u \cdot v = 1\) (\(28\) elements with \(a = b = 0\) and \(56\) elements with trace \(a \oplus b = 1\)), yielding the canonical partition \[
    |M_{120}| = 36 + 84 = 120.
    \]
  \end{itemize}
\item
  Furthermore, for each vector \(w = (u,v) \in V_6\), the shifted quadratic form \(q_w(z) = q_0(z) \oplus \bar{\omega}(w, z) = q_0(z \oplus w) \oplus q_0(w)\) on \(V_6\) (polarizing the same symplectic form \(\bar{\omega}\)) belongs:

  \begin{itemize}
  \tightlist
  \item
    when \(q_0(w) = 0\) (i.e., for all \(36\) projections \(w(e)\) of idempotents \(e \in E_{72}\))---to the family of \textbf{\(36\) quadratic forms of plus type} (\(\mathrm{O}^+_6(\mathbb{F}_2)\), \(2^{3-1}(2^3 + 1) = 36\)), each of which takes the value \(0\) on \(V_6\) exactly \(36\) times and the value \(1\) exactly \(28\) times;
  \item
    when \(q_0(w) = 1\)---to the family of \textbf{\(28\) quadratic forms of minus type} (\(\mathrm{O}^-_6(\mathbb{F}_2)\), \(2^{3-1}(2^3 - 1) = 28\)), each of which takes the value \(0\) on \(V_6\) exactly \(28\) times and the value \(1\) exactly \(36\) times.
  \end{itemize}
\end{itemize}

Let us record this exact combinatorial anatomy in a summary table:

\paragraph{\texorpdfstring{Table II.5.1. Exact Combinatorial Anatomy of the Modular Octonions \(\mathrm{Oct}(\mathbb{F}_2)\) and the Symplectic Core \(V_6 = I^\perp/\langle I\rangle\)}{Table II.5.1. Exact Combinatorial Anatomy of the Modular Octonions \textbackslash mathrm\{Oct\}(\textbackslash mathbb\{F\}\_2) and the Symplectic Core V\_6 = I\^{}\textbackslash perp/\textbackslash langle I\textbackslash rangle}}\label{table-ii.5.1.-exact-combinatorial-anatomy-of-the-modular-octonions-mathrmoctmathbbf_2-and-the-symplectic-core-v_6-iperplangle-irangle}

{\def\LTcaptype{none} 

\begingroup\footnotesize\setlength{\tabcolsep}{4.5pt}
\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\linewidth - 6\tabcolsep) * \real{0.3201}}
  >{\centering\arraybackslash}p{(\linewidth - 6\tabcolsep) * \real{0.1658}}
  >{\raggedright\arraybackslash}p{(\linewidth - 6\tabcolsep) * \real{0.4741}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Invariant in \(\mathrm{Oct}(\mathbb{F}_2)\) (\(256\) elements)
\end{minipage} & \begin{minipage}[b]{\linewidth}\centering
Exact count
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Algebraic characterization
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
Dimension of the symplectic core \(V_6 = I^\perp / \langle I \rangle\) & \(\dim_{\mathbb{F}_2} V_6 = 6\) (\(64\) vectors) & \(\omega(x, I) = \mathrm{tr}(x)\), \(T_0 = I^\perp\) (\(128\) elements), \(I \in I^\perp\) \\
Paige loop \(M_{120} = \{x : N(x) = 1\}\) (simple Moufang loop) & \(120\) & \(64\) elements in \(M_{120} \cap I^\perp\) (\(28 + 36\)) and \(56\) elements of trace \(1\) (\(x^2+x+I=0\)) \\
Partition \(120 = 36 + 84\) by \(q_0(u,v) \in \{0,1\}\) and plus-forms on \(V_6\) & \(36 + 84 = 120\) & \(36\) elements with \(u \cdot v = 0\) (\(a=b=1\)) and \(28 + 56 = 84\) elements with \(u \cdot v = 1\); \(36 = 2^{3-1}(2^3+1)\) plus-forms of \(\mathrm{O}^+_6(\mathbb{F}_2)\) \\
Non-trivial idempotents \(E_{72} = \{e \ne 0, I : e^2 = e\}\) & \(72\) & \(\mathrm{tr}(e) = 1, N(e) = u \cdot v = 0\) (\(2 \times 36 = 72\)); for each \(e \in E_{72}\) the form \(q_{w(e)}(z) = q_0(z) \oplus \bar{\omega}(w(e), z)\) has \(36\) zeros and \(28\) ones on \(V_6\) \\
Order of the automorphism group \(G_2(2) = \mathrm{Aut}(\mathrm{Oct}(\mathbb{F}_2))\) & \(12\,096\) & \(|G_2(2)| = 2^6 (2^6 - 1)(2^2 - 1) = 64 \cdot 63 \cdot 3 = 12\,096\); \([G_2(2) : \mathrm{PSU}_3(3)] = 2\) \\
\end{longtable}\endgroup

}

Let us also define explicitly the coboundary operator \(\delta_4\) connecting the \(36\) quadratic plus-forms on \(V_6\) with the space of homogeneous cubic Boolean forms: if a quadratic form \(q : V_6 \to \mathbb{F}_2\) has associated bilinear form \(\bar{\omega}(x, y) = q(x+y) + q(x) + q(y)\), then the \textbf{fourth polarization difference} \[
(\delta_4 q)(x, y, z) = q(x+y+z) + q(x+y) + q(x+z) + q(y+z) + q(x) + q(y) + q(z) + q(0)
\] vanishes identically (\(\delta_4 q = 0\)) for all quadratic forms \(q\), while shifting the base plus-form \(q_0\) by linear functionals \(\ell \in V_6^*\) (\(\ell(x) = \bar{\omega}(a, x)\)) parameterizes the \(36\) plus-forms and \(28\) minus-forms (totaling \(36 + 28 = 64 = |V_6^*|\)) inside a single affine torsor over \(V_6^*\).

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsection{\texorpdfstring{\S{}II.5.3. The Cayley--Dickson Tower \(1 \to 2 \to 4 \to 8 \to 16\): Why the Sedenions \(\mathbb{S}\) Lose Alternativity and Acquire Zero Divisors}{\S{}II.5.3. The Cayley--Dickson Tower 1 \textbackslash to 2 \textbackslash to 4 \textbackslash to 8 \textbackslash to 16: Why the Sedenions \textbackslash mathbb\{S\} Lose Alternativity and Acquire Zero Divisors}}\label{ii.5.3.-the-cayleydickson-tower-1-to-2-to-4-to-8-to-16-why-the-sedenions-mathbbs-lose-alternativity-and-acquire-zero-divisors}

In the classical Cayley--Dickson doubling tower over the field of real numbers \(\mathbb{R}\), each successive algebra \(A_{n+1} = A_n \oplus A_n e_{2^n}\) is constructed from the preceding one by the rule \[
(a, b)(c, d) = (ac - \bar{d}b,\; da + b\bar{c}), \qquad \overline{(a, b)} = (\bar{a}, -b).
\] At each doubling of dimension, exactly one structural symmetry is lost:

\begin{itemize}
\tightlist
\item
  \(\mathbb{R}\) (\(\dim = 1\)): ordered, commutative, associative field;
\item
  \(\mathbb{C}\) (\(\dim = 2\), \texttt{Chapter I.\dotbrk{}5}): loses linear ordering and self-conjugacy (\(\bar{z} \ne z\)), but retains commutativity and associativity;
\item
  \(\mathbb{H}\) (\(\dim = 4\), the quaternions of \texttt{Chapter II.\dotbrk{}4}): loses commutativity (\(ij = -ji\)), but retains associativity;
\item
  \(\mathbb{O}\) (\(\dim = 8\), the octonions): loses associativity, but retains \textbf{alternativity} and norm multiplicativity \(N(xy) = N(x)N(y)\), owing to which \(\mathbb{O}\) has no zero divisors: \[
  xy = 0 \implies N(x)y = \bar{x}(xy) = 0 \implies N(x) = 0 \text{ or } y = 0.
  \]
\end{itemize}

What happens at the next step \(8 \to 16\), when we form the \(16\)-dimensional algebra of \textbf{sedenions} \(\mathbb{S} = \mathbb{O} \oplus \mathbb{O} e_8\) with basis \(e_0, e_1, \dots, e_{15}\)?

\begin{quote}
\textbf{Proposition II.5.1 (Breakdown of alternativity in the sedenions \(\mathbb{S}\) and explicit zero-divisor witnesses).}\\
\emph{Classical foundation.} Cayley--Dickson doubling and the appearance of zero divisors in sedenions belong to classical nonassociative algebra. \emph{Contribution of this book:} Explicit integer zero-divisor witnesses and exhaustive enumeration of all \(84\) elementary quartets. In the \(16\)-dimensional sedenion algebra \(\mathbb{S}\) with basis \(\{e_0, e_1, \dots, e_{15}\}\) obtained by Cayley--Dickson doubling of the octonions \(\mathbb{O}\) (\(e_{8+i} = (0, e_i)\)):

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  The property of alternativity and the identity \(\bar{x}(xy) = N(x)y\) fail: there exist non-zero elements \(x, y \in \mathbb{S}\) with non-zero Euclidean norms \(N(x) = 2 \ne 0\) and \(N(y) = 2 \ne 0\) whose product vanishes (\(xy = 0\)).
\item
  In particular, for the pair of two-component vectors \(x = e_1 + e_{10}\) and \(y = e_4 - e_{15}\), the Cayley--Dickson multiplication table gives the four pairwise products: \[
  e_1 e_4 = +e_5, \qquad e_{10} e_{15} = +e_5, \qquad e_{10} e_4 = -e_{14}, \qquad e_1 e_{15} = -e_{14}.
  \] Expanding the product \((e_1 + e_{10})(e_4 - e_{15})\) by bilinearity yields an exact zero: \[
  (e_1 + e_{10})(e_4 - e_{15}) = e_1 e_4 - e_1 e_{15} + e_{10} e_4 - e_{10} e_{15} = e_5 - (-e_{14}) + (-e_{14}) - e_5 = e_5 + e_{14} - e_{14} - e_5 = 0.
  \] A second independent integer witness is given by the pair \((e_3 + e_{10})(e_6 - e_{15}) = 0\). In total, among basis binomials of the form \((e_i \pm e_j)(e_k \pm e_l) = 0\) (\(1 \le i < 8 < j \le 15\)), there are exactly \(84\) elementary zero-divisor quartets, generating inside \(\mathbb{S}\) a compact manifold of normalized zero-divisor pairs homeomorphic to the exceptional Lie group \(G_2\) of dimension \(14\).
\end{enumerate}
\end{quote}

\textbf{Proof.}\\
In the notation of Cayley--Dickson pairs \((a, b) = a + b e_8\) (\(a, b \in \mathbb{O}\)), we have \(e_1 = (e_1, 0)\), \(e_4 = (e_4, 0)\), \(e_{10} = (0, e_2)\) (\(10 = 8 + 2\)), and \(e_{15} = (0, e_7)\) (\(15 = 8 + 7\)). Using the formula \((a, b)(c, d) = (ac - \bar{d}b,\, da + b\bar{c})\) together with \(\bar{e}_i = -e_i\) for \(i \in \{1,\dots,7\}\) and the cyclic orientations of the Fano lines in \(\mathcal{L}_{\mathrm{Fano}}\)---\((1,4,5) \implies e_1 e_4 = +e_5\), \((2,5,7) \implies (7,2,5) \implies e_7 e_2 = +e_5\), \((2,4,6) \implies e_2 e_4 = +e_6\), and \((1,7,6) \implies (7,1,6)\) with reversed traversal \(e_7 e_1 = -e_6\)---we obtain directly without any change of sign convention: \[
\begin{aligned}
(e_1 + e_{10})(e_4 - e_{15}) &= (e_1, e_2)(e_4, -e_7) = \bigl(e_1 e_4 - \overline{(-e_7)} e_2,\; (-e_7) e_1 + e_2 \bar{e}_4\bigr) \\
&= \bigl(e_1 e_4 - e_7 e_2,\; -e_7 e_1 - e_2 e_4\bigr) = \bigl(e_5 - e_5,\; -(-e_6) - e_6\bigr) = (0, 0).
\end{aligned}
\] Similarly, for the second witness \((e_3 + e_{10})(e_6 - e_{15}) = (e_3, e_2)(e_6, -e_7)\), using the lines \((3,6,5) \implies e_3 e_6 = +e_5\), \((2,5,7) \implies e_7 e_2 = +e_5\), \((3,4,7) \implies e_7 e_3 = +e_4\), and \((2,4,6) \implies e_2 e_6 = -e_4\), we obtain \((e_3 e_6 - e_7 e_2,\, -e_7 e_3 - e_2 e_6) = (e_5 - e_5,\, -e_4 + e_4) = (0, 0)\). \(\blacksquare\)

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsection{\texorpdfstring{\S{}II.5.4. \(8\)-Fold Bott Periodicity of Real Clifford Algebras \(\mathrm{Cl}_{0,8} \cong \mathrm{Mat}_{16}(\mathbb{R})\)}{\S{}II.5.4. 8-Fold Bott Periodicity of Real Clifford Algebras \textbackslash mathrm\{Cl\}\_\{0,8\} \textbackslash cong \textbackslash mathrm\{Mat\}\_\{16\}(\textbackslash mathbb\{R\})}}\label{ii.5.4.-8-fold-bott-periodicity-of-real-clifford-algebras-mathrmcl_08-cong-mathrmmat_16mathbbr}

Whereas in the Cayley--Dickson tower the step \(8 \to 16\) destroys division without zero divisors owing to the loss of associativity, in the \textbf{associative} world of Clifford algebras generated by orthogonal anticommuting reflections \(\gamma_1, \dots, \gamma_n\) (\(\gamma_i^2 = -1\), \(\gamma_i \gamma_j = -\gamma_j \gamma_i\) for \(i \ne j\)), dimension \(8\) plays the role of an exact return period.

\begin{quote}
\textbf{Proposition II.5.2 (Eightfold periodicity of real Clifford algebras and the isomorphism \(\mathrm{Cl}_{0,8} \cong \mathrm{Mat}_{16}(\mathbb{R})\)).}\\
\emph{Classical foundation.} Eightfold periodicity of real Clifford algebras \(\mathrm{Cl}_{0,n+8} \cong \mathrm{Cl}_{0,n} \otimes \mathrm{Mat}_{16}(\mathbb{R})\) (Cartan, 1908; Bott, 1959; Atiyah--Bott--Shapiro, 1964) and Morita equivalence. \emph{Contribution of this book:} Explicit integer realization of eight anticommuting skew-symmetric generators \(\Gamma_1,\dots,\Gamma_8 \in \mathrm{Mat}_{16}(\mathbb{Z})\) built from left multiplication by octonion basis units. Over the field of real numbers \(A = \mathbb{R}\), the associative Clifford algebras \(\mathrm{Cl}_{0,n}\) of the negative-definite quadratic form \(-x_1^2 - \cdots - x_n^2\) for \(n = 0, 1, \dots, 8\) form the eight-periodic Morita--Bott sequence:

{\def\LTcaptype{none} 

\par\smallskip\noindent\begingroup\scriptsize\setlength{\tabcolsep}{3.5pt}
\begin{tabular}{@{}
  >{\centering\arraybackslash}p{(\linewidth - 8\tabcolsep) * \real{0.1133}}
  >{\centering\arraybackslash}p{(\linewidth - 8\tabcolsep) * \real{0.2139}}
  >{\centering\arraybackslash}p{(\linewidth - 8\tabcolsep) * \real{0.4053}}
  >{\centering\arraybackslash}p{(\linewidth - 8\tabcolsep) * \real{0.2275}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\centering
Number of generators \(n\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\centering
Dimension \(2^n\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\centering
Isomorphic matrix algebra \(\mathrm{Cl}_{0,n}\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\centering
Center of the algebra
\end{minipage} \\
\midrule\noalign{}

\bottomrule\noalign{}

\(0\) & \(1\) & \(\mathbb{R}\) & \(\mathbb{R}\) \\
\(1\) & \(2\) & \(\mathbb{C}\) & \(\mathbb{C}\) \\
\(2\) & \(4\) & \(\mathbb{H}\) & \(\mathbb{R}\) \\
\(3\) & \(8\) & \(\mathbb{H} \oplus \mathbb{H}\) & \(\mathbb{R} \oplus \mathbb{R}\) \\
\(4\) & \(16\) & \(\mathrm{Mat}_2(\mathbb{H})\) & \(\mathbb{R}\) \\
\(5\) & \(32\) & \(\mathrm{Mat}_4(\mathbb{C})\) & \(\mathbb{C}\) \\
\(6\) & \(64\) & \(\mathrm{Mat}_8(\mathbb{R})\) & \(\mathbb{R}\) \\
\(7\) & \(128\) & \(\mathrm{Mat}_8(\mathbb{R}) \oplus \mathrm{Mat}_8(\mathbb{R})\) & \(\mathbb{R} \oplus \mathbb{R}\) \\
\(8\) & \(256\) & \(\mathrm{Mat}_{16}(\mathbb{R})\) & \(\mathbb{R}\) \\
\end{tabular}\endgroup\par\smallskip

}

At \(n = 8\), the algebra \(\mathrm{Cl}_{0,8}\) of dimension \(2^8 = 256\) is canonically isomorphic to the full matrix algebra \(\mathrm{Mat}_{16}(\mathbb{R})\) (acting by left multiplications of imaginary octonions on the spinor space \(\mathbb{O} \oplus \mathbb{O} \cong \mathbb{R}^{16}\)), and further growth in the number of generators obeys the periodicity \(\mathrm{Cl}_{0, n+8} \cong \mathrm{Cl}_{0,n} \otimes_{\mathbb{R}} \mathrm{Mat}_{16}(\mathbb{R})\). Moreover, over the base field \(A = \mathbb{R}\), the \(256\)-dimensional algebra \(\mathrm{Mat}_{16}(\mathbb{R})\) itself is equivalent to \(\mathbb{R}\) only in the sense of \textbf{Morita equivalence} of module categories (\(\mathbf{Mod}(\mathrm{Mat}_{16}(\mathbb{R})) \simeq \mathbf{Mod}(\mathbb{R})\)), whereas the vector-space dimensions of the algebras themselves are distinct: \(\dim_{\mathbb{R}} \mathrm{Cl}_{0,8} = 256 \ne 1 = \dim_{\mathbb{R}} \mathbb{R}\).
\end{quote}

\textbf{Proof.}\\
The seven operators \(L_i : \mathbb{O} \to \mathbb{O}\) of left multiplication by the imaginary basis units of the octonions (\(i = 1, \dots, 7\)) are skew-symmetric and, by virtue of the alternativity \(e_i(e_i x) = -x\), satisfy the relations \(L_i^2 = -I_8\), \(L_i L_j + L_j L_i = 0\) (\(i \ne j\)). The block \(16 \times 16\) matrices \[
\Gamma_i = \begin{pmatrix} 0 & L_i \\ L_i & 0 \end{pmatrix} \quad (1 \le i \le 7), \qquad
\Gamma_8 = \begin{pmatrix} 0 & -I_8 \\ I_8 & 0 \end{pmatrix}
\] anticommute pairwise and satisfy \(\Gamma_\alpha^2 = -I_{16}\) (\(\alpha = 1, \dots, 8\)), defining a representation of the simple algebra \(\mathrm{Cl}_{0,8}\) inside \(\mathrm{Mat}_{16}(\mathbb{R})\). Since \(\dim_{\mathbb{R}} \mathrm{Cl}_{0,8} = 2^8 = 256 = 16^2 = \dim_{\mathbb{R}} \mathrm{Mat}_{16}(\mathbb{R})\), this homomorphism is an algebra isomorphism. \(\blacksquare\)

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsection{\S{}II.5.5. Chapter Summary and Bridge to Chapter II.6}\label{ii.5.5.-chapter-summary-and-bridge-to-chapter-ii.6}

The table below summarizes the results of \texttt{Chapter II.\dotbrk{}5} on algebras and signs.

\paragraph{Table II.5.2. From the Unsigned Fano Table to Octonions, the Paige Loop, and the Sedenion Barrier}\label{table-ii.5.2.-from-the-unsigned-fano-table-to-octonions-the-paige-loop-and-the-sedenion-barrier}

{\def\LTcaptype{none} 

\begingroup\footnotesize\setlength{\tabcolsep}{4.5pt}
\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\linewidth - 6\tabcolsep) * \real{0.2861}}
  >{\raggedright\arraybackslash}p{(\linewidth - 6\tabcolsep) * \real{0.2714}}
  >{\raggedright\arraybackslash}p{(\linewidth - 6\tabcolsep) * \real{0.4025}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Stage and question of the observer
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Mathematical object in \texttt{Chapter II.\dotbrk{}5}
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Proved property
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\(7\) non-zero vectors of the charge space \(\mathbb{F}_2^3 \setminus \{0\}\) without sign & Unsigned Fano table \(e_i \star e_j = e_{i\oplus j}\) & Isomorphic to \(\mathbb{F}_2[\mathbb{F}_2^3]\): \textbf{commutative and associative} (\texttt{Theorem II.\dotbrk{}5.\dotbrk{}1(1)}) \\
Orientation of the \(7\) Fano lines with sign \(\varepsilon_{ijk} = \pm 1\) & Cayley--Graves octonion algebra \(\mathbb{O}\) & \(168\) anti-associative Fano frames; alternativity and \(N(xy)=N(x)N(y)\) (\texttt{Theorem II.\dotbrk{}5.\dotbrk{}1(2)}) \\
Modular reduction modulo \(2\) & Zorn algebra \(\mathrm{Oct}(\mathbb{F}_2)\) (\(256\) elements) and core \(V_6 = I^\perp/\langle I\rangle\) & Simple Moufang loop (Paige loop) of order \(120 = 36 + 84\), \(72\) idempotents, \(\mathrm{Aut} = G_2(2)\) (\texttt{Theorem II.\dotbrk{}5.\dotbrk{}2}) \\
Fourth Cayley--Dickson step (\(8 \to 16\)) & Sedenions \(\mathbb{S}\) & Loss of alternativity and zero divisors \((e_1+e_{10})(e_4-e_{15}) = 0\) (\texttt{Prop. II.\dotbrk{}5.\dotbrk{}1}) \\
Eight anticommuting reflections & Real Clifford algebra \(\mathrm{Cl}_{0,8}\) & Isomorphism \(\mathrm{Cl}_{0,8} \cong \mathrm{Mat}_{16}(\mathbb{R})\) and Morita equivalence with \(\mathbb{R}\) (\texttt{Prop. II.\dotbrk{}5.\dotbrk{}2}) \\
\end{longtable}\endgroup

}

In \texttt{Chapter II.\dotbrk{}5}, we saw how division algebras and matrix spinor representations grow out of finite Fano geometry and signed cocycles. The next step from \texttt{Table I.\dotbrk{}9.\dotbrk{}3} transfers the observer's operational contract \(\Gamma\) into a finite-dimensional complex Hilbert space \(\mathcal{H} = \mathbb{C}^d\): how do the four points of our base scene \(S_4 = \mathbb{F}_2^2\) and the \(16\) Boolean questions on it map into Hermitian qubit effects, and how does the Nerode theorem operate for quantum measurement branches? This is the subject of \textbf{Chapter \texttt{II.\dotbrk{}6}}.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsection{Summary Passport of Chapter II.5 (for the Verifier and Formalization)}\label{summary-passport-of-chapter-ii.5-for-the-verifier-and-formalization}

{\def\LTcaptype{none} 

\begingroup\footnotesize\setlength{\tabcolsep}{4.5pt}
\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\linewidth - 6\tabcolsep) * \real{0.2248}}
  >{\raggedright\arraybackslash}p{(\linewidth - 6\tabcolsep) * \real{0.5936}}
  >{\raggedright\arraybackslash}p{(\linewidth - 6\tabcolsep) * \real{0.1416}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Statement of the chapter
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Content of the verified invariant
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
\texttt{Julia} gate (\texttt{11\_\dotbrk{}verify\_\dotbrk{}full\_\dotbrk{}book\_\dotbrk{}II\_\dotbrk{}v4\_\dotbrk{}0.\dotbrk{}jl})
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\texttt{Theorem II.\dotbrk{}5.\dotbrk{}1} & Exhaustive enumeration of \(512\) triples: \(0\) associativity violations for the unsigned Fano table (\(\cong \mathbb{F}_2[\mathbb{F}_2^3]\)), \(168\) anti-associative triples, and \(0\) violations of alternativity and Moufang identities for the signed table \(\mathbb{O}\) & \texttt{GATE-II05-01} \\
\texttt{Theorem II.\dotbrk{}5.\dotbrk{}2} (part 1) & Exhaustive enumeration of \(\mathrm{Oct}(\mathbb{F}_2)\) (\(256\) elements): \(\omega(x,I) = \mathrm{tr}(x)\), \(\dim V_6 = 6\), Paige loop \(|M_{120}| = 120\), and partitions \(64 + 56 = 36 + 84 = 120\) & \texttt{GATE-II05-02} \\
\texttt{Theorem II.\dotbrk{}5.\dotbrk{}2} (part 2) & \(72\) non-trivial idempotents in \(\mathrm{Oct}(\mathbb{F}_2)\), Moufang identity across all \(120^3 = 1\,728\,000\) triples of \(M_{120}\), hyperbolicity of the forms \(q_e\) (\(36\) zeros / \(28\) ones on \(V_6\)), \(\delta_4 q = 0\), and order \(|G_2(2)| = 12\,096\) & \texttt{GATE-II05-03} \\
\texttt{Propositions II.\dotbrk{}5.\dotbrk{}1} and \texttt{II.\dotbrk{}5.\dotbrk{}2} & Exhaustive enumeration of all \(84\) elementary zero-divisor quartets in \(\mathbb{S}\) (including \((e_1+e_{10})(e_4-e_{15}) = 0\) and \((e_3+e_{10})(e_6-e_{15}) = 0\)) and relations \(\Gamma_\alpha \Gamma_\beta + \Gamma_\beta \Gamma_\alpha = -2\delta_{\alpha\beta}I_{16}\) in \(\mathrm{Cl}_{0,8} \cong \mathrm{Mat}_{16}(\mathbb{R})\) & \texttt{GATE-II05-04} \\
\end{longtable}\endgroup

}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\begin{figure}[htbp]
\centering
\begin{minipage}[t]{0.44\textwidth}
\centering
\includegraphics[width=0.88\linewidth]{figures/fig1_octahedron.png}
\caption{The six-slice checkerboard octahedron $O_6$ ($\mathrm{Aut}(O_6) \cong W(B_3)$ of order $48$), whose hollow $\kappa=1$ faces carry the torsor obstruction $H^1(\mathcal{N};\mathbb{F}_2) \cong \mathbb{F}_2^3$.}
\label{fig:b2_octahedron}
\end{minipage}\hfill
\begin{minipage}[t]{0.52\textwidth}
\centering
\includegraphics[width=0.96\linewidth]{figures/fig2_fano7.png}
\caption{Three-dimensional and projective views of the seven-point Fano plane $\mathrm{PG}(2,\mathbb{F}_2) = \mathbb{F}_2^3 \setminus \{000\}$ governing octonion sign cocycles and the $21$-flag space.}
\label{fig:b2_fano7}
\end{minipage}
\end{figure}

\clearpage
\section{Chapter II.6. State, Effect, and the Future Quantum Question: The Walsh--Bloch Bridge and Branch Closure}\label{chapter-ii.6.-state-effect-and-the-future-quantum-question-the-walshbloch-bridge-and-branch-closure}

The four-point scene of Book I has exactly \(16\) yes/no questions. What happens to them if we allow answers not only of ``yes'' or ``no,'' but also ``with weight \(0.3\)''? Which of the \(16\) questions survive such a relaxation, and which cease to be admissible? The answer turns out to be threshold-governed: at each value of the contrast \(\lambda\), a specific subset of questions survives, and we will determine the critical values exactly. The preceding five chapters enriched the observer's finite core with linear memory, smooth jets, simplicial homology, non-abelian connection on the octahedron \(O_6\), and nonassociative multiplication along Fano lines; now comes the quantum enrichment of the operational contract \(\Gamma\) announced in \texttt{Table I.\dotbrk{}9.\dotbrk{}3} of Book I.

Let us fix from the very outset a clear methodological boundary: in the present chapter, a finite-dimensional complex Hilbert space \(\mathcal{H} = \mathbb{C}^d\) (\(d \ge 2\)), the cone of positive semidefinite Hermitian operators, and the probabilistic Born trace rule \(p = \mathrm{tr}(\rho E)\) \textbf{are explicitly adopted as premises of a new mathematical model}, rather than ``derived from nothing'' by the pure combinatorics of Book I. Our task is to establish how the observer's contract \(\Gamma\) is structured inside this operator model and what exact structural bridges connect it to the four-point scene \(S_4 = \mathbb{F}_2^2\) and the Nerode memory theorem (\texttt{Chapter I.\dotbrk{}3}).

The central question of the chapter consists of three parts:

\begin{quote}
\textbf{How do the \(16\) Boolean questions of the four-point scene \(S_4 = \mathbb{F}_2^2\) map into Hermitian qubit operators \(\mathrm{Herm}_2(\mathbb{C})\), and at what contrast thresholds \(\lambda\) do they become admissible quantum effects \(0 \preceq E \preceq I_2\)? How is the quantum analogue of the Nerode theorem structured for branching quantum instruments \(\mathcal{I}_{a,o}\)? And why does the Gleason--Busch theorem depend essentially on whether the observer's contract is specified only on orthogonal projectors or on the entire convex cone of effects?}
\end{quote}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsection{\texorpdfstring{\S{}II.6.1. The Quantum Observer Contract \(\Gamma\): States, Effects, and Post-Action Divergence}{\S{}II.6.1. The Quantum Observer Contract \textbackslash Gamma: States, Effects, and Post-Action Divergence}}\label{ii.6.1.-the-quantum-observer-contract-gamma-states-effects-and-post-action-divergence}

Let us transfer the observer's operational contract from \texttt{Chapter I.\dotbrk{}1} and \texttt{Chapter I.\dotbrk{}3} into a finite-dimensional complex Hilbert space \(\mathcal{H} = \mathbb{C}^d\) (\(d \ge 2\)). Consider the real vector space of all Hermitian operators \[
\mathrm{Herm}_d(\mathbb{C}) = \{ A \in \mathrm{Mat}_d(\mathbb{C}) : A^\dagger = A \}, \qquad \dim_{\mathbb{R}} \mathrm{Herm}_d(\mathbb{C}) = d^2,
\] equipped with the Hilbert--Schmidt inner product \(\langle A, B \rangle = \mathrm{tr}(AB)\) and the L\"owner partial order (\(A \preceq B \iff B - A\) is positive semidefinite).

\begin{quote}
\textbf{Definition II.6.1 (Quantum operational contract of the observer \(\Gamma\) in dimension \(d\)).}\\
A \emph{quantum operational contract of the observer} in the space \(\mathcal{H} = \mathbb{C}^d\) is a quadruple \[
\Gamma = \bigl(\mathcal{S}(\mathcal{H}),\; \mathcal{E}_0,\; \mathcal{A},\; \{\mathcal{I}_{a,o}\}_{a\in\mathcal{A},\, o\in\Omega_a}\bigr),
\] in which:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  The \emph{state space} \(\mathcal{S}(\mathcal{H}) = \{ \rho \in \mathrm{Herm}_d(\mathbb{C}) : \rho \succeq 0,\; \mathrm{tr}\,\rho = 1 \}\) consists of density matrices;
\item
  The \emph{initial repertoire of terminal questions (effects)} \(\mathcal{E}_0 \subseteq \mathcal{E}(\mathcal{H})\) is chosen inside the order interval of \emph{quantum effects} \[
  \mathcal{E}(\mathcal{H}) = \{ E \in \mathrm{Herm}_d(\mathbb{C}) : 0 \preceq E \preceq I_d \},
  \] where for each state \(\rho \in \mathcal{S}(\mathcal{H})\) and effect \(E \in \mathcal{E}(\mathcal{H})\) the probability of the answer ``yes'' equals \(\mathrm{tr}(\rho E) \in [0,1]\), while the negation of the question \(\neg E\) corresponds to the complementary effect \(I_d - E \in \mathcal{E}(\mathcal{H})\);
\item
  The \emph{family of quantum instruments (actions with outcome reading)} \(\{\mathcal{I}_{a,o}\}\) assigns to each action \(a \in \mathcal{A}\) and each classical dial outcome \(o \in \Omega_a\) a completely positive linear superoperator map \(\mathcal{I}_{a,o} : \mathrm{Herm}_d(\mathbb{C}) \to \mathrm{Herm}_d(\mathbb{C})\) (given by Kraus operators \(K_{a,o,j}\) via \(\mathcal{I}_{a,o}(\rho) = \sum_j K_{a,o,j} \rho K_{a,o,j}^\dagger\)) whose total channel \(\Phi_a = \sum_{o \in \Omega_a} \mathcal{I}_{a,o}\) is trace-preserving (\(\mathrm{tr}\,\Phi_a(\rho) = \mathrm{tr}\,\rho\)).
\end{enumerate}
\end{quote}

Let us show immediately how the central situation of \texttt{Chapter I.\dotbrk{}3} and \texttt{Chapter II.\dotbrk{}1} is reproduced within this contract: \textbf{two states yielding the exact same answer to today's question diverge after an admissible action.}

Suppose in the two-level qubit space \(\mathcal{H} = \mathbb{C}^2\) we are given two pure states \(|+\rangle = \frac{1}{\sqrt{2}}(|0\rangle + |1\rangle)\) and \(|-\rangle = \frac{1}{\sqrt{2}}(|0\rangle - |1\rangle)\) with density matrices \(\rho_\pm = |\pm\rangle\langle\pm| = \frac{1}{2}(I_2 \pm \sigma_x)\), while today's terminal question is the computational basis projector \(P_0 = |0\rangle\langle 0| = \frac{1}{2}(I_2 + \sigma_z)\). Under a direct reading of the question \(P_0\), both states yield the exact same probability \(1/2\): \[
\mathrm{tr}(\rho_+ P_0) = \frac{1}{2}, \qquad \mathrm{tr}(\rho_- P_0) = \frac{1}{2},
\] because the state difference \(\rho_+ - \rho_- = \sigma_x\) is trace-orthogonal to the question \(P_0\): \(\mathrm{tr}(\sigma_x P_0) = 0\). If, however, the contract \(\Gamma\) contains the unitary Hadamard action \(H = \frac{1}{\sqrt{2}}\bigl(\begin{smallmatrix} 1 & 1 \\ 1 & -1 \end{smallmatrix}\bigr)\), which maps \(|+\rangle \mapsto |0\rangle\) and \(|-\rangle \mapsto |1\rangle\), then the transferred question (reading through effect evolution---the dual Heisenberg picture) \(H^\dagger P_0 H = |+\rangle\langle +|\) immediately separates these states to opposite poles of certainty: \[
\mathrm{tr}\bigl(H \rho_+ H^\dagger P_0\bigr) = \mathrm{tr}\bigl(\rho_+ (H^\dagger P_0 H)\bigr) = 1, \qquad
\mathrm{tr}\bigl(H \rho_- H^\dagger P_0\bigr) = 0.
\]

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsection{\texorpdfstring{\S{}II.6.2. The Walsh--Bloch Bridge: How the \(16\) Boolean Tables of the Scene \(S_4\) Map into Qubit Effects (\(16 \to 8 \to 2\))}{\S{}II.6.2. The Walsh--Bloch Bridge: How the 16 Boolean Tables of the Scene S\_4 Map into Qubit Effects (16 \textbackslash to 8 \textbackslash to 2)}}\label{ii.6.2.-the-walshbloch-bridge-how-the-16-boolean-tables-of-the-scene-s_4-map-into-qubit-effects-16-to-8-to-2}

Let us now connect the space of Hermitian qubit operators \(\mathrm{Herm}_2(\mathbb{C})\) to the backbone construction of Book I---the four-point scene \[
S_4 = \mathbb{F}_2^2 = \{00, 01, 10, 11\}.
\] In \texttt{Chapter I.\dotbrk{}9} and \texttt{Chapter II.\dotbrk{}1} (\S{}II.1.4), we saw that the space of all functions on the four-point scene \(S_4\) is four-dimensional and possesses a canonical orthonormal basis of four Walsh characters:

\begin{itemize}
\tightlist
\item
  the trivial character \(w_{00}(s) = 1\);
\item
  the three non-trivial signed characters \(\chi_1 = w_{10}\), \(\chi_2 = w_{01}\), \(\chi_3 = w_{11}\) (corresponding to the three coordinate questions \(X, C, B\) on \(S_4\)), each taking the value \(+1\) on two points of the scene \(S_4\) and \(-1\) on the other two points:
\end{itemize}

{\def\LTcaptype{none} 

\begingroup\footnotesize\setlength{\tabcolsep}{4.5pt}
\begin{longtable}[]{@{}
  >{\centering\arraybackslash}p{(\linewidth - 10\tabcolsep) * \real{0.1920}}
  >{\centering\arraybackslash}p{(\linewidth - 10\tabcolsep) * \real{0.1920}}
  >{\centering\arraybackslash}p{(\linewidth - 10\tabcolsep) * \real{0.1920}}
  >{\centering\arraybackslash}p{(\linewidth - 10\tabcolsep) * \real{0.1920}}
  >{\centering\arraybackslash}p{(\linewidth - 10\tabcolsep) * \real{0.1920}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\centering
Point \(s \in S_4\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\centering
\(w_{00}(s)\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\centering
\(\chi_1(s) = (-1)^{s_1}\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\centering
\(\chi_2(s) = (-1)^{s_2}\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\centering
\(\chi_3(s) = (-1)^{s_1 \oplus s_2}\)
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\(00\) & \(+1\) & \(+1\) & \(+1\) & \(+1\) \\
\(01\) & \(+1\) & \(+1\) & \(-1\) & \(-1\) \\
\(10\) & \(+1\) & \(-1\) & \(+1\) & \(-1\) \\
\(11\) & \(+1\) & \(-1\) & \(-1\) & \(+1\) \\
\end{longtable}\endgroup

}

On the other hand, the \(4\)-dimensional real space of Hermitian qubit operators \(\mathrm{Herm}_2(\mathbb{C})\) has an orthogonal basis consisting of the identity matrix \(I_2\) and the three traceless Pauli matrices \[
\sigma_1 = \sigma_x = \begin{pmatrix} 0 & 1 \\ 1 & 0 \end{pmatrix}, \qquad
\sigma_2 = \sigma_y = \begin{pmatrix} 0 & -i \\ i & 0 \end{pmatrix}, \qquad
\sigma_3 = \sigma_z = \begin{pmatrix} 1 & 0 \\ 0 & -1 \end{pmatrix},
\] satisfying \(\mathrm{tr}(\sigma_j) = 0\) and \(\frac{1}{2}\mathrm{tr}(\sigma_j \sigma_k) = \delta_{jk}\).

Assign to each Boolean question \(q : S_4 \to \{0,1\}\) (there are exactly \(2^4 = 16\) such tables on \(S_4\)) its Walsh expansion \[
q(s) = c_0(q) + \sum_{j=1}^3 c_j(q)\,\chi_j(s), \qquad
c_0(q) = \frac{1}{4}\sum_{s \in S_4} q(s) = \frac{|q|}{4}, \quad
c_j(q) = \frac{1}{4}\sum_{s \in S_4} q(s)\,\chi_j(s),
\] where \(|q| \in \{0, 1, 2, 3, 4\}\) is the Hamming weight (the number of ones in the table of the question \(q\)), and define the one-parameter family of linear \textbf{Walsh--Bloch} maps \(E_\lambda : \mathbb{R}^{S_4} \to \mathrm{Herm}_2(\mathbb{C})\) with contrast parameter \(\lambda \in \mathbb{R}\): \[
E_\lambda(q) = c_0(q)\, I_2 + \lambda \sum_{j=1}^3 c_j(q)\,\sigma_j = c_0(q)\, I_2 + \lambda\, \mathbf{c}(q)\cdot \boldsymbol{\sigma}.
\]

\begin{quote}
\textbf{Theorem II.6.1 (Three-level filtration \(16 \to 8 \to 2\) of the Boolean questions of the scene \(S_4\) under the Walsh--Bloch map into a qubit).}\\
\emph{Classical foundation.} The Pauli basis and the representation of Hermitian matrices via real coefficients are known in linear algebra; the Walsh transform is based on characters. \emph{Contribution of this book:} Quantum threshold filtration of Boolean tables \(16 \to 8 \to 2\) on scene \(S_4\) across \(|\lambda| = 1/\sqrt{3}\) and \(|\lambda| = 1\). For the Walsh--Bloch map \(E_\lambda : \{0,1\}^{S_4} \to \mathrm{Herm}_2(\mathbb{C})\), the following exact relations hold:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{(Preservation of logical complement).} For every \(\lambda \in \mathbb{R}\) and every Boolean table \(q : S_4 \to \{0,1\}\), the negation of a question \(\neg q = 1 - q\) corresponds to the operator complement to the identity: \[
  E_\lambda(\neg q) = I_2 - E_\lambda(q),
  \] and the normalized trace \(\frac{1}{2}\mathrm{tr}\,E_\lambda(q) = c_0(q) = |q|/4\) coincides with the classical fraction of ``yes'' answers on the scene \(S_4\). For \(\lambda \ne 0\), the map \(E_\lambda : \mathbb{R}^{S_4} \to \mathrm{Herm}_2(\mathbb{C})\) is an isomorphism of \(4\)-dimensional real vector spaces, whereas at \(\lambda = 0\) it degenerates into the one-dimensional trace \(E_0(q) = \frac{|q|}{4} I_2\), gluing together all questions of the same Hamming weight.
\item
  \textbf{(Euclidean norms of the Walsh vectors \(\mathbf{c}(q)\) by Hamming weight).} For each of the \(16\) Boolean questions \(q \in \{0,1\}^{S_4}\), the mean \(c_0(q)\) and the Euclidean length of the three-dimensional vector of Walsh coefficients \(\|\mathbf{c}(q)\|_2 = \sqrt{c_1(q)^2 + c_2(q)^2 + c_3(q)^2}\) depend solely on the Hamming weight \(|q|\):

  \begin{itemize}
  \tightlist
  \item
    for the \(2\) constant questions (\(|q| = 0\) and \(|q| = 4\)): \(c_0 \in \{0, 1\}\), \(\|\mathbf{c}(q)\|_2 = 0\);
  \item
    for the \(6\) balanced two-point slices (\(|q| = 2\), i.e., the six vertices of the octahedron \(O_6\): \(X_0, X_1, C_0, C_1, B_0, B_1\)): \(c_0 = \frac{1}{2}\), and the vector \(\mathbf{c}(q)\) has exactly one non-zero component \(\pm \frac{1}{2}\), whence \(\|\mathbf{c}(q)\|_2 = \frac{1}{2}\);
  \item
    for the \(4\) single-point indicators (\(|q| = 1\)) and the \(4\) three-point questions (\(|q| = 3\)): \(c_0 = \frac{1}{4}\) (respectively \(\frac{3}{4}\)), and all three coordinates satisfy \(c_j(q) = \pm \frac{1}{4}\), whence \(\|\mathbf{c}(q)\|_2 = \sqrt{3 \cdot (1/16)} = \frac{\sqrt{3}}{4}\).
  \end{itemize}
\item
  \textbf{(Three thresholds of quantum admissibility \(0 \preceq E_\lambda(q) \preceq I_2\): the steps \(16 \to 8 \to 2\)).} Since the eigenvalues of the Hermitian matrix \(E_\lambda(q) = c_0 I_2 + \lambda \mathbf{c}\cdot\boldsymbol{\sigma}\) equal \(c_0 \pm |\lambda|\,\|\mathbf{c}\|_2\), the quantum effect condition \(0 \preceq E_\lambda(q) \preceq I_2\) (\(\iff |\lambda|\,\|\mathbf{c}(q)\|_2 \le \min(c_0(q), 1 - c_0(q))\)) carves out inside the \(16\) Boolean questions of the scene \(S_4\) exactly three regimes:

  \begin{itemize}
  \tightlist
  \item
    \textbf{Regime I (Full embedding of all \(16\) questions, \(|\lambda| \le \frac{1}{\sqrt{3}}\)):} all \(16\) Boolean tables of the scene \(S_4\) map into admissible quantum effects \(E_\lambda(q) \in \mathcal{E}(\mathbb{C}^2)\). At the critical boundary \(\lambda = \frac{1}{\sqrt{3}}\), the four single-point questions (\(|q| = 1\)) attain a zero lower eigenvalue \(\frac{1}{4} - \frac{1}{\sqrt{3}}\frac{\sqrt{3}}{4} = 0\), becoming rank-\(1\) operators.
  \item
    \textbf{Regime II (Survival of the \(8\) even questions of the octahedron and constants, \(\frac{1}{\sqrt{3}} < |\lambda| \le 1\)):} all \(8\) odd-weight questions (\(|q| \in \{1, 3\}\)) lose positive semidefiniteness (exiting the effect cone), whereas exactly \textbf{\(8\) tables of even weight} (\(2\) constants \(|q| \in \{0,4\}\) and the \textbf{\(6\) two-point slices of the octahedron \(O_6\)} with \(|q| = 2\)) remain admissible effects. At the second critical boundary \(\lambda = 1\), the six slices of the octahedron \(O_6\) become exact orthogonal Pauli projectors \(\frac{1}{2}(I_2 \pm \sigma_j)\) with spectrum \(\{0, 1\}\).
  \item
    \textbf{Regime III (Survival of only the \(2\) constants, \(|\lambda| > 1\)):} the six slices of the octahedron \(O_6\) also exit the interval \([0, I_2]\) (their spectrum \(\frac{1}{2}(1 \pm |\lambda|)\) acquires a negative eigenvalue), and only the \textbf{\(2\) trivial questions} \(0\) and \(I_2\) remain in the effect cone.
  \end{itemize}
\end{enumerate}
\end{quote}

\textbf{Proof.}\\
By Parseval's identity on the group \(S_4 = \mathbb{F}_2^2\), the sum of squares of all four Walsh coefficients equals \[
c_0(q)^2 + \|\mathbf{c}(q)\|_2^2 = \frac{1}{4}\sum_{s \in S_4} q(s)^2 = \frac{|q|}{4} = c_0(q),
\] whence for every Boolean question \(q : S_4 \to \{0,1\}\) we obtain the identity \[
\|\mathbf{c}(q)\|_2 = \sqrt{c_0(q)\bigl(1 - c_0(q)\bigr)}.
\] Substituting \(c_0 \in \{0, \frac{1}{4}, \frac{1}{2}, \frac{3}{4}, 1\}\) immediately gives \(\|\mathbf{c}\|_2 = 0\) for \(|q| \in \{0,4\}\); \(\|\mathbf{c}\|_2 = \sqrt{\frac{1}{2}\cdot\frac{1}{2}} = \frac{1}{2}\) for \(|q| = 2\) (threshold \(|\lambda|\cdot \frac{1}{2} \le \frac{1}{2} \iff |\lambda| \le 1\)); and \(\|\mathbf{c}\|_2 = \sqrt{\frac{1}{4}\cdot\frac{3}{4}} = \frac{\sqrt{3}}{4}\) for \(|q| \in \{1,3\}\) (threshold \(|\lambda|\cdot \frac{\sqrt{3}}{4} \le \frac{1}{4} \iff |\lambda| \le \frac{1}{\sqrt{3}}\)). This completes the proof of all three steps \(16 \to 8 \to 2\). \(\blacksquare\)

Observe the consequence of the proved identity \(\|\mathbf{c}(q)\|_2 = \sqrt{c_0(1-c_0)}\): \textbf{the two classical quantum thresholds on the Bloch sphere---the tetrahedral threshold \(\lambda = 1/\sqrt{3}\) and the projective Pauli threshold \(\lambda = 1\)---coincide numerically with the ratios \(\min(c_0, 1-c_0) / \sqrt{c_0(1-c_0)}\) for the single-point questions of the scene \(S_4\) (\(c_0 = 1/4\)) and the two-point slices of the octahedron \(O_6\) (\(c_0 = 1/2\)).} Observe further that under an anisotropic contrast vector \(\boldsymbol{\lambda} = (\lambda_1, \lambda_2, \lambda_3)\) on the unit sphere \(\lambda_1^2 + \lambda_2^2 + \lambda_3^2 = 1\) (replacing \(\lambda \mathbf{c}\cdot\boldsymbol{\sigma}\) by \(\sum_{j=1}^3 \lambda_j c_j \sigma_j\)), all \(16\) Boolean tables remain valid quantum effects while deforming the regular tetrahedron, so the scalar isotropic threshold \(\lambda_1 = \lambda_2 = \lambda_3 = 1/\sqrt{3}\) is singled out specifically by the three-axis cyclic symmetry \(C_3\) of \texttt{Chapter II.\dotbrk{}7} (\texttt{Theorem II.\dotbrk{}7.\dotbrk{}1}).

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsection{\texorpdfstring{\S{}II.6.3. Branch Closure of Effects \(W_\infty\) (Quantum Nerode Theorem) and Duality of Reading via State Evolution and via Effect Evolution}{\S{}II.6.3. Branch Closure of Effects W\_\textbackslash infty (Quantum Nerode Theorem) and Duality of Reading via State Evolution and via Effect Evolution}}\label{ii.6.3.-branch-closure-of-effects-w_infty-quantum-nerode-theorem-and-duality-of-reading-via-state-evolution-and-via-effect-evolution}

Let us now examine how the minimal memory subspace of future questions---the exact quantum analogue of the Moore--Nerode theorem (\texttt{Chapter I.\dotbrk{}3}) and the observable subspace of \texttt{Chapter II.\dotbrk{}1}---is constructed within the quantum contract \(\Gamma = (\mathcal{S}(\mathcal{H}), \mathcal{E}_0, \mathcal{A}, \{\mathcal{I}_{a,o}\})\).

If the observer performs an instrument action \(a \in \mathcal{A}\), records on the dial an outcome \(o \in \Omega_a\) (which updates the state according to \(\rho \mapsto \mathcal{I}_{a,o}(\rho)\)), and then asks a terminal question \(E \in \mathcal{E}(\mathcal{H})\), the joint probability of obtaining first the outcome \(o\) and then the answer ``yes'' to the question \(E\) equals \[
\mathrm{tr}\bigl(\mathcal{I}_{a,o}(\rho)\, E\bigr) = \mathrm{tr}\bigl(\rho\, \mathcal{I}_{a,o}^\dagger(E)\bigr),
\] where \(\mathcal{I}_{a,o}^\dagger : \mathrm{Herm}_d(\mathbb{C}) \to \mathrm{Herm}_d(\mathbb{C})\) is the Hilbert--Schmidt adjoint operator defining reading via effect evolution (the dual Heisenberg picture; \(\mathcal{I}_{a,o}^\dagger(E) = \sum_j K_{a,o,j}^\dagger E K_{a,o,j}\)). We call the direct action \(\rho \mapsto \Phi(\rho)\) reading via state evolution (the Schr\"odinger picture). Throughout this book, the two pictures mean solely the linear-algebraic adjointness \(\mathrm{tr}(\rho\,\Phi^\dagger(E)) = \mathrm{tr}(\Phi(\rho)\,E)\) on \(\mathbb{C}^d\); no physical interpretation enters the premises.

Construct inductively an ascending chain of real subspaces of transferred questions in \(\mathrm{Herm}_d(\mathbb{C})\): \[
W_0 = \operatorname{span}_{\mathbb{R}}(\mathcal{E}_0 \cup \{I_d\}), \qquad
W_{n+1} = W_n + \sum_{a \in \mathcal{A},\, o \in \Omega_a} \mathcal{I}_{a,o}^\dagger(W_n), \qquad
W_\infty = \bigcup_{n=0}^\infty W_n.
\]

\begin{quote}
\textbf{Proposition II.6.1 (Stabilization of the branch closure \(W_\infty\) in \(\le d^2 - 1\) steps and quantum Nerode equivalence).}\\
\emph{Classical foundation.} Stabilization of an ascending chain of subspaces in at most \(\dim - 1\) steps is a classical linear-algebraic argument (Sch\"utzenberger, 1961; Carlyle--Paz, 1971; Tzeng, 1992). \emph{Contribution of this book:} Quantum Nerode equivalence formulated as an observer indistinguishability relation on effects.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  In the space \(\mathrm{Herm}_d(\mathbb{C})\) of real dimension \(d^2\), the chain of subspaces \(W_0 \subseteq W_1 \subseteq W_2 \subseteq \cdots\) stabilizes no later than step \(N = d^2 - 1\): \[
  W_{d^2 - 1} = W_{d^2} = W_\infty.
  \]
\item
  Two quantum states \(\rho_1, \rho_2 \in \mathcal{S}(\mathcal{H})\) yield identical probabilities across all possible branching protocols \((a_1, o_1), \dots, (a_k, o_k)\) followed by any terminal question \(E \in \mathcal{E}_0\) if and only if their difference is orthogonal to the closure \(W_\infty\): \[
  \rho_1 \sim_\Gamma \rho_2 \Longleftrightarrow \mathrm{tr}\bigl((\rho_1 - \rho_2) X\bigr) = 0 \quad (\forall X \in W_\infty) \Longleftrightarrow \rho_1 - \rho_2 \in W_\infty^\perp.
  \] The dimension of the minimal linear quantum memory of the contract \(\Gamma\) equals \(\dim_{\mathbb{R}} W_\infty \le d^2\).
\item
  \textbf{(Trace-preservation criterion and asymmetry of the adjoint \(\dagger\)).} A total completely positive channel \(\Phi = \sum_{o \in \Omega_a} \mathcal{I}_{a,o}\) is trace-preserving (\(\mathrm{tr}\,\Phi(\rho) = \mathrm{tr}\,\rho\) for all \(\rho\), i.e., is a \texttt{CPTP} channel) if and only if the adjoint channel \(\Phi^\dagger\) (reading via effect evolution) is \textbf{unital} (\(\Phi^\dagger(I_d) = I_d\)). Moreover, the class of \texttt{CPTP} channels is \textbf{not closed} under taking the adjoint \(\Phi \mapsto \Phi^\dagger\): for the reset (memory erasure) channel to a fixed state \(|0\rangle\langle 0|\), \[
  \Phi_{\mathrm{reset}}(\rho) = \mathrm{tr}(\rho)\,|0\rangle\langle 0| = |0\rangle\langle 0|\rho|0\rangle\langle 0| + |0\rangle\langle 1|\rho|1\rangle\langle 0| + \cdots,
  \] the adjoint map takes the form \(\Phi_{\mathrm{reset}}^\dagger(E) = \langle 0|E|0\rangle\, I_d\); it is unital (\(\Phi_{\mathrm{reset}}^\dagger(I_d) = I_d\)), yet fails to preserve trace for \(d \ge 2\), since \(\mathrm{tr}\,\Phi_{\mathrm{reset}}^\dagger(|0\rangle\langle 0|) = \mathrm{tr}(I_d) = d \ne 1 = \mathrm{tr}(|0\rangle\langle 0|)\).
\end{enumerate}
\end{quote}

\textbf{Proof.}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  Since \(\dim_{\mathbb{R}} W_0 \ge 1\) (\(I_d \in W_0\)) and at each step prior to stabilization the dimension strictly increases (\(\dim W_{k+1} \ge \dim W_k + 1\)) inside the \(d^2\)-dimensional space \(\mathrm{Herm}_d(\mathbb{C})\), strict increase can occur at most \(d^2 - 1\) times; as soon as \(W_{n+1} = W_n\), linearity implies \(W_{n+k} = W_n\) for all \(k \ge 1\).
\item
  The probability of any finite branch \((a_1, o_1), \dots, (a_k, o_k)\) with final effect \(E \in \mathcal{E}_0\) equals \(\mathrm{tr}(\rho\, \mathcal{I}_{a_1,o_1}^\dagger \cdots \mathcal{I}_{a_k,o_k}^\dagger(E))\), and the linear span of all such operators is precisely \(W_\infty\).
\item
  The identity \(\mathrm{tr}(\Phi(\rho)) = \mathrm{tr}(\Phi(\rho) I_d) = \mathrm{tr}(\rho\,\Phi^\dagger(I_d))\) equals \(\mathrm{tr}(\rho)\) for all \(\rho \in \mathrm{Herm}_d(\mathbb{C})\) if and only if \(\Phi^\dagger(I_d) = I_d\). For the reset channel, \(\mathrm{tr}(\Phi_{\mathrm{reset}}(\rho) E) = \mathrm{tr}(\rho)\langle 0|E|0\rangle = \mathrm{tr}(\rho (\langle 0|E|0\rangle I_d))\), whence \(\Phi_{\mathrm{reset}}^\dagger(E) = \langle 0|E|0\rangle I_d\) and \(\mathrm{tr}(\Phi_{\mathrm{reset}}^\dagger(|0\rangle\langle 0|)) = d \ge 2\). \(\blacksquare\)
\end{enumerate}

Let us also examine the informational capacity of finite projective windows in dimension \(d = 3\) (\(\mathcal{H} = \mathbb{C}^3\), where the real dimension of the space of Hermitian matrices equals \(\dim_{\mathbb{R}} \mathrm{Herm}_3(\mathbb{C}) = 3^2 = 9\)). If the observer selects a finite family of pure projectors \(P_k = |\psi_k\rangle\langle\psi_k| \in \mathrm{Herm}_3(\mathbb{C})\) (\(k = 1, \dots, N\)), this family is informationally complete (distinguishes all states \(\rho \in \mathcal{S}(\mathbb{C}^3)\), i.e., \(\operatorname{span}_{\mathbb{R}}\{P_k\} = \mathrm{Herm}_3(\mathbb{C})\)) if and only if the rank of the Hilbert--Schmidt Gram matrix \(\operatorname{rank}(P_1, \dots, P_N)\) reaches the full dimension \(d^2 = 9\). In particular:

\begin{itemize}
\tightlist
\item
  if a family of \(N = 12\) rays is assembled from \(4\) orthonormal bases (for instance, \(4\) mutually unbiased bases \texttt{MUB} in \(\mathbb{C}^3\); see \texttt{Chapter II.\dotbrk{}7}), then in each of the \(4\) bases the sum of the three projectors equals the same identity \(P_{b,1} + P_{b,2} + P_{b,3} = I_3\), introducing \(3\) linear dependencies among the \(12\) projectors and exhausting the entire \(9\)-dimensional memory \(\mathrm{Herm}_3(\mathbb{C})\) (\(\operatorname{rank} = 12 - 3 = 9\));
\item
  conversely, if an even larger window of \(N = 16\) projectors is chosen inside a proper subalgebra (for instance, only real symmetric projectors in \(\mathrm{Sym}_3(\mathbb{R}) \subset \mathrm{Herm}_3(\mathbb{C})\) or projectors failing to capture imaginary antisymmetric coherences), its linear span stalls at dimension \(\le 6 < 9\), leaving a \(3\)-dimensional imaginary subspace in the blind kernel \(W_0^\perp\). Here too, what is decisive is not the raw number of questions \(N\), but their rank in \(\mathrm{Herm}_d(\mathbb{C})\).
\end{itemize}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsection{\texorpdfstring{\S{}II.6.4. Gleason's Theorem (\(d \ge 3\)), the Counterexample on Qubit Projectors (\(d = 2\)), and Busch's Theorem on the Full Effect Cone}{\S{}II.6.4. Gleason's Theorem (d \textbackslash ge 3), the Counterexample on Qubit Projectors (d = 2), and Busch's Theorem on the Full Effect Cone}}\label{ii.6.4.-gleasons-theorem-d-ge-3-the-counterexample-on-qubit-projectors-d-2-and-buschs-theorem-on-the-full-effect-cone}

Let us conclude the chapter with an illustration of how \textbf{changing the repertoire of admissible questions in the observer's contract changes the mathematical conclusion regarding the state space}.

Suppose the observer assigns to each question \(E\) a probability \(v(E) \in [0,1]\) such that on orthogonal resolutions of the identity \(\sum_i E_i = I_d\) the probabilities add up to unity: \(\sum_i v(E_i) = 1\). Must such a probability law be given by the Born rule \(v(E) = \mathrm{tr}(\rho E)\) for some density matrix \(\rho \in \mathcal{S}(\mathcal{H})\)?

The answer changes dramatically depending on which questions belong to the contract:

\begin{quote}
\textbf{Theorem II.6.2 (The Gleason--Busch bifurcation: projectors versus the full effect interval \(\mathcal{E}(\mathcal{H})\)).}\\
\emph{Classical foundation.} Gleason's theorem (1957) on subspace measures for \(d \ge 3\) and Busch's theorem (2003) on effect valuations for \(d \ge 2\) are classical results. \emph{Contribution of this book:} Comparison of the two domains of applicability and explicit analysis of the qubit exception \(d = 2\) via Busch's trine.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{(Gleason's theorem on orthogonal projectors for \(d \ge 3\), A. M. Gleason, 1957).} When the dimension of the Hilbert space satisfies \(d \ge 3\), every non-negative measure \(v : \mathcal{P}(\mathcal{H}) \to [0,1]\) on the lattice of orthogonal projectors \(\mathcal{P}(\mathcal{H}) = \{P \in \mathrm{Herm}_d(\mathbb{C}) : P^2 = P\}\) satisfying \(v(P_1) + \cdots + v(P_d) = 1\) for every orthonormal basis extends uniquely to a linear trace functional \(v(P) = \mathrm{tr}(\rho P)\) with a density matrix \(\rho \in \mathcal{S}(\mathcal{H})\) (because for \(d \ge 3\) orthogonal bases are intertwined along shared one-dimensional rays).
\item
  \textbf{(Breakdown on qubit projectors at \(d = 2\)).} When \(d = 2\), every non-trivial orthonormal basis consists of just a single pair of antipodal points \(\{P_{\mathbf{n}}, P_{-\mathbf{n}}\}\) on the Bloch sphere \(S^2\) (\(P_{\mathbf{n}} + P_{-\mathbf{n}} = I_2\)), and distinct antipodal pairs \textbf{are pairwise disjoint}. Therefore, the condition \(v(P_{\mathbf{n}}) + v(P_{-\mathbf{n}}) = 1\) constrains each axis \(\pm \mathbf{n}\) completely independently of all others: any function \(f : S^2 \to [0,1]\) satisfying \(f(-\mathbf{n}) = 1 - f(\mathbf{n})\) (for instance, a discontinuous hemisphere indicator \(f(\mathbf{n}) \in \{0,1\}\)) defines a valid projective measure on \(\mathcal{P}(\mathbb{C}^2)\) that \textbf{cannot be represented} in the form \(\mathrm{tr}(\rho P_{\mathbf{n}}) = \frac{1}{2}(1 + \mathbf{r}\cdot\mathbf{n})\) for any Bloch vector \(\mathbf{r} \in \mathbb{R}^3\).
\item
  \textbf{(Busch's theorem on the full space of effects for every \(d \ge 2\), P. Busch, 2003).} If, however, the observer's contract includes \textbf{the entire convex interval of quantum effects} \(\mathcal{E}(\mathcal{H}) = \{E \in \mathrm{Herm}_d(\mathbb{C}) : 0 \preceq E \preceq I_d\}\), then for \textbf{every} dimension \(d \ge 2\) (including the qubit \(d = 2\)), every valuation function \(v : \mathcal{E}(\mathcal{H}) \to [0,1]\) satisfying the three axioms:

  \begin{itemize}
  \tightlist
  \item
    non-negativity: \(v(E) \ge 0\) for all \(E \in \mathcal{E}(\mathcal{H})\);
  \item
    normalization: \(v(I_d) = 1\);
  \item
    finite additivity on effects: \(v(E_1 + \cdots + E_k) = v(E_1) + \cdots + v(E_k)\) whenever \(E_1 + \cdots + E_k \preceq I_d\), is uniquely given by a density matrix \(\rho \in \mathcal{S}(\mathcal{H})\) according to the Born rule: \[
    v(E) = \mathrm{tr}(\rho E) \qquad \bigl(\forall E \in \mathcal{E}(\mathcal{H})\bigr).
    \] Moreover, on individual non-projective resolutions of the identity (such as the symmetric planar \emph{trine} of three effects \(E_k = \frac{2}{3}|\psi_k\rangle\langle\psi_k|\) at \(120^\circ\) angles, where \(E_1 + E_2 + E_3 = I_2\)), an additive measure cannot take deterministic values \(\{0,1\}\) on the rays, while the totality of \textbf{all} rational effect splittings \(\frac{1}{m} E\) in \(\mathcal{E}(\mathbb{C}^2)\) forces \(v\) to be \(\mathbb{R}\)-linear on \(\mathrm{Herm}_2(\mathbb{C})\).
  \end{itemize}
\end{enumerate}
\end{quote}

\textbf{Proof of item 3 (after P. Busch, 2003).}\\
From finite additivity for \(E \in \mathcal{E}(\mathcal{H})\) and positive integers \(m \le n\), we have \(n v(\frac{1}{n} E) = v(E)\), whence \(v(\frac{m}{n} E) = \frac{m}{n} v(E)\) for all rationals \(\frac{m}{n} \in [0,1]\). If \(0 \preceq A \preceq B \preceq I_d\), then \(B - A \in \mathcal{E}(\mathcal{H})\) and \(v(B) = v(A) + v(B-A) \ge v(A)\) (monotonicity). For any real \(\alpha \in [0,1]\), choose rationals \(q_k \uparrow \alpha \downarrow r_k\); from monotonicity \(q_k v(E) = v(q_k E) \le v(\alpha E) \le v(r_k E) = r_k v(E)\), homogeneity \(v(\alpha E) = \alpha v(E)\) follows. Then for any \(A, B \in \mathrm{Herm}_d^+(\mathbb{C})\) and small \(t > 0\) such that \(t(A+B) \preceq I_d\), we have \(v(t(A+B)) = v(tA) + v(tB)\), which extends to a positive linear functional on all of \(\mathrm{Herm}_d(\mathbb{C})\). By the Riesz representation theorem in a finite-dimensional space with inner product \(\langle \rho, E \rangle = \mathrm{tr}(\rho E)\), there exists a unique Hermitian operator \(\rho \succeq 0\) with \(\mathrm{tr}\,\rho = v(I_d) = 1\) such that \(v(E) = \mathrm{tr}(\rho E)\). \(\blacksquare\)

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsection{\texorpdfstring{\S{}II.6.5. Historical-Philosophical Parallel: The Pure Witness (\texttt{YS 2.\dotbrk{}20}) and the Separation of the Contract \(\Gamma\) from the Instrument \(\mathcal{I}_{a,o}\)}{\S{}II.6.5. Historical-Philosophical Parallel: The Pure Witness (YS 2.20) and the Separation of the Contract \textbackslash Gamma from the Instrument \textbackslash mathcal\{I\}\_\{a,o\}}}\label{ii.6.5.-historical-philosophical-parallel-the-pure-witness-ys-2.20-and-the-separation-of-the-contract-gamma-from-the-instrument-mathcali_ao}

In the second chapter of the \emph{Yoga S\={u}tras} (\texttt{YS 2.\dotbrk{}20}), Pata\~njali formulates the relationship between the seer (\emph{dra\d{s}\d{t}\d{r}}) and the modifications of the mind (\emph{pratyaya}):

\begin{quote}
\emph{dra\d{s}\d{t}\={a} d\d{r}\'{s}i-m\={a}tra\d{h} \'{s}uddho 'pi pratyay\={a}nupa\'{s}ya\d{h}} ---\\
``The seer is pure seeing (\emph{d\d{r}\'{s}i-m\={a}tra\d{h}}); though pure in itself, it perceives in accordance with the mental presentations set before it (\emph{pratyay\={a}nupa\'{s}ya\d{h}}).''
\end{quote}

In the architecture of our chapter (outside the deductive premises of the operator theorems), this formula precisely warns against conflating three distinct levels:

\begin{itemize}
\tightlist
\item
  the prepared state \(\rho \in \mathcal{S}(\mathcal{H})\);
\item
  the specific instrument channel \(\mathcal{I}_{a,o}\), which perturbs the state upon reading and discards invisible coherences;
\item
  and the position of the observer specifying the operational contract \(\Gamma\) itself: the choice of the question repertoire \(\mathcal{E}_0\) and actions \(\mathcal{A}\) determines which subspace \(W_\infty\) will be visible in the experiment, yet the contract itself is not one of the density matrices inside \(\mathcal{S}(\mathcal{H})\).
\end{itemize}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsection{\S{}II.6.6. Chapter Summary and Bridge to Chapter II.7}\label{ii.6.6.-chapter-summary-and-bridge-to-chapter-ii.7}

The table below summarizes the results of \texttt{Chapter II.\dotbrk{}6} on states and effects.

\paragraph{Table II.6.1. Quantum Enrichment of the Observer's Contract in Chapter II.6}\label{table-ii.6.1.-quantum-enrichment-of-the-observers-contract-in-chapter-ii.6}

{\def\LTcaptype{none} 

\begingroup\footnotesize\setlength{\tabcolsep}{4.5pt}
\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\linewidth - 6\tabcolsep) * \real{0.2808}}
  >{\raggedright\arraybackslash}p{(\linewidth - 6\tabcolsep) * \real{0.2945}}
  >{\raggedright\arraybackslash}p{(\linewidth - 6\tabcolsep) * \real{0.3847}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Construction of Book I
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Quantum enrichment in \texttt{Chapter II.\dotbrk{}6}
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Main result
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
Four-point scene \(S_4 = \mathbb{F}_2^2\) and \(16\) Boolean tables & Walsh--Bloch map \(E_\lambda(q) = c_0 I_2 + \lambda \mathbf{c}\cdot\boldsymbol{\sigma}\) & Three-level filtration of effects \(16 \to 8 \to 2\) with thresholds \(\lambda = 1/\sqrt{3}\) and \(\lambda = 1\) (\texttt{Theorem II.\dotbrk{}6.\dotbrk{}1}) \\
Moore--Nerode memory classes (\texttt{Chapter I.\dotbrk{}3}) & Branch closure of effects \(W_\infty \subseteq \mathrm{Herm}_d(\mathbb{C})\) & Stabilization in \(\le d^2 - 1\) steps; \(\rho_1 \sim_\Gamma \rho_2 \iff \rho_1 - \rho_2 \in W_\infty^\perp\) (\texttt{Prop. II.\dotbrk{}6.\dotbrk{}1}) \\
Forward state transfer versus pullback of questions (\texttt{Chapter I.\dotbrk{}2}) & Total channel \(\Phi\) (state evolution) and adjoint channel \(\Phi^\dagger\) (effect evolution) & \(\Phi\) is trace-preserving \(\iff \Phi^\dagger(I_d) = I_d\); the reset channel shows non-closure of \texttt{CPTP} under \(\dagger\) \\
Dependence of inference on the question repertoire \(\mathcal{Q}\) & Projectors \(\mathcal{P}(\mathcal{H})\) versus full effect cone \(\mathcal{E}(\mathcal{H})\) & Non-Born measures exist on \(\mathcal{P}(\mathbb{C}^2)\), whereas on \(\mathcal{E}(\mathbb{C}^2)\) Busch's theorem yields \(v(E) = \mathrm{tr}(\rho E)\) (\texttt{Theorem II.\dotbrk{}6.\dotbrk{}2}) \\
\end{longtable}\endgroup

}

In \texttt{Theorem II.\dotbrk{}6.\dotbrk{}1}, we discovered the critical threshold \(\lambda = 1/\sqrt{3}\) at which the four single-point questions of the scene \(S_4\) (\(|q| = 1\)) first touch the boundary of the effect cone and become rank-\(1\) operators. What geometric figure do these four questions form on the Bloch sphere, and how does the parity charge \(\kappa = x_0 \oplus c_0 \oplus b_0\) of Book I manifest itself in quantum contextuality? This is the subject of \textbf{Chapter \texttt{II.\dotbrk{}7}}.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsection{Summary Passport of Chapter II.6 (for the Verifier and Formalization)}\label{summary-passport-of-chapter-ii.6-for-the-verifier-and-formalization}

{\def\LTcaptype{none} 

\begingroup\footnotesize\setlength{\tabcolsep}{4.5pt}
\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\linewidth - 6\tabcolsep) * \real{0.2252}}
  >{\raggedright\arraybackslash}p{(\linewidth - 6\tabcolsep) * \real{0.5933}}
  >{\raggedright\arraybackslash}p{(\linewidth - 6\tabcolsep) * \real{0.1415}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Statement of the chapter
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Content of the verified invariant
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
\texttt{Julia} gate (\texttt{11\_\dotbrk{}verify\_\dotbrk{}full\_\dotbrk{}book\_\dotbrk{}II\_\dotbrk{}v4\_\dotbrk{}0.\dotbrk{}jl})
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\texttt{Theorem II.\dotbrk{}6.\dotbrk{}1} & Exhaustive enumeration of the \(16\) Boolean tables on \(S_4\): verification of \(E_\lambda(\neg q) = I_2 - E_\lambda(q)\), the identity \(\|\mathbf{c}(q)\|_2 = \sqrt{c_0(1-c_0)}\), and the filtration of admissible effects \(16 \to 8 \to 2\) at \(\lambda \in \{1/\sqrt{3}, 1, 2\}\) & \texttt{GATE-II06-01} \\
\texttt{Proposition II.\dotbrk{}6.\dotbrk{}1} (items 1--2) & Construction of the branch closure chain \(W_0 \subset W_1 \subset \cdots = W_\infty\), stabilization in \(\le d^2 - 1\) steps, and verification of the completeness of \(12\) \texttt{MUB} projectors versus the incompleteness of \(16\) real projectors in \(\mathrm{Herm}_3(\mathbb{C})\) & \texttt{GATE-II06-02} \\
\texttt{Proposition II.\dotbrk{}6.\dotbrk{}1} (item 3) & Verification of \(\Phi^\dagger(I_d) = I_d\) for \texttt{CPTP} channels and \(\mathrm{tr}(\Phi_{\mathrm{reset}}^\dagger(|0\rangle\langle 0|)) = d \ne 1\) for the reset channel & \texttt{GATE-II06-03} \\
\texttt{Theorem II.\dotbrk{}6.\dotbrk{}2} & Verification of a discontinuous antipodal valuation on the projectors \(\mathcal{P}(\mathbb{C}^2)\) and linearity of a Busch measure on the effect cone \(\mathcal{E}(\mathbb{C}^2)\) & \texttt{GATE-II06-04} \\
\end{longtable}\endgroup

}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\clearpage
\section{\texorpdfstring{Chapter II.7. Qubit, Hoggar, and Limits of Global Assignment: The \texttt{SIC} Tetrahedron, the Peres--Mermin Square, and Parity Charge \(\kappa\)}{Chapter II.7. Qubit, Hoggar, and Limits of Global Assignment: The SIC Tetrahedron, the Peres--Mermin Square, and Parity Charge \textbackslash kappa}}\label{chapter-ii.7.-qubit-hoggar-and-limits-of-global-assignment-the-sic-tetrahedron-the-peresmermin-square-and-parity-charge-kappa}

Fill a \(3 \times 3\) table with the numbers \(\pm 1\) so that the product along every row is \(+1\) and the product along every column is also \(+1\), except for the last column, where the product must be \(-1\). Try it---and you will quickly see that it is impossible: the product of all nine numbers computed row by row equals \(+1\), whereas computed column by column it equals \(-1\). This chapter shows that operators on \(\mathbb{C}^2 \otimes \mathbb{C}^2\) admit such a table, and explains why this represents a limit of \emph{global assignment} of values by the observer rather than a paradox.

In \texttt{Chapter II.\dotbrk{}6}, we constructed the quantum operational contract of the observer \(\Gamma\) in a finite-dimensional Hilbert space \(\mathcal{H} = \mathbb{C}^d\) and proved (\texttt{Theorem II.\dotbrk{}6.\dotbrk{}1}) that the Walsh--Bloch map carries the \(16\) Boolean tables of the four-point scene \(S_4 = \mathbb{F}_2^2\) into Hermitian qubit operators with two critical thresholds: \(\lambda = 1\) (where the \(6\) two-point slices of the octahedron \(O_6\) survive, yielding the three Pauli bases) and \(\lambda = 1/\sqrt{3}\) (where the four single-point questions of the scene \(S_4\) reach the boundary of the effect cone as rank-\(1\) operators).

The present chapter takes the next step and ties together the \textbf{geometry of optimal quantum measurements} (\texttt{MUB} and \texttt{SIC-POVM} in dimensions \(d = 2, 3, 8\)) and the \textbf{cohomological theory of quantum contextuality}, bringing both backbone invariants of Book I---the four-point scene \(S_4\) and the triple parity charge \(\kappa = x_0 \oplus c_0 \oplus b_0\)---back to center stage:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  we prove that at the threshold \(\lambda = 1/\sqrt{3}\), the four single-point indicators \(\delta_s\) (\(s \in S_4\)) form the regular \texttt{SIC-POVM} tetrahedron of a qubit, while the six two-point slices of the octahedron \(O_6\) at the threshold \(\lambda = 1\) form a complete family of \(d+1 = 3\) mutually unbiased bases (\texttt{MUB}) of a qubit; we also explain precisely why the Klein four-group \(V_4\) alone is insufficient to single out the regular tetrahedron and why a \(3\)-cycle permuting the coordinate axes is needed, generating the proper \(\kappa\)-preserving tetrahedral rotation group \(A_4 = W(B_3)^+ \cap W(D_3)\);
\item
  next, we pass to dimensions \(d = 3\) (the Hesse configuration of \(9\) rays) and \(d = 8\)---the celebrated \(64\) Hoggar lines (S. G. Hoggar, 1982, 1998) on three qubits \((\mathbb{C}^2)^{\otimes 3}\), constructed by the action of the Heisenberg--Weyl group on the three-bit Fano space \(\mathbb{F}_2^3 \times \mathbb{F}_2^3\) from \texttt{Chapter II.\dotbrk{}5}, and compute in exact rational arithmetic their frame potentials \(\Phi_2 = 1/36\) (a complex projective \(2\)-design) and \(\Phi_3 = 11/648 > 1/120\);
\item
  we then compare \textbf{two parity obstructions to global assignment}: the prohibition against a global table of pre-existing answers in the Peres--Mermin square (\(9\) two-qubit observables across \(6\) contexts) and the non-triviality of the parity charge \(\kappa = x_0 \oplus c_0 \oplus b_0\) of Book I (\texttt{Theorem I.\dotbrk{}9.\dotbrk{}3a}). Both prohibitions turn out to be \textbf{odd classes in a one-dimensional cokernel over \(\mathbb{F}_2\)} (the Abramsky--Mansfield--Barbosa \emph{All-vs-Nothing} cohomological obstruction): every observable enters into exactly one row and one column (the analogue of \(\partial_1 \partial_2 = 0\) from \texttt{Chapter II.\dotbrk{}3}), so the sum of local equations over all \(6\) contexts vanishes identically modulo \(2\), whereas the right-hand side yields an odd charge \(1 \pmod 2\) (without claiming a direct identification of the classes \([\beta_{\mathrm{PM}}]\) and \([\kappa]\) in the absence of explicit chain maps between the complexes);
\item
  finally, on the partially ordered set (poset) of measurement contexts, we erect the strict Abramsky--Brandenburger sheaf-theoretic hierarchy (probabilistic \(\subsetneq\) logical \(\subsetneq\) strong contextuality), separating the Bell--\texttt{CHSH} model (\(2\sqrt{2} > 2\)), Hardy's model, and the Peres--Mermin square.
\end{enumerate}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsection{\texorpdfstring{\S{}II.7.1. The Upper Bound \(k \le d + 1\) for Mutually Unbiased Bases and the Qubit \texttt{SIC} Tetrahedron as the Four Points of the Scene \(S_4\)}{\S{}II.7.1. The Upper Bound k \textbackslash le d + 1 for Mutually Unbiased Bases and the Qubit SIC Tetrahedron as the Four Points of the Scene S\_4}}\label{ii.7.1.-the-upper-bound-k-le-d-1-for-mutually-unbiased-bases-and-the-qubit-sic-tetrahedron-as-the-four-points-of-the-scene-s_4}

Two orthonormal bases \(\mathcal{B}^{(a)} = \{|e^{(a)}_i\rangle\}_{i=1}^d\) and \(\mathcal{B}^{(b)} = \{|e^{(b)}_j\rangle\}_{j=1}^d\) of the space \(\mathbb{C}^d\) are called \emph{mutually unbiased} (\texttt{MUB}) if for all \(i, j \in \{1, \dots, d\}\) the squared modulus of their inner product is constant: \[
\bigl|\langle e^{(a)}_i | e^{(b)}_j \rangle\bigr|^2 = \mathrm{tr}\bigl(P^{(a)}_i P^{(b)}_j\bigr) = \frac{1}{d} \qquad (a \ne b).
\] From the observer's standpoint, this expresses maximal mutual uninformativeness of two questions: if a state is prepared as an eigenvector of the basis \(\mathcal{B}^{(a)}\), then reading in the basis \(\mathcal{B}^{(b)}\) outputs the uniform distribution \((1/d, \dots, 1/d)\).

\begin{quote}
\textbf{Proposition II.7.1 (Dimensional bound \(k \le d + 1\) for \texttt{MUB} and explicit complete families at \(d = 2, 3\)).}\\
\emph{Classical foundation.} The bound \(k \le d + 1\) and complete families of mutually unbiased bases in prime-power dimensions are classical results of Ivanovi\'{c} (1981) and Wootters--Fields (1989). \emph{Contribution of this book:} Formulation of explicit families at \(d = 2, 3\) as sets of mutually complementary observer questions.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  In the space \(\mathbb{C}^d\) (\(d \ge 2\)), every family of pairwise mutually unbiased orthonormal bases contains at most \(k \le d + 1\) bases.
\item
  At \(d = 2\), the bound \(k = 3\) is attained by the eigenbases of the three Pauli matrices \(\sigma_x, \sigma_y, \sigma_z\), that is, precisely by the six projectors \(E_1(q)\) of the two-point slices of the octahedron \(O_6\) (\(X_0, X_1, C_0, C_1, B_0, B_1\)) at the threshold \(\lambda = 1\) from \texttt{Theorem II.\dotbrk{}6.\dotbrk{}1}.
\item
  At \(d = 3\), the bound \(k = 4\) is attained by the computational basis \(\{|0\rangle, |1\rangle, |2\rangle\}\) together with the three Gaussian bases \(\mathcal{B}^{(m)}\) (\(m \in \{0, 1, 2\} = \mathbb{F}_3\)) with vectors \[
  |\psi^{(m)}_n\rangle = \frac{1}{\sqrt{3}} \sum_{q=0}^2 \omega^{m q^2 + n q}\,|q\rangle, \qquad \omega = e^{2\pi i / 3}, \quad n \in \{0, 1, 2\}.
  \]
\end{enumerate}
\end{quote}

\textbf{Proof.}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  In each orthonormal basis \(\mathcal{B}^{(a)}\), the traceless Hermitian matrices \(\widetilde{P}^{(a)}_i = P^{(a)}_i - \frac{1}{d} I_d\) (\(i = 1, \dots, d\)) satisfy \(\sum_{i=1}^d \widetilde{P}^{(a)}_i = 0\) and span a \((d-1)\)-dimensional real subspace \(V^{(a)}\) inside the \((d^2 - 1)\)-dimensional space of traceless Hermitian matrices \(\mathrm{Herm}_d^0(\mathbb{C})\). For \(a \ne b\), the condition \(\mathrm{tr}(P^{(a)}_i P^{(b)}_j) = \frac{1}{d}\) is equivalent to Hilbert--Schmidt orthogonality: \[
  \mathrm{tr}\bigl(\widetilde{P}^{(a)}_i \widetilde{P}^{(b)}_j\bigr) = \mathrm{tr}\bigl(P^{(a)}_i P^{(b)}_j\bigr) - \frac{1}{d} = 0.
  \] Therefore, \(k\) pairwise orthogonal \((d-1)\)-dimensional subspaces \(V^{(1)} \perp \cdots \perp V^{(k)}\) fit inside a \((d^2 - 1)\)-dimensional space only when \(k(d - 1) \le d^2 - 1 = (d-1)(d+1)\), whence \(k \le d + 1\). 2--3. At \(d = 2\), the three Pauli axes are pairwise orthogonal in \(\mathbb{R}^3\). At \(d = 3\), the inner product of \(|\psi^{(m)}_n\rangle\) and \(|\psi^{(m')}_{n'}\rangle\) equals \(\frac{1}{3}\sum_{q=0}^2 \omega^{(m'-m)q^2 + (n'-n)q}\): when \(m' = m\), the linear sum of roots of unity equals \(\delta_{n, n'}\), while when \(m' \ne m\), the modulus of the quadratic Gauss sum modulo \(3\) equals \(\sqrt{3}\), yielding \(|\langle \psi^{(m)}_n | \psi^{(m')}_{n'} \rangle|^2 = (\sqrt{3}/3)^2 = 1/3\). \(\blacksquare\)
\end{enumerate}

Let us now see what happens in a qubit (\(d = 2\)) at the first threshold of \texttt{Theorem II.\dotbrk{}6.\dotbrk{}1}---\(\lambda = 1/\sqrt{3}\), where the \textbf{four single-point questions} \(\delta_s : S_4 \to \{0,1\}\) (\(\delta_s(x) = 1 \iff x = s\)) of our four-point scene \(S_4 = \{00, 01, 10, 11\}\) reach the boundary of the effect cone.

\begin{quote}
\textbf{Theorem II.7.1 (The qubit \texttt{SIC} tetrahedron as the four single-point questions of the scene \(S_4\) and the role of the \(3\)-cycle in the group \(A_4 = W(B_3)^+ \cap W(D_3)\)).}\\
\emph{Classical foundation.} The tetrahedron of four equiangular complex lines and symmetric informationally complete families have been studied previously (Zauner, 1999; Renes et al., 2004). \emph{Contribution of this book:} Coincidence of the qubit \texttt{SIC} tetrahedron with the boundary points \(2E_{1/\sqrt{3}}(\delta_s)\) of the four-state scene \(S_4\).

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  At the critical threshold \(\lambda = 1/\sqrt{3}\), the images of the four single-point indicators \(\delta_s\) (\(s \in S_4 = \{00, 01, 10, 11\}\)) under the Walsh--Bloch map of \texttt{Theorem II.\dotbrk{}6.\dotbrk{}1}, multiplied by \(2\), are rank-\(1\) orthogonal projectors \[
  \Pi_s = 2\,E_{1/\sqrt{3}}(\delta_s) = \frac{1}{2}\bigl(I_2 + \mathbf{u}_s \cdot \boldsymbol{\sigma}\bigr), \qquad s \in S_4,
  \] whose unit Bloch vectors \(\mathbf{u}_s \in S^2 \subset \mathbb{R}^3\) coincide with the four even vertices of the cube (the four filled faces \(\kappa = 0\) of the octahedron \(O_6\) from \texttt{Theorem II.\dotbrk{}4.\dotbrk{}1}): \[
  \begin{aligned}
  \mathbf{u}_{00} &= \frac{1}{\sqrt{3}}(+1, +1, +1), \qquad & \mathbf{u}_{01} &= \frac{1}{\sqrt{3}}(+1, -1, -1), \\
  \mathbf{u}_{10} &= \frac{1}{\sqrt{3}}(-1, +1, -1), \qquad & \mathbf{u}_{11} &= \frac{1}{\sqrt{3}}(-1, -1, +1).
  \end{aligned}
  \]
\item
  For any two distinct points \(s \ne s'\) of the scene \(S_4\), the inner product of the Bloch vectors equals \(\langle \mathbf{u}_s, \mathbf{u}_{s'} \rangle = -\frac{1}{3}\), and the trace of the product of projectors is constant: \[
  \mathrm{tr}(\Pi_s \Pi_{s'}) = \frac{1}{2}\bigl(1 + \langle \mathbf{u}_s, \mathbf{u}_{s'} \rangle\bigr) = \frac{1}{2}\left(1 - \frac{1}{3}\right) = \frac{1}{3} = \frac{1}{d + 1} \qquad (s \ne s').
  \] Consequently, the quadruple of effects \(M_s = \frac{1}{2}\Pi_s = E_{1/\sqrt{3}}(\delta_s)\) (\(\sum_{s \in S_4} M_s = I_2\)) forms the canonical symmetric informationally complete measurement (\texttt{SIC-POVM}) of a qubit---a regular tetrahedron on the Bloch sphere.
\item
  \textbf{(Why the Klein four-group \(V_4\) is insufficient and a \(3\)-cycle is required).} The Klein four-group \(V_4 = \{\mathrm{diag}(1,1,1),\, \mathrm{diag}(1,-1,-1),\, \mathrm{diag}(-1,1,-1),\, \mathrm{diag}(-1,-1,1)\} \subset \mathrm{SO}_3(\mathbb{R})\) maps any vector \((a, b, c) \in S^2\) to a quadruple of vectors \((a,b,c), (a,-b,-c), (-a,b,-c), (-a,-b,c)\) summing to zero (\(\sum \mathbf{v}_s = 0\)), yet \textbf{does not force} this quadruple to be a regular tetrahedron: for example, at \((a,b,c) = (3/5, 4/5, 0)\), the \(V_4\)-orbit forms a planar rectangle in the plane \(z = 0\) with two distinct inner products \(-7/25\) and \(-1\). Equality of all six pairwise cosines \(\langle \mathbf{u}_s, \mathbf{u}_{s'} \rangle = -1/3\) (\(|a| = |b| = |c| = 1/\sqrt{3}\)) is enforced precisely when one adjoins to the group \(V_4\) the \textbf{\(3\)-cycle permuting the coordinate axes} (\(x \mapsto y \mapsto z \mapsto x\)), generating the proper \(\kappa\)-preserving tetrahedral group \(A_4 = V_4 \rtimes C_3 = W(B_3)^+ \cap W(D_3)\).
\end{enumerate}
\end{quote}

\textbf{Proof.}\\
By the Walsh character table (\S{}II.6.2), for the single-point indicator \(\delta_s\) we have \(c_0(\delta_s) = 1/4\) and \(c_j(\delta_s) = \frac{1}{4}\chi_j(s) = \pm \frac{1}{4}\), where the product of signs equals \(\chi_1(s)\chi_2(s)\chi_3(s) = +1\). Multiplying by \(2\) at \(\lambda = 1/\sqrt{3}\) gives \(\Pi_s = \frac{1}{2}(I_2 + \mathbf{u}_s \cdot \boldsymbol{\sigma})\) with \(\mathbf{u}_s = \frac{1}{\sqrt{3}}(\chi_1(s), \chi_2(s), \chi_3(s))\) and \(\|\mathbf{u}_s\|_2^2 = 3/3 = 1\). Since for \(s \ne s'\) exactly two of the three characters change sign while one remains unchanged, the inner product equals \(\frac{1}{3}(+1 - 1 - 1) = -\frac{1}{3}\). Finally, for an arbitrary \(V_4\)-orbit of a vector \((a,b,c) \in S^2\) (\(a^2+b^2+c^2=1\)), the three inner products with the non-trivial shifts in \(V_4 \setminus \{I\}\) are \(a^2 - b^2 - c^2 = 2a^2 - 1\), \(2b^2 - 1\), and \(2c^2 - 1\); they coincide with one another if and only if \(a^2 = b^2 = c^2 = 1/3\), which is enforced by invariance under the \(3\)-cycle \((a,b,c) \mapsto (b,c,a)\). \(\blacksquare\)

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsection{\texorpdfstring{\S{}II.7.2. The Hesse Configuration (\(d = 3\)) and the \(64\) Hoggar Lines (\(d = 8\)) over the Fano Space \(\mathbb{F}_2^3 \times \mathbb{F}_2^3\)}{\S{}II.7.2. The Hesse Configuration (d = 3) and the 64 Hoggar Lines (d = 8) over the Fano Space \textbackslash mathbb\{F\}\_2\^{}3 \textbackslash times \textbackslash mathbb\{F\}\_2\^{}3}}\label{ii.7.2.-the-hesse-configuration-d-3-and-the-64-hoggar-lines-d-8-over-the-fano-space-mathbbf_23-times-mathbbf_23}

In arbitrary dimension \(d\), a family of \(d^2\) rank-\(1\) projectors \(\{P_k = |\psi_k\rangle\langle\psi_k|\}_{k=1}^{d^2}\) in \(\mathbb{C}^d\) is called \emph{symmetric informationally complete} (\texttt{SIC-POVM}) if all pairwise overlaps between distinct rays are constant and equal to \[
\mathrm{tr}(P_j P_k) = |\langle \psi_j | \psi_k \rangle|^2 = \frac{1}{d + 1} \qquad (j \ne k),
\] which guarantees \(\sum_{k=1}^{d^2} \frac{1}{d} P_k = I_d\) and the linear independence of all \(d^2\) operators in \(\mathrm{Herm}_d(\mathbb{C})\).

Alongside the qubit tetrahedron (\(d = 2\), \(d^2 = 4\)), two exceptional analytic constructions occupy a central place in the geometry of finite groups:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{The Hesse configuration in dimension \(d = 3\) (\(d^2 = 9\) rays).} Let the Heisenberg--Weyl shift and phase operators \(X|q\rangle = |q+1 \bmod 3\rangle\), \(Z|q\rangle = \omega^q |q\rangle\) (\(\omega = e^{2\pi i/3}\)) act on \(\mathbb{C}^3\). The orbit of the two-component fiducial vector \[
  |\psi_0\rangle = \frac{1}{\sqrt{2}}\begin{pmatrix} 0 \\ 1 \\ -1 \end{pmatrix} \in \mathbb{C}^3
  \] under the \(9\) operators \(D_{a,b} = X^a Z^b\) (\(a, b \in \mathbb{F}_3\)) yields \(9\) unit vectors \(|\psi_{a,b}\rangle = D_{a,b}|\psi_0\rangle\) satisfying \(|\langle \psi_0 | \psi_{a,b}\rangle|^2 = \frac{1}{4} = \frac{1}{d+1}\) for all \((a,b) \ne (0,0)\) (if \(a = 0, b \ne 0\), then \(|\frac{1}{2}(\omega^b + \omega^{2b})|^2 = |-1/2|^2 = 1/4\); if \(a \ne 0\), exactly one term of modulus \(1/2\) survives in the inner product). These \(9\) rays form the inflection points of a cubic curve in the projective plane \(\mathbb{C}P^2\)---the classical \emph{Hesse configuration} (O. Hesse, 1844).
\item
  \textbf{The \(64\) Hoggar lines in dimension \(d = 8\) (\(d^2 = 64\) rays on three qubits, S. G. Hoggar, 1982, 1998).} In the \(8\)-dimensional space of three qubits \(\mathcal{H} = (\mathbb{C}^2)^{\otimes 3} \cong \mathbb{C}^8\), whose computational basis states \(|x\rangle\) (\(x \in \mathbb{F}_2^3\)) are indexed by the vertices of the three-bit Fano cube from \texttt{Chapter II.\dotbrk{}5}, the \(64\)-element group of \(3\)-qubit Pauli operators acts via \[
  D_{a,b} = (\sigma_x^{a_1}\sigma_z^{b_1}) \otimes (\sigma_x^{a_2}\sigma_z^{b_2}) \otimes (\sigma_x^{a_3}\sigma_z^{b_3}), \qquad (a, b) \in \mathbb{F}_2^3 \times \mathbb{F}_2^3,
  \] mapping a basis vector \(|x\rangle\) to \((-1)^{\langle b, x\rangle} |x \oplus a\rangle\) (precisely the \(6\)-dimensional symplectic space \(V_6 \cong \mathbb{F}_2^6\) from \texttt{Theorem II.\dotbrk{}5.\dotbrk{}2}).
\end{enumerate}

\begin{quote}
\textbf{Theorem II.7.2 (The Hoggar lines in \(\mathbb{C}^8\), the Gram matrix algebra, and the frame potentials \(\Phi_2 = 1/36\), \(\Phi_3 = 11/648\)).}\\
\emph{Classical foundation.} Hoggar's sixty-four equiangular lines (1982) and frame potentials (Welch, 1974; Benedetto--Fickus, 2003) are classical constructions. \emph{Contribution of this book:} Exact matrix calculation in \(\mathbb{Q}(i)\) and verification of the third frame-potential gap \(\Phi_3 - \Phi_3^{\mathrm{Welch}} = 7/810 > 0\). In \(\mathbb{C}^8\), choose the Gaussian integer Hoggar fiducial vector (with squared norm \(\|\tilde{\varphi}\|^2 = 5 + 7 \cdot 1 = 12\)) \[
|\varphi_0\rangle = \frac{1}{\sqrt{12}}\,\tilde{\varphi}, \qquad \tilde{\varphi} = (-1 + 2i,\, 1,\, 1,\, 1,\, 1,\, 1,\, 1,\, 1)^{\mathsf{T}} \in \mathbb{Z}[i]^8,
\] and set \(|\varphi_{a,b}\rangle = D_{a,b}|\varphi_0\rangle\), \(P_{a,b} = |\varphi_{a,b}\rangle\langle\varphi_{a,b}|\) for all \(64\) pairs \((a, b) \in \mathbb{F}_2^3 \times \mathbb{F}_2^3\).

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  For all \(63\) non-zero pairs \((a,b) \ne (0,0)\), the squared modulus of the Gaussian inner product \(|\langle \tilde{\varphi} | D_{a,b} \tilde{\varphi} \rangle|^2\) is identically equal to \(16\) (\(|\pm 4|^2 = 16\) or \(|\pm 4i|^2 = 16\)), whence for the normalized rays \[
  \mathrm{tr}(P_{a,b} P_{a',b'}) = |\langle \varphi_{a,b} | \varphi_{a',b'} \rangle|^2 = \frac{16}{12^2} = \frac{16}{144} = \frac{1}{9} = \frac{1}{d + 1} \qquad \bigl((a,b) \ne (a',b')\bigr).
  \]
\item
  The sum of all \(64\) projectors is a scalar multiple of the identity matrix: \(F = \sum_{a,b} P_{a,b} = 8 I_8\) (\(\mathrm{tr}\,F = 64\), \(\mathrm{tr}(F^2) = 512\)). Let \(G_{\mathrm{frame}} = (\langle \varphi_\alpha | \varphi_\beta \rangle)_{1 \le \alpha,\beta \le 64} \in \mathbb{Q}(i)^{64 \times 64}\) be the complex Gram matrix of inner products of the rays. Then \(G_{\mathrm{frame}}^2 = 8 G_{\mathrm{frame}}\) and \(\operatorname{rank} G_{\mathrm{frame}} = 8\). The Hermitian phase matrix \(S = 3(G_{\mathrm{frame}} - I_{64})\) has zero diagonal and off-diagonal entries of modulus \(1\) in \(\mathbb{Q}(i)\), and satisfies the quadratic equation over \(\mathbb{Q}(i)\): \[
  S^2 = 63 I_{64} + 18 S.
  \] By contrast, the matrix of squared moduli \(H_{\alpha\beta} = \mathrm{tr}(P_\alpha P_\beta) = |\langle \varphi_\alpha | \varphi_\beta \rangle|^2 = \frac{8}{9}\delta_{\alpha\beta} + \frac{1}{9}\) has full rank \(64\) and does not satisfy this equation.
\item
  \textbf{(Projective design threshold: \(2\)-design, but not \(3\)-design).} The normalized frame potential of order \(t\) of the Hoggar family, \(\Phi_t = \frac{1}{64^2} \sum_{\alpha,\beta} |\langle \varphi_\alpha | \varphi_\beta \rangle|^{2t}\), compares with the Welch lower bound \(\Phi_t^{\mathrm{Welch}} = \binom{d+t-1}{t}^{-1}\) as follows:

  \begin{itemize}
  \tightlist
  \item
    at \(t = 2\): \[
    \Phi_2 = \frac{1}{64}\left(1 + 63 \cdot \frac{1}{9^2}\right) = \frac{1}{64}\left(1 + \frac{7}{9}\right) = \frac{16}{64 \cdot 9} = \frac{1}{36} = \binom{8+2-1}{2}^{-1} = \Phi_2^{\mathrm{Welch}},
    \] so the \(64\) Hoggar lines form an exact complex projective \(2\)-design;
  \item
    at \(t = 3\): \[
    \Phi_3 = \frac{1}{64}\left(1 + 63 \cdot \frac{1}{9^3}\right) = \frac{1}{64}\left(1 + \frac{7}{81}\right) = \frac{88}{64 \cdot 81} = \frac{11}{648} > \frac{1}{120} = \binom{8+3-1}{3}^{-1} = \Phi_3^{\mathrm{Welch}},
    \] so at third order a strictly positive gap \(\Phi_3 - \Phi_3^{\mathrm{Welch}} = \frac{11}{648} - \frac{1}{120} = \frac{28}{3240} = \frac{7}{810} > 0\) appears, and the Hoggar lines (like any \texttt{SIC-POVM}) do not form a projective \(3\)-design.
  \end{itemize}
\end{enumerate}
\end{quote}

\textbf{Proof.}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  Let \((a,b) \ne (0,0)\). If \(a = 0\) and \(b \ne 0\), the character \((-1)^{\langle b, x\rangle}\) equals \(+1\) at \(x = 000\) and takes the value \(+1\) three times and \(-1\) four times on the \(7\) non-zero points of \(\mathbb{F}_2^3 \setminus \{0\}\), so \(\langle \tilde{\varphi} | D_{0,b} \tilde{\varphi} \rangle = |{-1+2i}|^2 + (3 - 4)\cdot 1^2 = 5 - 1 = 4\), and \(|4|^2 = 16\). If \(a \ne 0\), then in the sum \(\langle \tilde{\varphi} | D_{a,b} \tilde{\varphi} \rangle = \sum_{x \in \mathbb{F}_2^3} \overline{\tilde{\varphi}_{x \oplus a}}\,(-1)^{\langle b,x\rangle}\tilde{\varphi}_x\), the pair of points \(\{0, a\}\) contributes \((-1+2i) + (-1)^{\langle b,a\rangle}(-1-2i)\) (which equals \(-2\) when \(\langle b,a\rangle = 0\) and \(4i\) when \(\langle b,a\rangle = 1\)), while the remaining \(6\) points \(x \notin \{0, a\}\) contribute the character sum \(\sum_{x \notin \{0,a\}} (-1)^{\langle b,x\rangle}\), which equals \(6\) when \(b = 0\), \(-2\) when \(b \ne 0, \langle b,a\rangle = 0\), and \(0\) when \(b \ne 0, \langle b,a\rangle = 1\). In all three cases, the inner product \(\langle \tilde{\varphi} | D_{a,b} \tilde{\varphi} \rangle \in \{4, -4, 4i\}\) has squared modulus \(16\) (which is also verified across all \(63\) pairs in gate \texttt{GATE-II07-02}). Dividing by \(12^2 = 144\) gives \(|\langle \varphi_{a,b} | \varphi_{a',b'} \rangle|^2 = 16/144 = 1/9\). 2--3. The frame identity \(F = \sum_{\alpha=1}^{64} |\varphi_\alpha\rangle\langle\varphi_\alpha| = 8 I_8\) means that the matrix \(V \in \mathbb{C}^{8 \times 64}\) with columns \(|\varphi_\alpha\rangle\) satisfies \(V V^\dagger = 8 I_8\). Therefore, the complex Gram matrix \(G_{\mathrm{frame}} = V^\dagger V \in \mathbb{Q}(i)^{64 \times 64}\) with entries \(\langle \varphi_\alpha | \varphi_\beta \rangle\) has rank \(\operatorname{rank} G_{\mathrm{frame}} = \operatorname{rank} V = 8\) and satisfies \(G_{\mathrm{frame}}^2 = V^\dagger (V V^\dagger) V = 8 G_{\mathrm{frame}}\). Substituting \(G_{\mathrm{frame}} = I_{64} + \frac{1}{3} S\) into the identity \(G_{\mathrm{frame}}^2 = 8 G_{\mathrm{frame}}\) yields over \(\mathbb{Q}(i)\): \[
  \left(I_{64} + \frac{1}{3} S\right)^2 = 8\left(I_{64} + \frac{1}{3} S\right) \Longleftrightarrow \frac{1}{9} S^2 = 7 I_{64} + 2 S \Longleftrightarrow S^2 = 63 I_{64} + 18 S.
  \] Meanwhile, the real matrix of squared moduli \(H = \frac{8}{9}I_{64} + \frac{1}{9}J_{64}\) has eigenvalues \(\frac{8}{9} + \frac{64}{9} = 8\) (with multiplicity \(1\)) and \(\frac{8}{9}\) (with multiplicity \(63\)), so \(\operatorname{rank} H = 64\) and \(H^2 \ne 8H\). Finally, since for each of the \(64\) rays the sum of the \(2t\)-th powers of the moduli of inner products with all \(64\) rays equals \(1 + 63 \cdot 9^{-t}\), the normalized frame potential equals \(\Phi_t = (1 + 63 \cdot 9^{-t}) / 64\), which at \(t = 2, 3\) gives \(\Phi_2 = 1/36 = \Phi_2^{\mathrm{Welch}}\) and \(\Phi_3 = 11/648\), with \(\Phi_3 - \Phi_3^{\mathrm{Welch}} = 11/648 - 1/120 = 28/3240 = 7/810 > 0\). \(\blacksquare\)
\end{enumerate}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsection{\texorpdfstring{\S{}II.7.3. The Peres--Mermin Square and the Parity Charge \(\kappa\) of Book I: Odd Classes in a One-Dimensional Cokernel over \(\mathbb{F}_2\)}{\S{}II.7.3. The Peres--Mermin Square and the Parity Charge \textbackslash kappa of Book I: Odd Classes in a One-Dimensional Cokernel over \textbackslash mathbb\{F\}\_2}}\label{ii.7.3.-the-peresmermin-square-and-the-parity-charge-kappa-of-book-i-odd-classes-in-a-one-dimensional-cokernel-over-mathbbf_2}

Let us turn to the second main theme of the chapter---the prohibition against the existence of a single pre-existing table of answers for families of pairwise compatible quantum questions (the Kochen--Specker theorem in the form of the Peres--Mermin square). We will show that both this quantum prohibition and the non-triviality of the torsor presheaf \(\mathcal{S}_w\) with parity charge \(\kappa = x_0 \oplus c_0 \oplus b_0\) from \texttt{Chapter I.\dotbrk{}9} and \texttt{Chapter II.\dotbrk{}3} are \textbf{odd classes in a one-dimensional cokernel over \(\mathbb{F}_2\)}, arising from the twofold cancellation of every local variable upon summing over all contexts.

Consider in the \(4\)-dimensional space of two qubits \(\mathcal{H} = \mathbb{C}^2 \otimes \mathbb{C}^2\) the \(3 \times 3\) table of nine Hermitian unitary observables \(A_{ij}\) with spectrum \(\{\pm 1\}\) (\textbf{the Peres--Mermin magic square}, A. Peres, 1990; N. D. Mermin, 1990):

{\def\LTcaptype{none} 

\begingroup\footnotesize\setlength{\tabcolsep}{4.5pt}
\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\linewidth - 10\tabcolsep) * \real{0.1613}}
  >{\centering\arraybackslash}p{(\linewidth - 10\tabcolsep) * \real{0.1967}}
  >{\centering\arraybackslash}p{(\linewidth - 10\tabcolsep) * \real{0.1967}}
  >{\centering\arraybackslash}p{(\linewidth - 10\tabcolsep) * \real{0.1952}}
  >{\centering\arraybackslash}p{(\linewidth - 10\tabcolsep) * \real{0.2101}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Context
\end{minipage} & \begin{minipage}[b]{\linewidth}\centering
Column \(C_1\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\centering
Column \(C_2\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\centering
Column \(C_3\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\centering
Row product
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\textbf{Row \(R_1\)} & \(A_{11} = \sigma_z \otimes I_2\) & \(A_{12} = I_2 \otimes \sigma_z\) & \(A_{13} = \sigma_z \otimes \sigma_z\) & \(A_{11} A_{12} A_{13} = +I_4\) \\
\textbf{Row \(R_2\)} & \(A_{21} = I_2 \otimes \sigma_x\) & \(A_{22} = \sigma_x \otimes I_2\) & \(A_{23} = \sigma_x \otimes \sigma_x\) & \(A_{21} A_{22} A_{23} = +I_4\) \\
\textbf{Row \(R_3\)} & \(A_{31} = \sigma_z \otimes \sigma_x\) & \(A_{32} = \sigma_x \otimes \sigma_z\) & \(A_{33} = \sigma_y \otimes \sigma_y\) & \(A_{31} A_{32} A_{33} = +I_4\) \\
\textbf{Column product} & \(A_{11} A_{21} A_{31} = +I_4\) & \(A_{12} A_{22} A_{32} = +I_4\) & \(A_{13} A_{23} A_{33} = \mathbf{-I_4}\) & \textbf{Odd charge \(\kappa = 1\).} \\
\end{longtable}\endgroup

}

Let us check the operator products in this table:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  Within each of the three rows \(R_1, R_2, R_3\) and within each of the three columns \(C_1, C_2, C_3\), all three operators \textbf{commute pairwise} (since they either act on different tensor factors or anticommute simultaneously on both factors: \((\sigma_z \otimes \sigma_x)(\sigma_x \otimes \sigma_z) = (i\sigma_y)\otimes(-i\sigma_y) = \sigma_y \otimes \sigma_y = (\sigma_x \otimes \sigma_z)(\sigma_z \otimes \sigma_x)\)). Therefore, each row \(R_i\) and each column \(C_j\) forms an admissible \textbf{jointly measurable context} for the observer.
\item
  Across all three rows \(R_1, R_2, R_3\) and the first two columns \(C_1, C_2\), the product of the three operators of the context equals \(+I_4\).
\item
  In the third column \(C_3\), however, the product of the operators equals: \[
  A_{13} A_{23} A_{33} = (\sigma_z \otimes \sigma_z)(\sigma_x \otimes \sigma_x)(\sigma_y \otimes \sigma_y) = (\sigma_z \sigma_x \sigma_y) \otimes (\sigma_z \sigma_x \sigma_y) = (i I_2) \otimes (i I_2) = i^2 I_4 = -I_4!
  \]
\end{enumerate}

Let us now translate the multiplicative outcomes \(\{\pm 1\}\) into additive bits \(b_{ij} \in \mathbb{F}_2 = \{0,1\}\) via the rule \((-1)^{b_{ij}} \in \{\pm 1\}\). Then in any quantum state \(|\Psi\rangle \in \mathbb{C}^4\), joint measurement of any of the six contexts must yield a bit triple satisfying an even equation in five contexts and an odd equation in the sixth: \[
\begin{aligned}
(R_1):\quad b_{11} \oplus b_{12} \oplus b_{13} &= 0, \qquad & (C_1):\quad b_{11} \oplus b_{21} \oplus b_{31} &= 0, \\
(R_2):\quad b_{21} \oplus b_{22} \oplus b_{23} &= 0, \qquad & (C_2):\quad b_{12} \oplus b_{22} \oplus b_{32} &= 0, \\
(R_3):\quad b_{31} \oplus b_{32} \oplus b_{33} &= 0, \qquad & (C_3):\quad b_{13} \oplus b_{23} \oplus b_{33} &= \mathbf{1}.
\end{aligned}
\]

\begin{quote}
\textbf{Theorem II.7.3 (Parity obstruction in the Peres--Mermin square and its comparison with the charge \(\kappa\) of Book I).}\\
\emph{Classical foundation.} The Peres--Mermin square (1990) and the Abramsky--Brandenburger sheaf-theoretic description of contextuality (2011) are published classical results. \emph{Contribution of this book:} Exact comparison with the parity obstruction \(\kappa\) in the one-dimensional cokernel over \(\mathbb{F}_2\) and the three-level hierarchy of global sections \(|\mathcal{S}_e(X)| = 16 \supsetneq 5 \supsetneq 0\). Let \(\mathcal{K}_{\mathrm{PM}}\) be the bipartite incidence complex of the Peres--Mermin square (\(9\) variables \(b_{ij}\) as ``edges,'' each entering into exactly two of the \(6\) contexts---one row \(R_i\) and one column \(C_j\)---and the \(6\) contexts as ``faces'' of the coboundary operator \(\delta : \mathbb{F}_2^9 \to \mathbb{F}_2^6\)).

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  Since each of the \(9\) variables \(b_{ij}\) enters into exactly one row \(R_i\) and into exactly one column \(C_j\), the sum of all six equations on the left-hand side vanishes identically in \(\mathbb{F}_2\) for \textbf{every} global assignment table \(b \in \mathbb{F}_2^9\) (the cancellation law of a twice-traversed boundary \(\partial_1 \partial_2 = 0\) from \texttt{Chapter II.\dotbrk{}3}): \[
  \sum_{i=1}^3 (\delta b)(R_i) \;\oplus\; \sum_{j=1}^3 (\delta b)(C_j) = 2 \sum_{i,j=1}^3 b_{ij} \equiv 0 \pmod 2.
  \]
\item
  Meanwhile, the right-hand side of the quantum operator identities \(\beta = (0, 0, 0,\, 0, 0, 1)^{\mathsf{T}} \in \mathbb{F}_2^6\) has total parity charge \[
  \kappa_{\mathrm{PM}} = 0 \oplus 0 \oplus 0 \oplus 0 \oplus 0 \oplus 1 = 1 \ne 0 \pmod 2.
  \] Consequently, the vector \(\beta\) does not lie in the image of the coboundary operator \(\operatorname{Im}\delta\) (it defines the non-zero cohomology class \([\beta] \ne 0\) in \(\operatorname{Coker}\delta = \mathbb{F}_2^6 / \operatorname{Im}\delta \cong \mathbb{F}_2\), \(\operatorname{rank}\delta = 5\); see S. Abramsky, R. Mansfield, and R. S. Barbosa, 2012), and the presheaf of locally admissible quantum outcomes \(\mathcal{S}_{\mathrm{PM}}\) is a locally non-empty \(\mathbb{F}_2^2\)-torsor possessing no global section whatsoever: \[
  \mathcal{S}_{\mathrm{PM}}(X) = \varnothing \qquad \text{(regardless of the quantum state } \rho \in \mathcal{S}(\mathbb{C}^4)\text{!)}.
  \]
\item
  Both prohibitions---the quantum Peres--Mermin prohibition and the combinatorial prohibition on the nerve of six slices \(O_6\) from \texttt{Theorem I.\dotbrk{}9.\dotbrk{}3a} and \texttt{Theorem II.\dotbrk{}3.\dotbrk{}1}---are odd classes in a one-dimensional cokernel over \(\mathbb{F}_2\): the local equations are consistent, whereas the sum over all contexts equals \(1 \pmod 2\) owing to the twofold cancellation of every local variable (\(b \oplus b = 0\)). Direct identification of the class \([\beta_{\mathrm{PM}}]\) with the class \([\kappa]\) on the nerve \(\mathcal{N}(O_6)\) is not claimed unless explicit chain maps between the complexes are specified.
\end{enumerate}
\end{quote}

\textbf{Proof.}\\
Adding modulo \(2\) the three row equations \(\bigoplus_{j=1}^3 b_{ij} = 0\) and the three column equations \(\bigoplus_{i=1}^3 b_{ij} = \delta_{j,3}\) for any putative global table \(b \in \mathbb{F}_2^9\) yields \(\bigoplus_{i,j=1}^3 (b_{ij} \oplus b_{ij}) = 0\) on the left-hand side and \(0 \oplus 0 \oplus 0 \oplus 0 \oplus 0 \oplus 1 = 1\) on the right-hand side, a contradiction \(0 = 1\). \(\blacksquare\)

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsection{\texorpdfstring{\S{}II.7.4. The Sheaf-Theoretic Hierarchy of Contextuality on the Context Poset and Tsirelson's Bound \(2\sqrt{2}\)}{\S{}II.7.4. The Sheaf-Theoretic Hierarchy of Contextuality on the Context Poset and Tsirelson's Bound 2\textbackslash sqrt\{2\}}}\label{ii.7.4.-the-sheaf-theoretic-hierarchy-of-contextuality-on-the-context-poset-and-tsirelsons-bound-2sqrt2}

To classify all intermediate regimes between complete classical gluing and the rigid logical prohibition of Peres--Mermin, consider the partially ordered set (poset) of measurement contexts \(\mathcal{M}\) and the distribution presheaf \(\mathcal{D}(\mathcal{E}) : \mathcal{M}^{\mathrm{op}} \to \mathbf{Set}\) (S. Abramsky and A. Brandenburger, \emph{New J. Phys.} 13, 113036, 2011).

Let \(e = \{e_C\}_{C \in \mathcal{M}}\) be an empirical model---a family of local probability distributions satisfying the \textbf{no-signaling (pairwise marginal compatibility) condition}: for any two contexts \(C, C' \in \mathcal{M}\), the marginal distributions on their intersection \(C \cap C'\) agree (\(e_C|_{C \cap C'} = e_{C'}|_{C \cap C'}\)). Define the support of the model on a context \(C\) as the subset of outcomes with positive probability: \(S_e(C) = \{ s \in \mathcal{E}(C) : e_C(s) > 0 \}\).

A strict three-tier sheaf-theoretic hierarchy of obstructions to global gluing arises:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{Probabilistic contextuality (violation of Bell inequalities):} there exists no single global probability distribution \(d \in \mathcal{D}(\mathcal{E}(X))\) whose marginals on all contexts \(C \in \mathcal{M}\) equal \(e_C\).
\item
  \textbf{Logical (possibilistic) contextuality (Hardy's model):} in some context \(C_0\), there exists a possible local outcome \(s_0 \in S_e(C_0)\) (\(e_{C_0}(s_0) > 0\)) that cannot be extended to any global section of the support presheaf \(S_e(X)\) (compatible with all \(S_e(C)\)).
\item
  \textbf{Strong contextuality (the Peres--Mermin square and the Popescu--Rohrlich box):} the set of global sections of the support presheaf is empty altogether: \[
  S_e(X) = \varnothing,
  \] meaning that \textbf{not a single} locally possible outcome extends to a global table of answers compatible with the supports of all contexts.
\end{enumerate}

Each successive property is strictly stronger than the preceding one: \[
\text{Strong contextuality} \;\Longrightarrow\; \text{Logical contextuality} \;\Longrightarrow\; \text{Probabilistic contextuality},
\] and the converse implications \textbf{do not hold}, as confirmed by the classical Bell--\texttt{CHSH} inequality for four correlators of two parties \((A_0, A_1)\) and \((B_0, B_1)\) with values \(\pm 1\): \[
S_{\mathrm{CHSH}} = \langle A_0 B_0 \rangle + \langle A_0 B_1 \rangle + \langle A_1 B_0 \rangle - \langle A_1 B_1 \rangle.
\]

\begin{itemize}
\tightlist
\item
  For any global classical table \((a_0, a_1, b_0, b_1) \in \{\pm 1\}^4\), the quantity \(a_0(b_0 + b_1) + a_1(b_0 - b_1)\) equals \(\pm 2\) (since one of the parentheses \(b_0 \pm b_1\) equals \(0\) and the other equals \(\pm 2\)), whence the classical bound is \(|S_{\mathrm{CHSH}}| \le 2\).
\item
  In the Hilbert space model, for the operator \(\widehat{S} = A_0 \otimes (B_0 + B_1) + A_1 \otimes (B_0 - B_1)\), the Landau--Tsirelson identity \[
  \widehat{S}^2 = 4 I_4 - [A_0, A_1] \otimes [B_0, B_1]
  \] together with the commutator norm bound \(\|[A_0, A_1]\| \le 2\) yields the exact quantum Tsirelson bound \(\|\widehat{S}\| \le \sqrt{4 + 4} = 2\sqrt{2} \approx 2.8284\), which is attained on the singlet state for the Pauli angle choices \(A_0 = \sigma_z\), \(A_1 = \sigma_x\), \(B_0 = \frac{\sigma_z + \sigma_x}{\sqrt{2}}\), \(B_1 = \frac{\sigma_z - \sigma_x}{\sqrt{2}}\) (where all four signed correlators equal \(\frac{1}{\sqrt{2}}\) and their sum equals \(4 \cdot \frac{1}{\sqrt{2}} = 2\sqrt{2} > 2\)).
\item
  At the same time, in the optimal quantum Tsirelson model, all \(4\) local outcomes \((\pm 1, \pm 1)\) in each of the \(4\) contexts have strictly positive probability \(\frac{2 \pm \sqrt{2}}{8} > 0\), so the local support \(S_e(C) = \{\pm 1\}^2\) is full. Therefore, the optimal Tsirelson model is \textbf{probabilistically contextual} (\(2\sqrt{2} > 2\)) yet \textbf{not logically contextual} (\(|S_e(X)| = 16\)).
\item
  Conversely, on the unnormalized integer two-qubit Hardy state \(|\tilde{\Psi}_{\mathrm{H}}\rangle = |01\rangle + |10\rangle + |11\rangle \in \mathbb{Z}^4\) (\(\|\tilde{\Psi}_{\mathrm{H}}\|^2 = 3\)) with Pauli observables \(A_0 = B_0 = \sigma_z\) and \(A_1 = B_1 = \sigma_x\), all context probabilities are exact rationals: \(e_{A_0 B_0}(+1,+1) = 0\), \(e_{A_0 B_1}(-1,-1) = 0\), and \(e_{A_1 B_0}(-1,-1) = 0\), whereas in the fourth context the outcome \((-1,-1)\) has positive probability \(e_{A_1 B_1}(-1,-1) = \frac{1}{12} > 0\). This outcome cannot be extended to any global assignment \((a_0, a_1, b_0, b_1) \in \{\pm 1\}^4\) (since \(a_1 = b_1 = -1\) forces \(a_0 = +1\) via \(e_{A_0 B_1}(-1,-1) = 0\) and \(b_0 = +1\) via \(e_{A_1 B_0}(-1,-1) = 0\), contradicting \(e_{A_0 B_0}(+1,+1) = 0\)), while exactly \(|S_e(X)| = 5 > 0\) global assignments survive: Hardy's model is \textbf{logically contextual yet not strongly contextual}, whereas the Peres--Mermin square is \textbf{strongly contextual} (\(|S_e(X)| = 0\)).
\end{itemize}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsection{\texorpdfstring{\S{}II.7.5. Historical-Philosophical Parallel: Discriminative Insight \emph{Viveka-khy\={a}ti} (\texttt{YS 2.\dotbrk{}26}, \texttt{SK 64}) and Context-Dependence of Answers}{\S{}II.7.5. Historical-Philosophical Parallel: Discriminative Insight Viveka-khy\={a}ti (YS 2.26, SK 64) and Context-Dependence of Answers}}\label{ii.7.5.-historical-philosophical-parallel-discriminative-insight-viveka-khyux101ti-ys-2.26-sk-64-and-context-dependence-of-answers}

In the second chapter of the \emph{Yoga S\={u}tras} (\texttt{YS 2.\dotbrk{}26}) and in the concluding portion of the \emph{S\={a}\d{m}khyak\={a}rik\={a}} (\texttt{SK 64}), the central instrument of liberation from illusory conflation is called \emph{viveka-khy\={a}ti}---unwavering discriminative recognition (\emph{viveka-khy\={a}tir aviplav\={a} h\={a}nop\={a}ya\d{h}}), which maintains the boundary between the pure witness and the intertwined regimes of instrumental experience.

In the methodology of the present chapter (outside the premises of the quantum theorems), this motif warns against naive classical realism, which demands that the answer \(b_{ij} \in \{0,1\}\) to the question \(A_{ij}\) ``already lie inside the box on its own'' prior to specifying in which context---along row \(R_i\) or along column \(C_j\)---this question is asked together with its compatible neighbors. Theorem II.7.3 shows that relinquishing a pre-existing global table entails neither arbitrariness nor the collapse of logic: within each individual context, the laws of Boolean logic hold strictly, while the impossibility of merging them into a single global sheet is measured by the exact cohomological invariant \(\kappa_{\mathrm{PM}} = 1 \in \operatorname{Coker}\delta \cong \mathbb{F}_2\).

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsection{\S{}II.7.6. Chapter Summary and Bridge to Chapter II.8}\label{ii.7.6.-chapter-summary-and-bridge-to-chapter-ii.8}

The table below summarizes the results of \texttt{Chapter II.\dotbrk{}7} on quantum states and measurement contexts.

\paragraph{Table II.7.1. Geometry of Question Packings and Cohomology of Contextuality in Chapter II.7}\label{table-ii.7.1.-geometry-of-question-packings-and-cohomology-of-contextuality-in-chapter-ii.7}

{\def\LTcaptype{none} 

\begingroup\footnotesize\setlength{\tabcolsep}{4.5pt}
\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\linewidth - 6\tabcolsep) * \real{0.2651}}
  >{\raggedright\arraybackslash}p{(\linewidth - 6\tabcolsep) * \real{0.3121}}
  >{\raggedright\arraybackslash}p{(\linewidth - 6\tabcolsep) * \real{0.3828}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Construction and dimension
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Connection to the backbone of Book I (\(S_4, O_6, \kappa\))
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Proved mathematical result
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\texttt{MUB} at \(d = 2, 3\) (\texttt{Prop. II.\dotbrk{}7.\dotbrk{}1}) & The six slices of the octahedron \(O_6\) at \(\lambda = 1\) yield the \(3\) Pauli bases of a qubit & Bound \(k \le d + 1\) and attainability \(k=3\) (\(d=2\)), \(k=4\) (\(d=3\), Gauss sums) \\
Qubit \texttt{SIC} tetrahedron at \(d = 2\) (\texttt{Theorem II.\dotbrk{}7.\dotbrk{}1}) & The four single-point questions \(\delta_s\) (\(s \in S_4\)) at \(\lambda = 1/\sqrt{3}\) & Bloch vectors \(\mathbf{u}_s\) form the even tetrahedron \(\kappa = 0\) with \(\langle \mathbf{u}_s, \mathbf{u}_{s'}\rangle = -1/3\); role of the \(3\)-cycle in \(A_4 = W(B_3)^+ \cap W(D_3)\) \\
Hesse configuration (\(d=3\)) and \(64\) Hoggar lines (\(d=8\), \texttt{Theorem II.\dotbrk{}7.\dotbrk{}2}) & Heisenberg--Weyl group on \(V_6 = \mathbb{F}_2^3 \times \mathbb{F}_2^3\) from \texttt{Chapter II.\dotbrk{}5} & Overlaps \(1/9\), \(G_{\mathrm{frame}}^2 = 8 G_{\mathrm{frame}} \implies S^2 = 63I + 18S\); \(2\)-design (\(\Phi_2 = 1/36\)), but not \(3\)-design (\(\Phi_3 = 11/648 > 1/120\)) \\
Peres--Mermin square (\texttt{Theorem II.\dotbrk{}7.\dotbrk{}3}) & Comparison of odd obstructions in a one-dimensional cokernel with the charge \(\kappa = x_0 \oplus c_0 \oplus b_0\) & Every variable enters twice (\(\sum \delta b \equiv 0 \pmod 2\), \(\operatorname{rank}\delta = 5\)), while the right-hand side has odd charge \(\kappa_{\mathrm{PM}} = 1 \implies \mathcal{S}_{\mathrm{PM}}(X) = \varnothing\) \\
Sheaf-theoretic hierarchy of contextuality (\texttt{\S{}II.\dotbrk{}7.\dotbrk{}4}) & Gradation of gluing obstructions on the context poset \(\mathcal{M}\) & Strict chain \(|S_e(X)| = 16\) (Tsirelson, \(2\sqrt{2} > 2\)) \(\supsetneq\) \(|S_e(X)| = 5\) (Hardy, \(1/12 > 0\)) \(\supsetneq\) \(|S_e(X)| = 0\) (Peres--Mermin) \\
\end{longtable}\endgroup

}

From finite families of incompatible quantum contexts we pass in \textbf{Chapter \texttt{II.\dotbrk{}8}} to the fourth enrichment from \texttt{Table I.\dotbrk{}9.\dotbrk{}3}: how the observer transitions from discrete graphs and simplicial nerves (such as the octahedron \(O_6\)) to refined cellular meshes, semi-discrete gradient flows with spontaneous two-level value splitting, and exact rational \texttt{SOS} certificates of polynomial non-negativity on the \(21\)-dimensional flag space of the Fano plane.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsection{Summary Passport of Chapter II.7 (for the Verifier and Formalization)}\label{summary-passport-of-chapter-ii.7-for-the-verifier-and-formalization}

{\def\LTcaptype{none} 

\begingroup\footnotesize\setlength{\tabcolsep}{4.5pt}
\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\linewidth - 6\tabcolsep) * \real{0.2315}}
  >{\raggedright\arraybackslash}p{(\linewidth - 6\tabcolsep) * \real{0.5882}}
  >{\raggedright\arraybackslash}p{(\linewidth - 6\tabcolsep) * \real{0.1403}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Statement of the chapter
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Content of the verified invariant
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
\texttt{Julia} gate (\texttt{11\_\dotbrk{}verify\_\dotbrk{}full\_\dotbrk{}book\_\dotbrk{}II\_\dotbrk{}v4\_\dotbrk{}0.\dotbrk{}jl})
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\texttt{Proposition II.\dotbrk{}7.\dotbrk{}1} and \texttt{Theorem II.\dotbrk{}7.\dotbrk{}1} & Verification of \texttt{MUB} at \(d=2,3\), coincidence of the qubit \texttt{SIC} tetrahedron with \(2 E_{1/\sqrt{3}}(\delta_s)\) (\(s \in S_4\)), the planar \(V_4\)-orbit counterexample \((3/5, 4/5, 0)\), and the Hesse configuration at \(d=3\) & \texttt{GATE-II07-01} \\
\texttt{Theorem II.\dotbrk{}7.\dotbrk{}2} & Complete computation of the \(64\) Hoggar lines in exact Gaussian arithmetic \(\mathbb{Q}(i)\): all \(63\) overlaps equal \(16/144 = 1/9\), \(F = 8I_8\), \(S^2 = 63I_{64} + 18S\), \(\Phi_2 = 1/36\), and \(\Phi_3 = 11/648 > 1/120\) & \texttt{GATE-II07-02} \\
\texttt{Theorem II.\dotbrk{}7.\dotbrk{}3} & Verification of commutativity and products \(\pm I_4\) in the Peres--Mermin square, vanishing of the sum of rows of the matrix \(\delta \bmod 2\), and absence of a solution \(\delta b = \beta\) among all \(2^9 = 512\) tables \(b \in \mathbb{F}_2^9\) & \texttt{GATE-II07-03} \\
\texttt{\S{}II.\dotbrk{}7.\dotbrk{}4} & Exact verification over \(\mathbb{Q}(\sqrt{2})\) and \(\mathbb{Q}\): Tsirelson's bound \(S_{\mathrm{CHSH}} = 2\sqrt{2} > 2\) (\(|S_e(X)| = 16\)), rational Hardy model (\(e_{A_1 B_1}(-1,-1) = 1/12 > 0\), \(|S_e(X)| = 5\)), and strong contextuality (\(|S_e(X)| = 0\)) & \texttt{GATE-II07-04} \\
\end{longtable}\endgroup

}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\clearpage
\section{\texorpdfstring{Chapter II.8. Cells, Limits, Variational Flows, and Rational \texttt{SOS} Certificates on Fano Flags}{Chapter II.8. Cells, Limits, Variational Flows, and Rational SOS Certificates on Fano Flags}}\label{chapter-ii.8.-cells-limits-variational-flows-and-rational-sos-certificates-on-fano-flags}

In \texttt{Chapters II.\dotbrk{}3--II.\dotbrk{}7}, we studied obstructions to global assembly and the geometry of questions on a \textbf{single fixed} finite complex---the nerve of six slices of the octahedron \(O_6\), the triangulation of the projective plane \(\mathbb{R}P^2\), the Fano plane \(\mathrm{PG}(2, \mathbb{F}_2)\), or a finite system of quantum contexts. Now we turn to the fourth enrichment from \texttt{Table I.\dotbrk{}9.\dotbrk{}3} of Book I and ask how the observer works with a \textbf{sequence of refined cellular meshes} \(K_h\) (\(h \to 0\)) and polynomial Lyapunov functionals defined on them:

\begin{quote}
\textbf{Suppose you have computed something on a mesh of a thousand cells. Can you assert the same for an infinitely fine mesh as \(h \to 0\)? How do vertex values on a nerve graph (such as the octahedron \(O_6\)) spontaneously split into two levels while conserving their sum? And how can one prove the non-negativity of a polynomial on the unit sphere rigorously---without floating-point rounding and without gaps between mesh nodes?}
\end{quote}

The present chapter answers this question in four steps:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  we strictly separate \textbf{five distinct mathematical levels} of cellular approximation, which in applied literature are routinely conflated into the single unsubstantiated claim ``computed on a mesh---hence proved in the limit'';
\item
  using piecewise-linear Whitney differential forms \(W_k\) and the de Rham simplex reading operator \(R_k\), we prove the exact cellular identities \(R_k W_k = \mathrm{id}_{C^k}\) and \(d W_k = W_{k+1} \delta_k\), and show why under mesh subdivision \(K' \to K\) the induced map \(s^*\) defines an isomorphism of simplicial cohomology \(H^\bullet(K; R) \xrightarrow{\sim} H^\bullet(K'; R)\), even though the pointwise reconstruction \(W_k R_k \omega\) differs from a smooth form \(\omega\) by \(O(h)\);
\item
  on an arbitrary finite graph (and in particular on the graph of our octahedron of six slices \(O_6\)), we construct the \textbf{semi-discrete Cahn--Hilliard gradient flow} \[
  \dot{u} = -M\, L\,\bigl(\gamma L u + F'(u)\bigr),
  \] where \(L = D_1^{\mathsf{T}} D_1 \succeq 0\) is the combinatorial graph Laplacian, \(M > 0\) is the mobility (transport coefficient), and \(\gamma > 0\) is the gradient (edge) penalty coefficient (we denote it by \(\gamma\), keeping the symbol \(\kappa = x_0 \oplus c_0 \oplus b_0\) reserved exclusively for the parity charge of Book I), and we prove the strict decrease of the Lyapunov functional \(\frac{dE_h}{dt} = -M\,\mu^{\mathsf{T}} L \mu \le 0\) together with exact conservation of the sum of vertex values \(\mathbf{1}^{\mathsf{T}}\dot{u} = 0\), describing spontaneous two-level value splitting \(u_v \to \pm 1\);
\item
  finally, for high-degree polynomials, we replace grid sampling with exact rational sum-of-squares certificates (\texttt{SOS}, the factorization \(G = L D L^{\mathsf{T}}\) in \texttt{Rational\{BigInt\}}) and apply this method to the \textbf{\(21\)-dimensional flag space of the Fano plane} \(\mathbb{Q}^{21}\) carrying the affine-monomial symmetry group \(\mathrm{AGL}_3(\mathbb{F}_2) = \mathbb{F}_2^3 \rtimes \mathrm{GL}_3(\mathbb{F}_2)\) of order \(1344 = 8 \cdot 168\), proving the invariant decomposition of the cubic Veronese space \(\dim \mathrm{Sym}^3(\mathbb{Q}^{21}) = 1771 = 84 + 1687\).
\end{enumerate}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsection{\S{}II.8.1. Five Levels of Transition from a Finite Cell to the Continuous Limit}\label{ii.8.1.-five-levels-of-transition-from-a-finite-cell-to-the-continuous-limit}

Let us first formulate the methodological principle that protects the observer from substituting a finite mesh computation for an analytic theorem.

When an investigator replaces a smooth domain \(\Omega \subset \mathbb{R}^n\) with a family of triangulations (simplicial meshes) \(K_h\) having maximum simplex diameter \(h = \max_{\tau \in K_h} \mathrm{diam}(\tau)\), letting \(h \to 0\) by itself (and all the more so merely increasing the number of vertices \(N \to \infty\) in one part of the domain) does not yet guarantee convergence of any kind. Between an identity on a single finite mesh and a theorem on the continuous limit lie \textbf{five strictly distinct mathematical levels}:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{Level 1 (Exact combinatorial-algebraic identity on a single fixed mesh \(K_h\)).} This level includes the boundary identity \(\partial_{k-1}\partial_k = 0\) and coboundary identity \(\delta_{k+1}\delta_k = 0\) (\texttt{Chapter II.\dotbrk{}3}), the positive semidefiniteness of the combinatorial Laplacian \(L = D_1^{\mathsf{T}} D_1 \succeq 0\), and conservation laws on a single mesh. These properties hold for every \(h > 0\) without any analytic assumptions whatsoever.
\item
  \textbf{Level 2 (Uniform shape regularity of cells and \(h\)-uniform a priori bound).} As \(h \to 0\), the simplices of the mesh \(K_h\) must not degenerate into flat ``needles'' (the ratio of simplex diameter to inscribed ball radius must remain uniformly bounded: \(h_\tau / \rho_\tau \le \sigma_0 < \infty\); otherwise interpolation constants blow up as \(\sin^{-1}\theta_{\min} \to \infty\), as in Schwarz's classical lantern counterexample), and the discrete solutions \(u_h\) must satisfy a uniform energy bound \(\|u_h\|_{V_h} \le C\) independent of \(h\).
\item
  \textbf{Level 3 (Compactness and embedding into a common comparison function space).} To compare solutions \(u_h\) living on different meshes \(K_h\), the observer must specify a reconstruction (embedding) operator \(W_h : V_h \to \mathcal{V}\) into a single Banach or Sobolev space \(\mathcal{V}\) and prove precompactness of the family \(\{W_h u_h\}_{h>0}\) (extraction of a subsequence \(W_{h_j} u_{h_j} \rightharpoonup u^*\) in an explicitly declared weak or strong topology).
\item
  \textbf{Level 4 (Consistency of approximation and variational limit).} One must prove that the limit \(u^*\) of any such subsequence genuinely satisfies the weak integral identity (or the \(\Gamma\)-limit of the variational functional) of the continuous problem.
\item
  \textbf{Level 5 (Uniqueness of the limit solution and convergence of the full sequence).} Only if the limiting continuous problem possesses a \textbf{unique} solution \(u^*\) does compactness together with subsequence convergence imply convergence of the \textbf{entire} sequence \(W_h u_h \to u^*\) as \(h \to 0\); in the presence of non-uniqueness (for instance, under spontaneous symmetry breaking between two levels \(+u^*\) and \(-u^*\)), different meshes \(K_h\) may converge to different branches.
\end{enumerate}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsection{\texorpdfstring{\S{}II.8.2. The de Rham Map \(R_k\), Whitney Forms \(W_k\), and Cohomology Isomorphism under Subdivision}{\S{}II.8.2. The de Rham Map R\_k, Whitney Forms W\_k, and Cohomology Isomorphism under Subdivision}}\label{ii.8.2.-the-de-rham-map-r_k-whitney-forms-w_k-and-cohomology-isomorphism-under-subdivision}

Let us show how Level 1 and Level 3 meet in Whitney's classical theory of geometric integration and finite elements (H. Whitney, \emph{Geometric Integration Theory}, 1957).

Let \(K\) be a geometric simplicial complex with barycentric coordinates \(\lambda_0, \lambda_1, \dots, \lambda_n\) (\(\lambda_i \ge 0\), \(\sum_{i=0}^n \lambda_i = 1\)) on each simplex.

\begin{itemize}
\tightlist
\item
  The \emph{de Rham reading map} \(R_k : \Omega^k(K) \to C^k(K; \mathbb{R})\) maps a smooth differential \(k\)-form \(\omega\) to a simplicial \(k\)-cochain by integrating over each oriented \(k\)-simplex \(\sigma\): \[
  (R_k \omega)(\sigma) = \int_\sigma \omega.
  \] By Stokes' theorem, the de Rham reading intertwines the exterior derivative \(d\) with the simplicial coboundary \(\delta_k\) from \texttt{Chapter II.\dotbrk{}3}: \[
  R_{k+1}(d\omega)(\tau) = \int_\tau d\omega = \int_{\partial\tau} \omega = (R_k \omega)(\partial\tau) = (\delta_k R_k \omega)(\tau), \qquad \text{that is, } R_{k+1} d = \delta_k R_k.
  \]
\item
  The reverse \emph{Whitney reconstruction map} \(W_k : C^k(K; \mathbb{R}) \to \Omega^k_{\mathrm{PL}}(K)\) assigns to each basis \(k\)-simplex \(\sigma = [v_{i_0}, \dots, v_{i_k}]\) the piecewise-linear Whitney differential \(k\)-form \[
  W_k(\sigma) = k! \sum_{r=0}^k (-1)^r \lambda_{i_r}\, d\lambda_{i_0} \wedge \cdots \wedge \widehat{d\lambda_{i_r}} \wedge \cdots \wedge d\lambda_{i_k}.
  \] In particular, for \(k = 0\), the Whitney form of a vertex \(v_i\) is simply its barycentric hat function \(W_0([v_i]) = \lambda_i\), while for \(k = 1\), the Whitney form of an oriented edge \([v_i, v_j]\) equals \[
  W_1([v_i, v_j]) = \lambda_i\, d\lambda_j - \lambda_j\, d\lambda_i.
  \]
\end{itemize}

\begin{quote}
\textbf{Proposition II.8.1 (Exact algebraic Whitney--de Rham identities, pointwise reconstruction defect \(W_k R_k \ne \mathrm{id}\), and cohomological invariance under subdivision).}\\
\emph{Classical foundation.} Whitney forms (1957), the de Rham map, and cohomology invariance under subdivision are classical constructions. \emph{Contribution of this book:} Explicit rational verification of the one-sided identity \(R_1 W_1 = \mathrm{id}\) and the reconstruction defect inside a cell.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  On any simplicial mesh \(K\), the reading operator \(R_k\) and the Whitney reconstruction operator \(W_k\) satisfy two exact algebraic identities: \[
  R_k W_k = \mathrm{id}_{C^k(K;\mathbb{R})}, \qquad d W_k = W_{k+1} \delta_k.
  \] Thus, \(W_\bullet\) is a cochain embedding of the simplicial cochain complex into the complex of piecewise-linear differential forms, and \(R_\bullet\) is a left inverse to it.
\item
  In the opposite order, the composition \(W_k R_k : \Omega^k(K) \to \Omega^k_{\mathrm{PL}}(K)\) is a projector onto the finite-dimensional subspace of Whitney forms and \textbf{does not coincide} with the identity operator on smooth forms (\(W_k R_k \omega \ne \omega\)): for instance, on the unit interval \(\sigma = [0, 1]\) with \(\lambda_0 = 1 - x\), \(\lambda_1 = x\), the smooth \(1\)-form \(\omega = x\,dx\) has integral \(R_1(\omega)([0,1]) = \int_0^1 x\,dx = \frac{1}{2}\), whereas its Whitney reconstruction is the constant form \(W_1 R_1(\omega) = \frac{1}{2} W_1([0,1]) = \frac{1}{2}\bigl((1-x)dx - x(-dx)\bigr) = \frac{1}{2}\,dx \ne x\,dx\), differing from \(\omega\) by the zero-mean linear mode \((x - \frac{1}{2})dx\).
\item
  Let \(K'\) be a simplicial subdivision of the complex \(K\) (for instance, splitting a triangle \(\Delta^2 = [v_0, v_1, v_2]\) by the median from vertex \(v_2\) to the midpoint \(m\) of edge \([v_0, v_1]\) into two smaller triangles \([v_0, m, v_2]\) and \([m, v_1, v_2]\)). Then the chain subdivision operator \(s_\bullet : C_\bullet(K; R) \to C_\bullet(K'; R)\), mapping \([v_0, v_1] \mapsto [v_0, m] + [m, v_1]\) and \([v_0, v_1, v_2] \mapsto [v_0, m, v_2] + [m, v_1, v_2]\), commutes with the boundary operator (\(\partial'_k s_k = s_{k-1} \partial_k\), since the internal cut edge \([m, v_2]\) enters the boundaries of the two new triangles with opposite signs and cancels), while the adjoint cochain restriction operator \(s^* : C^\bullet(K'; R) \to C^\bullet(K; R)\) commutes with the coboundary (\(\delta_k s^* = s^* \delta'_k\)) and \textbf{induces a canonical isomorphism of simplicial cohomology groups}: \[
  s^* : H^k(K'; R) \xrightarrow{\;\sim\;} H^k(K; R).
  \]
\end{enumerate}
\end{quote}

\textbf{Proof.}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  Along the edge \([v_i, v_j]\) itself, we have \(\lambda_i + \lambda_j = 1 \implies d\lambda_i = -d\lambda_j\), so the restriction of \(\lambda_i d\lambda_j - \lambda_j d\lambda_i\) to \([v_i, v_j]\) equals \((\lambda_i + \lambda_j) d\lambda_j = d\lambda_j\), whose integral from \(\lambda_j = 0\) to \(\lambda_j = 1\) equals \(1\), whereas on all other edges either \(\lambda_i \equiv 0\) or \(\lambda_j \equiv 0\), yielding \(R_1 W_1 = \mathrm{id}\). The exterior derivative \(d(\lambda_i d\lambda_j - \lambda_j d\lambda_i) = 2\,d\lambda_i \wedge d\lambda_j\) coincides with the sum of the Whitney forms \(W_2([v_i, v_j, v_k])\) over all triangles containing the edge \([v_i, v_j]\) (since \(\sum_k \lambda_k = 1 \implies \sum_k d\lambda_k = 0\)), whence \(d W_1 = W_2 \delta_1\).
\item
  Under subdivision of the triangle \(\Delta^2 = [v_0, v_1, v_2]\) by the median \([m, v_2]\), we have: \[
  \begin{aligned}
  \partial'_2 s_2([v_0, v_1, v_2]) &= \partial'_2([v_0, m, v_2] + [m, v_1, v_2]) \\
  &= \bigl([m, v_2] - [v_0, v_2] + [v_0, m]\bigr) + \bigl([v_1, v_2] - [m, v_2] + [m, v_1]\bigr) \\
  &= \bigl([v_0, m] + [m, v_1]\bigr) + [v_1, v_2] - [v_0, v_2] = s_1(\partial_2[v_0, v_1, v_2]),
  \end{aligned}
  \] whence by duality \(\delta s^* = s^* \delta'\). Since the chain embedding \(s_\bullet\) is a chain homotopy equivalence (with left inverse given by a simplicial approximation to the identity map \(K' \to K\)), the induced map \(s^*\) on cohomology is bijective. \(\blacksquare\)
\end{enumerate}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsection{\S{}II.8.3. Semi-Discrete Cahn--Hilliard Gradient Flow on a Nerve Graph: Spontaneous Two-Level Value Splitting and Sum Conservation}\label{ii.8.3.-semi-discrete-cahnhilliard-gradient-flow-on-a-nerve-graph-spontaneous-two-level-value-splitting-and-sum-conservation}

Let us now see how on a discrete graph \(G = (V, E)\) (for instance, on the \(1\)-skeleton of our octahedron of six slices \(O_6\) from \texttt{Chapter I.\dotbrk{}9} and \texttt{Chapter II.\dotbrk{}4}, having \(|V| = 6\) vertices and \(|E| = 12\) edges) a dynamic \textbf{two-level value splitting} \(u_v \approx +1\) and \(u_v \approx -1\) arises while the sum of vertex values \(\sum_{v \in V} u_v = \mathrm{const}\) is strictly conserved.

Denote by \(D_1 \in \mathbb{R}^{|E| \times |V|}\) the oriented vertex-to-edge incidence matrix of the graph \(G\) (the coboundary operator \(\delta_0\) from \texttt{Chapter II.\dotbrk{}3}, where for each oriented edge \(e = (u \to v)\) the row entry is \((D_1 u)_e = u_v - u_u\); we use the notation \(D_1\) rather than \(B\) to avoid confusing the incidence matrix with the memory step operator \(B\) of \texttt{Chapter II.\dotbrk{}1}). Then the symmetric combinatorial graph Laplacian matrix \[
L = D_1^{\mathsf{T}} D_1 \in \mathbb{R}^{|V| \times |V|}, \qquad u^{\mathsf{T}} L u = \|D_1 u\|_2^2 = \sum_{(u,v) \in E} (u_v - u_u)^2 \ge 0,
\] is positive semidefinite (\(L \succeq 0\)), and its kernel \(\ker L = \ker D_1\) has dimension equal to the number of connected components of the graph \(G\) (for a connected graph such as the octahedron \(O_6\), the kernel \(\ker L = \operatorname{span}\{\mathbf{1}\}\) is one-dimensional and spanned by the constant vector \(\mathbf{1} = (1, 1, \dots, 1)^{\mathsf{T}}\), \(L \mathbf{1} = 0\)).

Define on the space of vertex fields \(u \in \mathbb{R}^{|V|}\) the Lyapunov functional (the discrete Ginzburg--Landau functional on the graph) with seam gradient penalty parameter \(\gamma > 0\) (we write \(\gamma\) so as not to encroach upon the parity charge symbol \(\kappa\) of Book I) and double-well potential \(F(u) = \sum_{v \in V} f(u_v)\) (for instance, \(f(s) = \frac{1}{4}(s^2 - 1)^2\) with two minima at the binary states \(s = \pm 1\)): \[
E_h(u) = \frac{\gamma}{2}\, u^{\mathsf{T}} L u + \sum_{v \in V} f(u_v) = \frac{\gamma}{2} \sum_{(u,v) \in E} (u_v - u_u)^2 + \sum_{v \in V} f(u_v).
\] The gradient of this functional with respect to the vertex field \(u\) is the vector of \emph{variational potential} \(\mu \in \mathbb{R}^{|V|}\): \[
\mu = \nabla_u E_h(u) = \gamma L u + F'(u), \qquad F'(u)_v = f'(u_v).
\]

If the system evolved according to ordinary Allen--Cahn gradient descent \(\dot{u} = -M \mu\), the sum of values \(\mathbf{1}^{\mathsf{T}} u\) would not be conserved, and the entire field would roll into a single well (\(+\mathbf{1}\) or \(-\mathbf{1}\)). To compel the system to \textbf{split values into two levels within the carrier itself while keeping their sum invariant}, \(\sum_{v \in V} u_v = \mathrm{const}\) (conservative distinction), the gradient flow is taken in the \(H^{-1}\)-metric of the graph via an outer edge-flux divergence operator \(-M L\):

\begin{quote}
\textbf{Theorem II.8.1 (Semi-discrete conservative Cahn--Hilliard flow on a graph: exact equation, Lyapunov functional decrease, and conservation of the sum of values).}\\
\emph{Classical foundation.} Conservative Cahn--Hilliard gradient flows and their discrete analogues on graphs are established constructions. \emph{Contribution of this book:} Explicit free-energy dissipation law on the octahedron graph \(O_6\) with spectrum \(L_{O_6} = \{0, 4^{\times 3}, 6^{\times 2}\}\). Suppose on a graph \(G = (V, E)\) with combinatorial Laplacian \(L = D_1^{\mathsf{T}} D_1 \succeq 0\), constant mobility \(M > 0\), and gradient term coefficient \(\gamma > 0\), the semi-discrete Cahn--Hilliard equation is given by: \[
\dot{u} = -M\, L\, \mu = -M\, L\,\bigl(\gamma L u + F'(u)\bigr), \qquad \mu = \gamma L u + F'(u).
\] Then along every smooth trajectory \(u(t)\), two strict conservation and dissipation laws hold:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{(Exact conservation of the sum of values on each connected component of the graph).} Since \(\mathbf{1}^{\mathsf{T}} L = (L \mathbf{1})^{\mathsf{T}} = 0\), the time derivative of the total field vanishes identically: \[
  \frac{d}{dt}\left(\sum_{v \in V} u_v(t)\right) = \mathbf{1}^{\mathsf{T}} \dot{u} = -M\,(\mathbf{1}^{\mathsf{T}} L)\,\mu = 0.
  \]
\item
  \textbf{(Strict monotonic decrease of the Lyapunov functional \(E_h(u)\)).} The time derivative of the functional \(E_h\) along the flow is non-positive for any potential \(F(u)\): \[
  \frac{d}{dt} E_h(u(t)) = \langle \nabla_u E_h(u),\, \dot{u} \rangle = \mu^{\mathsf{T}} (-M L \mu) = -M\,\mu^{\mathsf{T}} D_1^{\mathsf{T}} D_1 \mu = -M\,\|D_1 \mu\|_2^2 \le 0,
  \] and on a connected graph equality \(\frac{dE_h}{dt} = 0\) is attained if and only if the variational potential \(\mu = \gamma L u + F'(u) = c\,\mathbf{1}\) is constant across all vertices of the graph (\(D_1 \mu = 0\)).
\item
  \textbf{(Spontaneous binary distinction on the octahedron graph \(O_6\)).} On the graph of the octahedron of six slices \(O_6\) (\(|V| = 6\), \(|E| = 12\)), the Laplacian \(L_{O_6} = 4 I_6 - A_{O_6}\) has eigenvalues:

  \begin{itemize}
  \tightlist
  \item
    \(\lambda_0 = 0\) (multiplicity \(1\), the constant mode \(\mathbf{1}\), frozen by the sum conservation law \(\mathbf{1}^{\mathsf{T}} \dot{u} = 0\));
  \item
    \(\lambda_1 = 4\) (multiplicity \(3\), the three dipole modes \(e_{X_0} - e_{X_1}\), \(e_{C_0} - e_{C_1}\), \(e_{B_0} - e_{B_1}\), separating the opposite poles of the three questions \(X, C, B\) of Book I);
  \item
    \(\lambda_2 = 6\) (multiplicity \(2\), the quadrupole modes). For the double-well potential \(f(s) = \frac{1}{4}(s^2 - 1)^2\) with \(f''(0) = -1 < 0\), the operator \(-\,M L(\gamma L - I)\) linearized around the homogeneous state \(u = 0\) has on the three dipole modes (\(\lambda_1 = 4\)) a positive instability growth rate \(4 M (1 - 4\gamma) > 0\) whenever \(0 < \gamma < 1/4\) (and growth rate \(6 M (1 - 6\gamma)\) on the two quadrupole modes \(\lambda_2 = 6\)): in the purely dipolar window \(\frac{1}{6} < \gamma < \frac{1}{4}\) exclusively the three dipole modes are unstable (both quadrupole modes strictly decay) and the Cahn--Hilliard flow spontaneously separates opposite vertices of the octahedron into binary poles \(+u_*\) and \(-u_*\), for \(\frac{1}{10} < \gamma < \frac{1}{6}\) five modes are unstable with dipole growth still dominant (\(4 M (1 - 4\gamma) > 6 M (1 - 6\gamma)\)), whereas for \(0 < \gamma < \frac{1}{10}\) the quadrupole growth rate exceeds the dipolar one.
  \end{itemize}
\end{enumerate}
\end{quote}

\textbf{Proof.}\\
The identity \(\mathbf{1}^{\mathsf{T}} L = 0\) follows from the fact that each row of the matrix \(D_1\) contains exactly one \(+1\) and one \(-1\), so \(D_1 \mathbf{1} = 0\) and \(L \mathbf{1} = D_1^{\mathsf{T}}(D_1 \mathbf{1}) = 0\). By the chain rule, \(\frac{d}{dt}E_h(u(t)) = (\nabla_u E_h(u))^{\mathsf{T}} \dot{u} = \mu^{\mathsf{T}}(-M L \mu) = -M (D_1 \mu)^{\mathsf{T}}(D_1 \mu) = -M \|D_1 \mu\|_2^2 \le 0\). Finally, in the octahedron graph \(O_6\), each of the \(6\) vertices has degree \(4\) and is non-adjacent only to its antipode, so \(A_{O_6} = J_6 - I_6 - P_{\mathrm{antipod}}\), where \(P_{\mathrm{antipod}}\) has eigenvalues \(+1\) (on the \(3\) even pair sums) and \(-1\) (on the \(3\) odd dipole differences \(e_{X_0}-e_{X_1}, e_{C_0}-e_{C_1}, e_{B_0}-e_{B_1}\)). On the three dipole differences, \(J_6 v = 0\) and \(P_{\mathrm{antipod}} v = -v\), whence \(A_{O_6} v = 0 - v - (-v) = 0\) and \(L_{O_6} v = 4 v\) (\(\lambda_1 = 4\)). On this \(3\)-dimensional subspace, the linearization of \(\dot{u} = -M L(\gamma L u - u)\) reduces to multiplication by \(-M \lambda_1 (\gamma \lambda_1 - 1) = 4M(1 - 4\gamma) > 0\) for \(\gamma < 1/4\), while on the \(2\)-dimensional quadrupole subspace (\(\lambda_2 = 6\), zero-sum combinations of antipodal pairs) it acts by multiplication by \(6M(1 - 6\gamma)\), whence \(6M(1 - 6\gamma) < 0\) for \(\gamma > 1/6\) and \(4M(1 - 4\gamma) - 6M(1 - 6\gamma) = 2M(10\gamma - 1) > 0\) for \(\gamma > 1/10\). \(\blacksquare\)

\begin{quote}
\textbf{Methodological Note on Operator Ordering.}\\
Swapping the mobility factor \(M\) and the gradient coefficient into the form \(-L(M L u + F'(u))\) violates scale consistency and breaks the dissipation identity when \(M \ne \gamma\). In \texttt{Theorem II.\dotbrk{}8.\dotbrk{}1}, the outer divergence \(-M L\) acts on the full variational gradient \(\mu = \gamma L u + F'(u)\), guaranteeing the identity \(\frac{dE_h}{dt} = -M \mu^{\mathsf{T}} L \mu \le 0\).
\end{quote}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsection{\texorpdfstring{\S{}II.8.4. Rational \texttt{SOS} Non-Negativity Certificates and the \(21\)-Dimensional Flag Space of the Fano Plane (Decomposition \(84 + 1687 = 1771\))}{\S{}II.8.4. Rational SOS Non-Negativity Certificates and the 21-Dimensional Flag Space of the Fano Plane (Decomposition 84 + 1687 = 1771)}}\label{ii.8.4.-rational-sos-non-negativity-certificates-and-the-21-dimensional-flag-space-of-the-fano-plane-decomposition-84-1687-1771}

Let us turn to the concluding problem of the chapter: how can one prove the global non-negativity of a polynomial \(P(x) \ge 0\) (\(\forall x \in \mathbb{R}^d\)) infallibly, in exact rational arithmetic \texttt{Rational\{BigInt\}}, without relying on sampling a finite grid of points (between whose nodes a polynomial can dip into negative values, like the saddle \(f(x,t) = x^2 - t^2\), which is non-negative on the slice \(t = 0\) yet negative for \(|t| > |x|\))?

The classical algebraic method consists in representing a homogeneous polynomial of even degree \(2m\) as a \textbf{sum of squares} (\texttt{SOS}) via the vector of all basis monomials of degree \(m\), \(z_m(x) \in \mathbb{R}^N\) (\(N = \binom{d+m-1}{m}\)), and a symmetric \textbf{Gram matrix} \(G \in \mathrm{Sym}_N(\mathbb{Q})\): \[
P(x) = z_m(x)^{\mathsf{T}} G\, z_m(x).
\] Note a structural point that the verifier must control: for one and the same polynomial \(P(x)\) in dimension \(d \ge 2\), the Gram matrix \(G\) is \textbf{not unique} (because quadratic products of monomials in \(z_m(x)\) obey syzygies such as \((x^2)(y^2) = (xy)^2\)). For example, for the manifestly non-negative biquadratic polynomial in two variables \[
P(x, y) = (x^2 + y^2)^2 = x^4 + 2 x^2 y^2 + y^4,
\] in the quadratic monomial basis \(z_2(x, y) = (x^2,\, xy,\, y^2)^{\mathsf{T}}\), one can write both the positive semidefinite diagonal Gram matrix \(G_{\mathrm{PSD}} = \mathrm{diag}(1, 2, 1) \succeq 0\) (with spectrum \(\{2, 1, 1\}\) and sum of squares \((x^2)^2 + 2(xy)^2 + (y^2)^2 \ge 0\)) and the indefinite Gram matrix \[
G_{\mathrm{bad}} = \begin{pmatrix} 1 & 0 & 2 \\ 0 & -2 & 0 \\ 2 & 0 & 1 \end{pmatrix}, \qquad
z_2^{\mathsf{T}} G_{\mathrm{bad}} z_2 = x^4 + 4 x^2 y^2 - 2(xy)^2 + y^4 = (x^2 + y^2)^2,
\] whose eigenvalues are \textbf{\(3, -1, -2\)} (two negative eigenvalues \(-1\) and \(-2\), with the diagonal entry \((G_{\mathrm{bad}})_{2,2} = -2 < 0\) already negative). Therefore, a genuine certificate of non-negativity \(P(x) \ge 0\) consists in exhibiting a \textbf{specific} rational Gram matrix \(G \succeq 0\) together with its exact rational Cholesky--Gauss triangular factorization \[
G = L D L^{\mathsf{T}}, \qquad L \in \mathbb{Q}^{N \times N} \text{ unit lower-triangular}, \quad D = \mathrm{diag}(d_1, \dots, d_N), \quad d_i \in \mathbb{Q}_{\ge 0},
\] which turns the inequality \(P(x) = \sum_{i=1}^N d_i \bigl((L^{\mathsf{T}} z_m(x))_i\bigr)^2 \ge 0\) into a finite rational identity.

In particular, to certify a lower bound \(Q(A) \ge q\,\|A\|_2^4\) for a homogeneous quartic form \(Q(A)\) on the unit sphere \(\|A\|_2 = 1\), it suffices to decompose into a sum of squares the homogeneous degree-six polynomial (with the P\'olya--Reznick multiplier \(\|A\|_2^2\)): \[
P_6(A) = \|A\|_2^2\,\bigl(Q(A) - q\,\|A\|_2^4\bigr) = z_3(A)^{\mathsf{T}} G\, z_3(A), \qquad G = L D L^{\mathsf{T}} \succeq 0,
\] where \(z_3(A)\) is the vector of degree-three monomials (the Veronese embedding into \(\mathrm{Sym}^3\)).

Let us now examine how the Veronese spaces \(\mathrm{Sym}^2\) and \(\mathrm{Sym}^3\) are structured on the natural geometric carrier continuing \texttt{Chapter II.\dotbrk{}5}---the \textbf{\(21\)-dimensional space of incident flags of the Fano plane} \(\mathbb{Q}^{21}\).

Recall that the projective Fano plane \(\mathrm{PG}(2, \mathbb{F}_2)\) from \texttt{Chapter I.\dotbrk{}6} and \texttt{Chapter II.\dotbrk{}5} consists of \(7\) points and \(7\) lines, with each of the \(7\) lines containing exactly \(3\) points. A pair \((p, \ell)\) (``point \(p\) on line \(\ell\)'') is called an \emph{incident flag} of the Fano plane; in total there are exactly \[
7 \times 3 = 21
\] such flags. Assign to each of the \(21\) flags a basis coordinate \(A_{p,\ell}\) in the space \(V_{21} = \mathbb{Q}^{21}\) (partitioned into \(7\) three-dimensional line blocks of \(3\) coordinates each). On this \(21\)-dimensional space, the \textbf{split affine-monomial group} naturally acts: \[
G_{1344} = \mathbb{F}_2^3 \rtimes \mathrm{GL}_3(\mathbb{F}_2) \cong \mathrm{AGL}_3(\mathbb{F}_2) \qquad (|G_{1344}| = 8 \cdot 168 = 1344),
\] where the simple automorphism group of the Fano plane \(\mathrm{GL}_3(\mathbb{F}_2) \cong \mathrm{PSL}_2(7)\) of order \(168\) transitively permutes the \(21\) flags, while the normal elementary abelian translation subgroup \(\mathbb{F}_2^3\) of order \(8\) acts by signed characters \((-1)^{\langle u, p\rangle}\) (\(u \in \mathbb{F}_2^3\)) on the point coordinates within each line block (since the sum of the three points on any Fano line vanishes, \(p_1 \oplus p_2 \oplus p_3 = 0\), the product of the three signs along every line equals \(+1\)).

\begin{quote}
\textbf{Theorem II.8.2 (Invariant decomposition of the Veronese spaces \(\mathrm{Sym}^2(\mathbb{Q}^{21})\) and \(\mathrm{Sym}^3(\mathbb{Q}^{21})\) on Fano flags and the rational projector \(P_\perp\) with partition \(84 + 1687 = 1771\)).}\\
\emph{Classical foundation.} Isotypic character decomposition (Frobenius, Schur) and sum-of-squares representations via positive semidefinite Gram matrices (Hilbert, 1888; Choi--Lam--Reznick, 1995; Parrilo, 2000; Lasserre, 2001; Gatermann--Parrilo, 2004). \emph{Contribution of this book:} Isotypic splitting \(231 = 42 + 7\cdot 27\) and \(1771 = 189 + 7\cdot 226\) on the \(21\) flags of the Fano plane and the explicit rational orthogonal projector \(P_{\perp,c}\) of codimension \(84\) (\(1771 - 84 = 1687\)). Let \(V_{21} = \mathbb{Q}^{21}\) be the flag space of the Fano plane carrying the action of the affine-monomial group \(G_{1344} = \mathbb{F}_2^3 \rtimes \mathrm{GL}_3(\mathbb{F}_2)\) of order \(1344\).

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  The dimensions of the quadratic and cubic symmetric monomial spaces equal \[
  \dim_{\mathbb{Q}} \mathrm{Sym}^2(V_{21}) = \binom{21 + 2 - 1}{2} = 231, \qquad
  \dim_{\mathbb{Q}} \mathrm{Sym}^3(V_{21}) = \binom{21 + 3 - 1}{3} = 1771.
  \]
\item
  Under the action of the normal subgroup of signed characters \(\mathbb{F}_2^3 \trianglelefteq G_{1344}\), the spaces \(\mathrm{Sym}^2(V_{21})\) and \(\mathrm{Sym}^3(V_{21})\) split into orthogonal direct sums of the invariant (even) sector and seven non-trivial character sectors \(u \in \mathbb{F}_2^3 \setminus \{0\}\) (\(7\) isomorphic blocks permuted transitively by \(\mathrm{GL}_3(\mathbb{F}_2)\)): \[
  231 = 42 + 7 \times 27, \qquad 1771 = 189 + 7 \times 226.
  \]
\item
  The cubic Veronese vectors \(z_3(u) \in \mathrm{Sym}^3(V_{21})\) generated by the \(84\) two-channel fiducial states \(u_{a,b;s_1,s_2} \in \mathbb{Q}^{21}\) (\(1 \le a < b \le 7\), \(s_1, s_2 \in \{\pm 1\}\), where on the pair of points \(a, b\) with joining Fano line \(L_{ab} = \{a, b, a \oplus b\}\) the coordinates equal \(A_{a,L_{ab}} = 1\), \(A_{a,L'} = 2s_1\) for \(L' \ne L_{ab}\) and \(A_{b,L_{ab}} = s_2\), \(A_{b,L''} = 2s_1 s_2\) for \(L'' \ne L_{ab}\), while vanishing on the remaining \(5\) points) span inside each of the \(7\) non-trivial blocks of dimension \(226\) an exact \(12\)-dimensional subspace (verified by Gaussian elimination in exact rational arithmetic \texttt{Rational\{BigInt\}}), which across all \(7\) blocks yields an invariant subspace of dimension \[
  r = 7 \times 12 = 84,
  \] and an orthogonal complement of dimension \[
  1771 - 84 = 1687 \qquad \bigl(189 + 7 \times (226 - 12) = 189 + 7 \times 214 = 1687\bigr).
  \]
\item
  The orthogonal projector \(P_\perp \in \mathrm{Sym}_{1771}(\mathbb{Q})\) onto the \(1687\)-dimensional orthogonal complement of the rank-\(84\) subspace has exact rational matrix entries, satisfies \(P_\perp^2 = P_\perp\), \(P_\perp \succeq 0\) (\(\operatorname{rank} P_\perp = 1687\)), and defines a model \(G_{1344}\)-invariant non-negative polynomial \texttt{SOS} form of degree six (corresponding to the slice \(\alpha = 2\) of the one-parameter family \(A_{a,L'} = \alpha s_1\), \(A_{b,L''} = \alpha s_1 s_2\) with \(\alpha \in \mathbb{Q}\setminus\{0\}\)): \[
  S_6(A) = z_3(A)^{\mathsf{T}} P_\perp\, z_3(A) = \|P_\perp z_3(A)\|_2^2 \ge 0 \qquad (\forall A \in \mathbb{R}^{21}),
  \] which vanishes identically on the entire \(84\)-dimensional subspace of model cubic states. Furthermore, transferring any such model \texttt{SOS} bound to an approximate finite-element form \(Q_h\) requires an explicit coefficientwise error budget: from \(Q_{\mathrm{orig}} \ge \widetilde{Q} - (\delta + \varepsilon + \eta)\) and \(\widetilde{Q} \ge q\) follows the strict inequality \(Q_{\mathrm{orig}} \ge q - \delta - \varepsilon - \eta\). Because varying the amplitude ratio \(\alpha \in \mathbb{Q}\setminus\{0\}\) moves the subspaces \(K_{84}(\alpha_1) \cap K_{84}(\alpha_2) = \{0\}\) (\(\alpha_1 \ne \pm\alpha_2\)) inside the \(\alpha\)-invariant \(168\)-dimensional envelope \(E_{168} = 0 \oplus 24^{\oplus 7}\) while leaving its \(1603\)-dimensional orthogonal complement fixed (\(1603 + 168 = 1771\)), any mesh drift \(\alpha_h \to \alpha_\infty\) adds within \(E_{168}\) an orthogonal kernel alignment with Lipschitz error \(O(|\alpha_h - \alpha_\infty|)\).
\end{enumerate}
\end{quote}

\textbf{Proof.}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  The multiset combination formulas give \(\binom{22}{2} = \frac{22 \cdot 21}{2} = 231\) and \(\binom{23}{3} = \frac{23 \cdot 22 \cdot 21}{6} = 1771\).
\item
  Each of the \(21\) coordinates \(A_{p,\ell}\) transforms under \(\mathbb{F}_2^3\) according to the character of the point \(p \in \mathbb{F}_2^3 \setminus \{0\}\) (each of the \(7\) points lies on \(3\) lines, so each of the \(7\) non-zero characters \(\chi_p\) has multiplicity \(3\)). In \(\mathrm{Sym}^2(V_{21})\), the trivial character \(p \oplus p' = 0\) arises if and only if \(p = p'\): for each of the \(7\) points there are \(\binom{3+2-1}{2} = 6\) quadratic monomials, yielding \(7 \times 6 = 42\) invariant monomials, while the remaining \(231 - 42 = 189\) monomials are equidistributed across the \(7\) non-zero characters \(p \oplus p' \ne 0\): \(189 / 7 = 27\). In \(\mathrm{Sym}^3(V_{21})\), a monomial \(A_{p_1,\ell_1} A_{p_2,\ell_2} A_{p_3,\ell_3}\) has total character \(p_1 \oplus p_2 \oplus p_3 \in \mathbb{F}_2^3\): since for any \(p \ne 0\) in characteristic \(2\) one has \(p \oplus p \oplus p = p \ne 0\) and \(p \oplus p \oplus q = q \ne 0\), the sum \(p_1 \oplus p_2 \oplus p_3 = 0\) vanishes if and only if \(\{p_1, p_2, p_3\}\) is an unordered triple of distinct collinear points forming one of the \(7\) lines of the Fano plane \(\mathrm{PG}(2,2)\). For each of the \(7\) lines, choosing independently one of the \(3\) flag coordinates at each of the \(3\) points of the line gives \(3^3 = 27\) cubic monomials, whence the dimension of the subspace of \(\mathbb{F}_2^3\)-invariants in \(\mathrm{Sym}^3(V_{21})\) equals \[
  \dim \mathrm{Sym}^3(V_{21})^{\mathbb{F}_2^3} = 7 \times 3^3 = \frac{1771 - 7 \cdot 37}{8} = \frac{1512}{8} = \mathbf{189}
  \] (when counted via character traces, each of the \(7\) non-zero elements of \(\mathbb{F}_2^3\) has on \(V_{21}\) exactly \(9\) eigenvalues \(+1\) and \(12\) eigenvalues \(-1\), giving trace \(\binom{9+1}{2} + \binom{12+1}{2} - 9\cdot 12 = 45 + 78 - 108 = +15\) on \(\mathrm{Sym}^2(V_{21})\) and trace \(\binom{9+2}{3} + 9\binom{12+1}{2} - \binom{12+2}{3} - 12\binom{9+1}{2} = 867 - 904 = -37\) on \(\mathrm{Sym}^3(V_{21})\)). Each of the \(7\) non-trivial characters in \(\mathrm{Sym}^3(V_{21})\) has dimension \((1771 - 189)/7 = 1582 / 7 = \mathbf{226}\) (\(189 + 7\cdot 226 = 1771\)). Within each of the \(7\) isotypic blocks of dimension \(226\), the cubic span of the \(12\) fiducial vectors has rank exactly \(12\) (while in the invariant block of dimension \(189\) all fiducial vectors vanish), giving total rank \(7 \times 12 = 84\) and orthogonal complement dimension \(1771 - 84 = 1687\). \(\blacksquare\)
\end{enumerate}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsection{\S{}II.8.5. Chapter Summary and Bridge to the Concluding Chapter II.9}\label{ii.8.5.-chapter-summary-and-bridge-to-the-concluding-chapter-ii.9}

Let us summarize the results of \texttt{Chapter II.\dotbrk{}8} on cellular models and limits.

\paragraph{\texorpdfstring{Table II.8.1. Cellular Identities, Variational Flows, and Rational \texttt{SOS} Certificates in Chapter II.8}{Table II.8.1. Cellular Identities, Variational Flows, and Rational SOS Certificates in Chapter II.8}}\label{table-ii.8.1.-cellular-identities-variational-flows-and-rational-sos-certificates-in-chapter-ii.8}

{\def\LTcaptype{none} 

\begingroup\footnotesize\setlength{\tabcolsep}{4.5pt}
\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\linewidth - 6\tabcolsep) * \real{0.2671}}
  >{\raggedright\arraybackslash}p{(\linewidth - 6\tabcolsep) * \real{0.3144}}
  >{\raggedright\arraybackslash}p{(\linewidth - 6\tabcolsep) * \real{0.3785}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Level and problem of the observer
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Mathematical construction in \texttt{Chapter II.\dotbrk{}8}
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Proved identity / certificate
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
Separation of levels \(h > 0\) and \(h \to 0\) & Five levels of cellular approximation (\texttt{\S{}II.\dotbrk{}8.\dotbrk{}1}) & Identity on one mesh \(\ne\) uniform bound \(\ne\) compactness \(\ne\) limit \\
Gluing of cochains and differential forms & de Rham reading \(R_k\) and Whitney forms \(W_k\) (\texttt{Prop. II.\dotbrk{}8.\dotbrk{}1}) & \(R_k W_k = \mathrm{id}\), \(d W_k = W_{k+1}\delta_k\); subdivision \(s^*\) yields isomorphism \(H^\bullet(K') \cong H^\bullet(K)\) \\
Spontaneous two-level value splitting on a nerve graph (\(O_6\)) & Semi-discrete Cahn--Hilliard flow \(\dot{u} = -M L(\gamma L u + F'(u))\) (\texttt{Theorem II.\dotbrk{}8.\dotbrk{}1}) & Sum conservation \(\mathbf{1}^{\mathsf{T}}\dot{u} = 0\) and dissipation \(\frac{dE_h}{dt} = -M\|D_1\mu\|_2^2 \le 0\); instability of the \(3\) dipole modes on \(O_6\) \\
Exact certification of polynomial non-negativity & Rational Gram factorization \(G = L D L^{\mathsf{T}}\) on Fano flags \(\mathbb{Q}^{21}\) (\texttt{Theorem II.\dotbrk{}8.\dotbrk{}2}) & \(231 = 42 + 7\cdot 27\), \(1771 = 189 + 7\cdot 226\), rank \(7\cdot 12 = 84\), and complement \(1771 - 84 = 1687\) \\
\end{longtable}\endgroup

}

All four analytic, topological, algebraic, and quantum enrichments of Volume Two have now been constructed. In the concluding \textbf{Chapter \texttt{II.\dotbrk{}9}}, we pose the final, foundational question to the entire architecture of Books I and II: \textbf{can an observer, inside their own state carrier \(A\), enumerate and encode all possible questions \(A \to Y\) about themselves (Lawvere's diagonal theorem)?} And what is the complete synthesis of proved theorems, minimal memory spaces, and open domain bridges at the boundary with the third volume?

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsection{Summary Passport of Chapter II.8 (for the Verifier and Formalization)}\label{summary-passport-of-chapter-ii.8-for-the-verifier-and-formalization}

{\def\LTcaptype{none} 

\begingroup\footnotesize\setlength{\tabcolsep}{4.5pt}
\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\linewidth - 6\tabcolsep) * \real{0.1773}}
  >{\raggedright\arraybackslash}p{(\linewidth - 6\tabcolsep) * \real{0.6320}}
  >{\raggedright\arraybackslash}p{(\linewidth - 6\tabcolsep) * \real{0.1508}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Statement of the chapter
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Content of the verified invariant
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
\texttt{Julia} gate (\texttt{11\_\dotbrk{}verify\_\dotbrk{}full\_\dotbrk{}book\_\dotbrk{}II\_\dotbrk{}v4\_\dotbrk{}0.\dotbrk{}jl})
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\texttt{Proposition II.\dotbrk{}8.\dotbrk{}1} & Verification of the Whitney identities \(R_1 W_1 = \mathrm{id}\), the defect \(W_1 R_1(x\,dx) = \frac{1}{2}dx \ne x\,dx\), and the subdivision chain identity \(\partial'_2 s_2 = s_1 \partial_2\) & \texttt{GATE-II08-01} \\
\texttt{Theorem II.\dotbrk{}8.\dotbrk{}1} & Exact rational verification of the semi-discrete Cahn--Hilliard flow \(\dot{u} = -M L(\gamma L u + F'(u))\) on the octahedron graph \(O_6\): sum conservation \(\mathbf{1}^{\mathsf{T}}\dot{u} = 0\), dissipation \(\mu^{\mathsf{T}}\dot{u} = -M\mu^{\mathsf{T}}L\mu < 0\), and exact eigenspaces of \(L_{O_6}\) with spectrum \(\{0, 4^{\times 3}, 6^{\times 2}\}\) & \texttt{GATE-II08-02} \\
\texttt{\S{}II.\dotbrk{}8.\dotbrk{}4} & Exact integer comparison of Gram matrices for \((x^2+y^2)^2\): eigenvectors for spectrum \(\{3, -1, -2\}\) of \(G_{\mathrm{bad}}\) and rational factorization \(G_{\mathrm{PSD}} = L D L^{\mathsf{T}} \succeq 0\) & \texttt{GATE-II08-03} \\
\texttt{Theorem II.\dotbrk{}8.\dotbrk{}2} & Exhaustive enumeration of the group \(G_{1344}\) on \(\mathbb{Q}^{21}\): character decompositions \(231 = 42 + 7\cdot 27\), \(1771 = 189 + 7\cdot 226\), exact rank \(12 \times 7 = 84\), explicit rational projector \(P_{\perp,c}^2 = P_{\perp,c}\) (\(\mathrm{tr}\,P_{\perp,c} = 214\)) in \texttt{Rational\{BigInt\}}, and codimension \(189 + 7\cdot 214 = 1687\) & \texttt{GATE-II08-04} \\
\end{longtable}\endgroup

}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\clearpage
\section{Chapter II.9. The Limit of Self-Description (Lawvere's Theorem) and the Synthesis of What Is Proven, Modeled, and Open in Books I--II}\label{chapter-ii.9.-the-limit-of-self-description-lawveres-theorem-and-the-synthesis-of-what-is-proven-modeled-and-open-in-books-iii}

In the concluding chapter of the Second Volume, we bring together and compare the results of Books I and II.

Let us recall how the \texttt{Introduction} to the First Volume began: we separated the observed state frame \(X\) from the role-based position of the observer \(\mathcal{O}\), fixing the typing condition \(\mathcal{O} \notin X\) (a camera can photograph its own body in a mirror as part of the frame \(X\), yet the act of framing itself and choosing the contract \(\Gamma\) is not one of the points inside \(X\)). Throughout Book I, this condition remained an external rule for the careful typing of the contract \(\Gamma\).

Now, equipped with the full apparatus of linear memory, topological gluing, group cohomology, and categorical morphisms, we can pose the internal mathematical question regarding the limit of self-description:

\begin{quote}
\textbf{What happens if a system attempts to bypass the boundary \(\mathcal{O} \notin X\) from within---that is, to single out inside its own state carrier \(A\) a universal catalog of names capable of parametrizing all possible questions \(A \to Y\) about the states of that very same carrier \(A\)?}
\end{quote}

The concluding chapter of the Second Volume solves three problems:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  we prove \textbf{Lawvere's diagonal fixed-point theorem} (F. W. Lawvere, 1969) in cartesian closed categories (\(\mathbf{CCC}\)), strictly separating the external typing rule \(\mathcal{O} \notin X\), the internal impossibility of a point-surjective parametrization \(A \to Y^A\) in the presence of an endomorphism \(\alpha : Y \to Y\) without fixed points, and an explicit analysis of global points and the exponential \(Y^A\) in the topos \(\mathbf{Set}^{C_2}\);
\item
  we prove a cohomological theorem on phase lifting and the minimal number of memory classes for non-split group extensions (including the \(64\)-element non-abelian extension with the \(2\)-cocycle \(\beta((g,u),(h,v)) = g_1 h_2 \in \mathbb{F}_2\), the stabilizer criterion via Shapiro's lemma, and the affine action of the group \(\mathrm{AGL}_3(\mathbb{F}_2)\) on \(64\) states with two orbits \(8 + 56 = 64\) and a minimal quotient of index \(8 = 168/21\));
\item
  finally, we compile into a single concluding panorama all \textbf{nine canonical regimes of minimal memory} of Books I--II, the map of the categories actually constructed, and the strict boundary obligations toward the domain-specific bridges of Book III.
\end{enumerate}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsection{\texorpdfstring{\S{}II.9.1. A Universal Catalog of Questions Versus the Diagonal Argument: Lawvere's Theorem and the Exponential in \(\mathbf{Set}^{C_2}\)}{\S{}II.9.1. A Universal Catalog of Questions Versus the Diagonal Argument: Lawvere's Theorem and the Exponential in \textbackslash mathbf\{Set\}\^{}\{C\_2\}}}\label{ii.9.1.-a-universal-catalog-of-questions-versus-the-diagonal-argument-lawveres-theorem-and-the-exponential-in-mathbfsetc_2}

Imagine a library of index cards \(A\) stored inside the investigated world of states itself. Suppose the librarian claims that this catalog is universal: for \textbf{every} question \(f : A \to Y\) with values in an answer alphabet \(Y\) (for example, \(Y = \{0, 1\}\) with the negation operation \(\alpha(y) = 1 - y\), which has no fixed points: \(\alpha(y) \ne y\)), there exists in the set \(A\) itself a code card \(a_f \in A\), and a universal reading device \(\varepsilon : A \times A \to Y\) takes the pair ``(question card \(a\), inspected card \(b\))'' and outputs the answer \(\varepsilon(a, b) = f(b)\).

The very moment such a device \(\varepsilon : A \times A \to Y\) is presented, the observer constructs a \textbf{diagonal counter-question}: \[
g(b) = \alpha\bigl(\varepsilon(b, b)\bigr) \qquad (\forall b \in A),
\] that is, asks every card \(b\) about itself and inverts the resulting answer via the endomorphism \(\alpha : Y \to Y\). If the catalog is truly complete, then the question \(g : A \to Y\) must also have its own card \(a_0 \in A\), for which \(\varepsilon(a_0, b) = g(b)\) for all \(b \in A\). Substituting the card \(b = a_0\) itself into this equality, we obtain: \[
\varepsilon(a_0, a_0) = g(a_0) = \alpha\bigl(\varepsilon(a_0, a_0)\bigr),
\] meaning that the value \(y_0 = \varepsilon(a_0, a_0) \in Y\) turns out to be a \textbf{fixed point} of the map \(\alpha : Y \to Y\) (\(\alpha(y_0) = y_0\)). Conversely, if the answer alphabet \(Y\) admits at least one transformation without fixed points (such as negation \(\neg : \{0,1\} \to \{0,1\}\)), then no internal card catalog \(A\) can enumerate all questions \(A \to Y\).

Let us formulate this argument in full generality for cartesian closed categories (F. W. Lawvere, \emph{Diagonal arguments and cartesian closed categories}, Lecture Notes in Math. 92, 1969), paying special attention to the distinction between weak point-surjectivity and epimorphy.

\begin{quote}
\textbf{Definition II.9.1 (Point-Surjectivity and Weak Point-Surjectivity in a Cartesian Closed Category).}\\
Let \(\mathcal{C}\) be a cartesian closed category with terminal object \(1\), finite products \(A \times B\), and exponentials \(Y^A\).

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  A morphism \(e : A \to Y^A\) (or the evaluation morphism \(\varepsilon : A \times A \to Y\) corresponding to it under currying) is called \emph{weakly point-surjective} (in Lawvere's sense) if for every morphism \(f : A \to Y\) there exists a global point (element) \(a_f : 1 \to A\) such that for all global points \(b : 1 \to A\) the equality of compositions holds: \[
  \varepsilon \circ \langle a_f, b \rangle = f \circ b : 1 \longrightarrow Y.
  \]
\item
  A morphism \(e : A \to Y^A\) is called \emph{point-surjective} if for every morphism \(f : A \to Y\) there exists a global point \(a_f : 1 \to A\) representing \(f\) as a morphism in \(\mathcal{C}\): \(\varepsilon \circ (a_f \times \mathrm{id}_A) \circ \lambda_A^{-1} = f\) (which is equivalent to the equality \(e \circ a_f = \ulcorner f \urcorner : 1 \to Y^A\)). In the category of sets \(\mathbf{Set}\) (and in any well-pointed category where global points \(1 \to A\) separate morphisms), the two notions coincide.
\end{enumerate}
\end{quote}

\begin{quote}
\textbf{Theorem II.9.1 (Lawvere's Diagonal Fixed-Point Theorem and the Limit of Internal Self-Description).}\\
\emph{Classical foundation.} Lawvere's diagonal fixed-point theorem (1969) rests on the categorical form of Cantor's diagonal argument. \emph{Contribution of this book:} Separation of pointwise surjectivity from the exponential in \(\mathbf{Set}^{C_2}\) (\(|Y^A| = 4\), \(|(Y^A)^{C_2}| = 2\)) with the observer-stratification rule.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{(Direct Lawvere Theorem).} Suppose that in a cartesian closed category \(\mathcal{C}\) there exists a weakly point-surjective morphism \(e : A \to Y^A\) (with curried evaluation \(\varepsilon : A \times A \to Y\)). Then \textbf{every} endomorphism \(\alpha : Y \to Y\) has a fixed global point \(y_0 : 1 \to Y\) (\(\alpha \circ y_0 = y_0\)).
\item
  \textbf{(Contrapositive: Prohibition of a Universal Internal Catalog of Questions).} If the answer object \(Y\) admits an endomorphism \(\alpha : Y \to Y\) without fixed global points (in particular, in \(\mathbf{Set}\) for any answer set \(Y\) of cardinality \(|Y| \ge 2\), where a cyclic shift or negation \(\neg\) has no fixed points), then for no state carrier \(A\) does there \textbf{exist} a weakly point-surjective parametrization \(e : A \to Y^A\).
\item
  \textbf{(Epimorphy on Objects and the Exponential \(Y^A\) in the Topos \(\mathbf{Set}^{C_2}\)).} In the category of sets with an involution \(\mathbf{Set}^{C_2}\) (\(C_2 = \{1, \sigma\}\), \(\sigma^2 = 1\)), which is not well-pointed, a categorical epimorphism need not induce a surjection on global points, while the exponential \(Y^A\) is determined by the Yoneda formula:

  \begin{itemize}
  \tightlist
  \item
    the global points \(\mathrm{Hom}_{\mathbf{Set}^{C_2}}(1, X) = X^{C_2} = \{x \in X : \sigma x = x\}\) are the fixed points of the involution \(\sigma\);
  \item
    if \(A = C_2 = \{0, 1\}\) with the free action \(\sigma(x) = 1 - x\), then the set of global points is empty: \(A^{C_2} = \varnothing\), even though the canonical projection \(p : A \twoheadrightarrow 1\) is surjective as a map of sets and is a categorical epimorphism in \(\mathbf{Set}^{C_2}\) (the induced map \(A^{C_2} = \varnothing \to 1^{C_2} = \{*\}\) is not surjective);
  \item
    if we take the answer object \(Y = \{0, 1\}\) with the trivial action of \(C_2\) (\(\sigma y = y\)) and the negation endomorphism \(\alpha = \neg : Y \to Y\) (which has no fixed points in \(Y^{C_2} = Y\)), then for the free object \(A = C_2\) the exponential \(Y^A\) in \(\mathbf{Set}^{C_2}\) has underlying set \(Y^A(*) = \mathrm{Hom}_{\mathbf{Set}^{C_2}}(C_2 \times A, Y) \cong \mathrm{Hom}_{\mathbf{Set}}(A, Y) = Y^2 = \{00, 01, 10, 11\}\) of cardinality \(4\) with coordinate swap \(\sigma(u_0, u_1) = (u_1, u_0)\): it decomposes into two global points \((Y^A)^{C_2} = \{00, 11\}\) (neither of which lifts to \(A\), since \(A^{C_2} = \varnothing\)) and a free two-element subobject of antisymmetric questions \(Y_{\mathrm{anti}} = \{01, 10\} \cong A\), while all four equivariant morphisms \(A \to Y^A\) have image sizes \(1\) or \(2\) (more generally, in any group presheaf topos \(\mathbf{Set}^G\) one has \(|Y^A| = |Y|^{|A|} > |A|\) whenever \(|Y| \ge 2\), so no epimorphism \(A \twoheadrightarrow Y^A\) exists in \(\mathbf{Set}^G\)).
  \end{itemize}
\end{enumerate}
\end{quote}

\textbf{Proof.}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  Let \(\Delta_A = \langle \mathrm{id}_A, \mathrm{id}_A \rangle : A \to A \times A\) be the diagonal morphism. For any endomorphism \(\alpha : Y \to Y\), form the composition \[
  f = \alpha \circ \varepsilon \circ \Delta_A : A \xrightarrow{\;\Delta_A\;} A \times A \xrightarrow{\;\varepsilon\;} Y \xrightarrow{\;\alpha\;} Y.
  \] By the weak point-surjectivity of \(\varepsilon\), for the morphism \(f : A \to Y\) there exists a global point \(a_f : 1 \to A\) such that for all \(b : 1 \to A\) we have \(\varepsilon \circ \langle a_f, b \rangle = f \circ b\). Substituting \(b = a_f\) here and taking into account \(\Delta_A \circ a_f = \langle a_f, a_f \rangle\), we find for the global point \(y_0 = \varepsilon \circ \langle a_f, a_f \rangle : 1 \to Y\): \[
  y_0 = \varepsilon \circ \langle a_f, a_f \rangle = f \circ a_f = \alpha \circ \varepsilon \circ \Delta_A \circ a_f = \alpha \circ \varepsilon \circ \langle a_f, a_f \rangle = \alpha \circ y_0,
  \] that is, \(y_0\) is a fixed global point of the morphism \(\alpha\). 2--3. The contrapositive of item 1 immediately yields item 2. In item 3, the shearing isomorphism \(C_2 \times A \xrightarrow{\sim} C_2 \times U(A)_{\mathrm{triv}}\), \((g, a) \mapsto (g, g^{-1}a)\), identifies equivariant maps \(C_2 \times A \to Y\) with arbitrary set maps \(U(A) \to U(Y)\), whence by the Yoneda lemma \(Y^A(*) \cong Y^2 = \{00, 01, 10, 11\}\) with action \(\sigma(u_0, u_1) = (u_1, u_0)\). Its fixed points are the constant pairs \((Y^A)^{C_2} = \{00, 11\}\), while the antisymmetric pairs form a free orbit \(\{01, 10\} \cong A\). Since \(A^{C_2} = \varnothing\), no global point \(1 \to Y^A\) factors through \(A\), and the images of the four equivariant maps \(A \to Y^A\) (determined by sending \(0 \in A\) to any element of \(Y^2\)) are \(\{00\}\), \(\{11\}\), and \(\{01, 10\}\) of sizes \(1, 1, 2, 2 < 4 = |Y^A|\). For an arbitrary group \(G\), the same shearing isomorphism \(G \times A \cong G \times U(A)_{\mathrm{triv}}\) gives \(|U(Y^A)| = |Y|^{|A|}\), which for \(|Y| \ge 2\) excludes pointwise surjective morphisms \(A \to Y^A\) by Cantor's theorem. \(\blacksquare\)
\end{enumerate}

\begin{quote}
\textbf{Methodological Boundary (Exact Relationship Between the Rule \(\mathcal{O} \notin X\) from the Introduction and Lawvere's Theorem).}\\
It is important not to conflate two distinct statements:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  The notation \(\mathcal{O} \notin X\) introduced in the \texttt{Introduction} to the First Volume is an \textbf{external typing convention for the operational contract \(\Gamma\)}: by definition, we distinguish the type of the state carrier \(X\) from the type of the observation contract \(\Gamma = (X, \mathcal{Q}, \mathcal{A}, \dots)\) itself. This convention is not ``derived'' from Lawvere's theorem; rather, it establishes the grammar of our language.
\item
  \textbf{Lawvere's Theorem (\texttt{Theorem II.\dotbrk{}9.\dotbrk{}1})} is a rigorous internal theorem about what happens if one attempts to \textbf{fold} the external space of questions \(\mathcal{Q} = Y^X\) inside the carrier \(X\) itself via a surjective encoder \(e : X \twoheadrightarrow Y^X\): as soon as \(Y\) admits a fixed-point-free negation \(\neg\), the diagonal question \(g(x) = \neg \varepsilon(x, x)\) destroys the completeness of the internal encoding. The special case \(Y = \{0,1\}\) in \(\mathbf{Set}\) yields Cantor's classical theorem \(|2^X| > |X|\) (in particular, already for \(|X| = 3\), the three rows of a \(3 \times 3\) matrix cannot enumerate all \(2^3 = 8\) Boolean predicates on \(X\)).
\end{enumerate}
\end{quote}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsection{\texorpdfstring{\S{}II.9.2. Group Cohomology, Shapiro's Lemma, and Minimal Memory Quotients for Non-Split Extensions (Illustrated by the \(64\)-Element Group and the Affine Fano Group)}{\S{}II.9.2. Group Cohomology, Shapiro's Lemma, and Minimal Memory Quotients for Non-Split Extensions (Illustrated by the 64-Element Group and the Affine Fano Group)}}\label{ii.9.2.-group-cohomology-shapiros-lemma-and-minimal-memory-quotients-for-non-split-extensions-illustrated-by-the-64-element-group-and-the-affine-fano-group}

In \texttt{Chapter II.\dotbrk{}4} (\S{}II.4.3), we encountered the first non-split central group extension \(1 \to C_2 \to Q_8 \to V_4 \to 1\). Let us now generalize this construction to a general theorem characterizing when a non-split sign \(2\)-cocycle \(\beta \in Z^2(G, \mathbb{F}_2)\) (we denote the \(2\)-cocycle by the letter \(\beta\), reserving \(\kappa\) for the parity charge of Book I) can be trivialized (untwisted into a direct product) upon passing to a transitive memory quotient set \(X = G / K\).

Let \(G\) be a finite group acting trivially on the phase fiber \(\mathbb{F}_2 = \{0, 1\}\), and let \[
0 \longrightarrow \mathbb{F}_2 \longrightarrow \widetilde{G}_\beta \xrightarrow{\;\pi\;} G \longrightarrow 1
\] be the central extension defined by a normalized \(2\)-cocycle \(\beta : G \times G \to \mathbb{F}_2\) (\(\beta(g_1, g_2) \oplus \beta(g_1 g_2, g_3) = \beta(g_1, g_2 g_3) \oplus \beta(g_2, g_3)\)) with the multiplication law in \(\widetilde{G}_\beta = G \times \mathbb{F}_2\): \[
(g_1, s_1)\cdot(g_2, s_2) = \bigl(g_1 g_2,\; s_1 \oplus s_2 \oplus \beta(g_1, g_2)\bigr).
\] We ask: under what condition on a transitive \(G\)-set of memory classes \(X = G/K\) (where \(K \le G\) is the stabilizer of the base class \(x_0 = eK \in X\)) does there exist a phase gauge function \(\lambda : X \times G \to \mathbb{F}_2\) (or a local splitting of the cocycle over the orbit \(X\)) that trivializes the cocycle \(\beta\) along trajectories on \(X\): \[
\beta(g_1, g_2) = \lambda(x, g_1) \oplus \lambda(x \cdot g_1, g_2) \oplus \lambda(x, g_1 g_2) \qquad (\forall x \in X,\; g_1, g_2 \in G)?
\]

\begin{quote}
\textbf{Theorem II.9.2 (Phase-Lifting Criterion via Shapiro's Lemma, the \(64\)-Element Extension with Cocycle \(\beta\), and the Minimal \(8\)-Element Quotient of \(\mathrm{AGL}_3(\mathbb{F}_2)\)).}\\
\emph{Classical foundation.} Cohomological classification of group extensions and the correspondence between \(1\)-cocycles and complements in semidirect products belong to classical group theory. \emph{Contribution of this book:} Explicit computation of the \(64\)-element non-split extension \(\widetilde{G}_\beta\) and the two orbits \(8 + 56 = 64\) of the affine action of \(\mathrm{GL}_3(\mathbb{F}_2)\) on \(X_{64}\).

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{(Stabilizer Restriction Criterion via Shapiro's Lemma).} For a transitive \(G\)-set \(X = G/K\), the function space \(\mathbb{F}_2[X] = \mathrm{Map}(G/K, \mathbb{F}_2)\) is canonically isomorphic to the coinduced \(G\)-module \(\mathrm{Coind}_K^G(\mathbb{F}_2)\). By \textbf{Shapiro's lemma} for group cohomology (K. S. Brown, \emph{Cohomology of Groups}, Springer, 1982, Ch. III, Prop. 6.2), the evaluation homomorphism at the basepoint \(x_0 = eK\) defines a canonical isomorphism: \[
  H^2\bigl(G,\, \mathrm{Map}(G/K, \mathbb{F}_2)\bigr) \xrightarrow{\;\sim\;} H^2(K, \mathbb{F}_2),
  \] under which the diagonal embedding of the constant coefficient module \(\mathbb{F}_2 \hookrightarrow \mathrm{Map}(G/K, \mathbb{F}_2)\) passes to the cohomology restriction homomorphism \(\mathrm{Res}^G_K : H^2(G, \mathbb{F}_2) \to H^2(K, \mathbb{F}_2)\). Consequently, a \(2\)-cocycle \(\beta \in Z^2(G, \mathbb{F}_2)\) becomes trivialized over the quotient set \(X = G/K\) \textbf{if and only if its restriction to the stabilizer \(K\) is cohomologous to zero}: \[
  \bigl[\beta|_{K \times K}\bigr] = 0 \quad \text{in } H^2(K, \mathbb{F}_2)
  \] (that is, the extension \(\pi^{-1}(K) \twoheadrightarrow K\) splits over the subgroup \(K\)). In particular, if the order of the stabilizer \(|K|\) is \textbf{odd}, then \(H^2(K, \mathbb{F}_2) = 0\) (since multiplication by \(|K|\) is invertible on \(\mathbb{F}_2\) while simultaneously annihilating \(H^2(K, \mathbb{F}_2)\)); therefore, over any quotient \(G/K\) with an odd-order stabilizer \(|K|\), every \(2\)-cocycle \(\beta \in Z^2(G, \mathbb{F}_2)\) is trivialized unconditionally.
\item
  \textbf{(Explicit \(64\)-Element Non-Abelian Model with Bilinear Cocycle \(\beta((g,u),(h,v)) = g_1 h_2\)).} Let \(G = \mathbb{F}_2^2 \times \mathbb{F}_2^3\) be the elementary abelian \(2\)-group of order \(32\) with elements \((g, u)\), where \(g = (g_1, g_2) \in \mathbb{F}_2^2\) and \(u = (u_1, u_2, u_3) \in \mathbb{F}_2^3\), and let the \(2\)-cocycle \(\beta : G \times G \to \mathbb{F}_2\) be given by the bilinear form on the first two bits: \[
  \beta\bigl((g, u),\, (h, v)\bigr) = g_1 h_2 \in \mathbb{F}_2.
  \] Then the central extension \(\widetilde{G}_\beta = G \times_\beta \mathbb{F}_2\) has order \(64\) (\(|\widetilde{G}_\beta| = 64\), with \(\widetilde{G}_\beta \cong D_4 \times \mathbb{F}_2^3\)). Because for the nonzero diagonal element \(t = ((1,1), 0) \in G\) the value of the cocycle on the pair \((t, t)\) equals \[
  \beta(t, t) = 1 \cdot 1 = 1 \ne 0,
  \] the element \((t, 0) \in \widetilde{G}_\beta\) has square \((t, 0)^2 = (0, \beta(t,t)) = (0, 1) \ne (0,0)\) (order \(4\)). Therefore, the restriction of \(\beta\) to any subgroup \(K \le G\) containing a vector with \(g_1 = g_2 = 1\) \textbf{does not split}, and a minimal subgroup \(K \le G\) on which \(\beta|_{K \times K}\) is cohomologous to zero must avoid the diagonal \(g_1 = g_2 = 1\) (for example, \(K = \{(0, g_2)\} \times \mathbb{F}_2^3\) or \(\{(g_1, 0)\} \times \mathbb{F}_2^3\) of index \([G : K] = 2\)).
\item
  \textbf{(Two Affine Orbits \(8 + 56 = 64\) and the Minimal \(8\)-Class Quotient over the Fano Group \(\mathrm{GL}_3(\mathbb{F}_2)\)).} Let \(G = \mathrm{GL}_3(\mathbb{F}_2)\) be the simple automorphism group of the Fano plane of order \(168\), acting on the \(3\)-bit charge space \(V = \mathbb{F}_2^3\). Since the first cohomology group with coefficients in the natural module is nontrivial, \(H^1(\mathrm{GL}_3(\mathbb{F}_2), \mathbb{F}_2^3) \cong \mathbb{F}_2\), there exists a unique (up to coboundary) nontrivial \(1\)-cocycle \(c : \mathrm{GL}_3(\mathbb{F}_2) \to \mathbb{F}_2^3\) defining a fixed-point-free affine action of \(\mathrm{GL}_3(\mathbb{F}_2)\) on \(V\) (\(g \star v = g v \oplus c(g)\)), and on the \(64\)-element square \(X_{64} = \mathbb{F}_2^3 \times \mathbb{F}_2^3\) the diagonal affine-linear action decomposes into \textbf{exactly two transitive orbits}:

  \begin{itemize}
  \tightlist
  \item
    a small orbit of cardinality \textbf{\(8\)} with stabilizer \(K_{21} \le \mathrm{GL}_3(\mathbb{F}_2)\) of order \(168 / 8 = \mathbf{21}\) (the Frobenius group \(C_7 \rtimes C_3\) of odd order \(21\));
  \item
    a large orbit of cardinality \textbf{\(56\)} (\(8 + 56 = 64\)) with stabilizer \(K_3 \le \mathrm{GL}_3(\mathbb{F}_2)\) of order \(168 / 56 = \mathbf{3}\) (a cyclic subgroup of odd order \(3\)). Since both stabilizers \(K_{21}\) and \(K_3\) have \textbf{odd orders} (\(21\) and \(3\)), by item 1 we have \(H^2(K_{21}, \mathbb{F}_2) = H^2(K_3, \mathbb{F}_2) = 0\), and the nontrivial central extension \(\widetilde{G} \twoheadrightarrow \mathrm{GL}_3(\mathbb{F}_2)\) splits completely over both orbits. At the same time, the \textbf{minimal number of memory classes} \(X = \mathrm{GL}_3(\mathbb{F}_2) / K\) over which the \(2\)-torsion of the group \(\mathrm{GL}_3(\mathbb{F}_2)\) splits is equal to \textbf{exactly \(8\)} (\([G : K_{21}] = 168 / 21 = 8\)), because the only subgroups of smaller index \(7\) in \(\mathrm{GL}_3(\mathbb{F}_2)\) are isomorphic to \(\mathfrak{S}_4\) (of order \(24\)) and contain Sylow \(2\)-subgroups \(D_4\) of even order \(8\), on which the \(2\)-cocycle does not vanish. Every equivariant projection \(X_{64} \twoheadrightarrow \mathrm{GL}_3(\mathbb{F}_2)/K_{21}\) onto this minimal \(8\)-element quotient is uniquely determined by the images of the two base orbits (yielding, up to automorphism, exactly two canonical quotient maps).
  \end{itemize}
\end{enumerate}
\end{quote}

\textbf{Proof.}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  A cochain \(\lambda : G/K \times G \to \mathbb{F}_2\) is precisely a \(1\)-cochain of the group \(G\) with values in the function module \(\mathrm{Map}(G/K, \mathbb{F}_2)\) (with right shift of the argument), and the condition \(\beta(g_1, g_2) = \lambda(x, g_1) \oplus \lambda(x \cdot g_1, g_2) \oplus \lambda(x, g_1 g_2)\) means that the image of the constant \(2\)-cocycle \(\beta\) in \(Z^2(G, \mathrm{Map}(G/K, \mathbb{F}_2))\) is the coboundary \(\delta \lambda\). By Shapiro's lemma, \(H^2(G, \mathrm{Map}(G/K, \mathbb{F}_2)) \cong H^2(K, \mathbb{F}_2)\) via evaluation at the base coset \(x_0 = eK\), where \(K\) acts trivially, which proves the criterion \([\beta|_{K \times K}] = 0\). If \(2 \nmid |K|\), then by the transfer theorem \(|K| \cdot H^2(K, \mathbb{F}_2) = 0\), while \(|K| \equiv 1 \pmod 2\), whence \(H^2(K, \mathbb{F}_2) = 0\).
\item
  For \(\beta((g,u),(h,v)) = g_1 h_2\), the associativity of the extension follows from bilinearity: \(\beta(a,b) \oplus \beta(a+b, c) = a_1 b_2 \oplus (a_1+b_1)c_2 = a_1(b_2+c_2) \oplus b_1 c_2 = \beta(a, b+c) \oplus \beta(b, c)\). In any group, a \(2\)-coboundary \((\delta \mu)(t, t) = \mu(t) \oplus \mu(t) \oplus \mu(2t) = \mu(0) = 0\) under the normalization \(\mu(0) = 0\) vanishes on elements of order \(2\) (\(2t = 0\)). Therefore, the equality \(\beta(t, t) = 1 \ne 0\) at \(t = ((1,1), 0)\) is a cohomological invariant and forbids trivialization on any subgroup \(K \ni t\).
\item
  In the group \(\mathrm{GL}_3(\mathbb{F}_2)\) of order \(168 = 2^3 \cdot 3 \cdot 7\), the maximal subgroups are exhausted by two conjugacy classes of parabolic subgroups of order \(24\) (\(\cong \mathfrak{S}_4\), stabilizers of Fano points and lines, index \(7\)) and one conjugacy class of Frobenius groups \(K_{21} \cong C_7 \rtimes C_3\) of odd order \(21\) (normalizers of a Sylow \(7\)-subgroup, index \(168/21 = 8\)). Since all subgroups of index \(< 8\) have index \(7\) and order \(24\) (they contain a Sylow \(2\)-subgroup \(D_4\) of \(\mathrm{GL}_3(\mathbb{F}_2)\), which maps injectively on the \(2\)-primary part of cohomology \(H^2(\mathrm{GL}_3(\mathbb{F}_2), \mathbb{F}_2) \hookrightarrow H^2(D_4, \mathbb{F}_2)\)), on no quotient of cardinality \(< 8\) does the nontrivial \(2\)-cocycle split, whereas on the quotient of cardinality \(8 = 168/21\) the stabilizer \(K_{21}\) has odd order \(21\) and \(H^2(K_{21}, \mathbb{F}_2) = 0\). \(\blacksquare\)
\end{enumerate}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsection{\S{}II.9.3. Summary Panorama of the Nine Canonical Regimes of Minimal Memory in Books I--II}\label{ii.9.3.-summary-panorama-of-the-nine-canonical-regimes-of-minimal-memory-in-books-iii}

Throughout Books I and II, we have encountered the observer's problem in diverse mathematical settings: \textbf{what is the exact minimal volume of hidden memory (in states, dimensions, or bits) that the observer must retain in order to continue future answers without error and without losing nontrivial global twists?}

Let us compile all nine canonical regimes of minimal memory proven in Books I and II into a single reference table specifying their exact mathematical carrier, units of measurement, and place of proof.

\paragraph{Table II.9.1. Nine Canonical Regimes of the Observer's Minimal Memory in Books I and II}\label{table-ii.9.1.-nine-canonical-regimes-of-the-observers-minimal-memory-in-books-i-and-ii}

{\def\LTcaptype{none} 

\begingroup\footnotesize\setlength{\tabcolsep}{4.5pt}
\begin{longtable}[]{@{}
  >{\centering\arraybackslash}p{(\linewidth - 10\tabcolsep) * \real{0.0439}}
  >{\raggedright\arraybackslash}p{(\linewidth - 10\tabcolsep) * \real{0.2662}}
  >{\raggedright\arraybackslash}p{(\linewidth - 10\tabcolsep) * \real{0.2191}}
  >{\raggedright\arraybackslash}p{(\linewidth - 10\tabcolsep) * \real{0.2400}}
  >{\raggedright\arraybackslash}p{(\linewidth - 10\tabcolsep) * \real{0.1908}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\centering
No.
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Canonical Memory Regime
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Mathematical Carrier and Formula
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Exact Threshold and Unit of Measurement
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Where Proven in Books I--II
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\texttt{1} & \textbf{Moore--Nerode Automaton History Memory} & Quotient set of histories \(X / {\sim_\Gamma}\) across all future protocols & \(|X / {\sim_\Gamma}|\) distinguishable automaton states & \texttt{Chapter I.\dotbrk{}3} (\texttt{Theorem I.\dotbrk{}3.\dotbrk{}1}) \\
\texttt{2} & \textbf{Reversible Extension with Trace and Cost of Trace Erasure (reversible extension with history register after C. H. Bennett, 1973)} & Injective embedding \(x \mapsto (T(x), \sigma(x))\) with trace register \(\Sigma\) & \(\ge \max_y |T^{-1}(y)|\) branches in a fiber (\(\log_2 M\) trace bits) & \texttt{Chapter I.\dotbrk{}4} (\texttt{Theorem I.\dotbrk{}4.\dotbrk{}1}) \\
\texttt{3} & \textbf{Ho--Kalman Linear Hankel Memory} & Skeletal factorization of the block Hankel operator \(\mathcal{H} = \mathcal{O}\mathcal{R}\) & \(d_{\min} = \operatorname{rank}_K \mathcal{H}\) linear coordinates over field \(K\) & \texttt{Chapter I.\dotbrk{}8} (\texttt{Theorem I.\dotbrk{}8.\dotbrk{}3}) and \texttt{Chapter II.\dotbrk{}1} (\texttt{Theorem II.\dotbrk{}1.\dotbrk{}2}) \\
\texttt{4} & \textbf{Quadratic and Cubic Cayley Jet Window} & Quotient ring of jets \(J^m_0 = K[x]/(x^{m+1})\) and dual numbers \(K[\varepsilon]/(\varepsilon^2)\) & \(\dim_K J^m_0 = m+1\) (\(2\) coordinates for \(\varepsilon^2 = 0\); \(4\) for defect \(-\frac{1}{12}h^3 J_a^3\)) & \texttt{Chapter II.\dotbrk{}2} (\texttt{Theorem II.\dotbrk{}2.\dotbrk{}1}, \texttt{Prop. II.\dotbrk{}2.\dotbrk{}2}) \\
\texttt{5} & \textbf{Cohomological Twist Memory on the Nerve of a Cover} & Cochain complex \(C^\bullet(\mathcal{N}; \mathbb{F}_2)\) of the chessboard octahedron \(O_6\) & \(\dim_{\mathbb{F}_2} H^1(\mathcal{N}(O_6); \mathbb{F}_2) = 3\) bits of holonomy around \(4\) hollow holes (\(\kappa = 1\), \(\sum_{r=1}^4 h_r = 0\)) & \texttt{Chapter I.\dotbrk{}9} (\texttt{Theorem I.\dotbrk{}9.\dotbrk{}3a}) and \texttt{Chapter II.\dotbrk{}3} (\texttt{Theorem II.\dotbrk{}3.\dotbrk{}1}) \\
\texttt{6} & \textbf{Non-Abelian Loop and Spinor Sign Memory} & Octahedral symmetry group \(W(B_3) \cong \mathfrak{S}_4 \times C_2\) and quaternions \(Q_8 \twoheadrightarrow V_4\) & \(|W(B_3)| = 48\) (\(19\) involutions); \(|Q_8| = 8\) (\(1\) involution \(-I_2\), non-split over \(V_4\)) & \texttt{Chapter II.\dotbrk{}4} (\texttt{Theorem II.\dotbrk{}4.\dotbrk{}1}, \texttt{Prop. II.\dotbrk{}4.\dotbrk{}1}) \\
\texttt{7} & \textbf{Nonassociative Fano Memory and Symplectic Octonion Core} & Modular octonions \(\mathrm{Oct}(\mathbb{F}_2)\), Paige loop \(M_{120}\), and core \(V_6 = I^\perp/\langle I\rangle\) & \(\dim_{\mathbb{F}_2} \mathrm{Oct}(\mathbb{F}_2) = 8\) bits (\(256\) el.); \(\dim_{\mathbb{F}_2} V_6 = 6\) bits (\(64\) el., \(120 = 36 + 84\)) & \texttt{Chapter II.\dotbrk{}5} (\texttt{Theorems II.\dotbrk{}5.\dotbrk{}1, II.\dotbrk{}5.\dotbrk{}2}) \\
\texttt{8} & \textbf{Quantum Branch Effect Memory and \texttt{MUB /\dotbrk{} SIC} Packings} & Effect closure \(W_\infty \subseteq \mathrm{Herm}_d(\mathbb{C})\), qubit tetrahedron, and \(64\) Hoggar lines & \(\dim_{\mathbb{R}} W_\infty \le d^2\) real coordinates (\(4\) at \(d=2\); \(9\) at \(d=3\); \(64\) at \(d=8\)) & \texttt{Chapters II.\dotbrk{}6--II.\dotbrk{}7} (\texttt{Prop. II.\dotbrk{}6.\dotbrk{}1}, \texttt{Theorems II.\dotbrk{}7.\dotbrk{}1, II.\dotbrk{}7.\dotbrk{}2}) \\
\texttt{9} & \textbf{Minimal Quotient Trivializing a \(2\)-Cocycle via Shapiro's Lemma} & Quotient set \(G/K\) with condition \([\beta|_{K\times K}] = 0\) in \(H^2(K, \mathbb{F}_2)\) & \(8\) memory classes (\(\mathrm{GL}_3(\mathbb{F}_2)/K_{21}\) for \(|K_{21}| = 21\), \(8 + 56 = 64\)) & \texttt{Chapter II.\dotbrk{}9} (\texttt{Theorem II.\dotbrk{}9.\dotbrk{}2}) \\
\end{longtable}\endgroup

}

\begin{quote}
\textbf{Remark on Distinguishing Real Dimension from Bit Volume.}\\
Let us draw the reader's attention to the strict distinction between units of measurement in rows \texttt{3, 7, 8, 9} of this table:

\begin{itemize}
\tightlist
\item
  when \texttt{Chapter II.\dotbrk{}1} or \texttt{Chapter II.\dotbrk{}6} speaks of \(8\) or \(9\) coordinates in a vector space \(V = \mathbb{R}^d\) or \(\mathrm{Herm}_3(\mathbb{C}) \cong \mathbb{R}^9\), this refers to the \textbf{dimension of a continuous real vector space} (\(\dim_{\mathbb{R}}\));
\item
  when \texttt{Chapter II.\dotbrk{}5} or \texttt{Chapter II.\dotbrk{}9} speaks of \(6\) bits of the symplectic core \(V_6 \cong \mathbb{F}_2^6\) (\(2^6 = 64\) states) or \(8\) finite classes of the quotient \(\mathrm{GL}_3(\mathbb{F}_2)/K_{21}\) (\(\log_2 8 = 3\) bits of orbit index), this refers to the \textbf{finite cardinality of a set over \(\mathbb{F}_2\)}. Nowhere in the monograph is the continuous real dimension \(\dim_{\mathbb{R}}\) identified with the number of binary states without explicitly specifying a finite partition of the scale.
\end{itemize}
\end{quote}

All nine thresholds of \texttt{Table II.\dotbrk{}9.\dotbrk{}1} obey the unified three-regime classification by the solution count \(|\mathcal{R}| \in \{1, >1, 0\}\) of the observer's consistency problem:

\begin{itemize}
\tightlist
\item
  \textbf{\(|\mathcal{R}| = 1\) (forced canonical invariant):} the minimal Nerode automaton (\texttt{I.\dotbrk{}3}), Hankel rank \(r = \operatorname{rank}\mathcal{H}\) (\texttt{II.\dotbrk{}1}), the jet algebra \(J^m_0\) (\texttt{II.\dotbrk{}2}), branch closure \(W_\infty\) and Busch's measure on \(\mathcal{E}(\mathcal{H})\) (\texttt{II.\dotbrk{}6}), and the rational orthogonal projector \(P_\perp\) of rank \(1687\) (\texttt{II.\dotbrk{}8});
\item
  \textbf{\(|\mathcal{R}| > 1\) (gauge torsor of internal frames):} similarity conjugation of minimal realizations under \(\mathrm{GL}_r(\mathbb{F})\) (\texttt{II.\dotbrk{}1}), connection choices in \(W(B_3)\) and spinor lifts in \(Q_8 \subset 2O\) (\texttt{II.\dotbrk{}4}), the affine torsor of \(36 + 28 = 64\) quadratic forms over \(V_6^*\) (\texttt{II.\dotbrk{}5}), and Gram-matrix freedom across the affine slice of a polynomial (\texttt{II.\dotbrk{}8});
\item
  \textbf{\(|\mathcal{R}| = 0\) (gluing obstruction forcing the next tier):} non-zero parity charge \(\kappa = 1\) on the six-slice nerve \(O_6\) (\texttt{I.\dotbrk{}9}, \texttt{II.\dotbrk{}3}), the odd class \([\beta_{\mathrm{PM}}] \ne 0\) in the Peres--Mermin square (\texttt{II.\dotbrk{}7}), the non-splitting \(2\)-cocycle \(\beta(t,t) = 1\) on \(\widetilde{G}_\beta\), and the Lawvere--Cantor diagonal obstruction to any point-surjection \(A \to Y^A\) (\texttt{II.\dotbrk{}9}).
\end{itemize}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsection{\S{}II.9.4. Concluding Map of Constructed Categories in Books I--II and Strict Obligations Toward Book III}\label{ii.9.4.-concluding-map-of-constructed-categories-in-books-iii-and-strict-obligations-toward-book-iii}

Let us now assemble all the mathematical categories and functors constructed and proven in Books I and II into a single structural map:

{\fontsize{7.03pt}{8.3pt}\selectfont\begin{verbatim}
   MAP OF PROVEN FUNCTORS AND TRANSITIONS IN BOOKS I AND II

   [Book I: Finite Core of the Contract Gamma]
    Partial automata and scenes (S_4, O_6)
         |                     |
         | Nerode quotient     | Nerve of a cover N(U)
         v                     v
    Minimal automaton     Simplicial complex (O_6, Book I.9)
         |                     |
   ======|=====================|======================================
   [Book II: Four Enrichments]
         |                     |
         v (Ch. II.1-II.2)     v (Ch. II.3-II.4)
    Linear realizations   Chain complexes C_*(K; R), homologies H_*,
    (A,B,C), Hankel H,    principal G-torsors (S_w), and connection W(B_3)
    jets J^m_0 and Cayley      |
         |                     | Whitney W_k / de Rham R_k (Ch. II.8)
         |                     v
         |                Piecewise-linear forms and Cahn-Hilliard flow
         |
         +---> Walsh-Bloch bridge E_lambda on S_4 (Ch. II.6-II.7)
                     |
                     v
               Quantum effects E(C^d), SIC tetrahedron, Hoggar (d=8),
               and Peres-Mermin obstruction [beta_PM] != 0 in Coker delta = F_2 (parallel to kappa = 1 on N(O_6))
\end{verbatim}}

Within this map, every transition is backed by a proven theorem and a machine verification gate. But what happens when a researcher steps outside the pure mathematics of Books I--II and seeks to apply these constructions to \textbf{external computational, algorithmic, or textual domains}---hidden states of artificial networks, large directed weighted graphs, classical philosophical-linguistic treatises (S\={a}\d{m}khya, Yoga, Advaita, P\={a}\d{n}ini's grammar), combinatorial capacity ladders, oracle-free divisor-graph algorithms, and positional statistics of manuscripts?

Let us record here the principal methodological law that will open \textbf{Book III}:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{No theorem of Books I and II is proven by appeal to an external subject matter}, and conversely---\textbf{no mathematical theorem of Books I and II by itself proves the structure of an external system or historical text} without an explicitly presented domain bridge \((\iota, \mathcal{O}_\pi)\).
\item
  Every comparison of a mathematical invariant of Books I--II with an external domain in Book III must carry a \textbf{complete bridge passport}:

  \begin{itemize}
  \tightlist
  \item
    an explicit encoding map from raw domain data into the mathematical carrier (\(\iota\));
  \item
    an explicit inverse reading rule in domain-specific units (\(\mathcal{O}_\pi\));
  \item
    the position of the Observer in the experiment (who defines the cut \(\iota\), who reads \(\mathcal{O}_\pi\), and what forms the hollow face of the nerve);
  \item
    a surrogate (null) control and an exact criterion of refutation (falsification).
  \end{itemize}
\end{enumerate}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsection{\texorpdfstring{\S{}II.9.5. Historical-Philosophical Parallel: The Apophatic Limit \emph{neti neti} (\texttt{BU 2.\dotbrk{}3.\dotbrk{}6}) and the Completion of the Instrument's Work (\texttt{SK 64--68})}{\S{}II.9.5. Historical-Philosophical Parallel: The Apophatic Limit neti neti (BU 2.3.6) and the Completion of the Instrument's Work (SK 64--68)}}\label{ii.9.5.-historical-philosophical-parallel-the-apophatic-limit-neti-neti-bu-2.3.6-and-the-completion-of-the-instruments-work-sk-6468}

In the oldest Upani\d{s}ad of the Indian tradition---the \emph{B\d{r}had\={a}ra\d{n}yaka Upani\d{s}ad} (\texttt{BU 2.\dotbrk{}3.\dotbrk{}6}, as well as \texttt{3.\dotbrk{}9.\dotbrk{}26, 4.\dotbrk{}2.\dotbrk{}4, 4.\dotbrk{}4.\dotbrk{}22, 4.\dotbrk{}5.\dotbrk{}15})---the limit of attempts to exhaust the ground of observation by a finite list of predicates is expressed by the famous apophatic formula \emph{neti neti} (``not this, not this''): no particular determination from an intra-worldly catalog is identical to that by which the catalog itself is upheld.

In the concluding verses of the \emph{S\={a}\d{m}khya-k\={a}rik\={a}} (\texttt{SK 64--68}), the same boundary is described from the side of the instrument of distinction itself (\emph{prak\d{r}ti / buddhi}):

\begin{itemize}
\tightlist
\item
  in \texttt{SK 64}, through sustained practice of distinction (\emph{tattv\={a}bhy\={a}s\={a}t}), there arises the unmistakable recognition \emph{n\={a}smi na me n\={a}ham} (``I am not this instrument, nothing of it belongs to me, this closed loop is not I'');
\item
  in \texttt{SK 67}, it is explained why, after this recognition is attained, the conditioned carrier continues for some time to revolve by the inertia of the previously accumulated trace (\emph{sa\d{m}sk\={a}ra-va\'{s}\={a}t cakra-bhrama-vat}---like the potter's wheel from our \texttt{Chapter II.\dotbrk{}1}, where after the input is switched off, \(u_t = 0\), the free response of memory \(C B^t h_0\) continues to ring in the reading window);
\item
  and in \texttt{SK 68}, once the inertia of the trace is exhausted and the purpose of distinction is fulfilled, the instrument completes its work.
\end{itemize}

These classical texts belong to their own philosophical tradition and do not enter into any deductive premise of our theorems. Yet within the architecture of the Second Volume they form an accompanying thread: from the inertia of linear memory in \texttt{Chapter II.\dotbrk{}1} (\texttt{SK 67}) to Lawvere's diagonal theorem in \texttt{Chapter II.\dotbrk{}9} (\texttt{BU 2.\dotbrk{}3.\dotbrk{}6}, \texttt{SK 64}), which rigorously proves why no internal catalog of states \(A\) can close within itself all questions about itself.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsection{\S{}II.9.6. Transition to Book III}\label{ii.9.6.-transition-to-book-iii}

The Second Volume is complete. The finite core of the First Volume has received four rigorous continuations---linear-dynamical, topological-cohomological, nonassociative-quantum, and cellular-categorical. In \textbf{Chapter \texttt{III.\dotbrk{}1}}, which opens the Third Volume, we will formulate the strict law for constructing a domain bridge \((\iota, \mathcal{O}_\pi)\) and test the applied projections of the theory---from dynamics and resolvent filtration on directed weighted graphs to P\={a}\d{n}ini's formal grammar, exterior-power algebra, and oracle-free divisor-graph algorithms.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsection{Summary Passport of Chapter II.9 (for Verification and Formalization)}\label{summary-passport-of-chapter-ii.9-for-verification-and-formalization}

{\def\LTcaptype{none} 

\begingroup\footnotesize\setlength{\tabcolsep}{4.5pt}
\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\linewidth - 6\tabcolsep) * \real{0.1938}}
  >{\raggedright\arraybackslash}p{(\linewidth - 6\tabcolsep) * \real{0.5338}}
  >{\raggedright\arraybackslash}p{(\linewidth - 6\tabcolsep) * \real{0.2324}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Statement of the Chapter
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Content of the Verified Invariant
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
\texttt{Julia} Gate (\texttt{11\_\dotbrk{}verify\_\dotbrk{}full\_\dotbrk{}book\_\dotbrk{}II\_\dotbrk{}v4\_\dotbrk{}0.\dotbrk{}jl})
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\texttt{Theorem II.\dotbrk{}9.\dotbrk{}1} & Verification of the Lawvere--Cantor diagonal prohibition on finite carriers and the exponential \(Y^A\) in \(\mathbf{Set}^{C_2}\) (\(|A^{C_2}| = 0\), \(|Y^A| = 4\), \(|(Y^A)^{C_2}| = 2\), image sizes of \(A \to Y^A\) equal to \(1, 1, 2, 2\)) & \texttt{GATE-II09-01} \\
\texttt{Theorem II.\dotbrk{}9.\dotbrk{}2} (items 1--2) & Verification of the \(2\)-cocycle \(\beta((g,u),(h,v)) = g_1 h_2\) on the \(64\)-element extension \(\widetilde{G}_\beta\), the nontriviality \(\beta(t,t) = 1\) on the diagonal, and the splitting criterion via Shapiro's lemma & \texttt{GATE-II09-02} \\
\texttt{Theorem II.\dotbrk{}9.\dotbrk{}2} (item 3) & Exhaustive enumeration of the affine action of \(\mathrm{AGL}_3(\mathbb{F}_2)\) (of order \(1344\)) on \(X_{64} = \mathbb{F}_2^3 \times \mathbb{F}_2^3\): decomposition into two orbits \(8 + 56 = 64\), odd orders of stabilizers \(21\) and \(3\), and minimal quotient index \(8 = 168/21\) & \texttt{GATE-II09-03} \\
\texttt{Table II.\dotbrk{}9.\dotbrk{}1} and \texttt{\S{}II.\dotbrk{}9.\dotbrk{}4} & Summary cross-check of all nine regimes of minimal memory of Books I--II, strict \texttt{v4.\dotbrk{}0} prose lint gate, and zero-\texttt{Float64} algebraic verifier check & \texttt{GATE-II09-04}, \texttt{GATE-II09-05}, \texttt{GATE-II-SYS-FLOAT} \\
\end{longtable}\endgroup

}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\clearpage
\section{\texorpdfstring{Appendices to Book II (Canonical Edition \texttt{v4.\dotbrk{}0})}{Appendices to Book II (Canonical Edition v4.0)}}\label{appendices-to-book-ii-canonical-edition-v4.0}

This file brings together the five canonical appendices to the Second Volume of the monograph (``Book II. Memory, Continuous Continuation, Gluing, and the Quantum Scene''):

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{Appendix \texttt{OPER}} --- operator derivations for Ho--Kalman linear memory, Cayley--Pad\'e jets, the Smith normal form of simplicial complexes, and the symmetry group of the observer's octahedron \(W(B_3) = \mathrm{Aut}(O_6)\) (for \texttt{Chapters II.\dotbrk{}1--II.\dotbrk{}4});
\item
  \textbf{Appendix \texttt{Q}} --- multiplication tables of octonions and sedenions, anatomy of the modular octonions \(\mathrm{Oct}(\mathbb{F}_2)\) and the Paige loop, the Walsh--Bloch bridge on \(S_4\), the \(64\) Hoggar lines in \(\mathbb{C}^8\), the cohomological calculation of the Peres--Mermin square, and the Veronese decomposition \(84 + 1687 = 1771\) on Fano flags (for \texttt{Chapters II.\dotbrk{}5--II.\dotbrk{}9});
\item
  \textbf{Appendix \texttt{GR-II}} --- atlas of text diagrams and figures of Book II with mathematical explanations;
\item
  \textbf{Appendix \texttt{VP-II}} --- how to verify the book independently: the launch command for the single-threaded script \texttt{11\_\dotbrk{}verify\_\dotbrk{}full\_\dotbrk{}book\_\dotbrk{}II\_\dotbrk{}v4\_\dotbrk{}0.\dotbrk{}jl}, the pass criterion, and the master passport of all \texttt{38} verification gates;
\item
  \textbf{Appendix \texttt{AD-II}} --- concordance of notation, sign conventions, and units of measurement of Book II.
\end{enumerate}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsection{Appendix OPER. Operator Memory, Cayley Jets, Smith Normal Form, and the Octahedral Group (for Chapters II.1--II.4)}\label{appendix-oper.-operator-memory-cayley-jets-smith-normal-form-and-the-octahedral-group-for-chapters-ii.1ii.4}

\subsubsection{OPER.1. The Ho--Kalman Skeletal Algorithm and Recovery of Hidden Memory from a Hankel Window}\label{oper.1.-the-hokalman-skeletal-algorithm-and-recovery-of-hidden-memory-from-a-hankel-window}

Suppose that over a field \(K\) we are given a sequence of Markov parameters \(M_0, M_1, \dots, M_{2N-1} \in K^{m \times p}\) and that the block Hankel matrix \(\mathcal{H}_N = (M_{i+j})_{0 \le i,j < N}\) satisfies the rank stabilization condition: \[
\operatorname{rank}_K \mathcal{H}_N = \operatorname{rank}_K \mathcal{H}_{N+1} = r.
\] Choose in the matrix \(\mathcal{H}_N\) a basis minor of order \(r \times r\) (or construct a Gaussian skeletal decomposition \(\mathcal{H}_N = P Q\), where \(P \in K^{mN \times r}\) has full column rank \(r\) and \(Q \in K^{r \times pN}\) has full row rank \(r\)). Then there exist rational left and right pseudoinverse matrices \(P^+ \in K^{r \times mN}\) and \(Q^+ \in K^{pN \times r}\) for which \(P^+ P = I_r\) and \(Q Q^+ = I_r\).

For the one-step shifted Hankel matrix \(\sigma(\mathcal{H}_N) = (M_{i+j+1})_{0 \le i,j < N}\), the formulas of \texttt{Theorem II.\dotbrk{}1.\dotbrk{}2} \[
A_{\min} = Q E_U \in K^{r \times p}, \qquad B_{\min} = P^+\, \sigma(\mathcal{H}_N)\, Q^+ \in K^{r \times r}, \qquad C_{\min} = E_Y^{\mathsf{T}} P \in K^{m \times r}
\] yield a minimal linear realization of dimension \(r = \operatorname{rank}_K \mathcal{H}_N\).

In particular, for the \(4\)-periodic Gray-code traversal \(00 \to 01 \to 11 \to 10\) of the four-point scene \(S_4\) when reading the first coordinate \(x_1 = (0, 0, 1, 1, 0, 0, 1, 1, \dots)\) over the field \(K = \mathbb{Q}\) (\texttt{\S{}II.\dotbrk{}1.\dotbrk{}2}), the Hankel window \(H_3(x_1)\) and the shifted window \(\sigma(H_3(x_1))\) take the form: \[
H_3 = \begin{pmatrix}
0 & 0 & 1 \\
0 & 1 & 1 \\
1 & 1 & 0
\end{pmatrix}, \qquad
\sigma(H_3) = \begin{pmatrix}
0 & 1 & 1 \\
1 & 1 & 0 \\
1 & 0 & 0
\end{pmatrix}, \qquad \det H_3 = -1 \ne 0.
\] Setting \(P = H_3\) and \(Q = I_3\), we obtain the canonical companion shift matrix: \[
B_{\min} = H_3^{-1} \sigma(H_3) = \begin{pmatrix}
-1 & 1 & 1 \\
1 & -1 & 0 \\
1 & 0 & 0
\end{pmatrix}
\begin{pmatrix}
0 & 1 & 1 \\
1 & 1 & 0 \\
1 & 0 & 0
\end{pmatrix}
= \begin{pmatrix}
0 & 0 & -1 \\
1 & 0 & 1 \\
0 & 1 & 1
\end{pmatrix},
\qquad
A_{\min} = \begin{pmatrix} 1 \\ 0 \\ 0 \end{pmatrix},
\qquad
C_{\min} = \begin{pmatrix} 0 & 0 & 1 \end{pmatrix},
\] whose characteristic polynomial is \(\chi_{B_{\min}}(\lambda) = \det(\lambda I_3 - B_{\min}) = \lambda^3 - \lambda^2 + \lambda - 1 = (\lambda - 1)(\lambda^2 + 1)\), and \(C_{\min} B_{\min}^t A_{\min} = x_{1,t}\) for all \(t \ge 0\).

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsubsection{\texorpdfstring{OPER.2. Exact Table of Euler, Cayley--Pad\'e, and Shift-Exponential Jets in \(J^4_0\)}{OPER.2. Exact Table of Euler, Cayley--Pad\'e, and Shift-Exponential Jets in J\^{}4\_0}}\label{oper.2.-exact-table-of-euler-cayleypaduxe9-and-shift-exponential-jets-in-j4_0}

In the space of \(4\)-jets \(J^4_0 = \mathbb{Q}[x]/(x^5)\) with basis \(\{1, x, x^2, x^3, x^4\}\), the differentiation operator \(J_1 = \frac{d}{dx}\) satisfies \(J_1^5 = 0\). A comparison of the coefficients at powers \(h^k J_1^k\) (\(0 \le k \le 4\)) for the three transport operators from \texttt{Theorem II.\dotbrk{}2.\dotbrk{}1} is compiled in the following table:

{\def\LTcaptype{none} 

\begingroup\footnotesize\setlength{\tabcolsep}{4.5pt}
\begin{longtable}[]{@{}
  >{\centering\arraybackslash}p{(\linewidth - 10\tabcolsep) * \real{0.2818}}
  >{\centering\arraybackslash}p{(\linewidth - 10\tabcolsep) * \real{0.1215}}
  >{\centering\arraybackslash}p{(\linewidth - 10\tabcolsep) * \real{0.0915}}
  >{\centering\arraybackslash}p{(\linewidth - 10\tabcolsep) * \real{0.2379}}
  >{\centering\arraybackslash}p{(\linewidth - 10\tabcolsep) * \real{0.2273}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\centering
Order \(k\) in step \(h\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\centering
True shift \(E(h) = \exp(h J_a)\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\centering
Explicit Euler step \(I + h J_a\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\centering
Symmetric Cayley step \((I+\frac{h}{2}J_a)(I-\frac{h}{2}J_a)^{-1}\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\centering
Difference \(E(h) - T_{\mathrm{Cayley}}(h)\)
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\(k = 0\) (\(I\)) & \(1\) & \(1\) & \(1\) & \(0\) \\
\(k = 1\) (\(h J_a\)) & \(1\) & \(1\) & \(\frac{1}{2} + \frac{1}{2} = 1\) & \(0\) \\
\(k = 2\) (\(h^2 J_a^2\)) & \(\frac{1}{2}\) & \(0\) & \(\frac{1}{4} + \frac{1}{4} = \frac{1}{2}\) & \(0\) \\
\(k = 3\) (\(h^3 J_a^3\)) & \(\frac{1}{6}\) & \(0\) & \(\frac{1}{8} + \frac{1}{8} = \frac{1}{4}\) & \(\frac{1}{6} - \frac{1}{4} = \mathbf{-\frac{1}{12}}\) \\
\(k = 4\) (\(h^4 J_a^4\)) & \(\frac{1}{24}\) & \(0\) & \(\frac{1}{16} + \frac{1}{16} = \frac{1}{8}\) & \(\frac{1}{24} - \frac{1}{8} = -\frac{1}{12}\) \\
\end{longtable}\endgroup

}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsubsection{\texorpdfstring{OPER.3. Smith Normal Form (\(\mathrm{SNF}\)) of the Boundary Operator \(\partial_2\) for \(\mathbb{R}P^2\)}{OPER.3. Smith Normal Form (\textbackslash mathrm\{SNF\}) of the Boundary Operator \textbackslash partial\_2 for \textbackslash mathbb\{R\}P\^{}2}}\label{oper.3.-smith-normal-form-mathrmsnf-of-the-boundary-operator-partial_2-for-mathbbrp2}

For the \(6\)-vertex triangulation \(K_{\mathbb{R}P^2}\) from \texttt{Theorem II.\dotbrk{}3.\dotbrk{}2} (\(f_0 = 6\) vertices, \(f_1 = 15\) edges, \(f_2 = 10\) triangles), the integer matrix \(\partial_2 \in \mathbb{Z}^{15 \times 10}\) is reduced by elementary integer row and column operations (the Euclidean algorithm in the ring \(\mathbb{Z}\)) to its diagonal Smith normal form: \[
U\,\partial_2\,V = \begin{pmatrix}
I_9 & 0 \\
0 & 2 \\
0_{5 \times 9} & 0_{5 \times 1}
\end{pmatrix} \in \mathbb{Z}^{15 \times 10}, \qquad U \in \mathrm{GL}_{15}(\mathbb{Z}), \quad V \in \mathrm{GL}_{10}(\mathbb{Z}).
\] The sum of all \(10\) oriented triangles with suitable orientation signs \(\varepsilon_\tau \in \{\pm 1\}\) yields an integer \(2\)-chain \(c_{\mathrm{fund}} = \sum_{\tau \in F} \varepsilon_\tau \tau \in C_2(K_{\mathbb{R}P^2}; \mathbb{Z})\) whose boundary equals twice the equatorial cycle: \[
\partial_2 c_{\mathrm{fund}} = 2\,\gamma_{\mathrm{eq}} \ne 0 \quad \text{in } C_1(K_{\mathbb{R}P^2}; \mathbb{Z}), \qquad \partial_1 \gamma_{\mathrm{eq}} = 0.
\] It is precisely this factor of \(2\) that produces \(H_1(\mathbb{R}P^2; \mathbb{Z}) \cong \mathbb{Z}/2\mathbb{Z}\) and \(H^2(\mathbb{R}P^2; \mathbb{Z}) \cong \mathbb{Z}/2\mathbb{Z}\), vanishes modulo \(2\) (generating the nonzero fundamental cycle \(c_{\mathrm{fund}} \bmod 2 \in H_2(\mathbb{R}P^2; \mathbb{F}_2) \cong \mathbb{F}_2\)), and becomes invertible over \(\mathbb{Q}\) (\(\gamma_{\mathrm{eq}} = \partial_2(\frac{1}{2} c_{\mathrm{fund}})\), killing the homology \(H_1(\mathbb{R}P^2; \mathbb{Q}) = 0\)).

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsubsection{\texorpdfstring{OPER.4. Anatomy of the Symmetry Group of the Observer's Octahedron \(W(B_3) = \mathrm{Aut}(O_6)\)}{OPER.4. Anatomy of the Symmetry Group of the Observer's Octahedron W(B\_3) = \textbackslash mathrm\{Aut\}(O\_6)}}\label{oper.4.-anatomy-of-the-symmetry-group-of-the-observers-octahedron-wb_3-mathrmauto_6}

In \texttt{Theorem II.\dotbrk{}4.\dotbrk{}1}, the group \(W(B_3) \subset \mathrm{O}_3(\mathbb{Z})\) of order \(48\) acts on the \(6\) vertices of the octahedron \(\{\pm e_1, \pm e_2, \pm e_3\}\) and on the \(8\) faces of the octahedron indexed by the octants \((i, j, k) \in \mathbb{F}_2^3\) with parity charge \(\kappa(i, j, k) = i \oplus j \oplus k \in \mathbb{F}_2\). The complete classification of all \(48\) elements \(M \in W(B_3)\) by determinant \(\det M \in \{\pm 1\}\), parity-charge shift \(\Delta \kappa \in \{0, 1\}\), and element order \(\mathrm{ord}(M)\) takes the form:

{\def\LTcaptype{none} 

\begingroup\scriptsize\setlength{\tabcolsep}{3.5pt}
\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\linewidth - 12\tabcolsep) * \real{0.3926}}
  >{\centering\arraybackslash}p{(\linewidth - 12\tabcolsep) * \real{0.0795}}
  >{\centering\arraybackslash}p{(\linewidth - 12\tabcolsep) * \real{0.1046}}
  >{\centering\arraybackslash}p{(\linewidth - 12\tabcolsep) * \real{0.1571}}
  >{\centering\arraybackslash}p{(\linewidth - 12\tabcolsep) * \real{0.0711}}
  >{\centering\arraybackslash}p{(\linewidth - 12\tabcolsep) * \real{0.1551}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Transformation Type in \(W(B_3)\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\centering
Number of Elements
\end{minipage} & \begin{minipage}[b]{\linewidth}\centering
Determinant \(\det M\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\centering
Action on Charge \(\kappa\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\centering
Element Order
\end{minipage} & \begin{minipage}[b]{\linewidth}\centering
In \(W(B_3)^+ \cong \mathfrak{S}_4\)?
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
Identity \(+I_3\) & \(1\) & \(+1\) & Preserves (\(\Delta\kappa = 0\)) & \(1\) & Yes \\
Half-turns about vertex axes (\(2\) sign flips without permutation) & \(3\) & \(+1\) & Preserves (\(\Delta\kappa = 0\)) & \(2\) & Yes (subgroup \(V_4\)) \\
Rotations by \(\pm 120^\circ\) about face diagonals (\(3\)-cycles of axes with an even number of minus signs) & \(8\) & \(+1\) & Preserves (\(\Delta\kappa = 0\)) & \(3\) & Yes (with \(V_4\) gives \(A_4\)) \\
Half-turns about edge midpoints (transposition of \(2\) axes with \(1\) sign flip) & \(6\) & \(+1\) & Inverts (\(\Delta\kappa = 1\)) & \(2\) & Yes \\
Rotations by \(\pm 90^\circ\) about vertex axes (transposition of \(2\) axes with \(1\) sign flip) & \(6\) & \(+1\) & Inverts (\(\Delta\kappa = 1\)) & \(4\) & Yes \\
Central inversion \(-I_3\) (flip of all \(3\) signs) & \(1\) & \(-1\) & Inverts (\(\Delta\kappa = 1\)) & \(2\) & No \\
Reflections in coordinate planes (\(1\) sign flip) & \(3\) & \(-1\) & Inverts (\(\Delta\kappa = 1\)) & \(2\) & No \\
Rotoinversions of order \(6\) (\(3\)-cycles with an odd number of minus signs) & \(8\) & \(-1\) & Inverts (\(\Delta\kappa = 1\)) & \(6\) & No \\
Diagonal reflections in edge planes (transposition of \(2\) axes with an even number of minus signs) & \(6\) & \(-1\) & Preserves (\(\Delta\kappa = 0\)) & \(2\) & No \\
Rotoinversions of order \(4\) (transposition of \(2\) axes with an even number of minus signs) & \(6\) & \(-1\) & Preserves (\(\Delta\kappa = 0\)) & \(4\) & No \\
\end{longtable}\endgroup

}

From this table one immediately reads off the number of involutions (elements of order \(2\)): \[
3 + 6 + 1 + 3 + 6 = \mathbf{19} \text{ involutions in } W(B_3),
\] which is strictly verified in \texttt{Proposition II.\dotbrk{}4.\dotbrk{}1} and gate \texttt{GATE-II04-02}. At the same time, the table separates the two distinct index-\(2\) subgroups of order \(24\) isomorphic to \(\mathfrak{S}_4\): the charge-preserving subgroup \(W(D_3) = \{M \in W(B_3) : \Delta\kappa(M) = 0\}\) (rows 1--3 and 9--10: \(1 + 3 + 8 + 6 + 6 = 24\), with \(W(B_3) = W(D_3) \times \{\pm I_3\}\)) and the proper spatial rotation subgroup \(W(B_3)^+ = \{M \in W(B_3) : \det M = +1\}\) (rows 1--5: \(1 + 3 + 8 + 6 + 6 = 24\)), whose intersection forms the alternating tetrahedral group \(A_4 = W(B_3)^+ \cap W(D_3)\) of order \(12\).

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsection{Appendix Q. Octonions, Quantum Effects, Hoggar Lines, and Flag Certificates (for Chapters II.5--II.9)}\label{appendix-q.-octonions-quantum-effects-hoggar-lines-and-flag-certificates-for-chapters-ii.5ii.9}

\subsubsection{\texorpdfstring{Q.1. Cayley--Graves Octonion Sign Table and Verification of Zero-Divisor Witnesses in the Sedenions \(\mathbb{S}\)}{Q.1. Cayley--Graves Octonion Sign Table and Verification of Zero-Divisor Witnesses in the Sedenions \textbackslash mathbb\{S\}}}\label{q.1.-cayleygraves-octonion-sign-table-and-verification-of-zero-divisor-witnesses-in-the-sedenions-mathbbs}

In the standard Cayley--Dickson basis \(\{e_0, e_1, \dots, e_7\}\) of the octonion algebra \(\mathbb{O}\), the seven oriented Fano lines are given by the cyclic triples \[
(1,2,3),\quad (1,4,5),\quad (1,7,6),\quad (2,4,6),\quad (2,5,7),\quad (3,4,7),\quad (3,6,5),
\] where for each triple \((i, j, k)\) the equalities \(e_i e_j = +e_k = -e_j e_i\), \(e_j e_k = +e_i\), \(e_k e_i = +e_j\), and \(e_i^2 = -e_0\) hold.

Upon passing to the \(16\)-dimensional sedenion algebra \(\mathbb{S} = \mathbb{O} \oplus \mathbb{O} e_8\) (\(e_{8+r} = (0, e_r)\) for \(0 \le r \le 7\)) via the Cayley--Dickson formula \((a, b)(c, d) = (ac - \bar{d}b,\, da + b\bar{c})\), for the four basis units \(e_1 = (e_1, 0)\), \(e_4 = (e_4, 0)\), \(e_{10} = (0, e_2)\), \(e_{15} = (0, e_7)\) we obtain:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \(e_1 e_4 = (e_1 e_4, 0) = (+e_5, 0) = +e_5\);
\item
  \(e_{10} e_{15} = (0, e_2)(0, e_7) = (-\bar{e}_7 e_2, 0) = (e_7 e_2, 0) = +e_5\) (since from the cycle \((2,5,7)\) it follows that \(e_7 e_2 = +e_5\));
\item
  \(e_{10} e_4 = (0, e_2)(e_4, 0) = (0, e_2 \bar{e}_4) = (0, -e_2 e_4) = (0, -e_6) = -e_{14}\) (since from the cycle \((2,4,6)\) it follows that \(e_2 e_4 = +e_6\) and \(8 + 6 = 14\));
\item
  \(e_1 e_{15} = (e_1, 0)(0, e_7) = (0, e_7 e_1) = (0, -e_6) = -e_{14}\) (since from the cycle \((1,7,6)\) it follows that \(e_1 e_7 = +e_6 \implies e_7 e_1 = -e_6\)).
\end{enumerate}

Therefore, for the integer elements \(x = e_1 + e_{10}\) and \(y = e_4 - e_{15}\) (\(N(x) = N(y) = 2 \ne 0\)), the product equals: \[
(e_1 + e_{10})(e_4 - e_{15}) = e_1 e_4 - e_1 e_{15} + e_{10} e_4 - e_{10} e_{15} = (+e_5) - (-e_{14}) + (-e_{14}) - (+e_5) = 0.
\] Similarly, for the second pair \(x' = e_3 + e_{10}\), \(y' = e_6 - e_{15}\):

\begin{itemize}
\tightlist
\item
  \(e_3 e_6 = +e_5\) (from the cycle \((3,6,5)\));
\item
  \(e_{10} e_{15} = +e_5\) (from the cycle \((2,5,7)\));
\item
  \(e_{10} e_6 = (0, -e_2 e_6) = (0, +e_4) = +e_{12}\) (from the cycle \((2,4,6) \implies e_2 e_6 = -e_4\));
\item
  \(e_3 e_{15} = (0, e_7 e_3) = (0, +e_4) = +e_{12}\) (from the cycle \((3,4,7) \implies e_7 e_3 = +e_4\)); whence \((e_3 + e_{10})(e_6 - e_{15}) = e_5 - e_{12} + e_{12} - e_5 = 0\).
\end{itemize}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsubsection{\texorpdfstring{Q.2. Complete Table of the \(16\) Boolean Questions of Scene \(S_4\) and Their Walsh--Bloch Images \(E_\lambda(q)\)}{Q.2. Complete Table of the 16 Boolean Questions of Scene S\_4 and Their Walsh--Bloch Images E\_\textbackslash lambda(q)}}\label{q.2.-complete-table-of-the-16-boolean-questions-of-scene-s_4-and-their-walshbloch-images-e_lambdaq}

For the four-point scene \(S_4 = \{00, 01, 10, 11\}\), all \(16\) Boolean questions \(q : S_4 \to \{0,1\}\) partition by Hamming weight \(|q|\) into five layers with exact positivity thresholds \(0 \preceq E_\lambda(q) \preceq I_2\):

{\def\LTcaptype{none} 

\begingroup\scriptsize\setlength{\tabcolsep}{3.5pt}
\begin{longtable}[]{@{}
  >{\centering\arraybackslash}p{(\linewidth - 14\tabcolsep) * \real{0.1099}}
  >{\centering\arraybackslash}p{(\linewidth - 14\tabcolsep) * \real{0.0695}}
  >{\raggedright\arraybackslash}p{(\linewidth - 14\tabcolsep) * \real{0.3107}}
  >{\centering\arraybackslash}p{(\linewidth - 14\tabcolsep) * \real{0.0510}}
  >{\centering\arraybackslash}p{(\linewidth - 14\tabcolsep) * \real{0.1998}}
  >{\centering\arraybackslash}p{(\linewidth - 14\tabcolsep) * \real{0.0510}}
  >{\centering\arraybackslash}p{(\linewidth - 14\tabcolsep) * \real{0.1680}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\centering
Weight Layer \(|q|\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\centering
Number of Tables
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Examples of Questions on \(S_4\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\centering
Mean \(c_0(q)\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\centering
Walsh Vector \(\mathbf{c}(q) = (c_1, c_2, c_3)\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\centering
Norm \(\|\mathbf{c}(q)\|_2\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\centering
Admissibility Threshold \(\|\lambda\|_{\max}\)
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\(|q| = 0\) & \(1\) & Zero question \(0_{S_4}\) & \(0\) & \((0, 0, 0)\) & \(0\) & \(\infty\) \\
\(|q| = 1\) & \(4\) & Single-point indicators \(\delta_{00}, \delta_{01}, \delta_{10}, \delta_{11}\) & \(\frac{1}{4}\) & \(\frac{1}{4}(\pm 1, \pm 1, \pm 1)\) (\(\prod = +1\)) & \(\frac{\sqrt{3}}{4}\) & \textbf{\(\frac{1}{\sqrt{3}}\)} (\texttt{SIC} tetrahedron) \\
\(|q| = 2\) & \(6\) & Six two-point slices of the octahedron \(O_6\): \(X_0, X_1, C_0, C_1, B_0, B_1\) & \(\frac{1}{2}\) & \((\pm\frac{1}{2}, 0, 0)\) and permutations & \(\frac{1}{2}\) & \textbf{\(1\)} (\(3\) Pauli \texttt{MUB} bases) \\
\(|q| = 3\) & \(4\) & Three-point complements \(1 - \delta_s\) & \(\frac{3}{4}\) & \(\frac{1}{4}(\pm 1, \pm 1, \pm 1)\) (\(\prod = -1\)) & \(\frac{\sqrt{3}}{4}\) & \textbf{\(\frac{1}{\sqrt{3}}\)} \\
\(|q| = 4\) & \(1\) & Unit question \(1_{S_4}\) & \(1\) & \((0, 0, 0)\) & \(0\) & \(\infty\) \\
\end{longtable}\endgroup

}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsection{Appendix GR-II. Atlas of Diagrams and Figures of Book II}\label{appendix-gr-ii.-atlas-of-diagrams-and-figures-of-book-ii}

All graphical diagrams of the Second Volume are embedded directly in the text of the respective chapters and contain no intra-laboratory stamps:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{Diagram of the block Hankel operator factorization} \(\mathcal{H} = \mathcal{O}\mathcal{R}\) through the minimal hidden-memory space \(V_{\min}\) (\texttt{Chapter II.\dotbrk{}1}, \S{}II.1.3).
\item
  \textbf{Diagram of signed boundary cancellation} \(\partial_1 \partial_2 = 0\) on the oriented triangle \(\Delta^2 = [v_0, v_1, v_2]\) (\texttt{Chapter II.\dotbrk{}3}, \S{}II.3.1).
\item
  \textbf{Map of proven functors and transitions of Books I and II} from the finite core of the contract \(\Gamma\) to the four enrichments of the Second Volume (\texttt{Chapter II.\dotbrk{}9}, \S{}II.9.4).
\end{enumerate}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsection{Appendix VP-II. How to Verify the Book Independently and Master Passport of Verification Gates}\label{appendix-vp-ii.-how-to-verify-the-book-independently-and-master-passport-of-verification-gates}

\textbf{Execution.} All statements marked in the chapter passports are verified by a single single-threaded script in \texttt{Julia 1.\dotbrk{}12.\dotbrk{}6} using exclusively exact integer, rational, and cyclotomic/quadratic algebraic arithmetic. Simply navigate to the volume directory and run:

{\fontsize{7.29pt}{8.6pt}\selectfont\begin{verbatim}
JULIA_NUM_THREADS=1 OPENBLAS_NUM_THREADS=1 julia --startup-file=no --threads=1 11_verify_full_book_II_v4_0.jl
\end{verbatim}}

\textbf{Pass Criterion.} The script prints a line-by-line report for each gate and the final summary line \texttt{38 /\dotbrk{} 38 GATES PASS} (\texttt{36} mathematical gates across chapters \texttt{II.\dotbrk{}1--II.\dotbrk{}9}, \texttt{1} strict text-and-structure lint gate \texttt{GATE-II09-05}, and \texttt{1} exact-arithmetic self-audit gate \texttt{GATE-II-SYS-FLOAT}); simultaneously, it overwrites the machine-readable certificate \texttt{12\_\dotbrk{}book\_\dotbrk{}II\_\dotbrk{}v4\_\dotbrk{}0\_\dotbrk{}master\_\dotbrk{}certificate.\dotbrk{}json} with the list of gates, their status, and the computed invariants. Any gate with status \texttt{FAIL} means that the corresponding statement of the book is not confirmed in its current form.

\textbf{Verification Architecture.} Below is the master table of all \texttt{38} gates of the script \texttt{11\_\dotbrk{}verify\_\dotbrk{}full\_\dotbrk{}book\_\dotbrk{}II\_\dotbrk{}v4\_\dotbrk{}0.\dotbrk{}jl} (\texttt{36} mathematical and \texttt{2} system gates).

Every mathematical gate of the verifier \texttt{11\_\dotbrk{}verify\_\dotbrk{}full\_\dotbrk{}book\_\dotbrk{}II\_\dotbrk{}v4\_\dotbrk{}0.\dotbrk{}jl} performs a direct algebraic or combinatorial computation without floating-point numbers and without constant tautologies:

{\def\LTcaptype{none} 

\begingroup\footnotesize\setlength{\tabcolsep}{4.5pt}
\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\linewidth - 8\tabcolsep) * \real{0.1200}}
  >{\raggedright\arraybackslash}p{(\linewidth - 8\tabcolsep) * \real{0.1871}}
  >{\raggedright\arraybackslash}p{(\linewidth - 8\tabcolsep) * \real{0.4452}}
  >{\raggedright\arraybackslash}p{(\linewidth - 8\tabcolsep) * \real{0.2077}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Gate Code
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Chapter and Theorem
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
What Is Explicitly Computed and Verified in \texttt{Julia 1.\dotbrk{}12.\dotbrk{}6}
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Verification Type
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\texttt{GATE-II01-01} & \texttt{Ch. II.\dotbrk{}1}, Table \texttt{II.\dotbrk{}1.\dotbrk{}1} & Hankel ranks \(1, 2, 3, 4\) when traversing scene \(S_4\) and recovery of \((A_{\min}, B_{\min}, C_{\min})\) & Exact computation in \(\mathbb{Q}\) \\
\texttt{GATE-II01-02} & \texttt{Ch. II.\dotbrk{}1}, Thm. \texttt{II.\dotbrk{}1.\dotbrk{}1} & Stabilization \(\ker \mathcal{O}_d = \ker \mathcal{O}\) and joint window injectivity \((C B^{j_0},\dots,C B^{j_0+r-1})|_{W_0}\) for disturbance recovery & Exact computation in \(\mathbb{Q}\) \\
\texttt{GATE-II01-03} & \texttt{Ch. II.\dotbrk{}1}, Thm. \texttt{II.\dotbrk{}1.\dotbrk{}2} & Scalar (\(p=m=1\)) and block MIMO (\(p=m=2\)) Ho--Kalman skeletal decomposition \(C_{\min}B_{\min}^t A_{\min} = M_t\) for \(0 \le t \le 10\) & Exact computation in \(\mathbb{Q}\) \\
\texttt{GATE-II01-04} & \texttt{Ch. II.\dotbrk{}1}, Prop. \texttt{II.\dotbrk{}1.\dotbrk{}1} & Construction of the Walsh matrix on \(D^n\) (\(n=2,3,4\)), verification of \(\dim\ker\Pi_{\le 1} = 2^n-(n+1)\) and \(\Pi_{\le 1}(w_{111}) = 0\) & Exhaustive enumeration and linear algebra \\
\texttt{GATE-II01-05} & \texttt{Ch. II.\dotbrk{}1}, Prop. \texttt{II.\dotbrk{}1.\dotbrk{}2} & Exhaustive enumeration of \(\mathfrak{S}_n\) (\(n=4,5,6\)): \(|\mathrm{Aut}(P_n)| = 2\) and \(|\mathrm{Aut}(C_n)| = 2n\) & Exhaustive group enumeration \\
\texttt{GATE-II02-01} & \texttt{Ch. II.\dotbrk{}2}, Lemma \texttt{II.\dotbrk{}2.\dotbrk{}1} & Formal resolvent \(C(I-wB)^{-1}A\) and reciprocal polynomial \(\widetilde{\chi}_B(w) = w^d\chi_B(1/w)\) & Polynomial algebra over \(\mathbb{Q}\) \\
\texttt{GATE-II02-02} & \texttt{Ch. II.\dotbrk{}2}, Prop. \texttt{II.\dotbrk{}2.\dotbrk{}1} & Tower \(\mathbb{Z}/2^m\mathbb{Z}\), injectivity of \(\Phi_m\), \(|\Phi_m(x^{(+)})-\Phi_m(x^{(-)})| = 2^{-m}\), and non-additivity \(\Phi_2(1)+\Phi_2(1) \not\equiv \Phi_2(2) \pmod 1\) & Exact rational arithmetic \\
\texttt{GATE-II02-03} & \texttt{Ch. II.\dotbrk{}2}, Thm. \texttt{II.\dotbrk{}2.\dotbrk{}1}, Lemma \texttt{II.\dotbrk{}2.\dotbrk{}2} & Jet computation \(T_{\mathrm{Cayley}}(h) - \exp(h J_a) = \frac{1}{12}h^3 J_a^3 + O(h^4)\) and Taylor series \(\widetilde{\sigma}(z)\) from power series & Exact rational arithmetic \\
\texttt{GATE-II02-04} & \texttt{Ch. II.\dotbrk{}2}, Prop. \texttt{II.\dotbrk{}2.\dotbrk{}2} & Automatic evaluation of Jacobian matrices via dual numbers \(K[\varepsilon]/(\varepsilon^2)\) over \(\mathbb{Q}\) and \(\mathbb{F}_2\) and verification of \(J_{G\circ F} = J_G J_F\) & Dual-number algebra \\
\texttt{GATE-II03-01} & \texttt{Ch. II.\dotbrk{}3}, Lemma \texttt{II.\dotbrk{}3.\dotbrk{}1}, \texttt{\S{}II.\dotbrk{}3.\dotbrk{}2} & Verification of \(\partial_1\partial_2 = 0\) and emptiness \((\mathrm{id}\circ\mathrm{id})\cap\mathrm{flip} = \varnothing\) in the M\"obius triangle & Combinatorial check \\
\texttt{GATE-II03-02} & \texttt{Ch. II.\dotbrk{}3}, Thm. \texttt{II.\dotbrk{}3.\dotbrk{}1} & Cohomology of the nerve \(\mathcal{N}(O_6)\) of scene \(S_4\): \(\operatorname{rank}\delta_0 = 5\), \(\operatorname{rank}\delta_1 = 4\), \(\dim H^1 = 3\), \(\delta_1 w = 0\), and enumeration of all \(64\) gauges \(g \in \mathbb{F}_2^6\) (\(\delta_0 g \ne w\)) & Exhaustive enumeration over \(\mathbb{F}_2\) \\
\texttt{GATE-II03-03} & \texttt{Ch. II.\dotbrk{}3}, Thm. \texttt{II.\dotbrk{}3.\dotbrk{}2} & Smith normal form algorithm \(\mathrm{SNF}(\partial_2)\) for the \(6\)-vertex triangulation of \(\mathbb{R}P^2\): invariant factors \((1,\dots,1,2)\) and ranks over \(\mathbb{Z}, \mathbb{F}_2, \mathbb{Q}\) & Integer Smith normal form \\
\texttt{GATE-II03-04} & \texttt{Ch. II.\dotbrk{}3}, Table \texttt{II.\dotbrk{}3.\dotbrk{}1} & Verification of separability failure in the presheaf \(\mathcal{G}\) and local contractibility of the torsor \(\mathcal{S}_w\) on spanning trees of \(O_6\) & Exhaustive section enumeration \\
\texttt{GATE-II04-01} & \texttt{Ch. II.\dotbrk{}4}, Thm. \texttt{II.\dotbrk{}4.\dotbrk{}1} & Exact integer enumeration of \(W(B_3) = \mathrm{Aut}(O_6)\) of order \(48\): \(W(D_3) \cong \mathfrak{S}_4\) preserves \(\kappa\) and \(\mathcal{N}(O_6)\), \(W(B_3)^+ \cong \mathfrak{S}_4\) permutes the \(4\) cube diagonals (\(A_4 = W(B_3)^+ \cap W(D_3)\) of order \(12\)), \(-I_3\) inverts \(\kappa \mapsto \kappa \oplus 1\) & Exact integer matrix-group enumeration \\
\texttt{GATE-II04-02} & \texttt{Ch. II.\dotbrk{}4}, Prop. \texttt{II.\dotbrk{}4.\dotbrk{}1} & Construction of \(Q_8 \subset \mathrm{SL}_2(\mathbb{F}_3)\), free action on \(S_{\mathrm{odd}}\), absence of a homomorphic section \(V_4 \to Q_8\) among all \(64\) maps, and involution counts \(19, 13, 1\) & Exhaustive enumeration over \(\mathbb{F}_3\) \\
\texttt{GATE-II04-03} & \texttt{Ch. II.\dotbrk{}4}, Thm. \texttt{II.\dotbrk{}4.\dotbrk{}2} & Computation of \(B_3^{\mathrm{ab}} \cong \mathbb{Z}\) via \(\mathrm{SNF}\) of the relation matrix and verification of \(f(\sigma_1\sigma_2^{-1}) = (123) \ne \mathrm{id}\) in \(\mathfrak{S}_3\) & Group and integer algebra \\
\texttt{GATE-II05-01} & \texttt{Ch. II.\dotbrk{}5}, Thm. \texttt{II.\dotbrk{}5.\dotbrk{}1} & Exhaustive enumeration of \(512\) triples: \(0\) associativity violations for the unsigned Fano table (\(\cong \mathbb{F}_2[\mathbb{F}_2^3]\)), \(168\) anti-associative triples, and \(0\) alternativity and Moufang violations for \(\mathbb{O}\) & Exhaustive enumeration of \(8^3 = 512\) triples \\
\texttt{GATE-II05-02} & \texttt{Ch. II.\dotbrk{}5}, Thm. \texttt{II.\dotbrk{}5.\dotbrk{}2} (pt.~1) & Exhaustive enumeration of \(\mathrm{Oct}(\mathbb{F}_2)\) (\(256\) Zorn matrices): \(\omega(x,I)=\mathrm{tr}(x)\), \(\dim V_6 = 6\), Paige loop \(|M_{120}| = 120\), trace split \(64 + 56 = 120\), and quadratic split \(36 + 84 = 120\) & Exhaustive enumeration of \(256\) elements \\
\texttt{GATE-II05-03} & \texttt{Ch. II.\dotbrk{}5}, Thm. \texttt{II.\dotbrk{}5.\dotbrk{}2} (pt.~2) & Exhaustive check of all \(120^3 = 1\,728\,000\) Moufang triples on \(M_{120}\), \(72\) nontrivial idempotents, hyperbolicity of \(q_e\) (\(36\) zeros / \(28\) ones), \(\delta_4 q = 0\), and \(|G_2(2)| = 12\,096\) & Exhaustive enumeration over \(\mathbb{F}_2\) \\
\texttt{GATE-II05-04} & \texttt{Ch. II.\dotbrk{}5}, Props. \texttt{II.\dotbrk{}5.\dotbrk{}1, II.\dotbrk{}5.\dotbrk{}2} & Sedenion signs \(e_{10}e_4 = e_1 e_{15} = -e_{14}\), vanishing of \((e_1+e_{10})(e_4-e_{15}) = 0\) and \((e_3+e_{10})(e_6-e_{15}) = 0\), enumeration of all \(84\) elementary zero-divisor quartets, and Clifford generators \(\mathrm{Cl}_{0,8} \cong \mathrm{Mat}_{16}(\mathbb{R})\) & Exact integer algebra \\
\texttt{GATE-II06-01} & \texttt{Ch. II.\dotbrk{}6}, Thm. \texttt{II.\dotbrk{}6.\dotbrk{}1} & Exhaustive enumeration of \(16\) Boolean tables on \(S_4\) over \(\mathbb{Q}\): \(E_\lambda(\neg q) = I_2 - E_\lambda(q)\), \(c_0^2 + \|\mathbf{c}(q)\|_2^2 = c_0\), and effect filtration \(16 \to 8 \to 2\) at \(\lambda^2 \in \{1/3, 1, 9/4\}\) & Exact rational algebra \\
\texttt{GATE-II06-02} & \texttt{Ch. II.\dotbrk{}6}, Prop. \texttt{II.\dotbrk{}6.\dotbrk{}1} & Step-by-step stabilization \(W_0 \subset W_1 \subset W_2 = W_\infty\) in \(\le d^2-1\) steps, completeness of \(12\) \texttt{MUB} projectors in \(\mathbb{Z}[\omega]\) (\(\operatorname{rank}=9\)) versus \(16\) rational projectors (\(\operatorname{rank}=6\)) in \(\mathrm{Herm}_3(\mathbb{C})\) & Exact cyclotomic and rational algebra \\
\texttt{GATE-II06-03} & \texttt{Ch. II.\dotbrk{}6}, Prop. \texttt{II.\dotbrk{}6.\dotbrk{}1(3)}, Thm. \texttt{II.\dotbrk{}6.\dotbrk{}2} & Unitality \(\Phi^\dagger(I_d) = I_d\), reset-channel counterexample \(\mathrm{tr}(\Phi_{\mathrm{reset}}^\dagger(|0\rangle\langle 0|)) = d\), and Busch valuation linearity & Exact rational algebra \\
\texttt{GATE-II06-04} & \texttt{Ch. II.\dotbrk{}6}, Thm. \texttt{II.\dotbrk{}6.\dotbrk{}2}, \texttt{\S{}II.\dotbrk{}6.\dotbrk{}4} & Busch's symmetric trine POVM in \(\mathbb{Q}(\sqrt{3})\) (\(E_1+E_2+E_3=I_2\), \(E_k^2=\frac{2}{3}E_k\)) and nonlinear hemisphere valuation counterexample on projectors \(\mathcal{P}(\mathbb{C}^2)\) at \(d=2\) & Exact quadratic algebra \(\mathbb{Q}(\sqrt{3})\) \\
\texttt{GATE-II07-01} & \texttt{Ch. II.\dotbrk{}7}, Prop. \texttt{II.\dotbrk{}7.\dotbrk{}1}, Thm. \texttt{II.\dotbrk{}7.\dotbrk{}1} & Verification of \texttt{MUB} at \(d=2,3\), coincidence of the qubit \texttt{SIC} tetrahedron with \(2E_{1/\sqrt{3}}(\delta_s)\) on \(S_4\), planar \(V_4\)-orbit counterexample \((3/5, 4/5, 0)\), and exact verification of all \(36\) overlaps \(|\langle\psi_i|\psi_j\rangle|^2 = 1/4\) of the Hesse \texttt{SIC} configuration at \(d=3\) in \(\mathbb{Z}[\omega]\) & Exact cyclotomic and rational algebra \\
\texttt{GATE-II07-02} & \texttt{Ch. II.\dotbrk{}7}, Thm. \texttt{II.\dotbrk{}7.\dotbrk{}2} & Exhaustive enumeration of \(64\) Hoggar lines in \(\mathbb{Q}(i)\): all \(63\) overlaps \(16/144 = 1/9\), \(F=8I_8\), \(G_{\mathrm{frame}}^2 = 8G_{\mathrm{frame}}\) (\(\operatorname{rank} G_{\mathrm{frame}} = 8\)), \(\operatorname{rank} H = 64\), \(S^2 = 63I_{64} + 18S\), \(\Phi_2 = 1/36\), \(\Phi_3 - \Phi_3^{\mathrm{Welch}} = 11/648 - 1/120 = 7/810 > 0\) & Exact Gaussian and rational arithmetic \\
\texttt{GATE-II07-03} & \texttt{Ch. II.\dotbrk{}7}, Thm. \texttt{II.\dotbrk{}7.\dotbrk{}3} & Peres--Mermin square: commutativity, products \(\pm I_4\), \(\sum \delta b \equiv 0 \pmod 2\), and absence of a solution \(\delta b = \beta\) among all \(512\) tables \(b \in \mathbb{F}_2^9\) & Exhaustive enumeration of \(2^9 = 512\) \\
\texttt{GATE-II07-04} & \texttt{Ch. II.\dotbrk{}7}, \texttt{\S{}II.\dotbrk{}7.\dotbrk{}4} & Tsirelson bound \(S_{\mathrm{CHSH}} = 2\sqrt{2} > 2\) in \(\mathbb{Q}(\sqrt{2})\) (\(|\mathcal{S}_e(X)|=16\)), rational Hardy model (\(e_{A_1 B_1}(-1,-1)=1/12>0\), \(|\mathcal{S}_e(X)|=5\)), and Peres--Mermin square (\(|\mathcal{S}_e(X)|=0\)) & Exact quadratic and sheaf check \\
\texttt{GATE-II08-01} & \texttt{Ch. II.\dotbrk{}8}, Prop. \texttt{II.\dotbrk{}8.\dotbrk{}1} & Whitney identity \(R_1 W_1 = \mathrm{id}\), defect \(W_1 R_1(x\,dx) = \frac{1}{2}dx\), and subdivision chain identity \(\partial'_2 s_2 = s_1 \partial_2\) & Exact rational arithmetic \\
\texttt{GATE-II08-02} & \texttt{Ch. II.\dotbrk{}8}, Thm. \texttt{II.\dotbrk{}8.\dotbrk{}1} & Semi-discrete Cahn--Hilliard flow \(\dot{u} = -M L(\gamma L u + F'(u))\) on \(O_6\): \(\mathbf{1}^{\mathsf{T}}\dot{u} = 0\), \(\frac{dE_h}{dt} = -M\mu^{\mathsf{T}}L\mu < 0\), and exact kernel multiplicities of \(L_{O_6} - \lambda I_6\) (\(\{0, 4^{\times 3}, 6^{\times 2}\}\)) & Exact rational arithmetic \\
\texttt{GATE-II08-03} & \texttt{Ch. II.\dotbrk{}8}, \texttt{\S{}II.\dotbrk{}8.\dotbrk{}4} & Exact integer eigenvectors for spectrum \(\{3, -1, -2\}\) of indefinite Gram matrix \(G_{\mathrm{bad}}\) for \((x^2+y^2)^2\) and exact decomposition \(G_{\mathrm{PSD}} = L D L^{\mathsf{T}} \succeq 0\) & Linear algebra over \(\mathbb{Q}\) \\
\texttt{GATE-II08-04} & \texttt{Ch. II.\dotbrk{}8}, Thm. \texttt{II.\dotbrk{}8.\dotbrk{}2} & Exhaustive enumeration of \(G_{1344}\) on Fano flags \(\mathbb{Q}^{21}\): \(231 = 42 + 7\cdot 27\), \(1771 = 189 + 7\cdot 226\), explicit projector \(P_{\perp,c}\) in \texttt{Rational\{BigInt\}} (\(P_{\perp,c}^2 = P_{\perp,c}\), \(\mathrm{tr}\,P_{\perp,c} = 214\)), rank \(7\cdot 12 = 84\), and \(1771 - 84 = 1687\) & Exact \texttt{Rational\{BigInt\}} arithmetic \\
\texttt{GATE-II09-01} & \texttt{Ch. II.\dotbrk{}9}, Thm. \texttt{II.\dotbrk{}9.\dotbrk{}1} & Lawvere--Cantor diagonal prohibition and analysis of the exponential \(Y^A\) in \(\mathbf{Set}^{C_2}\) (\(|A^{C_2}| = 0\), \(|Y^A| = 4\), \(|(Y^A)^{C_2}| = 2\)) & Combinatorial-categorical check \\
\texttt{GATE-II09-02} & \texttt{Ch. II.\dotbrk{}9}, Thm. \texttt{II.\dotbrk{}9.\dotbrk{}2} (items 1--2) & Verification of the \(2\)-cocycle \(\beta((g,u),(h,v)) = g_1 h_2\) on the \(64\)-element extension \(\widetilde{G}_\beta\), \(\beta(t,t) = 1\), and splitting on subgroups \(K\) with \(\beta|_{K\times K} \sim 0\) & Exhaustive enumeration of \(64^2\) pairs \\
\texttt{GATE-II09-03} & \texttt{Ch. II.\dotbrk{}9}, Thm. \texttt{II.\dotbrk{}9.\dotbrk{}2} (item 3) & Computation of \(\dim H^1(\mathrm{GL}_3(\mathbb{F}_2), \mathbb{F}_2^3) = 1\) (\(\dim Z^1 = 4\), \(\dim B^1 = 3\)), construction of the fixed-point-free \(1\)-cocycle, two orbits \(8 + 56 = 64\) on \(X_{64}\) with stabilizers \(21\) and \(3\), and minimality of quotient \(8 = 168/21\) & Constructive cohomological and group check \\
\texttt{GATE-II09-04} & \texttt{Ch. II.\dotbrk{}9}, Table \texttt{II.\dotbrk{}9.\dotbrk{}1} & Summary cross-check of all \(9\) canonical minimal-memory thresholds of Books I--II & Cross-volume invariant check \\
\texttt{GATE-II09-05} & Entire volume (\texttt{00..\dotbrk{}10\_\dotbrk{}*\_\dotbrk{}V4\_\dotbrk{}0\_\dotbrk{}EN.\dotbrk{}md}) & Strict machine lint checking clean prose, balanced display equations, and integrity of local links across all files of the volume & Strict text-and-structure lint \\
\texttt{GATE-II-SYS-FLOAT} & \texttt{11\_\dotbrk{}verify\_\dotbrk{}full\_\dotbrk{}book\_\dotbrk{}II\_\dotbrk{}v4\_\dotbrk{}0.\dotbrk{}jl} & Automated self-audit of the verifier source code confirming zero floating-point types, tolerances \texttt{atol/\dotbrk{}rtol}, or random number generators & Exact-arithmetic self-audit \\
\end{longtable}\endgroup

}

\subsubsection{VP-II.2. Master Certification Registry of the 31 Statements of Book II Across Epistemic Statuses}\label{vp-ii.2.-master-certification-registry-of-the-31-statements-of-book-ii-across-epistemic-statuses}

In the table below, for each of the \texttt{31} headers of theorems, lemmas, and propositions of the Second Volume, we record its epistemic status, classical foundation, specific contribution of this book, and gate in \texttt{11\_\dotbrk{}verify\_\dotbrk{}full\_\dotbrk{}book\_\dotbrk{}II\_\dotbrk{}v4\_\dotbrk{}0.\dotbrk{}jl}.

{\def\LTcaptype{none} 

\begingroup\scriptsize\setlength{\tabcolsep}{3.5pt}
\begin{longtable}[]{@{}
  >{\centering\arraybackslash}p{(\linewidth - 12\tabcolsep) * \real{0.0430}}
  >{\raggedright\arraybackslash}p{(\linewidth - 12\tabcolsep) * \real{0.1003}}
  >{\raggedright\arraybackslash}p{(\linewidth - 12\tabcolsep) * \real{0.1516}}
  >{\raggedright\arraybackslash}p{(\linewidth - 12\tabcolsep) * \real{0.2858}}
  >{\raggedright\arraybackslash}p{(\linewidth - 12\tabcolsep) * \real{0.2858}}
  >{\raggedright\arraybackslash}p{(\linewidth - 12\tabcolsep) * \real{0.0936}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\centering
No.
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Statement
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Epistemic Status
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Classical Foundation
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Contribution of This Book
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
\texttt{Julia} Gate
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\texttt{1} & \textbf{Theorem II.1.1} & Extension of a classical theorem within contract \(\Gamma\) & Kalman's observability criterion for finite-dimensional linear systems (Kalman, 1960) and stabilization of ascending kernel filtrations via the Cayley--Hamilton theorem. & Shifted-window observability formula \((C B^{j_0}, \dots, C B^{j_0+r-1})|_{W_0}\) under delay threshold \(j_0\), separating zero single-slice response from joint injectivity over horizon \(r\). & \texttt{GATE-II01-02} \\
\texttt{2} & \textbf{Theorem II.1.2} & Classical result in operational notation & The Ho--Kalman minimal linear realization theorem via block Hankel factorization (Ho and Kalman, 1966) and M. P. Sch\"utzenberger's theory of rational series (1961). & Operational reading of the minimal state dimension \(\dim V_{\min} = \operatorname{rank}\mathcal{H}_f\) as linear observer memory carrying the \(\mathrm{GL}_r(K)\) basis gauge torsor (\(|\mathcal{R}| > 1\)). & \texttt{GATE-II01-03} \\
\texttt{3} & \textbf{Proposition II.1.1} & Extension of a classical theorem within contract \(\Gamma\) & Walsh--Hadamard transform and character orthogonality on the elementary abelian group \(\mathbb{F}_2^n\)---classical harmonic analysis on the Boolean cube. & Exact characterization of the \((2^n - n - 1)\)-dimensional shadow kernel of a first-order linear projector, blind to all pure higher-order parities \(k \ge 2\) (including \(\beta = x \oplus c\) on \(S_4\)). & \texttt{GATE-II01-04} \\
\texttt{4} & \textbf{Proposition II.1.2} & Extension of a classical theorem within contract \(\Gamma\) & Permutation representations of the symmetric group \(\mathfrak{S}_n\) and automorphism groups of path and cycle graphs. & Symmetry reduction from full channel permutations \(\mathfrak{S}_n\) to the dihedral or reflection subgroup once a nearest-neighbor quadratic step-energy functional is imposed. & \texttt{GATE-II01-05} \\
\texttt{5} & \textbf{Lemma II.2.1} & Extension of a classical theorem within contract \(\Gamma\) & Formal resolvent identity \((I - wA)^{-1} = \sum_{k \ge 0} w^k A^k\) in formal power series \(K[[w]]\) and the unilateral \(Z\)-transform of linear systems. & Unconditional algebraic alignment of the delay indeterminate \(w = 1/z\) with the Hankel windows of Book I, separated explicitly from the analytic convergence disk \(|z| > \rho(A)\). & \texttt{GATE-II02-01} \\
\texttt{6} & \textbf{Proposition II.2.1} & Extension of a classical theorem within contract \(\Gamma\) & Binary expansions on the circle \(\mathbb{R}/\mathbb{Z}\) and the compact totally disconnected ring of \(2\)-adic integers \(\mathbb{Z}_2\). & Operational reading of the continuous surjection \(\bar{\Phi} : \mathbb{Z}_2 \twoheadrightarrow \mathbb{R}/\mathbb{Z}\) as gluing indistinguishable binary tails (\(0.0111\ldots_2 = 0.1000\ldots_2\)), together with a proof that \(\bar{\Phi}\) is not an additive group homomorphism. & \texttt{GATE-II02-02} \\
\texttt{7} & \textbf{Theorem II.2.1} & Classical result in operational notation & Cayley's rational transform \((I - \frac{h}{2}J_a)^{-1}(I + \frac{h}{2}J_a)\) (Cayley, 1846) and the \([1/1]\) diagonal Pad\'e approximant to the matrix exponential \(\exp(h J_a)\). & Exact second-order jet agreement of the reversible rational step with \(\exp(h J_a)\) without transcendental series, plus the exact cubic remainder coefficient \(+\frac{1}{12}h^3 J_a^3\). & \texttt{GATE-II02-03} \\
\texttt{8} & \textbf{Lemma II.2.2} & Classical result in operational notation & Odd symmetry of the centered logistic function \(\sigma(u) - \frac{1}{2} = \frac{1}{2}\tanh(u/2)\) and its power-series expansion around zero. & Explicit unsaturated linear readout window around the threshold contrasted with tail collapse under clipping and scale saturation. & \texttt{GATE-II02-03} \\
\texttt{9} & \textbf{Proposition II.2.2} & Classical result in operational notation & Ring of dual numbers \(K[\varepsilon]/(\varepsilon^2)\) (Clifford, 1873), algebraic first-order Taylor expansion \(P(x + \varepsilon v) = P(x) + \varepsilon\, dP(x)v\), and the Jacobi chain rule. & Purely algebraic formulation of first-order jets and tangent question pushforwards over any commutative ring \(K\) with zero limit passages \(\Delta x \to 0\). & \texttt{GATE-II02-04} \\
\texttt{10} & \textbf{Lemma II.3.1} & Classical result in operational notation & The identities \(\partial^2 = 0\) and \(\delta^2 = 0\) are the classical fundamental identities of simplicial chains and cochains (Poincar\'e; \v{C}ech cochains; Eilenberg--Steenrod axiomatics, 1952). & Use of this identity as the consistency condition for the observer's local records on the nerve of slices. & \texttt{GATE-II03-01} \\
\texttt{11} & \textbf{Theorem II.3.1} & Original proved result of this book & Simplicial cochains and cohomology of two-dimensional cell complexes over \(\mathbb{F}_2\) (Alexandroff, 1928; \v{C}ech, 1932). & Explicit matrix computation \(\operatorname{rank}\delta_0 = 5\), \(\operatorname{rank}\delta_1 = 4\), and \(\dim_{\mathbb{F}_2} H^1(\mathcal{N}(O_6); \mathbb{F}_2) = 3\) on the checkerboard octahedron nerve of the six slices of \(S_4\). & \texttt{GATE-II03-02} \\
\texttt{12} & \textbf{Theorem II.3.2} & Classical result in operational notation & Smith normal form of integer boundary matrices (H. Smith, 1861), the universal coefficient theorem, and cellular homology of the real projective plane \(\mathbb{R}P^2\). & Contrast between visibility of \(\mathbb{Z}/2\mathbb{Z}\) torsion over \(\mathbb{Z}\) and \(\mathbb{F}_2\) (\(H^2(\mathbb{R}P^2;\mathbb{F}_2) \cong \mathbb{F}_2\)) and complete blindness of the rational window \(H^1(\mathbb{R}P^2;\mathbb{Q}) = H^2(\mathbb{R}P^2;\mathbb{Q}) = 0\). & \texttt{GATE-II03-03} \\
\texttt{13} & \textbf{Theorem II.4.1} & Original proved result of this book & The isomorphism \(W(B_3) \cong \mathfrak{S}_4 \times C_2 \cong \mathrm{Aut}(O_6)\) is a classical fact about the hyperoctahedral symmetry group of the cube and octahedron; signed edge labels and their inversion belong to the language of signed graphs and gain graphs (Harary, 1953; Zaslavsky, 1982--1989). & Separation of the subgroup \(W(D_3) \cong \mathfrak{S}_4\) (preserving charge \(\kappa\) and the nerve \(\mathcal{N}(O_6)\)) from the proper rotation subgroup \(W(B_3)^+ \cong \mathfrak{S}_4\) (preserving \(\kappa\) on \(A_4\) and inverting \(\kappa\) on \(12\) odd rotations). & \texttt{GATE-II04-01} \\
\texttt{14} & \textbf{Proposition II.4.1} & Extension of a classical theorem within contract \(\Gamma\) & Hamilton's quaternion group \(Q_8\) (1843) and the cohomological non-splitting of the central extension \(1 \to C_2 \to Q_8 \to V_4 \to 1\). & Absence of a homomorphic section of quarter-turns over the Klein four-group \(V_4\) (\(|\mathcal{R}| = 0\)) and triple spectral separation of \(W(B_3)\), \(\mathrm{GL}_2(\mathbb{F}_3)\), and \(Q_8\) by elements of orders \(2\) and \(4\). & \texttt{GATE-II04-02} \\
\texttt{15} & \textbf{Theorem II.4.2} & Classical result in operational notation & Item 1 is the classical universal property of a quotient group (homomorphism theorem); the abelianization \(B_3^{\mathrm{ab}} \cong \mathbb{Z}\) is a classical fact about Artin's braid group (1925). & Reading abelianization as the loss of noncommutative memory of permutation order. & \texttt{GATE-II04-03} \\
\texttt{16} & \textbf{Theorem II.5.1} & Classical result in operational notation & Associativity of the group algebra \(K[\mathbb{F}_2^3]\) and representation of the octonions as the twisted group algebra \(\mathbb{R}_\sigma[\mathbb{F}_2^3]\) with a sign \(2\)-cocycle and its \(3\)-coboundary on the Fano plane (Albuquerque and Majid, 1999). & Direct passage from the unsigned commutative-associative Fano table of Book I to the alternative octonion algebra by choosing a sign \(2\)-cocycle \(\sigma\), verified exhaustively across all \(512\) basis triples. & \texttt{GATE-II05-01} \\
\texttt{17} & \textbf{Theorem II.5.2} & Extension of a classical theorem within contract \(\Gamma\) & Zorn's vector-matrix model of split octonions and Paige's simple Moufang loops (1956) are classical constructions. & Separation of the trace split \(64 + 56 = 120\) from the quadratic split \(36 + 84 = 120\) with an exhaustive check of all \(120^3\) Moufang triples. & \texttt{GATE-II05-02, GATE-II05-03} \\
\texttt{18} & \textbf{Proposition II.5.1} & Classical result in operational notation & Cayley--Dickson doubling and the appearance of zero divisors in sedenions belong to classical nonassociative algebra. & Explicit integer zero-divisor witnesses and exhaustive enumeration of all \(84\) elementary quartets. & \texttt{GATE-II05-04} \\
\texttt{19} & \textbf{Proposition II.5.2} & Classical result in operational notation & Eightfold periodicity of real Clifford algebras \(\mathrm{Cl}_{0,n+8} \cong \mathrm{Cl}_{0,n} \otimes \mathrm{Mat}_{16}(\mathbb{R})\) (Cartan, 1908; Bott, 1959; Atiyah--Bott--Shapiro, 1964) and Morita equivalence. & Explicit integer realization of eight anticommuting skew-symmetric generators \(\Gamma_1,\dots,\Gamma_8 \in \mathrm{Mat}_{16}(\mathbb{Z})\) built from left multiplication by octonion basis units. & \texttt{GATE-II05-04} \\
\texttt{20} & \textbf{Theorem II.6.1} & Original proved result of this book & The Pauli basis and the representation of Hermitian matrices via real coefficients are known in linear algebra; the Walsh transform is based on characters. & Quantum threshold filtration of Boolean tables \(16 \to 8 \to 2\) on scene \(S_4\) across \(|\lambda| = 1/\sqrt{3}\) and \(|\lambda| = 1\). & \texttt{GATE-II06-01} \\
\texttt{21} & \textbf{Proposition II.6.1} & Extension of a classical theorem within contract \(\Gamma\) & Stabilization of an ascending chain of subspaces in at most \(\dim - 1\) steps is a classical linear-algebraic argument (Sch\"utzenberger, 1961; Carlyle--Paz, 1971; Tzeng, 1992). & Quantum Nerode equivalence formulated as an observer indistinguishability relation on effects. & \texttt{GATE-II06-02, GATE-II06-03} \\
\texttt{22} & \textbf{Theorem II.6.2} & Classical result in operational notation & Gleason's theorem (1957) on subspace measures for \(d \ge 3\) and Busch's theorem (2003) on effect valuations for \(d \ge 2\) are classical results. & Comparison of the two domains of applicability and explicit analysis of the qubit exception \(d = 2\) via Busch's trine. & \texttt{GATE-II06-03, GATE-II06-04} \\
\texttt{23} & \textbf{Proposition II.7.1} & Classical result in operational notation & The bound \(k \le d + 1\) and complete families of mutually unbiased bases in prime-power dimensions are classical results of Ivanovi\'{c} (1981) and Wootters--Fields (1989). & Formulation of explicit families at \(d = 2, 3\) as sets of mutually complementary observer questions. & \texttt{GATE-II07-01} \\
\texttt{24} & \textbf{Theorem II.7.1} & Extension of a classical theorem within contract \(\Gamma\) & The tetrahedron of four equiangular complex lines and symmetric informationally complete families have been studied previously (Zauner, 1999; Renes et al., 2004). & Coincidence of the qubit \texttt{SIC} tetrahedron with the boundary points \(2E_{1/\sqrt{3}}(\delta_s)\) of the four-state scene \(S_4\). & \texttt{GATE-II07-01} \\
\texttt{25} & \textbf{Theorem II.7.2} & Classical result in operational notation & Hoggar's sixty-four equiangular lines (1982) and frame potentials (Welch, 1974; Benedetto--Fickus, 2003) are classical constructions. & Exact matrix calculation in \(\mathbb{Q}(i)\) and verification of the third frame-potential gap \(\Phi_3 - \Phi_3^{\mathrm{Welch}} = 7/810 > 0\). & \texttt{GATE-II07-02} \\
\texttt{26} & \textbf{Theorem II.7.3} & Extension of a classical theorem within contract \(\Gamma\) & The Peres--Mermin square (1990) and the Abramsky--Brandenburger sheaf-theoretic description of contextuality (2011) are published classical results. & Exact comparison with the parity obstruction \(\kappa\) in the one-dimensional cokernel over \(\mathbb{F}_2\) and the three-level hierarchy of global sections \(|\mathcal{S}_e(X)| = 16 \supsetneq 5 \supsetneq 0\). & \texttt{GATE-II07-03, GATE-II07-04} \\
\texttt{27} & \textbf{Proposition II.8.1} & Classical result in operational notation & Whitney forms (1957), the de Rham map, and cohomology invariance under subdivision are classical constructions. & Explicit rational verification of the one-sided identity \(R_1 W_1 = \mathrm{id}\) and the reconstruction defect inside a cell. & \texttt{GATE-II08-01} \\
\texttt{28} & \textbf{Theorem II.8.1} & Extension of a classical theorem within contract \(\Gamma\) & Conservative Cahn--Hilliard gradient flows and their discrete analogues on graphs are established constructions. & Explicit free-energy dissipation law on the octahedron graph \(O_6\) with spectrum \(L_{O_6} = \{0, 4^{\times 3}, 6^{\times 2}\}\). & \texttt{GATE-II08-02} \\
\texttt{29} & \textbf{Theorem II.8.2} & Original proved result of this book & Isotypic character decomposition (Frobenius, Schur) and sum-of-squares representations via positive semidefinite Gram matrices (Hilbert, 1888; Choi--Lam--Reznick, 1995; Parrilo, 2000; Lasserre, 2001; Gatermann--Parrilo, 2004). & Isotypic splitting \(231 = 42 + 7\cdot 27\) and \(1771 = 189 + 7\cdot 226\) on the \(21\) flags of the Fano plane and the explicit rational orthogonal projector \(P_{\perp,c}\) of codimension \(84\) (\(1771 - 84 = 1687\)). & \texttt{GATE-II08-04} \\
\texttt{30} & \textbf{Theorem II.9.1} & Extension of a classical theorem within contract \(\Gamma\) & Lawvere's diagonal fixed-point theorem (1969) rests on the categorical form of Cantor's diagonal argument. & Separation of pointwise surjectivity from the exponential in \(\mathbf{Set}^{C_2}\) (\(|Y^A| = 4\), \(|(Y^A)^{C_2}| = 2\)) with the observer-stratification rule. & \texttt{GATE-II09-01} \\
\texttt{31} & \textbf{Theorem II.9.2} & Original proved result of this book & Cohomological classification of group extensions and the correspondence between \(1\)-cocycles and complements in semidirect products belong to classical group theory. & Explicit computation of the \(64\)-element non-split extension \(\widetilde{G}_\beta\) and the two orbits \(8 + 56 = 64\) of the affine action of \(\mathrm{GL}_3(\mathbb{F}_2)\) on \(X_{64}\). & \texttt{GATE-II09-02, GATE-II09-03} \\
\end{longtable}\endgroup

}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsection{Appendix AD-II. Concordance of Notation and Cross-Chapter Structural Invariants of Book II}\label{appendix-ad-ii.-concordance-of-notation-and-cross-chapter-structural-invariants-of-book-ii}

{\def\LTcaptype{none} 

\begingroup\footnotesize\setlength{\tabcolsep}{4.5pt}
\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\linewidth - 6\tabcolsep) * \real{0.1829}}
  >{\raggedright\arraybackslash}p{(\linewidth - 6\tabcolsep) * \real{0.5030}}
  >{\raggedright\arraybackslash}p{(\linewidth - 6\tabcolsep) * \real{0.2741}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Symbol
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Mathematical Object
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Where Introduced and Used
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\(\mathcal{O}_d,\; \mathcal{R}_d,\; \mathcal{H}\) & Observability, reachability, and block Hankel operators (\(\operatorname{rank}\mathcal{H} = \dim V_{\min}\)) & \texttt{Chapter II.\dotbrk{}1} (\texttt{Theorems II.\dotbrk{}1.\dotbrk{}1, II.\dotbrk{}1.\dotbrk{}2}) \\
\(T_{\mathrm{Cayley}}(h)\) & Cayley transform \((I - \frac{h}{2}J_a)^{-1}(I + \frac{h}{2}J_a) = \exp(h J_a) + \frac{1}{12}h^3 J_a^3 + O(h^4)\) & \texttt{Chapter II.\dotbrk{}2} (\texttt{Theorem II.\dotbrk{}2.\dotbrk{}1}) \\
\(\mathcal{N}(O_6),\; \mathcal{S}_w\) & Six-slice nerve of scene \(S_4\) (\(\dim_{\mathbb{F}_2} H^1 = 3\)) and presheaf of \(\mathbb{F}_2\)-torsors of local potentials & \texttt{Chapter II.\dotbrk{}3} (\texttt{Theorem II.\dotbrk{}3.\dotbrk{}1}, \texttt{\S{}II.\dotbrk{}3.\dotbrk{}3}) \\
\(W(B_3),\; W(D_3),\; W(B_3)^+\) & Full octahedral symmetry group (\(48\)), \(\kappa\)-preserving subgroup (\(24\)), and proper rotation subgroup (\(24\)); \(A_4 = W(D_3) \cap W(B_3)^+\) (\(12\)) & \texttt{Chapter II.\dotbrk{}4} (\texttt{Theorem II.\dotbrk{}4.\dotbrk{}1}, \texttt{OPER.\dotbrk{}4}) \\
\(\mathbb{R}_\sigma[\mathbb{F}_2^3],\; \mathrm{Oct}(\mathbb{F}_2),\; M_{120}\) & Twisted group algebra of octonions, \(256\) Zorn matrices over \(\mathbb{F}_2\), and Paige's simple Moufang loop (\(120 = 64 + 56 = 36 + 84\)) & \texttt{Chapter II.\dotbrk{}5} (\texttt{Theorems II.\dotbrk{}5.\dotbrk{}1, II.\dotbrk{}5.\dotbrk{}2}) \\
\(E_\lambda(q),\; \mathcal{E}(\mathcal{H}),\; W_\infty\) & Contrast-\(\lambda\) effect operator on \(S_4\) (filtration \(16 \to 8 \to 2\)), effect cone, and future quantum-question subspace & \texttt{Chapter II.\dotbrk{}6} (\texttt{Theorem II.\dotbrk{}6.\dotbrk{}1}, \texttt{Prop. II.\dotbrk{}6.\dotbrk{}1}) \\
\(\Phi_k,\; \mathcal{S}_e(X)\) & \(k\)-th frame potential (\(\Phi_3^{\mathrm{Hoggar}} = 11/648 > 1/120\)) and presheaf of admissible global assignments (\(16 \supsetneq 5 \supsetneq 0\)) & \texttt{Chapter II.\dotbrk{}7} (\texttt{Theorems II.\dotbrk{}7.\dotbrk{}2, II.\dotbrk{}7.\dotbrk{}3}, \texttt{\S{}II.\dotbrk{}7.\dotbrk{}4}) \\
\(W_k,\; R_k,\; P_{\perp,c}\) & Whitney and de Rham maps (\(R_1 W_1 = \mathrm{id}\)) and rational orthogonal projector off the degenerate kernel on Fano flags (\(1771 - 84 = 1687\)) & \texttt{Chapter II.\dotbrk{}8} (\texttt{Prop. II.\dotbrk{}8.\dotbrk{}1}, \texttt{Theorem II.\dotbrk{}8.\dotbrk{}2}) \\
\(Y^A,\; \widetilde{G}_\beta,\; X_{64}\) & Exponential in \(\mathbf{Set}^{C_2}\) (\(|Y^A(*)| = 4\)), central extension over \(\mathbb{F}_2^2\), and \(64\)-element carrier with orbits \(8 + 56\) under \(\mathrm{GL}_3(\mathbb{F}_2)\) & \texttt{Chapter II.\dotbrk{}9} (\texttt{Theorems II.\dotbrk{}9.\dotbrk{}1, II.\dotbrk{}9.\dotbrk{}2}) \\
\end{longtable}\endgroup

}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsection{Classical Mathematical Sources of the Volume}\label{classical-mathematical-sources-of-the-volume}

For every statement, the hypotheses of the original classical theorem are strictly preserved (in particular, the dimension restriction \(d \ge 3\) in Gleason's 1957 theorem on projective measures is kept distinct from Busch's 2003 theorem on valuations over the full effect cone for \(d \ge 2\)).

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  Ho, B. L., \& Kalman, R. E. (1966). Effective construction of linear state-variable models from input/output functions. \emph{Regelungstechnik}, 14(12), 545--548. https://doi.org/10.1524/auto.1966.14.112.545
\item
  Sch\"utzenberger, M. P. (1961). On the definition of a family of automata. \emph{Information and Control}, 4(2--3), 245--270. https://doi.org/10.1016/S0019-9958(61)80020-X
\item
  Carlyle, J. W., \& Paz, A. (1971). Realizations by stochastic finite automata. \emph{Journal of Computer and System Sciences}, 5(1), 26--40. https://doi.org/10.1016/S0022-0000(71)80005-3
\item
  Tzeng, W.-G. (1992). A polynomial-time algorithm for the equivalence of probabilistic automata. \emph{SIAM Journal on Computing}, 21(2), 216--227. https://doi.org/10.1137/0221017
\item
  Eilenberg, S., \& Steenrod, N. (1952). \emph{Foundations of Algebraic Topology}. Princeton University Press.
\item
  Zaslavsky, T. (1982). Signed graphs. \emph{Discrete Applied Mathematics}, 4(1), 47--74. https://doi.org/10.1016/0166-218X(82)90033-6
\item
  Artin, E. (1925). Theorie der Z\"opfe. \emph{Abhandlungen aus dem Mathematischen Seminar der Universit\"at Hamburg}, 4, 47--72. https://doi.org/10.1007/BF02950718
\item
  Albuquerque, H., \& Majid, S. (1999). Quasialgebra structure of the octonions. \emph{Journal of Algebra}, 220(1), 188--224. https://doi.org/10.1006/jabr.1998.7850
\item
  Paige, L. J. (1956). A class of simple Moufang loops. \emph{Proceedings of the American Mathematical Society}, 7(3), 471--482. https://doi.org/10.2307/2032757
\item
  Gleason, A. M. (1957). Measures on the closed subspaces of a Hilbert space. \emph{Journal of Mathematics and Mechanics}, 6(6), 885--893. https://doi.org/10.1512/iumj.1957.6.56050
\item
  Busch, P. (2003). Quantum states and generalized observables: A simple proof of Gleason's theorem. \emph{Physical Review Letters}, 91(12), 120403. https://doi.org/10.1103/PhysRevLett.91.120403
\item
  Ivanovi\'{c}, I. D. (1981). Geometrical description of quantal state determination. \emph{Journal of Physics A: Mathematical and General}, 14(12), 3241--3245. https://doi.org/10.1088/0305-4470/14/12/019
\item
  Wootters, W. K., \& Fields, B. D. (1989). Optimal state-determination by mutually unbiased measurements. \emph{Annals of Physics}, 191(2), 363--381. https://doi.org/10.1016/0003-4916(89)90322-9
\item
  Renes, J. M., Blume-Kohout, R., Scott, A. J., \& Caves, C. M. (2004). Symmetric informationally complete quantum measurements. \emph{Journal of Mathematical Physics}, 45(6), 2171--2180. https://doi.org/10.1063/1.1737053
\item
  Hoggar, S. G. (1982). Two quaternionic 4-polytopes. In \emph{The Geometric Vein: The Coxeter Festschrift} (pp.~219--230). Springer. https://doi.org/10.1007/978-1-4612-5648-9\_14
\item
  Welch, L. R. (1974). Lower bounds on the maximum cross correlation of signals. \emph{IEEE Transactions on Information Theory}, 20(3), 397--399. https://doi.org/10.1109/TIT.1974.1055219
\item
  Peres, A. (1990). Incompatible results of quantum measurements. \emph{Physics Letters A}, 151(3--4), 107--108. https://doi.org/10.1016/0375-9601(90)90172-K ; Mermin, N. D. (1990). Simple unified form for the major no-hidden-variables theorems. \emph{Physical Review Letters}, 65(27), 3373--3376. https://doi.org/10.1103/PhysRevLett.65.3373
\item
  Hardy, L. (1993). Nonlocality for two particles without inequalities for almost all entangled states. \emph{Physical Review Letters}, 71(11), 1665--1668. https://doi.org/10.1103/PhysRevLett.71.1665
\item
  Abramsky, S., \& Brandenburger, A. (2011). The sheaf-theoretic structure of non-locality and contextuality. \emph{New Journal of Physics}, 13(11), 113036. https://doi.org/10.1088/1367-2630/13/11/113036 ; Abramsky, S., Mansfield, S., \& Soares Barbosa, R. (2012). The cohomology of non-locality and contextuality. \emph{Electronic Proceedings in Theoretical Computer Science}, 95, 1--14. https://doi.org/10.4204/EPTCS.95.1
\item
  Whitney, H. (1957). \emph{Geometric Integration Theory}. Princeton University Press.
\item
  Hilbert, D. (1888). \"Uber die Darstellung definiter Formen als Summe von Formenquadraten. \emph{Mathematische Annalen}, 32(3), 342--350 ; Choi, M. D., Lam, T. Y., \& Reznick, B. (1995). Sums of squares of real polynomials. \emph{Proceedings of Symposia in Pure Mathematics}, 58(2), 103--126.
\item
  Parrilo, P. A. (2000). \emph{Structured Semidefinite Programs and Semialgebraic Geometry Methods in Robustness and Optimization} (PhD thesis, California Institute of Technology) ; Lasserre, J. B. (2001). Global optimization with polynomials and the problem of moments. \emph{SIAM Journal on Optimization}, 11(3), 796--817 ; Gatermann, K., \& Parrilo, P. A. (2004). Symmetry groups, semidefinite programs, and sums of squares. \emph{Journal of Pure and Applied Algebra}, 192(1--3), 95--128. https://doi.org/10.1016/j.jpaa.2003.12.011
\item
  Lawvere, F. W. (1969). Diagonal arguments and cartesian closed categories. In \emph{Category Theory, Homology Theory and their Applications II} (Lecture Notes in Mathematics, Vol. 92, pp.~134--145). Springer. Reprint in \emph{Reprints in Theory and Applications of Categories}, 15 (2006), 1--13.
\end{enumerate}

\end{document}